\documentclass[aps,prx,twocolumn,superscriptaddress,amsmath,amssymb,longbibliography]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{graphicx}
\usepackage{amsthm}
\usepackage{mathtools}
\usepackage{mathrsfs}
\usepackage{bm}
\usepackage{braket}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\ran}{ran}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\Qss}{Q_{\mathrm{ss}}}
\newcommand{\Pss}{P_{\mathrm{ss}}}
\newcommand{\Ehalf}{\mathcal{E}_{1/2}^{(2)}}
\newcommand{\Lerr}{\mathcal{L}_{\mathrm{err}}}
\newcommand{\Lpriv}{\mathcal{L}_{\mathrm{priv}}}
\newcommand{\Dres}{D_{\mathrm{res}}}
\newcommand{\Dside}{D_{\mathrm{side}}}
\newcommand{\Kto}{K_{\to}}
\newcommand{\KD}{K_{D}}
\newcommand{\PG}{\mathcal{P}_{G}}
\newcommand{\MG}{\mathcal{M}_{G}}
\newcommand{\HR}{H_{\mathbb{R}}}

\begin{document}

\title{Undecidable PPT Superactivation and the Algorithmic Obstruction of Symmetric Side Channels}

% === ARCHIVE:META:BEGIN ===
\author{Shuaifan Cao}
\affiliation{State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China}
\affiliation{Shanghai Buchou Quantum Technology Co., Ltd.}
\author{Xinyang Yu}
\affiliation{State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China}
\affiliation{Shanghai Buchou Quantum Technology Co., Ltd.}
\author{Xiaopeng Li}
\email[Corresponding author: ]{xiaopeng\_li@fudan.edu.cn}
\affiliation{State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China}
\affiliation{Shanghai Buchou Quantum Technology Co., Ltd.}
\date{\today}
% === ARCHIVE:META:END ===

\begin{abstract}
Entangled inputs make quantum coherent information nonadditive and allow zero-capacity channels to superactivate, leaving open whether quantum capacity positivity---or even the single-letter, additive symmetric-side-channel capacity $\Qss$---is algorithmically or algebraically tractable. Here we establish a rank-free universal catalysis equivalence showing that $\Qss(\mathcal{N})>0$ holds if and only if $\Ehalf\otimes\mathcal{N}$ has positive unassisted quantum and private capacity for a single fixed single-qubit $50\%$ erasure channel $\Ehalf$ (superactivating precisely those zero-capacity channels with $Q(\mathcal{N})=0<\Qss(\mathcal{N})$, including PPT examples). Coupling a complete-order resolvent criterion to a shared signed operator-to-channel compiler (equipped with a Sylvester--Hadamard positive-partial-transpose shield where PPT structure is required), we close four successive escape hatches. Conditional on the standard nonlocal-game gap of $\mathrm{MIP}^*=\mathrm{RE}$, deciding fixed-qubit PPT superactivation and positivity of $Q$, $P$, $\Qss$, and one-way distillable key $\Kto$ are $\mathrm{RE}$-complete, and no total computable function upper-bounds any of the finite witness sizes. Under maximally entangled completeness of $\mathrm{MIP}^*=\mathrm{RE}$, even $\pm 1/4$-bit additive approximation of $\Qss$ on real-rational PPT channels is uncomputable, while an $\Omega((\log_2 D)^2)$ block-recovery barrier isolates rate dilution in fixed-alphabet erasure simulation. Unconditionally, at fixed finite dimensions $\{Q=0\}$ and $\{\Qss=0\}$ are non-semialgebraic, every fixed-format finite-degree Gram or sum-of-squares truncation is incomplete, and witness sizes diverge approaching a non-anti-degradable zero-capacity limit. Finally, the sharp law $Q\le P\le\Pss\le 2\Qss$ and a transpose-simulated PPT channel with $P=0<\Qss$ achieve quantum superactivation from two channels whose private capacities both vanish.
\end{abstract}

\maketitle

% ==============================================================================
\section{Introduction}
\label{sec:intro}
% ==============================================================================

In classical information theory, Shannon's channel coding theorem reduces the capacity of any memoryless channel to a single-letter concave optimization, making both zero-capacity detection and numerical approximation algorithmically elementary. Quantum communication breaks this picture at its root. Entangled inputs across channel uses make coherent information strictly nonadditive, so determining whether a finite-dimensional memoryless quantum channel $\mathcal{M}$ has positive regularized quantum capacity $Q(\mathcal{M})>0$ or positive private classical capacity $P(\mathcal{M})>0$ can require checking arbitrarily large blocks of parallel uses~\cite{Lloyd1997,Shor2002,Devetak2005,Cubitt2015}. Even more counterintuitively, two channels that individually cannot transmit quantum information---a $50\%$ erasure channel and a positive-partial-transpose (PPT) channel---can superactivate when used in parallel to achieve $Q>0$~\cite{SmithYard2008,HHH1998}.

Because unbounded multi-letter regularization ($n\to\infty$) is the most visible obstacle to evaluating $Q(\mathcal{M})$, four natural escape hatches have long framed the search for tractable characterizations. First, eliminating regularization via the strictly additive, single-letter symmetric-side-channel-assisted quantum capacity $\Qss(\mathcal{N})$~\cite{SSW2008,Smith2008} might restore algorithmic decidability of positive capacity. Second, even if exact positivity is undecidable, the obstruction might be a fragile boundary artifact while $\Qss$ remains approximable to coarse additive precision. Third, intractability might arise solely when physical dimensions grow without bound, whereas fixing input and output dimensions $(d_A,d_B)$ might render zero-capacity loci semialgebraic and decidable by finite-degree semidefinite or sum-of-squares (SOS) hierarchies. Fourth, PPT superactivation might simply act as an operational proxy detecting positive private capacity $P(\mathcal{P})>0$ on the PPT factor, mirroring the private-bit mechanism of Smith and Yard~\cite{SmithYard2008,HHHO2005}; while recent September~2026 constructions~\cite{Uthirakalyani2026,ZhuWang2026} already separate zero private capacity from superactivation (using a larger composite helper~\cite{Uthirakalyani2026} or achieving positive joint private capacity with $\Ehalf$~\cite{ZhuWang2026}), clarifying the sharp universal quantitative relation among $P$, $\Pss$, and $\Qss$ and exhibiting an explicit real-rational PPT channel with $P=0$ that superactivates quantum capacity directly with $\Ehalf$ and certified quantitative $\Qss$ lower bounds remain essential to completing this picture.

\begin{table*}[t]
\centering
\caption{Landscape of quantum channel capacity hardness, symmetric-side-channel dimensionality, and PPT superactivation. Conditional results cite the nonlocal-game complexity input explicitly; unconditional results hold independently of $\mathrm{MIP}^*=\mathrm{RE}$.}
\label{tab:comparison}
{\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}p{0.19\textwidth}p{0.21\textwidth}p{0.33\textwidth}p{0.20\textwidth}@{}}
\toprule
Work & Channel class / target & Core established result & Complexity / algebraic status \\
\midrule
{\raggedright Smith \& Yard (2008)~\cite{SmithYard2008}; Smith, Smolin \& Winter (2008)~\cite{SSW2008}} &
{\raggedright $50\%$ erasure $\otimes$ PPT private channel; general $\Qss$} &
{\raggedright Superactivation $Q(\mathcal{E}_{1/2}\otimes\mathcal{P})>0$ with $P(\mathcal{P})>0$; additive single-letter $\Qss$ formula} &
{\raggedright Existential construction; decidability left open} \\
\addlinespace[4pt]
{\raggedright Cubitt \emph{et al.} (2015)~\cite{Cubitt2015}} &
{\raggedright Finite-dimensional channels of varying dimension} &
{\raggedright Unbounded blocklength $n$ needed for $Q^{(1)}(\mathcal{N}^{\otimes n})>0$ (no fixed finite cutoff)} &
{\raggedright Unbounded $n$; decidability and growth rate open} \\
\addlinespace[4pt]
{\raggedright Bhattacharyya, Mehta \& Zhao (FOCS 2026)~\cite{BMZ2026}} &
{\raggedright General channels; one-shot zero-error entanglement-assisted $C_0$} &
{\raggedright $\mathrm{QMA}$-hardness of general $Q(\mathcal{N})$; $\mathrm{RE}$-hardness for restricted one-shot zero-error classical variant} &
{\raggedright Asymptotic $Q>0$, $P>0$, and superactivation open} \\
\addlinespace[4pt]
{\raggedright Uthirakalyani, Halder \& Elkouss (Sept.\ 2026)~\cite{Uthirakalyani2026}; Zhu \& Wang (Sept.\ 2026)~\cite{ZhuWang2026}} &
{\raggedright Zero-private-capacity Pauli / $4$-level channels with composite helper or $\Ehalf$} &
{\raggedright Existence of quantum superactivation from two $P=0$ channels with a larger composite helper~\cite[Sec.~5, Eqs.~(51)--(53)]{Uthirakalyani2026}; $P(\Ehalf\otimes\mathcal{N})>0.0001903$ for a $P=0$ channel (Lean~4)~\cite[Thm.~1, App.~A]{ZhuWang2026}, giving $Q(\Ehalf\otimes\mathcal{N})>0$ via our Theorem~\ref{thm:half-erasure-equiv}} &
{\raggedright Unconditional existence constructions} \\
\addlinespace[4pt]
{\raggedright Sandhu (Oct.\ 2026)~\cite{Sandhu2026a,Sandhu2026b}} &
{\raggedright Complete channel information orders; $4$-dimensional flagged self-activation channel} &
{\raggedright Equivalence and undecidability of complete channel information orders~\cite{Sandhu2026a}; transfer to exact-zero $Q,P$ and one-way distillation via a flagged $4$-dimensional auxiliary-input channel (under prescribed two-way distillation lower bounds)~\cite{Sandhu2026b}} &
{\raggedright Complete-order undecidability reductions} \\
\addlinespace[4pt]
{\raggedright Iyer \emph{et al.} (2026)~\cite{IGAMS2026}} &
{\raggedright Full-Kraus-rank channels; anti-degradable boundary} &
{\raggedright For full-Kraus-rank channels with $\Qss>0$, no finite side dimension attains the optimal value (a finite witness exists by Eq.~\eqref{eq:qss-single-letter}); diverging witness dimension near anti-degradable boundary} &
{\raggedright Unconditional Fisher-information analysis} \\
\addlinespace[4pt]
{\raggedright Contemporaneous preprints (2026)~\cite{Wang2026a,Wang2026b}} &
{\raggedright General memoryless channels ($Q$, $P$, $C$)} &
{\raggedright Independent undecidability and additive noncomputability analyses for memoryless channel capacities} &
{\raggedright Conditional on $\mathrm{MIP}^*=\mathrm{RE}$} \\
\addlinespace[4pt]
{\raggedright \textbf{This work} (Theorems~\ref{thm:superactivation}--\ref{thm:private-laws}, Corollary~\ref{cor:fixed-dim-blocklength})} &
{\raggedright Fixed $\Ehalf\otimes\mathcal{P}$ (real-rational PPT $\mathcal{P}$); fixed-dimension families; $\Lpriv^{(d)}$, $\HR$} &
{\raggedright Universal $\Ehalf$ catalysis; $\mathrm{RE}$-complete fixed-qubit PPT superactivation and $Q,P,\Kto,\Qss>0$; $\pm 1/4$-bit uncomputable $\Qss$; fixed-dimension non-semialgebraicity \& SOS incompleteness; sharp $P\le 2\Qss$, $4\to 8$ gap, and new real-rational transpose-simulated PPT $\HR$ with fixed qubit helper $\Ehalf$ and explicit bound $\Qss(\HR)>0.004573$~bit} &
{\raggedright Theorems~\ref{thm:superactivation}--\ref{thm:qss-additive}: $\mathrm{MIP}^*=\mathrm{RE}$; Theorems~\ref{thm:nonsemialgebraic}--\ref{thm:private-laws} \& Corollary~\ref{cor:fixed-dim-blocklength}: unconditional} \\
\bottomrule
\end{tabular*}}
\end{table*}

In this paper we close all four escape hatches via one shared mechanism: a rank-free universal catalysis equivalence for \emph{one fixed single-qubit $50\%$ erasure channel} $\Ehalf$ (Sec.~\ref{sec:catalysis}; Theorem~\ref{thm:half-erasure-equiv} in Appendix~\ref{app:coding}), paired with a complete-order resolvent criterion and a shared signed operator-to-channel compiler (augmented by a Sylvester--Hadamard PPT shield for our PPT constructions). In Sec.~\ref{sec:thm1} (Theorem~\ref{thm:superactivation}), we prove $\mathrm{RE}$-completeness of fixed-qubit PPT superactivation and of $Q,P,\Kto,\Qss>0$, showing that no total computable function upper-bounds any of the finite witness sizes (complementing complete-order capacity reductions via flagged four-dimensional self-activation channels~\cite{Sandhu2026a,Sandhu2026b}). Section~\ref{sec:thm2} (Theorem~\ref{thm:qss-additive}) reuses the same PPT family with a dimension-independent cubic entropy remainder and rational localization window to establish $\pm 1/4$-bit additive uncomputability of single-letter $\Qss$ and an $\Omega((\log_2 D)^2)$ erasure block-recovery barrier. Section~\ref{sec:thm3} (Theorem~\ref{thm:nonsemialgebraic} and Corollary~\ref{cor:fixed-dim-blocklength}) encodes a degree-six spectral ladder to prove unconditional fixed-dimension non-semialgebraicity, SOS incompleteness, and diverging witness sizes and blocklengths approaching a non-anti-degradable zero-capacity limit. Finally, building on the September~2026 zero-private-capacity superactivation constructions~\cite{Uthirakalyani2026,ZhuWang2026}, Sec.~\ref{sec:thm4} (Theorem~\ref{thm:private-laws}) establishes the sharp universal hierarchy $Q\le P\le\Pss\le 2\Qss$ (with $4\to 8$ separation $\Lpriv$) and adds a new real-rational transpose-simulated PPT construction $\HR$ that achieves quantum superactivation directly with the fixed single-qubit helper $\Ehalf$ together with explicit quantitative $\Qss$ lower bounds (Table~\ref{tab:comparison}).

Throughout the paper we keep unconditional theorems strictly separated from results relying on nonlocal-game complexity. The universal fixed-qubit catalysis equivalence (Sec.~\ref{sec:catalysis}), the complete-order resolvent criterion, the cubic entropy remainder and block-recovery barrier of Theorem~\ref{thm:qss-additive}, all of Theorem~\ref{thm:nonsemialgebraic} and Corollary~\ref{cor:fixed-dim-blocklength} (fixed-dimension non-semialgebraicity, SOS incompleteness, and diverging witness sizes and blocklengths), and all of Theorem~\ref{thm:private-laws} (sharp $P\le 2\Qss$ and zero-private-capacity PPT superactivation) are proved unconditionally from finite-dimensional operator algebra and real algebraic geometry. Theorem~\ref{thm:superactivation} and the zero-indicator part of Theorem~\ref{thm:qss-additive} are conditional solely on the standard two-player one-round tensor-product gap theorem of $\mathrm{MIP}^*=\mathrm{RE}$~\cite{JNVWY2020} ($\omega^*(G)=1$ versus $\omega^*(G)\le 1/2$, without synchronous completeness or finite-dimensional attainment of value~$1$). The uniform $\pm 1/4$-bit additive uncomputability of $\Qss$ in Theorem~\ref{thm:qss-additive} additionally invokes the maximally entangled (also implied by synchronous) completeness formulation of $\mathrm{MIP}^*=\mathrm{RE}$ with tensor-product soundness~\cite{JNVWY2020,MNY2022}.

% ==============================================================================
\section{Universal Fixed-Qubit Catalysis and the Resolvent--PPT Compiler}
\label{sec:catalysis}
% ==============================================================================

All Hilbert spaces below are finite dimensional over $\mathbb{C}$, with no common dimension bound inside suprema over auxiliary spaces. A quantum channel $\mathcal{N}:\mathcal{B}(\mathcal{H}_A)\to\mathcal{B}(\mathcal{H}_B)$ is a completely positive trace-preserving (CPTP) linear map with Stinespring isometry $V_{\mathcal{N}}:A\to BE$~\cite{Stinespring1955}, defining $\mathcal{N}(X)=\Tr_E(V_{\mathcal{N}} X V_{\mathcal{N}}^\dagger)$ and complementary channel $\mathcal{N}^c(X)=\Tr_B(V_{\mathcal{N}} X V_{\mathcal{N}}^\dagger)$. Throughout the entire paper we enforce one global Choi convention: the unnormalized Choi matrix and normalized Choi state of $\mathcal{N}$ are
\begin{equation}
J_{\mathcal{N}} = \sum_{i,j=1}^{d_A} \ket{i}\!\bra{j}\otimes\mathcal{N}(\ket{i}\!\bra{j}),
\qquad
\rho_{\mathcal{N}} = \frac{J_{\mathcal{N}}}{d_A},
\label{eq:choi-convention}
\end{equation}
where $d_A=\dim\mathcal{H}_A$. A channel $\mathcal{N}$ is PPT if $J_{\mathcal{N}}^{\Gamma_B}\ge 0$, where $\Gamma_B$ denotes partial transposition on output $B$ in a fixed computational basis, equivalently if $\mathcal{N}^\Gamma=\mathsf{T}_B\circ\mathcal{N}$ is completely positive~\cite{Choi1975}. Real-rational means all matrix entries lie in $\mathbb{Q}$ in fixed computational bases, while states, measurements, and codes in capacity optimizations may be arbitrary complex operators.

We write $S(\rho)=-\Tr(\rho\log_2\rho)$ for von Neumann entropy in bits ($0\log 0=0$), $S(X|Y)=S(XY)-S(Y)$, $I(X;Y)=S(X)+S(Y)-S(XY)$, $I(X;Y|Z)=I(X;YZ)-I(X;Z)$, and $h_2(t)=-t\log_2 t-(1-t)\log_2(1-t)$. For analytic expansions we also use the unnormalized natural-logarithm entropy $S_{\ee}(H)=-\Tr(H\ln H)$ in nats on positive semidefinite matrices $H$, dividing by $\ln 2$ to convert to bits. For a channel $\mathcal{N}$, the coherent information $I_c(\mathcal{N},\rho)=S(\mathcal{N}(\rho))-S(\mathcal{N}^c(\rho))$ and single-letter private information $P^{(1)}(\mathcal{N})=\sup_{\{p_x,\rho_x\}}[\chi(X;B)-\chi(X;E)]$ (with Holevo quantity $\chi(X;B)=I(X;B)$) yield the operational unassisted capacities
\begin{equation}
Q(\mathcal{N}) = \sup_{n\ge 1}\frac{Q^{(1)}(\mathcal{N}^{\otimes n})}{n},
\qquad
P(\mathcal{N}) = \sup_{n\ge 1}\frac{P^{(1)}(\mathcal{N}^{\otimes n})}{n},
\label{eq:qp-regularized}
\end{equation}
where $Q^{(1)}(\mathcal{N})=\max_\rho I_c(\mathcal{N},\rho)$~\cite{Lloyd1997,Shor2002,Devetak2005}. For a bipartite state $\rho_{AB}$ with purification $\psi_{ABE}$, the one-way distillable key rate is $\Kto(\rho_{AB})=\sup_{n\ge 1}n^{-1}\sup_{\{M_{xt}\}}[I(X;B^n|T)-I(X;E^n|T)]$ over finite POVMs on $A^n$ with private output $X$ and public transcript $T$~\cite{DevetakWinter2005}; $\KD(\rho_{AB})$ denotes the two-way distillable key rate. Classical capacity is $C(\mathcal{N})=\sup_{n\ge 1}n^{-1}\chi^{(1)}(\mathcal{N}^{\otimes n})$~\cite{Holevo1998,SW1997}, and regularized minimum output entropy is $s(\mathcal{N})=\inf_{n\ge 1}n^{-1}\min_\rho S(\mathcal{N}^{\otimes n}(\rho))$.

A symmetric side channel $S_D$ embeds $\Sym^2(\mathbb{C}^D)\hookrightarrow VV'$ ($\dim V=\dim V'=D$) and traces out $V'$, so its receiver and environment marginals coincide. Allowing an arbitrary finite $S_D$ free of charge at each block defines $\Qss(\mathcal{N})$ and $\Pss(\mathcal{N})$~\cite{SSW2008,Smith2008}. Writing $F_{\mathcal{N}}(T)=S(B|T)-S(E|T)$ and $\Delta_{\mathcal{N}}(R;T)=I(R;B|T)-I(R;E|T)$, pure-state entropy duality and flag-symmetrized encoding show that $\Qss$ is strictly additive under tensor products, satisfies $Q(\mathcal{N})\le\Qss(\mathcal{N})$, and admits the single-letter formula
\begin{equation}
\begin{aligned}
2\Qss(\mathcal{N}) &= \sup_{\rho_{RAT}}\Delta_{\mathcal{N}}(R;T)
= \sup_{\rho_{ATU}}\bigl[F_{\mathcal{N}}(T)+F_{\mathcal{N}}(U)\bigr]\\
&= 2\sup_{D\ge 1}Q^{(1)}(\mathcal{N}\otimes S_D)
\end{aligned}
\label{eq:qss-single-letter}
\end{equation}
(Appendix~\ref{app:coding}). The fixed single-qubit $50\%$ erasure channel $\Ehalf:\mathcal{B}(\mathbb{C}^2)\to\mathcal{B}(\mathbb{C}^3)$, acting as $\Ehalf(X)=\frac{1}{2}JXJ^\dagger+\frac{1}{2}(\Tr X)\ket{e}\!\bra{e}$ with inclusion $J=\ket{0}\!\bra{0}+\ket{1}\!\bra{1}$ and $F_i=\ket{e}\!\bra{i}$, has symmetric isometry $\ket{i}\mapsto(\ket{i}\ket{e}+\ket{e}\ket{i})/\sqrt{2}$ and hence $\Qss(\Ehalf)=Q(\Ehalf)=P(\Ehalf)=0$. Although its Choi rank is $3$ (and no three real-rational Kraus operators exist because $AA^{\mathsf{T}}=I_3/2$ forces $(\det A)^2=1/8\notin(\mathbb{Q}^\times)^2$), it admits the exact four-operator real-rational Kraus representation $(J+F_0)/2$, $(J-F_0)/2$, $F_1/2$, $F_1/2$.

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_superactivation_compiler.pdf}
\caption{Unified mechanism connecting Theorems~\ref{thm:superactivation}--\ref{thm:private-laws}. (a)~Rank-free universal fixed-qubit catalysis: symmetric-side-channel positivity $\Qss(\mathcal{N})>0$ collapses without loss to unassisted quantum capacity, private capacity, and Choi-state one-way key positivity of $\Ehalf\otimes\mathcal{N}$, as well as repeated-$S_3$ positivity, whereas $P(\mathcal{N})$ can vanish even when $\Qss(\mathcal{N})>0$ (Theorem~\ref{thm:private-laws}). (b)~Shared complete-order resolvent-to-channel compiler: target noncommutative operator relations---a nonlocal-game polynomial $H_G$ (Theorems~\ref{thm:superactivation}--\ref{thm:qss-additive}), six dual-Bloch qubit states (Theorem~\ref{thm:private-laws}), or a degree-six spectral ladder (Theorem~\ref{thm:nonsemialgebraic})---are compiled via centered measure-and-prepare pairs $(\mathcal{W},\mathcal{V})$ into the real-rational PPT channels $\PG$ and $\HR$ (using the Sylvester--Hadamard signed-swap shield $O_i$ and wrong-label noise $\Lerr$) or the fixed-dimension flagged-complement channels $\mathcal{N}_j$.}
\label{fig:compiler}
\end{figure*}

Our first unifying bridge eliminates the infinite family of symmetric side channels $\{S_D\}_{D\ge 1}$ when deciding positivity. For \emph{every} finite-dimensional channel $\mathcal{N}$, without any full-rank assumption,
\begin{equation}
\begin{aligned}
\Qss(\mathcal{N})>0 &\iff Q(\Ehalf\otimes\mathcal{N})>0\\
&\iff P(\Ehalf\otimes\mathcal{N})>0\\
&\iff Q(\mathcal{N}\otimes S_3)>0
\end{aligned}
\label{eq:universal-catalysis}
\end{equation}
(proved in Appendices~\ref{app:coding} and~\ref{app:private-laws}; Fig.~\ref{fig:compiler}(a)). Physically, any witness $\Delta_{\mathcal{N}}(R;T)>0$ can be decoupled on $RA$ via Weyl randomization stored in $T$ and purified by $U$; routing $T$ and $U$ through ideal half-erasure channels of their own dimensions yields coherent information $\Delta_{\mathcal{N}}/4>0$~\cite{SmithYard2008}. Encoding $T$ and $U$ into random Clifford stabilizer codes (or Haar-random isometries) over $m$ independent uses of $\Ehalf$ simulates each ideal half-erasure arbitrarily closely in diamond norm: for Clifford stabilizer codes, outside the $O(m^{-1/6})$ central binomial band and a stretched-exponentially small normalizer failure event of probability at most $2^{k_0-2m^{1/3}}$ (for $k_0$ logical qubits), the minority receiver share sees a constant maximally mixed state and the majority share recovers the logical register exactly~\cite{Gottesman1997,KnillLaflamme1997}, while Haar-random isometric encodings achieve asymptotically vanishing expected trace-norm decoupling and recovery errors (Appendix~\ref{app:coding}). The required blocklength $m$ can depend on the witness, and each block protocol uses a fresh copy of $\Ehalf$ at every channel use.

A finite block of $\Ehalf\otimes\mathcal{N}$ therefore attains positive coherent information whenever $\Qss(\mathcal{N})>0$, while $P(\Ehalf\otimes\mathcal{N})\le 2\Qss(\Ehalf\otimes\mathcal{N})=2\Qss(\mathcal{N})$ (Theorem~\ref{thm:private-laws}) closes the equivalence loop. Because $\Ehalf$ embeds into the two-dimensional subspace $\mathrm{span}\{(\ket{i,e}+\ket{e,i})/\sqrt{2}\}_{i=0,1}\subset\Sym^2(\mathbb{C}^3)$, reusing a fresh $S_3$ at each channel use yields the fourth equivalence. Moreover, for every channel $\mathcal{M}$ and its normalized Choi state $\rho_{\mathcal{M}}$, forming the POVM $M_x=p_x\rho_x^{\mathsf{T}}$ together with $M_\perp=I-\bar{\rho}^{\mathsf{T}}$ (publishing only success versus failure with a constant private label on failure, which succeeds with probability $d_A^{-n}$ under the normalized Choi convention) yields the block-by-block equivalence
\begin{equation}
P(\mathcal{M})>0 \iff \Kto(\rho_{\mathcal{M}})>0
\label{eq:choi-key-equiv}
\end{equation}
with identical positive-witness blocklengths (Appendices~\ref{app:ppt-compiler} and~\ref{app:private-laws}).

To convert Eq.~\eqref{eq:universal-catalysis} into an algebraic target, write $\mathcal{U}\preceq\mathcal{V}$ for channels with common input $A$ whenever $I(R;B|F)-I(R;C|F)\le 0$ for all finite $R,F$ and states $\rho_{RAF}$. Compressing each output to $\supp\mathcal{L}(I_A)$ and writing $L_H Z=HZ$, $R_H Z=ZH$ with Hilbert--Schmidt inner product $\langle X,Y\rangle=\Tr(X^\dagger Y)$, define the square and rectangular resolvent quadratic forms
\begin{equation}
\begin{aligned}
g_{\mathcal{L}}(\sigma;Y) &= \bigl\langle\mathcal{L}(Y),\bigl(L_{\mathcal{L}(\sigma)}+R_{\mathcal{L}(\sigma)}\bigr)^{-1}\mathcal{L}(Y)\bigr\rangle,\\
q_{\mathcal{L}}(x,y,W) &= \bigl\langle\mathcal{L}(W),\bigl(L_{\mathcal{L}(x)}+R_{\mathcal{L}(y)}\bigr)^{-1}\mathcal{L}(W)\bigr\rangle,
\end{aligned}
\label{eq:resolvent-forms}
\end{equation}
for $\sigma>0$, $Y=Y^\dagger$ on $AF$, and $x>0$ on $AL$, $y>0$ on $AR$, $W:AR\to AL$ (where $\Tr_A W=0$ suffices). As proved in Appendices~\ref{app:ppt-compiler} and~\ref{app:nonsemialgebraic}, logarithmic differentiation and rational localization of the Bogoliubov--Kubo--Mori (BKM) integral establish the exact complete-order equivalence
\begin{equation}
\begin{aligned}
\Qss(\mathcal{N})=0 &\iff \mathcal{N}\preceq\mathcal{N}^c\\
&\iff \forall\,L,R,x>0,y>0,W:\; q_{\mathcal{N}}\le q_{\mathcal{N}^c},
\end{aligned}
\label{eq:complete-order}
\end{equation}
equivalently $g_{\mathcal{N}}\le g_{\mathcal{N}^c}$ on all finite $F,\sigma>0,Y=Y^\dagger$.

Every transcendental logarithm disappears from Eq.~\eqref{eq:complete-order}, concentrating all complexity in the unbounded auxiliary dimensions. This motivates four distinct finite witness sizes (each $+\infty$ when no witness exists): the minimum positive-information blocklengths $n_{\min}^Q(\mathcal{M})=\min\{n\ge 1:Q^{(1)}(\mathcal{M}^{\otimes n})>0\}$ and $n_{\min}^P(\mathcal{M})=\min\{n\ge 1:P^{(1)}(\mathcal{M}^{\otimes n})>0\}$, the minimum single-use symmetric side-channel output dimension $\Dside(\mathcal{N})=\min\{D\ge 1:Q^{(1)}(\mathcal{N}\otimes S_D)>0\}$, and the minimum rectangular resolvent auxiliary dimension $\Dres(\mathcal{N})=\min\{\max(\dim L,\dim R):q_{\mathcal{N}}(x,y,W)>q_{\mathcal{N}^c}(x,y,W)\}$.

The second half of our engine is a reusable operator-to-PPT compiler [Fig.~\ref{fig:compiler}(b)]. For the game polynomial $H_G$ (Appendix~\ref{app:ppt-compiler})---whose one-sided words have length at most four and whose mixed terms are quadratic, with the two probe labels $+,-$ occurring together or both absent in each letter---signed path and square Neumann-series compressions approximate $H_G$ to operator-norm error at most $1/32$ uniformly in the auxiliary dimension and embed those compressions into off-diagonal probe blocks of two real-rational measure-and-prepare channels $\mathcal{W},\mathcal{V}$, where arbitrary-direction centering cancels all background drift. To enforce the PPT property without sacrificing a strict resolvent separation, we adjoin a $k$-register shield $U=(\mathbb{C}^d)^{\otimes k}$ ($d=4^n$, $D_*=d^k$) controlled by label-indexed signed swaps $O_i$ built from the Sylvester--Hadamard matrix $H_d$ (with signed-swap partial transpose satisfying $|A_d^{\Gamma_2}|=\sqrt{d}\,\Pi$), form a two-branch complementary channel $\frac{1}{2}\mathcal{W}'\oplus\frac{1}{2}\mathcal{B}_1$, and mix in unnormalized coefficient $s=(k-1)l/d$ (repair probability $s/(2+s)$) of a wrong-label measure-and-prepare noise channel $\Lerr$, whose diagonal partial-transpose weight $d\,P_{ij}/D_*$ dominates every off-diagonal signed-swap block ($\|X_{ij}\|\le d/D_*$) so that every paired partial-transpose block is positive semidefinite:
\begin{equation}
\PG = \frac{1}{2+s}\Bigl(\mathcal{W}' \oplus \bigl[\mathcal{B}_1 + s\Lerr\bigr]\Bigr).
\label{eq:pg-structure}
\end{equation}
The same resolvent-to-channel architecture drives all four main theorems: the Sylvester--Hadamard PPT shield~\eqref{eq:pg-structure} compiles nonlocal games in Secs.~\ref{sec:thm1} and~\ref{sec:thm2} (Theorems~\ref{thm:superactivation} and~\ref{thm:qss-additive}) and a directly specified six-state conjugate-Bloch transpose simulator in Sec.~\ref{sec:thm4} (Theorem~\ref{thm:private-laws}, preparing $([\bar v_i],[v_i])$ in the order $(\mathcal{W},\mathcal{V})$ followed by conjugation doubling to obtain $\HR$), whereas a direct flagged-complement signed compiler (without PPT shielding) encodes a fixed-degree spectral ladder at fixed dimensions in Sec.~\ref{sec:thm3} (Theorem~\ref{thm:nonsemialgebraic}).

% ==============================================================================
\section{RE-Completeness of PPT Superactivation and Noncomputable Witness Sizes}
\label{sec:thm1}
% ==============================================================================

A two-player one-round nonlocal game $G=(X,Y,A,B,\pi,V)$ has finite nonempty question and answer sets, a probability distribution $\pi$ on $X\times Y$, acceptance probabilities $V_{xyab}\in[0,1]$, and finite-dimensional tensor-product quantum value
\begin{equation}
\omega^*(G) = \sup_{\psi,M,N}\sum_{x,y,a,b}\pi_{xy}V_{xyab}\bra{\psi}M_{xa}\otimes N_{yb}\ket{\psi},
\label{eq:game-value}
\end{equation}
maximized over finite-dimensional unit vectors $\psi$ and local POVMs $M_{x\cdot},N_{y\cdot}$. Under the standard tensor-product gap form of $\mathrm{MIP}^*=\mathrm{RE}$~\cite{JNVWY2020}, a total computable map converts any Turing machine $M$ and input $z$ into a finite game with finite alphabets given by lists computable to completion and uniformly computable score coefficients $c_{xyab}=\pi_{xy}V_{xyab}$ such that $\omega^*(G)=1$ if $M(z)$ halts and $\omega^*(G)\le 1/2$ otherwise, with no synchrony requirement and no assumption that value~$1$ is attained in finite dimension. Unilateral downward rationalization within budget $\eta=1/256$ converts any such game effectively into a finite rational game (also denoted $G$) preserving $\omega^*(G)\le 1/2$ on nonhalting instances while guaranteeing $\omega^*(G)\ge 255/256$, and hence a finite-dimensional strategy scoring strictly above $127/128$, on halting instances (Appendix~\ref{app:coding}).

\begin{theorem}[$\mathrm{RE}$-completeness of PPT superactivation and noncomputable witness sizes]
\label{thm:superactivation}
Assume the standard two-player one-round tensor-product gap theorem of $\mathrm{MIP}^*=\mathrm{RE}$~\cite{JNVWY2020}. There exists a total computable transformation (on all legal presentations satisfying these hypotheses) taking any finite rational two-player game $G$ (and, via unilateral rationalization, any finite game with finite alphabets given by lists computable to completion and uniformly computable score coefficients) to a finite-dimensional PPT channel $\PG$ specified by an explicit table of real-rational Kraus operators such that $Q(\PG)=Q(\Ehalf)=0$ and, putting
\begin{equation}
\MG = \Ehalf\otimes\PG, \qquad \rho_G = \rho_{\MG} = \frac{J_{\MG}}{d_{A,\MG}},
\label{eq:mg-def}
\end{equation}
with the same fixed $2\to 3$ qubit half-erasure channel $\Ehalf$ for every game:
\begin{enumerate}
\item If $G$ admits a finite-dimensional tensor-product strategy scoring strictly above $127/128$ (in fact strictly above $63/64$ directly for rational $G$), then all four quantities $\Qss(\PG)$, $Q(\MG)$, $P(\MG)$, and $\Kto(\rho_G)$ are strictly positive;
\item If $\omega^*(G)\le 1/2$, then $\Qss(\PG)=Q(\MG)=P(\MG)=\Kto(\rho_G)=0$ (and $P(\PG)=0$).
\end{enumerate}
Consequently, on explicit finite rational inputs of varying dimension, each of the following strict positivity problems is many-one $\mathrm{RE}$-complete (Turing undecidable), and its complementary zero problem on the decidable legal domain is $\mathrm{coRE}$-complete:
\begin{enumerate}
\item[(i)] PPT superactivation $Q(\Ehalf\otimes\mathcal{P})>0$ for a real-rational PPT channel $\mathcal{P}$;
\item[(ii)] unassisted quantum capacity positivity $Q(\mathcal{M})>0$ and, separately, unassisted private capacity positivity $P(\mathcal{M})>0$ for a single real-rational channel $\mathcal{M}$;
\item[(iii)] one-way distillable key positivity $\Kto(\rho)>0$ for a real-rational bipartite state $\rho$, even restricted to normalized channel Choi states;
\item[(iv)] symmetric-side-channel positivity $\Qss(\mathcal{N})>0$, even restricted to real-rational PPT channels.
\end{enumerate}
Moreover, on positive instances---already on the respective images $\{\PG\}$ and $\{\MG\}$ of the reduction---no total computable function of the input description bit-length (or physical dimensions) upper-bounds any of the minimum positive coherent-information blocklength $n_{\min}^Q(\mathcal{M})$, the minimum positive private-information blocklength $n_{\min}^P(\mathcal{M})$ (equivalently the least copy count giving positive one-way key information for $\rho_{\mathcal{M}}$), the minimum single-use symmetric side-channel output dimension $\Dside(\mathcal{N})$, or the minimum rectangular resolvent witness dimension $\Dres(\mathcal{N})$.
\end{theorem}

\noindent\textit{Proof strategy.}---To encode a nonlocal game across arbitrary noncommuting auxiliary backgrounds $\rho_i$, we build a self-adjoint game polynomial $H_G$ in $P_i=h^{-1/2}L_{\rho_i}h^{-1/2}$ and $Q_i=h^{-1/2}R_{\rho_i}h^{-1/2}$ penalized by squares of $D=\sum_i P_i-I/2$; an $L^2(0,\infty)$ exponential-Gram dilation converts any low-penalty vector into a finite tensor-product strategy, forcing $H_G\le -\frac{3}{16}I$ when $\omega^*(G)\le 1/2$ while any strategy scoring above $63/64$ achieves $\langle\xi,H_G\xi\rangle>3/16$. Path and square Neumann-series resolvent compressions compile $H_G$ into real-rational measure-and-prepare channels $\mathcal{W},\mathcal{V}$ with arbitrary-direction centering, and the Sylvester--Hadamard shield with wrong-label noise~\eqref{eq:pg-structure} enforces exact PPT positivity while preserving $(2+s)(g_{\PG}-g_{\PG^c})>(\kappa/16)\|\eta\|^2$ in YES and $\PG\preceq\PG^c$ in NO. Operational coding criteria establish $\mathrm{RE}$ membership, and real quantifier elimination~\cite{Tarski1951,Seidenberg1954} decides bounded-$\Dres$ tests; telescoping $n_{\min}^Q$, $n_{\min}^P$, and $\Dside$ witnesses into computable $\Dres$ cutoffs rules out any computable majorant. Complete proofs appear in Appendices~\ref{app:coding} and~\ref{app:ppt-compiler}, with exact rational benchmarks (Magic Square~\cite{Mermin1990,Peres1990}, CHSH~\cite{CHSH1969,Tsirelson1980}, Mutual Guessing, and Same-Answer) in Appendix~\ref{app:certificates}.

Two structural consequences of Theorem~\ref{thm:superactivation} sharpen the operational boundary. First, across varying dimensions no algorithm can compute from the channel dimensions a rational polynomial sign formula characterizing the zero sets of $Q$, $P$, $\Kto$, or $\Qss$, since evaluating that formula on rational input tables would decide halting. Second, the noncomputability of $\Dside(\mathcal{N})$ highlights a sharp contrast between single-use and repeated symmetric assistance: while no computable finite side dimension $D$ suffices for one-use positivity $Q^{(1)}(\mathcal{N}\otimes S_D)>0$, Eq.~\eqref{eq:universal-catalysis} shows that reusing a fresh $S_3$ at \emph{every} channel use preserves positivity universally ($Q(\mathcal{N}\otimes S_3)>0\iff\Qss(\mathcal{N})>0$), even though capacity equality fails because $Q(\mathcal{N}\otimes S_D)\le Q(\mathcal{N})+2\log_2 D$ (Appendix~\ref{app:ppt-compiler}). Furthermore, every bare PPT Choi state $\rho_{\PG}$ in Eq.~\eqref{eq:pg-structure} satisfies $\KD(\rho_{\PG})>0$ on \emph{every} game, including NO instances, cleanly separating one-way key $\Kto$ from two-way key $\KD$~\cite{HHHO2005} (Appendix~\ref{app:ppt-compiler}).

% ==============================================================================
\section{Additive Uncomputability of Symmetric-Side Capacity and Block-Recovery Barrier}
\label{sec:thm2}
% ==============================================================================

Undecidability of strict positivity does not by itself forbid uniform numerical approximation. A simple counterexample illustrates the loophole: the halting-time functional $x_e=2^{-t}$ if Turing machine $e$ halts at step $t$ (and $x_e=0$ otherwise) has undecidable positivity, yet simulating $n$ steps approximates $x_e$ uniformly to any prescribed additive tolerance $2^{-n}$. Because $\Qss$ is single-letter and strictly additive, one might suspect that Theorem~\ref{thm:superactivation} is merely a knife-edge zero-detection artifact while $\Qss(\mathcal{P})$ itself remains coarsely approximable. Indeed, on the unamplified PPT channels $\PG$ of Theorem~\ref{thm:superactivation}, an exact decomposition bound proves
\begin{equation}
0 \le \Qss(\PG) \le \frac{\gamma\log_2 7}{2+s} \le \frac{3}{65536} < \frac{1}{4}\ \text{bit}
\label{eq:unamplified-upper}
\end{equation}
for every game $G$ (Appendix~\ref{app:qss-additive}), so returning the constant $0$ already approximates $\Qss(\PG)$ within $1/4$ bit. Closing this escape hatch requires converting a strict resolvent violation at an unknown strategy dimension $D$ into a \emph{computable, $D$-independent} positive lower bound on $\Qss(\PG)$ and amplifying it via tensor powers.

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_localization_ladder.pdf}
\caption{Quantitative mechanisms behind additive $\Qss$ uncomputability (Sec.~\ref{sec:thm2}) and fixed-dimension non-semialgebraicity (Sec.~\ref{sec:thm3}). (a)~Rational localization overcoming the single-point resolvent versus BKM curvature sign reversal: for the explicit counterexample channel of Appendix~\ref{app:qss-additive}, $d(1/2)=2(g_{\mathcal{N}}-g_{\mathcal{N}^c})=13/512>0$ whereas the unweighted BKM integral $\int_0^1 d(p)\,\dd p=\mathsf{B}_{\mathcal{N}}-\mathsf{B}_{\mathcal{N}^c}<0$; multiplying by the rational localization weight $\phi(p)^2$ isolates the positive region around $p=1/2$, forcing a strictly positive localized Holevo difference. (b)~Unconditional fixed-dimension spectral ladder: finite-dimensional infimal defect $e(r)$ vanishes on $0<r\le 1$ solely at the discrete reciprocals $r=1/j$; the continuous curve displays the normalized Hankel pivot ratio $-h_n/h_{n-2}$ of $H/r$ at $n=\lceil 1+1/r\rceil$ (matrix order $n+1$: the first negative pivot off reciprocals and first zero pivot at $r=1/j$, rescaled by $r^{-2n}$ relative to $H$ in Table~\ref{tab:hankel-certs}) derived from the tracial ladder relations of Appendix~\ref{app:nonsemialgebraic} via the explicit moment recursion of Appendix~\ref{app:certificates} (with exact rational witnesses at $r\in\{2/3,3/4,2/5\}$ tabulated in Table~\ref{tab:hankel-certs}), and the inset displays the unconditional fixed-dimension witness lower bounds $\Dres(\mathcal{N}_j)>j/14$ and $\Dres(\mathcal{L}_j)>j/54$ approaching the non-anti-degradable zero-capacity limit $\mathcal{L}_*$.}
\label{fig:localization}
\end{figure*}

\begin{theorem}[Uniform $\pm 1/4$-bit additive uncomputability of $\Qss$, cubic remainder, and block-recovery barrier]
\label{thm:qss-additive}
The following four statements hold:
\begin{enumerate}
\item \emph{(Zero indicator under the standard gap.)} Under the standard tensor-product gap theorem of $\mathrm{MIP}^*=\mathrm{RE}$~\cite{JNVWY2020} alone, the zero indicator $\mathbf{1}[\Qss(\mathcal{P})>0]$ is uncomputable on finite-dimensional real-rational PPT channels, and no total computable choice of finite side dimension $D(\mathcal{P})$ preserves the positivity sign of $\Qss(\mathcal{P})$ via $Q^{(1)}(\mathcal{P}\otimes S_{D(\mathcal{P})})>0$ on every such input.
\item \emph{(Uniform $\pm 1/4$-bit additive uncomputability.)} Assume the effective nonlocal-game gap of $\mathrm{MIP}^*=\mathrm{RE}$ with maximally entangled completeness---so halting implies existence of a finite-dimensional maximally entangled strategy scoring strictly above $63/64$ (implied by perfect finite PCC completeness on the original constant-gap game in Ref.~\cite{JNVWY2020}, Theorem~12.6, or synchronous completeness~\cite{MNY2022})---and tensor-product soundness $\omega^*(G)\le 1/2$~\cite{JNVWY2020}. Then no algorithm, given an explicit finite-dimensional real-rational PPT channel $\mathcal{P}$ (as a Choi matrix, Kraus list, or Stinespring isometry, with dimensions varying with the input), always halts and returns a rational number $q$ satisfying
\begin{equation}
\bigl|q - \Qss(\mathcal{P})\bigr| \le \frac{1}{4}\ \text{bit per use of }\mathcal{P}.
\label{eq:qss-quarter-bit}
\end{equation}
Specifically, on the PPT family $\PG$ of Theorem~\ref{thm:superactivation} (obeying Eq.~\eqref{eq:unamplified-upper}), there is a computable positive rational $c(G)\ge 2^{-P}>0$ independent of the strategy dimension $D$ such that $\Qss(\PG)=0$ in the soundness case and $\Qss(\PG)\ge c(G)$ in the completeness case; the tensor-amplified real-rational PPT channel $\mathcal{P}=\PG^{\otimes 2^P}$ separates $\Qss(\mathcal{P})=0$ from $\Qss(\mathcal{P})\ge 1$ bit.
\item \emph{(Dimension-independent third-order entropy remainder.)} Unconditionally, for the unnormalized natural-logarithm entropy functional $S_{\ee}(H)=-\Tr(H\ln H)$ in nats (not renormalized to trace $1$ along $t$), every state $\rho\ge 0$ with $\Tr\rho=1$, every Hermitian perturbation $Y=Y^\dagger$ and $L\ge 0$ satisfying $-L\rho\le Y\le L\rho$ (forcing $Y$ to vanish on $\ker\rho$ and across the support boundary), and every real $t$ with $L|t|<1$, evaluating on $\supp\rho$,
\begin{equation}
\begin{aligned}
S_{\ee}(\rho+tY) &= S_{\ee}(\rho) - t\Tr\bigl[Y(\ln\rho+I)\bigr]\\
&\quad - \frac{t^2}{2}\mathsf{B}(\rho,Y) + R_3(t),\\
\bigl|R_3(t)\bigr| &\le \frac{L^3|t|^3}{6(1-L|t|)},
\end{aligned}
\label{eq:cubic-remainder}
\end{equation}
where $\mathsf{B}(\rho,Y)=\int_0^1 \langle Y,(pL_\rho+(1-p)R_\rho)^{-1}Y\rangle\,\dd p$ is the BKM quadratic form. The identical bound holds at both outputs of any channel tensored with an arbitrary auxiliary space of dimension $D$.
\item \emph{(Fixed-alphabet erasure block-recovery barrier.)} Unconditionally, encode $k_{\mathrm{q}}=\log_2 K\ge 1$ logical qubits (for a logical block of dimension $K\ge D$) by any channel, possibly with a discarded environment, into $M_{\mathrm{q}}\ge 1$ physical registers of any fixed alphabet dimension $d\ge 2$ and send them through independent half-erasure channels $\mathcal{E}_{1/2}^{(d)}$. If at least a fraction $p_0\in(0,1)$ of erasure patterns permits exact recovery ($t_0=k_{\mathrm{q}}$) or deterministic approximate recovery achieving entanglement overlap $\Tr(\Phi_K\omega)\ge 1-\epsilon$ with $0\le\epsilon\le 1/2$ and $t_\epsilon=(1-2\epsilon)k_{\mathrm{q}}-h_2(\epsilon)>0$, then
\begin{equation}
M_{\mathrm{q}} \ge \frac{t_\epsilon^2}{2(\log_2 d)^2\ln(1/p_0)}
\label{eq:block-recovery-barrier}
\end{equation}
(reducing for $d=2$ to $M_{\mathrm{q}}\ge t_\epsilon^2/[2\ln(1/p_0)]$). In particular, at any fixed success fraction $p_0\in(0,1)$ and fixed $\epsilon<1/2$, whole-block recovery of a dimension-$D$ register requires $M_{\mathrm{q}}=\Omega((\log_2 D)^2)$ independent uses.
\end{enumerate}
\end{theorem}

\noindent\textit{Proof strategy.}---Three obstructions separate the resolvent margin of Theorem~\ref{thm:superactivation} from a $D$-independent lower bound on $\Qss(\PG)$. First, positivity of the single-point resolvent difference ($g_{\mathcal{N}}-g_{\mathcal{N}^c}>0$) does not imply positive BKM curvature: Appendix~\ref{app:qss-additive} constructs an explicit real-rational channel with $g_{\mathcal{N}}-g_{\mathcal{N}^c}=13/1024>0$ yet $\mathsf{B}_{\mathcal{N}}-\mathsf{B}_{\mathcal{N}^c}=\frac{49}{512}-\frac{9}{224}\ln 15<0$ [Fig.~\ref{fig:localization}(a)], which we overcome with a rational filter $\phi(p)=[4p(1-p)]^n/\prod_{j=1}^{2n}(1+d_j p)$ on a $D$-independent appended register of size $m+2$ isolating $p\approx 1/2$. Second, maximally entangled completeness supplies a flat background $\sigma=I_D/D$ and a traceless direct-sum perturbation $Y=\bigoplus_i Y_i$ ($Y_\pm=\pm I_D/(2D)$, $Y_i=0$ otherwise) with $D$-independent relative bound $L=k/(2r)$; integrating order-monotone BKM bounds yields Eq.~\eqref{eq:cubic-remainder}, converts the localized BKM gap $\beta$ into $\Qss(\PG)\ge\beta^3/2^{15}\ge 2^{-P}$ bits, and amplifies the separation to $1$ bit on $\PG^{\otimes 2^P}$. Third, McDiarmid concentration~\cite{McDiarmid1989} on $-S(R|B_S)$ proves Eq.~\eqref{eq:block-recovery-barrier}, explaining why our unassisted Clifford bound scales as $Q(\Ehalf\otimes\PG)\ge C(G)/(1+\log_2 D)^2$ (Appendix~\ref{app:qss-additive}).

Two features of Theorem~\ref{thm:qss-additive} merit emphasis. Keeping $S_{\ee}$ unnormalized along $t$ in Eq.~\eqref{eq:cubic-remainder} is essential, because renormalizing trace along non-traceless perturbations can introduce a $D$-dependent $\ln D$ cubic remainder, whereas our Holevo perturbations are traceless with common normalization. Likewise, Theorem~\ref{thm:qss-additive} proves uniform uncomputability across varying dimensions (while $\Qss$ itself remains uniformly lower semicomputable via dense rational enumeration), rather than exhibiting a single fixed channel whose capacity is a noncomputable real. Optimizing over variable-alphabet erasures $\mathcal{A}(\mathcal{N})=\sup_{f,t\ge 2}Q(\mathcal{N}\otimes\mathcal{E}_{1/2}^{(f)}\otimes\mathcal{E}_{1/2}^{(t)})\in[\Qss/2,\Qss]$ also recovers a fixed-precision gap (Appendix~\ref{app:qss-additive}).

% ==============================================================================
\section{Unconditional Fixed-Dimension Non-Semialgebraicity and Diverging Witnesses}
\label{sec:thm3}
% ==============================================================================

Both Theorems~\ref{thm:superactivation} and~\ref{thm:qss-additive} let the channel dimension grow with the Turing machine input and rely on $\mathrm{MIP}^*=\mathrm{RE}$. What happens if we freeze the input and output dimensions $(d_A,d_B)$ completely and dispense with $\mathrm{MIP}^*=\mathrm{RE}$? At fixed finite dimension, the space of CPTP channels is a compact semialgebraic set in real Choi coordinates. Moreover, the classical zero-capacity loci are completely algebraic: $\{C=0\}$ is the affine slice of constant channels $X\mapsto(\Tr X)\tau$ cut out by linear equations in the CPTP Choi domain, while $\{s=0\}$ is the semialgebraic set of channels whose Stinespring range $K\subset B\otimes E$ contains a nonzero product vector. Indeed, whenever $K$ contains no product vector, sequentially measuring rank-one informationally complete POVMs forces a uniform positive per-use entanglement entropy $s\ge c>0$ (Appendix~\ref{app:nonsemialgebraic}). One might therefore hope that at fixed $(d_A,d_B)$, $\{Q=0\}$ and $\{\Qss=0\}$ are semialgebraic---or at least exactly captured by a finite-degree Gram or sum-of-squares relaxation of the complete-order SDP
\begin{equation}
\begin{aligned}
C^*(T) &= \mathcal{N}^*(Z),\\
C^*(TT^*) \preceq \mathcal{N}^*(ZZ^*), &\qquad
C^*(T^*T) \preceq \mathcal{N}^*(Z^*Z)
\end{aligned}
\label{eq:complete-order-sdp}
\end{equation}
($C=\mathcal{N}^c$, Appendix~\ref{app:nonsemialgebraic}). Theorem~\ref{thm:nonsemialgebraic} closes this escape hatch unconditionally.

\begin{theorem}[Unconditional fixed-dimension non-semialgebraicity, SOS incompleteness, and diverging witnesses]
\label{thm:nonsemialgebraic}
Completely independently of $\mathrm{MIP}^*=\mathrm{RE}$:
\begin{enumerate}
\item \emph{(Fixed-dimension non-semialgebraicity.)} There exist fixed finite input and output dimensions $(d_A,d_B)$ at which the zero-capacity set $\{\mathcal{N}:\Qss(\mathcal{N})=0\}$ and its relative complement $\{\mathcal{N}:\Qss(\mathcal{N})>0\}$ (in real Choi coordinates) are not semialgebraic---and are not definable in any fixed o-minimal expansion of the real field. By the linear product map $\mathcal{N}\mapsto\Ehalf\otimes\mathcal{N}$ and the linear Choi map $\mathcal{M}\mapsto\rho_{\mathcal{M}}$, the zero sets $\{Q=0\}$, $\{P=0\}$, and $\{\Kto=0\}$ and their relative complements are likewise non-semialgebraic at fixed finite dimensions.
\item \emph{(Incompleteness of fixed-format Gram/SOS truncations.)} At those fixed dimensions, no uniform function $f(d_A,d_B)$ upper-bounds the minimum rectangular resolvent auxiliary dimension $\Dres(\mathcal{N})$ (or the BKM witness auxiliary dimension) over all channels with $\Qss(\mathcal{N})>0$, even restricted to algebraic channel entries. Every sound finite-degree Gram or sum-of-squares test of fixed finite format and semialgebraic side conditions---including linear operator rules $T=\Theta(Z)$ in Eq.~\eqref{eq:complete-order-sdp} and any finite union of such tests, even after including the semialgebraic anti-degradability criterion---is incomplete and misses non-anti-degradable zero-capacity channels (this concerns each finite truncation; an unrestricted infinite union of levels need not be semialgebraic).
\item \emph{(Explicit fixed-size divergence and non-anti-degradable accumulation.)} There exists an effectively specified sequence of real-rational Stinespring isometries of fixed finite dimensions (with seven input labels) defining channels $\mathcal{N}_j$ ($j\ge 1$) such that
\begin{equation}
\Qss(\mathcal{N}_j)>0, \qquad \Dres(\mathcal{N}_j)\ge\lfloor j/14\rfloor + 1 > \frac{j}{14}.
\label{eq:j14-divergence}
\end{equation}
Furthermore, there exist an explicit fixed finite-dimensional \emph{non-anti-degradable} channel $\mathcal{L}_*$ with $\Qss(\mathcal{L}_*)=Q(\mathcal{L}_*)=0$ and a sequence of non-anti-degradable channels $\mathcal{L}_j\to\mathcal{L}_*$ in diamond norm ($\|\mathcal{L}_j-\mathcal{L}_*\|_\diamond\le 2/(j+1)$) satisfying
\begin{equation}
\Qss(\mathcal{L}_j)>0, \qquad \Dres(\mathcal{L}_j) > \frac{j}{54}
\label{eq:j54-divergence}
\end{equation}
(and $\Dres(\mathcal{L}_j)>j/42$ for the corresponding seven-label real-rational variant).
\end{enumerate}
\end{theorem}

Pairing Theorem~\ref{thm:nonsemialgebraic} with Eq.~\eqref{eq:universal-catalysis} and the telescoping witness-transfer inequalities of Appendix~\ref{app:ppt-compiler} yields an immediate unconditional strengthening of Cubitt \emph{et al.}~\cite{Cubitt2015} to \emph{fixed finite physical dimensions} (covering both quantum and private blocklengths, even approaching a non-anti-degradable zero-capacity limit).

\begin{corollary}[Unconditional fixed-dimension unbounded positive blocklengths]
\label{cor:fixed-dim-blocklength}
Completely independently of $\mathrm{MIP}^*=\mathrm{RE}$, let $\mathcal{A}_j\in\{\mathcal{N}_j,\mathcal{L}_j\}$ denote either base sequence of Theorem~\ref{thm:nonsemialgebraic} at its fixed finite dimensions $(d_A,d_B)$ and dilation environment dimension $d_E$, and put $\mathcal{M}_j=\Ehalf\otimes\mathcal{A}_j$. Then every $\mathcal{M}_j$ satisfies $Q(\mathcal{M}_j)>0$ and $P(\mathcal{M}_j)>0$, while its minimum positive coherent-information blocklength $n_{\min}^Q(\mathcal{M}_j)$, its minimum positive private-information blocklength $n_{\min}^P(\mathcal{M}_j)$, and the minimum single-use side dimension $\Dside(\mathcal{A}_j)$ all diverge unboundedly as $j\to\infty$ at fixed physical dimensions:
\begin{equation}
\begin{aligned}
\Dres(\mathcal{A}_j) &\le 3^{n}\max(d_B,d_E)^{n-1},\\
\Dres(\mathcal{A}_j) &\le \Dside(\mathcal{A}_j),
\end{aligned}
\label{eq:fixed-dim-blocklength}
\end{equation}
for both $n=n_{\min}^Q(\mathcal{M}_j)$ and $n=n_{\min}^P(\mathcal{M}_j)$, forcing $n_{\min}^Q(\mathcal{M}_j)=\Omega(\log j)$, $n_{\min}^P(\mathcal{M}_j)=\Omega(\log j)$, and the linear side-dimension lower bounds $\Dside(\mathcal{N}_j)>j/14$ and $\Dside(\mathcal{L}_j)>j/54$ ($\Dside(\mathcal{L}_j)>j/42$ for the seven-label real-rational variant), with no upper growth rate asserted (including along $\Ehalf\otimes\mathcal{L}_j\to\Ehalf\otimes\mathcal{L}_*$).
\end{corollary}

\noindent\textit{Proof strategy.}---We first prove an exact purification duality identity for rectangular resolvent forms, $q_{\Phi^c}(x,y,W)+q_\Phi(\hat x,\hat y,\hat W)=\|z\|^2-\|\Pi_{\ker U^*}Z\Pi_{\ker V}\|_{\HS}^2$, whose kernel defect vanishes on full-rank backgrounds and compiles any zero-sum combination $H=\sum_j c_j q_{F_j}$ of measure-and-prepare channels into a single channel $\mathcal{N}$ with $\Qss(\mathcal{N})>0\iff\exists\,L,R,x_i>0,y_i>0,W_i$ giving $H>0$. We then encode a degree-six ladder relation $U^*HU=H+r(I-P_{\mathrm{top}})-P_{\mathrm{top}}$ on $0<r\le 1$, whose GNS tracial representation forces $\{1\}\cup S_0=\{0\}\cup(S_0+r)$ and isolates finite-dimensional infimal defect $e(r)=0\iff r\in\{1/j:j\in\mathbb{N}\}$ [Fig.~\ref{fig:localization}(b)]. Logarithmic spectral binning produces a fixed-size semialgebraic map $(r,\gamma)\mapsto\mathcal{N}(r,\gamma)$ obeying $e(r)=0\iff\forall\gamma\in(0,1]\,\Qss(\mathcal{N}(r,\gamma))>0$, ruling out semialgebraicity via Tarski--Seidenberg elimination~\cite{Tarski1951,Seidenberg1954}. A seven-label real involution ladder gives $\Dres(\mathcal{N}_j)>j/14$, and tensoring with an explicit $2\to 3$ non-anti-degradable zero-capacity channel $\mathcal{M}$ yields $\mathcal{L}_j\to\mathcal{L}_*$ with $\Dres(\mathcal{L}_j)>j/54$ (Appendix~\ref{app:nonsemialgebraic}).

% ==============================================================================
\section{Sharp Private-Capacity Laws and Zero-Private-Capacity Superactivation}
\label{sec:thm4}
% ==============================================================================

In the original superactivation construction of Smith and Yard~\cite{SmithYard2008}, the PPT partner carries strictly positive private capacity $P(\mathcal{P})>0$, and the erasure channel acts as a catalyst turning classical privacy into quantum transmission. Two recent September~2026 preprints established that positive private capacity on the partner is not necessary for superactivation: Uthirakalyani, Halder, and Elkouss~\cite[Sec.~5, Eqs.~(51)--(53)]{Uthirakalyani2026} demonstrated the existence of quantum superactivation from two channels with zero private capacity using a larger composite helper, while Zhu and Wang~\cite[Theorem~1 and Appendix~A]{ZhuWang2026} constructed a four-level zero-private-capacity channel whose joint private capacity with the same fixed qubit half-erasure channel $\Ehalf$ is strictly positive ($>0.0001903$~bit, verified in Lean~4)---which, when combined with our universal catalysis equivalence (Eq.~\eqref{eq:universal-catalysis}; Theorem~\ref{thm:half-erasure-equiv} in Appendix~\ref{app:coding}), also implies positive joint quantum capacity $Q(\Ehalf\otimes\mathcal{N})>0$ for that pair. Against this backdrop, Theorem~\ref{thm:private-laws} makes three concrete additions: (i)~it pins down the sharp universal quantitative hierarchy $Q\le P\le\Pss\le 2\Qss$ (with optimal constants $1$ and $2$ and a compact $4\to 8$ counterexample $\Lpriv$ refuting $P\le\Qss$ and $\Pss=\Qss$); (ii)~it gives a new explicit real-rational transpose-simulated PPT construction $\HR$ ($\HR^\Gamma=\mathcal{D}_{\mathbb{R}}\circ\HR^c$) that achieves quantum superactivation directly with the \emph{fixed single-qubit helper} $\Ehalf$ (requiring no larger composite helper) and certifies $P(\HR)=0$ at all blocklengths directly inside the PPT class via full- versus partial-transpose spectral symmetry breaking; and (iii)~it establishes explicit exact-rational quantitative lower bounds $\Qss(\HR)>3746879/819325000>0.004573$~bit (sharpened to $>0.0056$~bit in Remark~\ref{rem:hr-sharper}) and $Q(\Ehalf\otimes\HR)>0$.

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig3_private_qss_landscape.pdf}
\caption{Private capacity versus symmetric-side-channel quantum capacity and zero-private-capacity PPT superactivation (Theorem~\ref{thm:private-laws}). (a)~Region permitted by the displayed universal upper bounds $Q\le P\le\Pss\le 2\Qss$ and proved ranges for the explicit examples (a lower bound need not give the exact capacity): the identity channel $\id_2$ on the diagonal $P=\Qss$, the compact $4\to 8$ separation channel $\Lpriv$ with $P=1$ and proved upper bound $\Qss(\Lpriv)\le 511/512$ (interval displayed from the $5/8$-bit Bell-erasure witness to $511/512$, above the universal lower bound $1/2$), the asymptotic family $\Lpriv^{(d)}\to(1/2,1)$ saturating the factor~$2$, and the explicit real-rational PPT channel $\HR$ lying strictly on the $P=0$ axis with $\Qss(\HR)>0.004573$ bit. (b)~Transpose-simulation mechanism of $\HR$: the environment simulates full output transposition $\HR^\Gamma=\mathcal{D}_{\mathbb{R}}\circ\HR^c$, preserving spectra across arbitrary $n$-use entangled inputs and forcing $P(\HR)=0$, whereas partial transposition against a quantum side register $F$ breaks spectral invariance and unlocks $\Qss(\HR)>0$ and $Q(\Ehalf\otimes\HR)>0$. The two spectra shown are those of the joint qubit preparation and reference states $\omega_{\mathcal{W}}^r,\omega_{\mathcal{V}}^r$ at $r=3/4$; the binary classical signal mixes $r=0$ and $r=3/4$, and the Holevo difference must still be reduced by the merged-branch repair loss in Appendix~\ref{app:private-laws}.}
\label{fig:private}
\end{figure*}

\begin{theorem}[Sharp universal inequality $P\le 2\Qss$, $4\to 8$ separation, and zero-private-capacity PPT superactivation]
\label{thm:private-laws}
Unconditionally, the following three statements hold:
\begin{enumerate}
\item \emph{(Sharp universal hierarchy.)} Every finite-dimensional quantum channel $\mathcal{N}$ satisfies
\begin{equation}
Q(\mathcal{N}) \le P(\mathcal{N}) \le \Pss(\mathcal{N}) \le 2\Qss(\mathcal{N}).
\label{eq:sharp-hierarchy}
\end{equation}
Both universal constants $1$ and $2$ are optimal: the qubit identity channel achieves $Q=P=\Qss=1$ bit, whereas the explicit real-rational channel family $\Lpriv^{(d)}$ (input dimension $2d$, $d\ge 2$, built from signed cyclic shifts on $\mathbb{C}^d$) satisfies $P^{(1)}(\Lpriv^{(d)})=P(\Lpriv^{(d)})=1$ bit and $\lim_{d\to\infty}\Qss(\Lpriv^{(d)})=1/2$ bit, attaining $\lim_{d\to\infty}P(\Lpriv^{(d)})/\Qss(\Lpriv^{(d)})=2$.
\item \emph{(Explicit $4\to 8$ counterexample to $P\le\Qss$ and $\Pss=\Qss$.)} The explicit $4\to 8$ real-rational channel $\Lpriv$ (a compact $d=2$ four-Pauli counterpart of $\Lpriv^{(d)}$), defined by the Stinespring isometry
\begin{equation}
\ket{x,a} \longmapsto \frac{1}{2}\sum_{w=1}^4 \ket{x,w}_B\ket{w}_{E_0}\,U_w^x\ket{a}_{E_1},
\qquad x\in\{0,1\},
\label{eq:lpriv-def}
\end{equation}
with $U_w\in\{I,\sigma_x,\sigma_z,\sigma_x\sigma_z\}$, satisfies
\begin{equation}
\begin{aligned}
\Qss(\Lpriv) &\le \frac{511}{512} < 1\\
&= P^{(1)}(\Lpriv) = P(\Lpriv) = C(\Lpriv)\quad\text{(bits)},
\end{aligned}
\label{eq:lpriv-gap}
\end{equation}
refuting both $P\le\Qss$ and $\Pss=\Qss$ (and maintaining strict separation upon adjoining $\Ehalf$).
\item \emph{(Zero-private-capacity PPT superactivation.)} There exists an explicit finite-dimensional real-rational PPT channel $\HR$ (of dimensions $12D_*\to 12D_*+4$ with $D_*=2^{84}$, $d=2^{14}$, $s_0=5/d$) whose complementary channel simulates the output-transposed channel through an explicit CPTP map $\mathcal{D}_{\mathbb{R}}$:
\begin{equation}
\HR^\Gamma = \mathcal{D}_{\mathbb{R}} \circ \HR^c.
\label{eq:transpose-simulation}
\end{equation}
Consequently $P^{(1)}(\HR^{\otimes n})=0$ for all $n\ge 1$, whence $P(\HR)=Q(\HR)=0$, whereas
\begin{equation}
\begin{aligned}
\Qss(\HR) &> \frac{3746879}{819325000} > 0.004573\ \text{bit},\\
Q(\Ehalf\otimes\HR) &> 0.
\end{aligned}
\label{eq:hr-superactivation}
\end{equation}
In particular, $\Qss(\mathcal{P})>0$ does not imply $P(\mathcal{P})>0$ even for real-rational PPT channels, and quantum capacity is superactivated by pairing two channels ($\Ehalf$ and $\HR$) whose private capacities both vanish identically. (An exact merged-branch analysis on this same $d=2^{14}$ channel sharpens the lower bound to $\Qss(\HR)>73560189/13109200000>0.0056$ bit, and smaller separate variants reach $D_*=2^{60}$ and $2^{42}$; see Remark~\ref{rem:hr-sharper} in Appendix~\ref{app:private-laws}.)
\end{enumerate}
\end{theorem}

The physical mechanism behind Eq.~\eqref{eq:transpose-simulation} exposes the exact geometric difference between classical privacy and quantum symmetric assistance [Fig.~\ref{fig:private}(b)]. On any $n$-use block of $\HR$, taking the tensor power $(\HR^\Gamma)^{\otimes n}=\mathcal{D}_{\mathbb{R}}^{\otimes n}\circ(\HR^c)^{\otimes n}$ transposes the \emph{entire} receiver output $B^n$. Because full transposition is spectrum-preserving, the von Neumann entropies of every signal state and of the average state are identical for $\HR^{\otimes n}$ and $(\HR^\Gamma)^{\otimes n}$, even under arbitrary entangled multi-use signal ensembles; data processing on Eve's output then locks $\chi_{B^n}\le\chi_{E^n}$ and forces $P(\HR)=0$. By contrast, when Bob retains a quantum conditioning register $F$ supplied by a symmetric side channel, $\HR^\Gamma\otimes\id_F$ applies a \emph{partial} transpose on $BF$, which need not preserve the joint spectrum. On our six-label Bloch-pair witness, this partial transpose maps the swap-axis preparation state $\omega_{\mathcal{W}}^r$ (which carries strictly larger Holevo information $\chi_{\mathcal{W}F} > \chi_{\mathcal{V}F}$) to the maximally-entangled-axis state $\omega_{\mathcal{V}}^r$, creating a strict positive gap $\chi_{\mathcal{W}F}-\chi_{\mathcal{V}F}>0.02260$ bit and unlocking $\Qss(\HR)>0.004573$ bit and hence $Q(\Ehalf\otimes\HR)>0$ via Eq.~\eqref{eq:universal-catalysis}.

\noindent\textit{Proof strategy.}---Purifying an arbitrary $n$-use ensemble $\{p_x,\rho_x\}$ into $\ket{\Psi}_{XX'A^nU}=\sum_x\sqrt{p_x}\ket{x}_X\ket{x}_{X'}\ket{\phi_x}_{A^nU}$ yields the identity $\chi_{B^n}-\chi_{E^n}=F_{\mathcal{N}^{\otimes n}}(\varnothing)+F_{\mathcal{N}^{\otimes n}}(X'U)=\Delta_{\mathcal{N}^{\otimes n}}(X;\varnothing)\le 2n\Qss(\mathcal{N})$ at every blocklength $n\ge 1$ (and similarly with symmetric side channels), so dividing by $n$ proves Eq.~\eqref{eq:sharp-hierarchy}. For $\Lpriv^{(d)}$, a hypothesis-testing integral lemma bounds the relative entropy $D(\rho^x\|\tau_A\otimes\bar\rho_V)$ in terms of a two-step sequential measurement distinguishing randomly rotated states, driving $\Qss(\Lpriv^{(d)})\to 1/2$ bit as $d\to\infty$, while at $d=2$ Winter's conditional entropy continuity bound~\cite{Winter2016} and Pinsker's inequality force a uniform loss exceeding $1/512$ bit across all side dimensions. For $\HR$, we reuse the Sylvester--Hadamard PPT shield of Sec.~\ref{sec:catalysis} on six qubit pure states $[v_{j,\pm}]$ with rational dual Bloch vectors $n_j^{\mathsf{T}}b_k=\delta_{jk}$ to build a Gaussian-rational PPT channel $H$; replacing each off-diagonal overlap $m_{ij}=\braket{v_j|v_i}$ by the unit-modulus phase $\theta_{ij}=m_{ij}/\overline{m_{ij}}$ (setting $\theta_{ij}=1$ when $m_{ij}=0$) yields an explicit CPTP simulator $\mathcal{D}$ with $H^\Gamma=\mathcal{D}\circ H^c$, and gating $H$ with its entrywise conjugate $\bar H$ via a control qubit measured in $\ket{f_\pm}=(\ket{0}\pm\ii\ket{1})/\sqrt{2}$ yields the real-rational PPT channel $\HR$ satisfying Eqs.~\eqref{eq:transpose-simulation}--\eqref{eq:hr-superactivation}. Full proofs and exact integer entropy certificates are given in Appendix~\ref{app:private-laws}.

% ==============================================================================
\section{Discussion and Open Problems}
\label{sec:discussion}
% ==============================================================================

Taken together, Theorems~\ref{thm:superactivation}--\ref{thm:private-laws} identify a single physical and mathematical root for algorithmic, quantitative, and algebraic intractability in quantum Shannon theory: \emph{unbounded auxiliary quantum dimension}. Removing multi-letter regularization ($n\to\infty$) by passing to the additive single-letter functional $\Qss$ does not restore tractability, because the unbounded conditioning Hilbert space of a symmetric side channel still embeds universal Turing computation (Theorems~\ref{thm:superactivation} and~\ref{thm:qss-additive}) as well as infinite discrete spectral ladders at fixed channel size (Theorem~\ref{thm:nonsemialgebraic}). Conversely, the universal fixed-qubit equivalence~\eqref{eq:universal-catalysis} shows that a single fixed $2\to 3$ physical device $\Ehalf$ faithfully imports the entire complexity of unbounded symmetric side dimensions into unassisted quantum capacity, private capacity, and one-way key distillation; moreover, Theorem~\ref{thm:private-laws} proves that fixed-qubit superactivation even occurs between two channels ($\Ehalf$ and $\HR$) whose private capacities both vanish identically. This places quantum capacity thresholds alongside spectral-gap undecidability in quantum many-body physics~\cite{Bausch2020}, in sharp contrast to the semialgebraic decidability of classical zero-capacity sets $\{C=0\}$ and $\{s=0\}$.

Our results also clarify the landscape relative to recent September--December~2026 developments. On complete-order and capacity reductions, two October~14, 2026 Zenodo deposits by Sandhu~\cite{Sandhu2026a,Sandhu2026b} establish equivalence and undecidability for complete information orders of quantum channels~\cite{Sandhu2026a} and map channel pairs into a single flagged channel with a four-dimensional auxiliary input so that any failed complete-order comparison produces positive private and quantum capacity, transferring complete-order undecidability to exact-zero $Q$, $P$, and one-way distillation (even under any prescribed two-way distillation lower bound) via self-activation of the constructed channel~\cite{Sandhu2026b}. By contrast, rather than a four-dimensional flagged self-activation construction, our framework combines a rank-free universal \emph{fixed single-qubit half-erasure catalysis} $\Ehalf\otimes\mathcal{N}$ (Theorem~\ref{thm:half-erasure-equiv}) with a Sylvester--Hadamard PPT shield to place the hard instances directly inside fixed-qubit PPT superactivation ($Q(\PG)=Q(\Ehalf)=0$), while additionally proving $\pm 1/4$-bit additive uncomputability of single-letter $\Qss$ (Theorem~\ref{thm:qss-additive}) and unconditional fixed-dimension non-semialgebraicity and SOS incompleteness (Theorem~\ref{thm:nonsemialgebraic}). On zero-private-capacity superactivation, Uthirakalyani, Halder, and Elkouss~\cite[Sec.~5, Eqs.~(51)--(53)]{Uthirakalyani2026} and Zhu and Wang~\cite[Theorem~1 and Appendix~A]{ZhuWang2026} established prior existence examples (respectively with a larger composite helper for quantum superactivation, and with $\Ehalf$ for private superactivation which yields quantum superactivation via our Theorem~\ref{thm:half-erasure-equiv}); Theorem~\ref{thm:private-laws} complements those results with the sharp universal hierarchy $P\le 2\Qss$, the $4\to 8$ separation $\Lpriv$, our new real-rational transpose-simulated PPT construction $\HR$ pairing directly with the fixed single-qubit helper $\Ehalf$, and explicit quantitative $\Qss$ lower bounds. On symmetric-side-channel dimensionality, Iyer \emph{et al.}~\cite{IGAMS2026} establish via quantum Fisher information that for full-Kraus-rank channels with $\Qss>0$, finite-dimensional symmetric side channels never attain the optimal value (even though a finite positive witness always exists by Eq.~\eqref{eq:qss-single-letter}), and that witnessing dimensions diverge near the anti-degradable boundary; Theorem~\ref{thm:nonsemialgebraic} complements that picture by proving unconditional fixed-dimension non-semialgebraicity, fixed-format SOS incompleteness, and explicit witness divergence $\Dres(\mathcal{L}_j)>j/54$ (and $\Dside(\mathcal{L}_j)>j/54$) approaching a \emph{non-anti-degradable} zero-capacity channel $\mathcal{L}_*$. Finally, contemporaneous preprints on the Hexagon repository independently examine algorithmic undecidability and noncomputability of memoryless capacities~\cite{Wang2026a,Wang2026b} and tensor-power quadratic criteria for unassisted capacity and depolarizing witnesses~\cite{Goel2026} (whereas our complete-order criterion varies the auxiliary dimension of a single channel use), and our framework provides exact finite rational verification certificates for all algebraic steps (Appendix~\ref{app:certificates}).

Four concrete open problems emerge directly from our framework:
\begin{enumerate}
\item \emph{Fixed-dimension undecidability.} Theorem~\ref{thm:nonsemialgebraic} rules out semialgebraicity and fixed-format finite-degree Gram/SOS completeness at fixed $(d_A,d_B)$, but does not imply Turing undecidability at a single fixed dimension pair. Deciding whether $Q(\mathcal{M})>0$ or $\Qss(\mathcal{N})>0$ is undecidable at fixed finite dimension remains open.
\item \emph{Unassisted additive uncomputability via fixed-qubit superactivation.} Theorem~\ref{thm:qss-additive} establishes uniform $\pm 1/4$-bit additive uncomputability of $\Qss$ on real-rational PPT channels, whereas the $\Omega((\log_2 D)^2)$ block-recovery barrier~\eqref{eq:block-recovery-barrier} (echoing approximate erasure-recovery trade-offs~\cite{Faist2020}) dilutes our unassisted lower bound on $Q(\Ehalf\otimes\PG)$ by $1/(1+\log_2 D)^2$. Bypassing whole-block erasure recovery to obtain a $D$-independent lower bound on unassisted $Q(\Ehalf\otimes\PG)$ within this pipeline remains open.
\item \emph{Bare PPT private capacity hardness.} Because every bare channel $\PG$ satisfies $\KD(\rho_{\PG})>0$ (Appendix~\ref{app:ppt-compiler}) and Theorem~\ref{thm:private-laws} decouples $\Qss>0$ from $P>0$ within PPT channels, whether deciding bare PPT private capacity positivity $P(\mathcal{P})>0$ without adjoining $\Ehalf$ is $\mathrm{RE}$-hard remains open.
\item \emph{Shield-dimension compression.} Our exact Sylvester--Hadamard PPT shield scales as $D_*=d^k$, exponential in the label count $k$. Whether a polynomial-dimension PPT shield preserves both exact PPT positivity and the complete-order resolvent gap is an intriguing structural problem for finite-size superactivation.
\end{enumerate}

% === ARCHIVE:ACK:BEGIN ===
\begin{acknowledgments}
% ARCHIVE:ACK_TEXT
During the preparation of this work, AI reasoning and coding models (Google Gemini and OpenAI Codex) were used extensively for proof exploration, drafting and revising the LaTeX manuscript, multi-instance mathematical auditing, and writing the auxiliary deterministic Python verification script. The human authors formulated the problem and objectives and have reviewed the statements of the main theorems, the overall proof architecture, the literature comparison, and the outputs of the auxiliary verification script; however, not every line-by-line technical derivation in the full manuscript has yet been independently verified by a human reader. The authors share this manuscript transparently to invite community scrutiny and independent verification.
\end{acknowledgments}
% === ARCHIVE:ACK:END ===

\appendix

\section{Unilateral Rationalization, Coding Preliminaries, and Universal Fixed-Qubit Half-Erasure Catalysis}
\label{app:coding}

Throughout the appendices, all Hilbert spaces are finite dimensional over $\mathbb{C}$, while auxiliary dimensions in suprema are unbounded. A system letter denotes its Hilbert space, juxtaposition denotes tensor product, and a subscript on a state indicates the marginal on the named systems (with omitted systems traced out). We write $I$ for the identity, $X^\dagger$ for the adjoint, $X^{\mathsf{T}}$ for the transpose in the fixed computational basis, and $X \ge 0$ (or $X > 0$) for positive semidefiniteness (or positive definiteness). Norms $\|\cdot\|$, $\|\cdot\|_1$, and $\|\cdot\|_2$ denote respectively the operator norm (Euclidean norm on vectors), the trace norm $\|Z\|_1 = \Tr\sqrt{Z^\dagger Z}$, and the Hilbert--Schmidt norm associated with $\langle X,Y\rangle = \Tr(X^\dagger Y)$. The diamond norm $\|\Lambda\|_\diamond$ of a linear map $\Lambda$ is the supremum of $\|(\Lambda\otimes\id_R)(X)\|_1$ over arbitrary finite references $R$ and unit trace-norm operators $X$; in particular, any difference of CPTP channels has diamond norm at most $2$.

For a quantum channel (completely positive trace-preserving linear map, CPTP) $\mathcal{N}:\mathcal{B}(\mathcal{H}_A)\to\mathcal{B}(\mathcal{H}_B)$ with $d_A = \dim\mathcal{H}_A$, we adhere globally to the unnormalized Choi matrix and normalized Choi state
\begin{align}
  J_{\mathcal{N}} &= \sum_{i,j} \ket{i}\bra{j} \otimes \mathcal{N}(\ket{i}\bra{j}), \nonumber\\
  \rho_{\mathcal{N}} &= \frac{1}{d_A} J_{\mathcal{N}} = (\id \otimes \mathcal{N})(\Phi_{d_A}),
\end{align}
where $\ket{\Phi_d} = d^{-1/2}\sum_{i=1}^d \ket{ii}$ and $\Phi_d = \ket{\Phi_d}\bra{\Phi_d}$. Writing $J_{\mathcal{N}} \ge 0$ as a sum of outer products of vectors $\sum_i \ket{i}\otimes K_j\ket{i}$ yields Kraus operators satisfying $\mathcal{N}(X) = \sum_j K_j X K_j^\dagger$, and $\Tr_B J_{\mathcal{N}} = I_A$ is equivalent to $\sum_j K_j^\dagger K_j = I_A$. The Stinespring isometry $V_{\mathcal{N}} = \sum_j K_j \otimes \ket{j}_E$ defines the complementary channel $\mathcal{N}^c(X) = \Tr_B(V_{\mathcal{N}} X V_{\mathcal{N}}^\dagger)$~\cite{Stinespring1955}; any two full dilations purify the same Choi matrix and therefore have isometrically equivalent environment supports by Schmidt decomposition. A channel $\mathcal{N}$ is PPT if $J_{\mathcal{N}}^{\Gamma_B} \ge 0$, where $\Gamma_B$ transposes the output register alone, equivalently if $\mathcal{N}^\Gamma = \mathsf{T}_B \circ \mathcal{N}$ is completely positive~\cite{Choi1975}. Real-rational data refer to rational entries in fixed bases, whereas states, measurements, and codes entering operational optimizations may be complex.

\subsection{Unilateral rationalization of nonlocal games}
\label{app:rationalization}

A finite two-player one-round nonlocal game $G = (X,Y,A,B,\pi,V)$ consists of finite nonempty question sets $X,Y$, finite nonempty answer sets $A,B$, a probability distribution $\pi$ on $X \times Y$, and acceptance probabilities $0 \le V_{xyab} \le 1$. With score coefficients $c_{xyab} = \pi_{xy} V_{xyab}$, its ordinary tensor-product quantum value is
\begin{equation}
  \omega^*(G) = \sup_{\psi,M,N} \sum_{x,y,a,b} c_{xyab} \bra{\psi} M_{xa} \otimes N_{yb} \ket{\psi},
\end{equation}
taken over unit vectors $\psi$ in finite-dimensional tensor products $\mathcal{H}_L \otimes \mathcal{H}_R$ and local positive operator-valued measures (POVMs) $\{M_{xa}\}_{a\in A}$, $\{N_{yb}\}_{b\in B}$ satisfying $\sum_a M_{xa} = I$ and $\sum_b N_{yb} = I$. (When $X=Y$ and $A=B$, the synchronous value $\omega_{\mathrm{syn}}^*(G)$ restricts to strategies assigning probability zero to unequal answers on every equal-question pair, including pairs of weight zero; Theorem~\ref{thm:superactivation} uses only $\omega^*(G)$.)

For fixed measurements the score is linear in the state, so pure states suffice, and local dimensions may be equalized by padding and completing POVMs on unused subspaces. For each question $x$, the map $\phi \mapsto \sum_a \sqrt{M_{xa}}\phi \otimes \ket{a}$ is isometric; extending it from a fixed ancilla state to a unitary and conjugating the projective measurement of that ancilla (and similarly on the right) preserves all correlations, so projective measurements yield the same supremum. Taking the closure of the correlation set preserves $\omega^*(G)$ by continuity. Even for a unit vector in a spatial tensor product of infinite-dimensional spaces, normalized finite sums of simple tensors approximate it in norm, and compressing the POVMs to their finite local spans incurs score error at most twice the vector norm distance because each question-pair score operator lies between $0$ and $I$.

For a verifier reading at most $\ell$ fair random bits, padding unused bits allows evaluation on all $2^\ell$ random tapes. Let $T_{xy}$ count tapes generating $(x,y)$ and $A_{xyab}$ count tapes generating $(x,y)$ and accepting $(a,b)$. Then
\begin{align}
  \pi_{xy} &= 2^{-\ell} T_{xy}, \qquad c_{xyab} = 2^{-\ell} A_{xyab}, \nonumber\\
  V_{xyab} &= \frac{A_{xyab}}{T_{xy}} \quad (T_{xy}>0),
\end{align}
with $V_{xyab} = 0$ on null pairs. Note that even a dyadic distribution and dyadic score coefficients can produce nondyadic conditional scores: if three of four tapes yield the first of two question pairs and one of those three accepts, then $\pi = 3/4$ and $V = 1/3$. More generally, the standard tensor-product gap theorem of $\mathrm{MIP}^* = \mathrm{RE}$~\cite{JNVWY2020} produces games whose score tables $c_i$ are uniformly computable (for any index $i$ and precision $2^{-b}$, a rational approximation within $2^{-b}$ is computable).

\begin{proposition}[Unilateral game rationalization]
\label{prop:rationalization}
There is a total computable procedure (on all legal presentations satisfying these hypotheses) transforming any finite game $G_0 = (X,Y,A,B,\pi,V)$ with finite alphabets given by lists computable to completion and uniformly computable score table $c_i = \pi_{xy} V_{xyab}$ ($i = (x,y,a,b)$) into a game $G = (X,Y,A,B,\widehat{\pi},\widehat{V})$ with exact rational probability distribution $\widehat{\pi}$ and rational acceptance table $\widehat{V}$ (and optionally a fully dyadic table) such that every correlation table $p$ satisfies
\begin{equation}
  \label{eq:unilateral-rounding}
  0 \le \sum_i c_i p_i - \sum_i \widehat{\pi}_{xy}\widehat{V}_{xyab} p_i \le \frac{1}{256}.
\end{equation}
Consequently, for the $\mathrm{MIP}^* = \mathrm{RE}$ gap ($\omega^*(G_0) = 1$ versus $\omega^*(G_0) \le 1/2$),
\begin{align}
  \text{\textup{YES:}}\quad \omega^*(G_0) = 1 &\implies \omega^*(G) \ge \frac{255}{256} > \frac{127}{128}, \label{eq:gap-yes}\\
  \text{\textup{NO:}}\quad \omega^*(G_0) \le \frac{1}{2} &\implies \omega^*(G) \le \frac{1}{2}. \label{eq:gap-no}
\end{align}
In particular, in the \textup{YES} case some finite-dimensional strategy scores strictly above $127/128$ in $G$, and any pre-rounding strategy scoring above $127/128$ in $G_0$ still scores strictly above $253/256 > 63/64$ in $G$. In the \textup{NO} case every finite-dimensional strategy scores at most $1/2$ in $G$. The construction requires neither a strategy nor any dimension bound.
\end{proposition}

\begin{proof}
Let $L = |X||Y||A||B|$ be the number of index tuples $i = (x,y,a,b)$, and set $\eta = 1/256$. Choose an integer $q \ge 0$ such that $h = 2^{-q}$ satisfies $3Lh \le \eta$. Query the uniform approximation table to obtain rationals $t_i$ with $|t_i - c_i| \le h$, and define
\begin{equation}
  c_i^- = \max\!\left\{0,\; h\left\lfloor \frac{t_i - h}{h} \right\rfloor \right\}.
\end{equation}
Before truncation at zero, the rounded value satisfies $t_i - 2h \le h\lfloor(t_i-h)/h\rfloor \le t_i - h$, and hence $c_i - 3h \le h\lfloor(t_i-h)/h\rfloor \le c_i$. Since $c_i \ge 0$, truncation preserves both inequalities, so $0 \le c_i - c_i^- \le 3h$ for every $i$. The floor is evaluated on a rational number. For every correlation table $p$ (satisfying $0 \le p_i \le 1$), summing yields
\begin{equation}
  0 \le \sum_i c_i p_i - \sum_i c_i^- p_i \le 3Lh \le \eta = \frac{1}{256}.
\end{equation}

To realize $c_i^-$ by an explicit rational game, set $\pi_{xy}^- = \max_{a,b} c_{xyab}^-$. Because $c_{xyab}^- \le c_{xyab} \le \pi_{xy}$, we have $\pi_{xy}^- \le \pi_{xy}$ and therefore $\sum_{x,y} \pi_{xy}^- \le 1$. Add the nonnegative dyadic deficit $1 - \sum_{x,y}\pi_{xy}^-$ to any single question pair to obtain a dyadic probability distribution $\widehat{\pi}$ on $X \times Y$. Set $\widehat{V}_{xyab} = c_{xyab}^- / \widehat{\pi}_{xy}$ whenever $\widehat{\pi}_{xy} > 0$, and $\widehat{V}_{xyab} = 0$ otherwise. On every positive-mass pair, $0 \le c_{xyab}^- \le \pi_{xy}^- \le \widehat{\pi}_{xy}$, so $\widehat{V}_{xyab} \in [0,1] \cap \mathbb{Q}$ and $\widehat{\pi}_{xy}\widehat{V}_{xyab} = c_{xyab}^-$ exactly, proving~\eqref{eq:unilateral-rounding}.

If an entirely dyadic acceptance table is desired, allocate budget $\eta/2$ to the rounding $c_i^-$ above and round each $\widehat{V}_{xyab}$ down onto a dyadic mesh of step at most $\eta/2$; the additional loss on any correlation $p$ is at most $(\eta/2)\sum_{x,y}\widehat{\pi}_{xy}\sum_{a,b}p(a,b|x,y) = \eta/2$. When $V$ is a known Boolean predicate and only $\pi$ is uniformly computable, one may alternatively round the probabilities $\pi_{xy}$ downward within total budget $\eta$ and place the deficit on a new always-rejecting question pair.

Taking suprema over finite-dimensional quantum correlations in~\eqref{eq:unilateral-rounding} immediately yields~\eqref{eq:gap-yes} and~\eqref{eq:gap-no}, because the one-sided rounding $c_i^- \le c_i$ never increases the value of any strategy, while $\omega^*(G_0) = 1$ gives $\omega^*(G) \ge 1 - 1/256 = 255/256 > 127/128$. Finally, any strategy scoring $>127/128$ in $G_0$ scores $> 127/128 - 1/256 = 253/256 > 63/64$ in $G$.
\end{proof}

\subsection{Entropy inequalities and continuity bounds}
\label{app:entropy}

We measure von Neumann entropy in bits, $S(X) = -\Tr(\rho_X\log_2\rho_X)$ (with $0\log_2 0 = 0$), and write $S(\rho)$ for the same functional of a density matrix. Conditional entropy, mutual information, and conditional mutual information are defined by
\begin{align}
  S(X|Y) &= S(XY) - S(Y), \nonumber\\
  I(X;Y) &= S(X) + S(Y) - S(XY), \\
  I(X;Y|Z) &= I(X;YZ) - I(X;Z). \nonumber
\end{align}
For a classical register $X$ with distribution $\{p_x\}$ and conditional states $\{\rho_x\}$ on $B$, the Holevo quantity is $\chi(X;B) = I(X;B) = S(\sum_x p_x\rho_x) - \sum_x p_x S(\rho_x)$, and $H(p) = -\sum_x p_x\log_2 p_x$ is the Shannon entropy, with binary entropy $h_2(t) = -t\log_2 t - (1-t)\log_2(1-t)$. We write $S_{\mathrm{e}}(H) = -\Tr(H\ln H)$ for entropy in nats on possibly unnormalized positive semidefinite matrices $H \ge 0$, so $S(\rho) = S_{\mathrm{e}}(\rho)/\ln 2$. For a channel $\mathcal{N}$ with isometry $V_{\mathcal{N}}:A\to BE$ and a purification on $RA$ of $\rho_A$, the global state on $RBE$ is pure, so complementary marginals share the same nonzero spectrum and the coherent information satisfies
\begin{align}
  I_c(\mathcal{N},\rho) &= S(B) - S(E) = -S(R|B) = S(R|E), \nonumber\\
  Q^{(1)}(\mathcal{N}) &= \max_\rho I_c(\mathcal{N},\rho).
\end{align}
Pure inputs yield zero coherent information.

We summarize and prove the core entropic inequalities (cf.~\cite{ArakiLieb1970,LiebRuskai1973,Lindblad1975,Winter2016}) needed throughout the paper. For positive definite density matrices $a,b$, define the relative entropy $D(a\|b) = \Tr[a(\log_2 a - \log_2 b)]$ and $D_{\mathrm{e}}(a\|b) = (\ln 2) D(a\|b)$, and let $L_a Z = aZ$, $R_b Z = Zb$ act on the matrix Hilbert space equipped with $\langle X,Y\rangle = \Tr(X^\dagger Y)$. Then
\begin{equation}
  \label{eq:rel-ent-int}
  (\ln 2)\, D(a\|b) = \int_0^\infty \left(\langle a, (L_a + s R_b)^{-1} a\rangle - \frac{1}{1+s}\right)\frac{\dd s}{s}.
\end{equation}
Indeed, in the orthonormal matrix basis $\{\ket{i_a}\bra{j_b}\}$ formed from eigenbases of $a$ and $b$ with eigenvalues $a_i,b_j > 0$, the inner product equals $\sum_{i,j} a_i |\braket{i_a|j_b}|^2 \frac{a_i}{a_i + s b_j}$. Since the weights $a_i |\braket{i_a|j_b}|^2$ sum to $\Tr a = 1$, each $(i,j)$ scalar integrand simplifies to
\begin{equation}
  \frac{1}{s}\left(\frac{a_i}{a_i + s b_j} - \frac{1}{1+s}\right)
  = \frac{1}{1+s} - \frac{b_j}{a_i + s b_j},
\end{equation}
whose integral over $(0,\infty)$ is $\ln(a_i/b_j)$, proving~\eqref{eq:rel-ent-int}. Completing the square gives
\begin{equation}
  \langle a, (L_a + s R_b)^{-1} a\rangle
  = \sup_Z \bigl\{2\operatorname{Re}\langle a, Z\rangle - \langle Z, (L_a + s R_b) Z\rangle\bigr\},
\end{equation}
a pointwise supremum of jointly affine functions of $(a,b)$ and therefore jointly convex. Integrating against $\dd s / s$ proves joint convexity of $D$.

On a $d$-dimensional system, the $d^2$ discrete Weyl unitaries are the products of powers of the cyclic shift $\ket{j} \mapsto \ket{j+1 \bmod d}$ and the phase $\ket{j} \mapsto \ee^{2\pi\ii j/d}\ket{j}$. Uniform conjugation over all $d^2$ unitaries first eliminates off-diagonal entries (phase averaging) and then equalizes diagonal blocks (shift averaging), sending any bipartite operator to its partial trace tensored with $I_d/d$. Joint convexity, unitary invariance, and cancellation of the common tensor factor $I_d/d$ give data processing of $D$ under partial trace. For singular states $a,b$, replace both by mixtures $(1-\epsilon)a + \epsilon I/d$ and $(1-\epsilon)b + \epsilon I/d$ with $\epsilon > 0$: in the spectral bases, terms with $a_i = 0$ vanish as $\epsilon\downarrow 0$ because $\epsilon|\ln\epsilon|\to 0$; any positive weight of $a$ on $\ker b$ diverges to $+\infty$; otherwise the limit equals the support formula $\Tr[a(\log_2 a - \log_2 b)]$. Because maximally mixed states have maximally mixed marginals, partial-trace monotonicity passes to the limit. Isometries preserve the spectral formula on their images, and every CPTP map is an isometry followed by a partial trace, proving data processing $D(\mathcal{N}(a)\|\mathcal{N}(b)) \le D(a\|b)$ for all channels. Tracing to dimension one gives $D(a\|b) \ge 0$.

Since $I(R;B) = D(\rho_{RB}\|\rho_R\otimes\rho_B)$, both $I(R;B)$ and $-S(R|B) = I(R;B) - S(R)$ are nonincreasing under processing of $B$. Retaining an auxiliary system $F$ and subtracting $I(R;F)$ gives the same monotonicity for $I(R;B|F)$, which is nonnegative by discarding $B$ (strong subadditivity). Subadditivity follows from $I \ge 0$. Purifying $RB$ to $RBD$ gives $S(R|B) = -S(R|D)$, whence
\begin{equation}
  |S(R|B)| \le S(R) \le \log_2\dim R,
\end{equation}
where the second bound follows from $D(\rho_R \| I_R/\dim R) \ge 0$.

Diagonalizing each block gives the direct-sum identity $S(\bigoplus_i p_i\rho_i) = H(p) + \sum_i p_i S(\rho_i)$. Forgetting a classical mixing label $X$ increases entropy relative to the average conditional entropy by $I(X;\text{system}) \in [0, H(p)]$, because the system is generated from a copy of $X$. For conditional entropy the corresponding increment is $I(R;X|B) \in [0, I(RB;X)] \subseteq [0, H(p)]$.

For any two states $\rho,\sigma$ with trace distance $z = \|\rho-\sigma\|_1/2 > 0$, decompose $\rho - \sigma = z(\tau_+ - \tau_-)$ into normalized positive and negative parts $\tau_\pm \ge 0$. The common mixture state
\begin{equation}
  \omega = \frac{\rho + z\tau_-}{1+z} = \frac{\sigma + z\tau_+}{1+z}
\end{equation}
admits two binary-mixture expansions. Subtracting their entropy identities and bounding the difference of the two mixing increments (each lying in $[0, h_2(z/(1+z))]$) by the interval length, while bounding the entropy difference of $\tau_\pm$ by $\log_2 D_0$ (in dimension $D_0$) and the conditional entropy difference of $\tau_\pm$ on $RB$ by $2\log_2 r$ ($r = \dim R$), yields the uniform continuity bounds~\cite{Winter2016}
\begin{align}
  |S(\rho) - S(\sigma)| &\le z\log_2 D_0 + (1+z)h_2\!\left(\frac{z}{1+z}\right), \nonumber\\
  |S(R|B)_\rho - S(R|B)_\sigma| &\le f_r(z) \nonumber\\
  &:= 2z\log_2 r + (1+z)h_2\!\left(\frac{z}{1+z}\right).
  \label{eq:afw-continuity}
\end{align}
The final term equals $(1+z)\log_2(1+z) - z\log_2 z$, which is increasing and concave on $[0,\infty)$ by differentiation and vanishes at $z=0$, extending~\eqref{eq:afw-continuity} to $z=0$ by continuity. Trace distance is contractive under every CPTP map because the images of the positive and negative parts remain positive semidefinite with unchanged traces.

\subsection{Self-contained operational coding lemma}
\label{app:coding-lemma}

Operationally, the unassisted quantum capacity $Q(\mathcal{N})$ is the supremum of rates $\liminf_{n\to\infty} n^{-1}\log_2 K_n$ for transmitting half of $\ket{\Phi_{K_n}}$ through $n$ independent uses of $\mathcal{N}$ using arbitrary local encoding and decoding maps such that the final entanglement fidelity $\bra{\Phi_{K_n}}\omega_n\ket{\Phi_{K_n}} \to 1$.

\begin{lemma}[Regularized coherent information~\cite{Lloyd1997,Shor2002,Devetak2005}]
\label{lem:coding}
For every finite-dimensional memoryless quantum channel $\mathcal{N}$,
\begin{equation}
  \label{eq:coding-formula}
  Q(\mathcal{N}) = \sup_{n\ge 1} \frac{1}{n} Q^{(1)}(\mathcal{N}^{\otimes n}).
\end{equation}
In particular, $Q(\mathcal{N}) > 0$ if and only if $Q^{(1)}(\mathcal{N}^{\otimes n}) > 0$ for some finite $n \ge 1$. Moreover, the worst-case pure-state subspace transmission convention yields the exact same capacity $Q(\mathcal{N})$.
\end{lemma}

\noindent\textit{Proof strategy.}---The converse reduces any high-fidelity entanglement transmission code to a pure encoded component and applies data processing with the continuity bound~\eqref{eq:afw-continuity}. Achievability restricts a product input $\rho^{\otimes n}$ to its most probable type class of rank $L$, applies a Haar-random isometric encoding of dimension $K = \lfloor 2^{nR}\rfloor$, and uses a two-copy Haar average to decouple the reference from the typical environment whenever $R < I_c(\mathcal{N},\rho)$, after which Uhlmann's theorem produces the decoding isometry. Finally, a spectral-subspace pruning argument equates entanglement fidelity with worst-case pure-state fidelity.

\begin{proof}
\textit{Converse.}---Suppose an $n$-use code of dimension $K$ achieves entanglement fidelity at least $1-\epsilon$. Decompose the joint state of the reference and encoded physical input into pure states. Because final overlap with $\Phi_K$ is affine, at least one pure component achieves overlap $\ge 1-\epsilon$; this pure state purifies some physical input to $\mathcal{N}^{\otimes n}$ (even if its reference marginal is no longer maximally mixed). For any two unit vectors $\psi,\phi$, diagonalizing $\ket{\psi}\bra{\psi} - \ket{\phi}\bra{\phi}$ on their two-dimensional span gives half trace norm $\sqrt{1 - |\braket{\psi|\phi}|^2}$. Decomposing a mixed decoded state into pure states and invoking concavity of $\sqrt{\cdot}$ therefore bounds the trace distance $\|\cdot\|_1/2$ between the decoded pure-input output and $\Phi_K$ by $\sqrt{\epsilon}$. By data processing and~\eqref{eq:afw-continuity},
\begin{equation}
  Q^{(1)}(\mathcal{N}^{\otimes n}) \ge -S(R|\text{decoded output}) \ge \log_2 K - f_K(\sqrt{\epsilon}).
\end{equation}
Collecting $\log_2 K$ gives a coefficient $1 - 2\sqrt{\epsilon} \to 1$. Dividing by $n$ and taking $\epsilon \to 0$ yields $Q(\mathcal{N}) \le \sup_{n\ge 1} n^{-1} Q^{(1)}(\mathcal{N}^{\otimes n})$, which is nonnegative by pure inputs.

\textit{Two-copy Haar average.}---Let $F_L$ denote the swap operator on $(\mathbb{C}^L)^{\otimes 2}$ ($L \ge 2$). Orthonormalizing $L$ independent standard complex Gaussian columns yields a random unitary $U$ whose distribution is left-unitarily invariant, since Gram--Schmidt orthonormalization commutes with left multiplication by unitaries. Consequently, any two-copy conjugation average $\mathbb{E}[(U\otimes U) M (U\otimes U)^\dagger]$ commutes with every $V\otimes V$. Commutation with diagonal phase unitaries forces every nonzero matrix entry to connect only equal unordered index pairs; commutation with permutations makes all distinct-index two-by-two blocks identical of the form $aI + bF_L$ and assigns a common scalar to all repeated-index vectors $\ket{ii}$. Evaluating on $[(\ket{i}+\ket{j})/\sqrt{2}]^{\otimes 2}$ and using unitary invariance shows that this diagonal scalar equals $a+b$, so the average lies in $\operatorname{span}\{I, F_L\}$.

Let $C:\mathbb{C}^K \to \mathbb{C}^L$ ($K \le L$) consist of the first $K$ columns of $U$. For $M = \mathbb{E}[(C\otimes C) F_K (C\otimes C)^\dagger]$, we have $\Tr M = K$ and $\Tr(M F_L) = K^2$. Solving $L^2 a + L b = K$ and $L a + L^2 b = K^2$ yields
\begin{equation}
  \label{eq:two-copy-haar}
  \mathbb{E}\bigl[(C\otimes C) F_K (C\otimes C)^\dagger\bigr]
  = \frac{K - K^2/L}{L^2 - 1} I + \frac{K^2 - K/L}{L^2 - 1} F_L.
\end{equation}
Now let $W:\mathbb{C}^L \to B'E'$ be any contraction, set $\sigma = W(I_L/L)W^\dagger$, and let $\omega$ be the (possibly subnormalized) outer product of $(I_R \otimes WC)\ket{\Phi_K}$. Left invariance and trace give $\mathbb{E}[C\ket{i}\bra{j}C^\dagger] = \delta_{ij} I_L/L$, so $\mathbb{E}[\omega_{RE'}] = (I_R/K)\otimes\sigma_{E'}$. Using the swap identity $\Tr(XY) = \Tr[(X\otimes Y)F]$, contracting the two reference copies against $F_K$ produces the left-hand side of~\eqref{eq:two-copy-haar} divided by $K^2$ prior to applying $W\otimes W$. Contracting the remaining $E'$ copies against their swap yields $L^2\Tr(\sigma_{E'}^2)$ for the $I$ term and $L^2\Tr(\sigma_{B'}^2)$ for the $F_L$ term (where the two $E'$ swaps cancel). Hence
\begin{equation}
  \label{eq:two-copy-purity}
  \mathbb{E}\bigl[\Tr(\omega_{RE'}^2)\bigr]
  = \frac{L(L-K)}{K(L^2-1)}\Tr(\sigma_{E'}^2)
    + \frac{L(KL-1)}{K(L^2-1)}\Tr(\sigma_{B'}^2).
\end{equation}
Because $LK \ge 1$ and $K \le L$, the two prefactors are at most $1/K$ and $1$, respectively. Subtracting the squared Hilbert--Schmidt norm of the mean, $\Tr(\sigma_{E'}^2)/K$, and applying Cauchy--Schwarz first to the at most $Ke$ singular values (where $e$ is the dimension of $\supp\sigma_{E'}$) and then to the expectation yields
\begin{equation}
  \label{eq:decoupling-l1}
  \mathbb{E}\bigl\|\omega_{RE'} - (I_R/K)\otimes\sigma_{E'}\bigr\|_1
  \le \sqrt{K e\, \Tr(\sigma_{B'}^2)}.
\end{equation}

\textit{Recovery from decoupling~\cite{Uhlmann1976,FvdG1999}.}---For any two states $a,b$, the maximum overlap amplitude $|\braket{\psi_a|\psi_b}|$ of purifications achievable by an isometry on a purifying system (enlarged if needed) equals $\|\sqrt{a}\sqrt{b}\|_1$: vectorizing $\sqrt{a},\sqrt{b}$ gives canonical purifications, Schmidt decomposition relates any others by isometries on purifying supports, and maximizing $|\Tr(\sqrt{a}\sqrt{b} U)|$ over unitaries $U$ yields $\|\sqrt{a}\sqrt{b}\|_1$ by polar decomposition. Moreover,
\begin{equation}
  1 - \|\sqrt{a}\sqrt{b}\|_1 \le \frac{1}{2}\|a - b\|_1.
\end{equation}
To verify this for invertible $a,b$, diagonalize the positive operator $M = a^{-1/2}(\sqrt{a}\,b\sqrt{a})^{1/2}a^{-1/2}$. Since $MaM = b$, the outcome probabilities in the eigenbasis of $M$ satisfy $q_i = m_i^2 p_i$, giving
\begin{align}
  \|\sqrt{a}\sqrt{b}\|_1 &= \Tr(aM) = \sum_i \sqrt{p_i q_i} \ge \sum_i \min(p_i, q_i) \nonumber\\
  &= 1 - \frac{1}{2}\sum_i |p_i - q_i| \ge 1 - \frac{1}{2}\|a - b\|_1.
\end{align}
Mixing with $I/d$ and taking the limit extends the inequality to singular states. Taking $b = (I_R/K)\otimes\tau_{E'}$ with target purification $\ket{\Phi_K}_{R\widehat{A}}\otimes\ket{\tau}_{E'D}$, whenever the true $RE'$ marginal $a$ satisfies $\|a-b\|_1 \le t$ ($0 \le t \le 2$), the purifying isometry on the receiver followed by discarding $D$ produces trace-norm error at most $2\sqrt{1 - (1-t/2)^2} \le 2\sqrt{t}$.

\textit{Achievability.}---Fix an input state $\rho$ on $A$ with $h_A = S(\rho)$, $h_B = S(\mathcal{N}(\rho))$, $h_E = S(\mathcal{N}^c(\rho))$ satisfying $h_B - h_E > 0$. Global purity and subadditivity give $h_A + h_E \ge h_B$, so $h_A \ge h_B - h_E > 0$. Fix $0 < R < h_B - h_E$ and $0 < 2\delta < h_B - h_E - R$.

For any fixed finite spectrum $\{\lambda\}$, sampling the positive eigenvalues with their own probabilities defines a bounded random variable $-\log_2\lambda$ with mean $h$ equal to its entropy. Letting $Z$ be the centered variable, $\mathbb{E}[\ee^{tZ}] = 1 + O(t^2)$, so for sufficiently small fixed $t > 0$, $\Pr(\sum_{i=1}^n Z_i \ge n\delta) \le (\ee^{-t\delta}\mathbb{E}[\ee^{tZ}])^n$ decays exponentially in $n$; the same applies to $-Z$. Thus the typical projector onto eigenvalues of $\rho^{\otimes n}$ lying in $[2^{-n(h+\delta)}, 2^{-n(h-\delta)}]$ has exponentially small failure probability and rank at most $2^{n(h+\delta)}$.

Group the product eigenvectors of $\rho^{\otimes n}$ on its support by empirical letter counts (types). There are at most $(n+1)^{\dim A}$ types. Let $P$ project onto a most probable type, with probability $p \ge (n+1)^{-\dim A}$ and rank $L$. Every eigenvalue in this type equals $p/L$, so $P/L \le p^{-1}\rho^{\otimes n}$, and for large $n$ this type lies inside the input typical projector because $p$ exceeds the exponentially small atypical probability. Consequently,
\begin{equation}
  L \ge p\, 2^{n(h_A - \delta)} \ge K = \lfloor 2^{nR} \rfloor
\end{equation}
for all sufficiently large $n$. Let $P_B, P_E$ be the output typical projectors of $\mathcal{N}(\rho)^{\otimes n}$ and $\mathcal{N}^c(\rho)^{\otimes n}$. Since $I - P_B\otimes P_E \le (I-P_B)\otimes I + I\otimes(I-P_E)$, their joint failure probability on $V_{\mathcal{N}}^{\otimes n}(P/L)(V_{\mathcal{N}}^{\otimes n})^\dagger$ is bounded by $p^{-1}$ times the sum of two exponentially small probabilities. Set
\begin{align}
  W &= (P_B\otimes P_E) V_{\mathcal{N}}^{\otimes n}\big|_{\ran P}, \nonumber\\
  \sigma &= W(I_L/L)W^\dagger, \qquad q = \Tr\sigma \to 1.
\end{align}
Here $e = \rank\sigma_E \le \rank P_E \le 2^{n(h_E+\delta)}$. Dropping $P_E$ before tracing out $E$ can only increase the resulting positive operator on $B$ (the complementary diagonal block is positive and off-diagonal blocks trace to zero). Combining $P/L \le p^{-1}\rho^{\otimes n}$ with the spectral upper bound on $P_B$ gives $\|\sigma_B\| \le p^{-1} 2^{-n(h_B-\delta)}$. Since $\Tr\sigma_B \le 1$, the bound~\eqref{eq:decoupling-l1} is at most
\begin{equation}
  \sqrt{p^{-1} 2^{n(R + h_E - h_B + 2\delta)}} = o(1).
\end{equation}

The physical code applies no output projections. For a unit vector $\psi$ before projection and its projection $\varphi = (I_R\otimes P_B\otimes P_E)\psi$, we have $\ket{\psi}\bra{\psi} - \ket{\varphi}\bra{\varphi} = \ket{\psi-\varphi}\bra{\psi} + \ket{\varphi}\bra{\psi-\varphi}$, of trace norm at most $2\|\psi-\varphi\|$. Since the expected squared projection loss equals $1-q$, concavity gives expected trace-norm perturbation at most $2\sqrt{1-q}$, and normalizing $\sigma_E$ to $\sigma_E/q$ adds at most $1-q$. Therefore some deterministic isometric encoding achieves true $RE$ marginal within trace-norm distance $o(1)$ of $(I_R/K)\otimes(\sigma_E/q)$. The recovery step yields a decoder achieving rate $R$. Applying this argument to any fixed $b$-use block $\mathcal{N}^{\otimes b}$, dividing the rate by $b$, filling incomplete trailing blocks with pure states, and taking the supremum over $b$ proves~\eqref{eq:coding-formula}.

\textit{Worst-case pure-state subspace equivalence.}---For an effective encoded-and-decoded channel on $\mathbb{C}^K$ with Kraus operators $\{A_j\}$, let $\alpha_j = \Tr(A_j)/K$. Its entanglement fidelity is $\sum_j |\alpha_j|^2 = 1-\epsilon$. Expanding $\sum_j (A_j - \alpha_j I)^\dagger(A_j - \alpha_j I) \ge 0$ yields trace $K\epsilon$, so its spectral subspace for eigenvalues $\le 2\epsilon$ has dimension at least $K/2$. On this subspace the effective isometry differs from $I \otimes \sum_j \alpha_j\ket{j}$ by at most $\sqrt{2\epsilon}$ in operator norm, and normalizing the environment vector adds $1-\sqrt{1-\epsilon}$. Projecting decoded outputs back to the subspace (replacing failure by a fixed state) preserves convergence to unit fidelity by trace-distance contractivity at a rate loss of at most one bit per block. Conversely, applying~\eqref{eq:two-copy-haar} with one random column gives $\mathbb{E}[(\ket{\psi}\bra{\psi})^{\otimes 2}] = (I+F_K)/(K(K+1))$; contracting with $\sum_j A_j\otimes A_j^\dagger$ yields average pure-state fidelity $(K\sum_j|\alpha_j|^2 + 1)/(K+1)$. If the worst-case pure-state fidelity tends to $1$, so does the average, forcing entanglement fidelity to tend to $1$ (while $K=1$ is automatic from trace preservation).
\end{proof}

\subsection{Symmetric side channels, exact additivity, and purification identity}
\label{app:qss-additivity}

For $D \ge 1$, the standard symmetric side channel $S_D$ is the isometric inclusion $\Sym^2(\mathbb{C}^D) \hookrightarrow VV'$ ($\dim V = \dim V' = D$, input dimension $D(D+1)/2$) followed by discarding $V'$. Because $\Sym^2(\mathbb{C}^D)$ is the $+1$ eigenspace of the swap operator, $S_D$ and $S_D^c$ coincide identically, including on inputs correlated with arbitrary auxiliary registers. Following Smith, Smolin, and Winter~\cite{SSW2008,Smith2008}, the symmetric-side-channel-assisted quantum capacity $\Qss(\mathcal{N})$ allows an arbitrary free finite-dimensional symmetric side channel $S_D$ at each finite block before regularizing: $\Qss(\mathcal{N}) = \sup_{n\ge 1} \frac{1}{n} \sup_{D\ge 1} Q^{(1)}(\mathcal{N}^{\otimes n}\otimes S_D)$ (and analogously $\Pss(\mathcal{N}) = \sup_{n\ge 1}\frac{1}{n}\sup_{D\ge 1} P^{(1)}(\mathcal{N}^{\otimes n}\otimes S_D)$ for private communication).

For a channel $\mathcal{N}:A\to B$ with Stinespring isometry $A\to BE$ and any extension of the channel input, define
\begin{align}
  F_{\mathcal{N}}(T) &= S(B|T) - S(E|T) = S(BT) - S(ET), \nonumber\\
  \Delta_{\mathcal{N}}(R;T) &= I(R;B|T) - I(R;E|T).
\end{align}

\begin{proposition}[Single-letter formula, exact additivity, and purification identity]
\label{prop:qss-additivity}
For every finite-dimensional quantum channel $\mathcal{N}$,
\begin{align}
  \Qss(\mathcal{N})
  &= \sup_{\substack{x_{AVV'}:\\ x_{AV}=x_{AV'}}} F_{\mathcal{N}}(V)
   = \sup_{D\ge 1} Q^{(1)}(\mathcal{N}\otimes S_D) \nonumber\\
  &= \frac{1}{2}\sup_{x_{ATU}} \bigl[F_{\mathcal{N}}(T) + F_{\mathcal{N}}(U)\bigr]
   = \frac{1}{2}\sup_{\rho_{RAT}} \Delta_{\mathcal{N}}(R;T).
  \label{eq:qss-var}
\end{align}
Moreover, $\Qss$ is strictly additive on tensor products and upper-bounds the unassisted quantum capacity:
\begin{equation}
  \label{eq:qss-add}
  \Qss(\mathcal{N}_1 \otimes \mathcal{N}_2) = \Qss(\mathcal{N}_1) + \Qss(\mathcal{N}_2),
  \qquad
  Q(\mathcal{N}) \le \Qss(\mathcal{N}).
\end{equation}
Any channel unitarily equivalent to its complement on its output support satisfies $F_{\mathcal{N}}(T) = 0$ identically and hence $\Qss(\mathcal{N}) = 0$.
\end{proposition}

\begin{proof}
Write $g_0(\mathcal{N}) = \sup_{x_{AVV'}:x_{AV}=x_{AV'}} F_{\mathcal{N}}(V)$. On the symmetric subspace $\Sym^2(\mathbb{C}^D)$, any input state $x_{AVV'}$ has equal marginals $x_{AV} = x_{AV'}$, so the coherent information of $\mathcal{N}\otimes S_D$ equals $S(BV) - S(EV') = S(BV) - S(EV) = F_{\mathcal{N}}(V)$. Thus $\sup_{D\ge 1} Q^{(1)}(\mathcal{N}\otimes S_D) \le g_0(\mathcal{N}) \le \frac{1}{2}\sup_{x_{ATU}}[F_{\mathcal{N}}(T)+F_{\mathcal{N}}(U)]$. Conversely, for any state $x_{ATU}$, embed $T$ and $U$ into a common space $W$ with orthogonal flags $0,1$ and apply the linear map
\begin{equation}
  \ket{t,u} \longmapsto \frac{\ket{t,0}\ket{u,1} + \ket{u,1}\ket{t,0}}{\sqrt{2}} \in \Sym^2(W\otimes\mathbb{C}^2).
\end{equation}
Orthogonality of the flag bits makes this map isometric into $\Sym^2(W\otimes\mathbb{C}^2)$ and eliminates cross terms upon tracing out either factor, leaving marginal $\frac{1}{2}x_{AT}\otimes\ket{0}\bra{0} \oplus \frac{1}{2}x_{AU}\otimes\ket{1}\bra{1}$ on both $AV$ and $AV'$. The common flag entropy cancels in coherent information, producing exactly $\frac{1}{2}[F_{\mathcal{N}}(T)+F_{\mathcal{N}}(U)]$. This proves equality of the first three suprema in~\eqref{eq:qss-var}.

To prove additivity of $g_0$, apply the isometries of $\mathcal{N}_1,\mathcal{N}_2$ to a joint state on $A_1 A_2 T U$. Inserting $S(E_1 B_2 T)$ into $F_{12}(T)$ and $S(B_1 E_2 U)$ into $F_{12}(U)$ gives the exact identities
\begin{align}
  F_{12}(T) &= F_1(TB_2) + F_2(TE_1), \nonumber\\
  F_{12}(U) &= F_1(UE_2) + F_2(UB_1).
\end{align}
Applying the isometry of $\mathcal{N}_2$ before $\mathcal{N}_1$ makes $TB_2$ and $UE_2$ simultaneously disjoint extensions of $A_1$, so $F_1(TB_2) + F_1(UE_2) \le 2 g_0(\mathcal{N}_1)$. Applying $\mathcal{N}_1$ before $\mathcal{N}_2$ similarly bounds $F_2(TE_1) + F_2(UB_1) \le 2 g_0(\mathcal{N}_2)$. Averaging and taking the supremum yields $g_0(\mathcal{N}_1\otimes\mathcal{N}_2) \le g_0(\mathcal{N}_1) + g_0(\mathcal{N}_2)$, while tensor products of near-optimal states give the reverse inequality.

Any finite tensor product of symmetric side channels embeds into a single symmetric side channel because a state fixed by each individual swap is fixed by their product (the swap of the grouped outputs). The converse of Lemma~\ref{lem:coding} applied to any assisted $n$-use block therefore bounds its coherent information by $g_0(\mathcal{N}^{\otimes n}) = n g_0(\mathcal{N})$, giving $\Qss(\mathcal{N}) \le g_0(\mathcal{N})$. Conversely, any fixed finite $S_D$ can be repeated freely in the achievability direction of Lemma~\ref{lem:coding}, and taking $D=1$ recovers unassisted coding, establishing $\Qss(\mathcal{N}) = g_0(\mathcal{N})$ and~\eqref{eq:qss-add}.

For the purification identity, purify any state $x_{ATU}$ to a pure state on $RATU$. After applying the Stinespring isometry $A\to BE$, the global state on $RBETU$ is pure, so complementary marginals have equal entropies:
\begin{align}
  S(BRT) &= S(EU), \qquad S(ERT) = S(BU), \nonumber\\
  S(RT) &= S(BEU).
\end{align}
Consequently,
\begin{align}
  S(B|RT) &= S(EU) - S(BEU), \nonumber\\
  S(E|RT) &= S(BU) - S(BEU),
  \label{eq:qss-purif}
\end{align}
which yields $S(B|RT) - S(E|RT) = S(EU) - S(BU) = -F_{\mathcal{N}}(U)$. Subtracting this identity from $F_{\mathcal{N}}(T) = S(B|T) - S(E|T)$ gives
\begin{equation}
  \Delta_{\mathcal{N}}(R;T) = F_{\mathcal{N}}(T) + F_{\mathcal{N}}(U) = \Delta_{\mathcal{N}}(R;U).
\end{equation}
Since conversely every state $\rho_{RAT}$ purifies to some $RATU$, taking suprema completes~\eqref{eq:qss-var}. Finally, if $\mathcal{N}$ and $\mathcal{N}^c$ are unitarily equivalent on their output supports, then $S(BT) = S(ET)$ for every extension $T$, so $F_{\mathcal{N}}(T) = 0$ identically and $\Qss(\mathcal{N}) = 0$.
\end{proof}

\subsection{Fixed qubit half-erasure channel and universal catalysis}
\label{app:half-erasure}

For any dimension $D \ge 1$, the $D$-dimensional half-erasure channel $\mathcal{E}_{1/2}^{(D)}(\rho) = \frac{1}{2}\rho \oplus \frac{1}{2}(\Tr\rho)\ket{e}\bra{e}$ (with $\ket{e}$ orthogonal to $\mathbb{C}^D$) has symmetric Stinespring isometry
\begin{equation}
  \ket{i} \longmapsto \frac{\ket{i}\ket{e} + \ket{e}\ket{i}}{\sqrt{2}}.
\end{equation}
Hence $\mathcal{E}_{1/2}^{(D)}$ is self-complementary, $\Qss(\mathcal{E}_{1/2}^{(D)}) = 0$, and Proposition~\ref{prop:qss-additivity} yields
\begin{equation}
  \label{eq:erasure-upper}
  Q\!\left(\mathcal{N} \otimes \bigl(\mathcal{E}_{1/2}^{(D)}\bigr)^{\otimes j}\right) \le \Qss(\mathcal{N})
  \qquad (j \ge 1).
\end{equation}
Specializing to $D=2$ defines our fixed qubit half-erasure channel $\Ehalf = \mathcal{E}_{1/2}^{(2)}:\mathcal{B}(\mathbb{C}^2)\to\mathcal{B}(\mathbb{C}^3)$. Writing $J = \ket{0}\bra{0}+\ket{1}\bra{1}:\mathbb{C}^2\to\mathbb{C}^3$ and $F_i = \ket{e}\bra{i}$ ($i=0,1$), we have $\Ehalf(X) = \frac{1}{2} J X J^\dagger + \frac{1}{2}(\Tr X)\ket{e}\bra{e}$ with exact real-rational Kraus operators
\begin{equation}
  \label{eq:ehalf-kraus}
  \frac{J + F_0}{2}, \qquad \frac{J - F_0}{2}, \qquad \frac{F_1}{2}, \qquad \frac{F_1}{2}.
\end{equation}
The opposite cross terms between $J$ and $F_0$ cancel, each of $J, F_0, F_1$ carries combined squared weight $1/2$, and $\sum_\mu K_\mu^\dagger K_\mu = I_2$. (Alternatively, $J/2, J/2, \ket{e}(\bra{0}+\bra{1})/2, \ket{e}(\bra{0}-\bra{1})/2$ gives four real-rational Kraus operators, while two copies each of $J/2, F_0/2, F_1/2$ give six nonnegative real-rational Kraus operators.) The unnormalized Choi matrix
\begin{equation}
  J_{\Ehalf} = \frac{1}{2}(\ket{00}+\ket{11})(\bra{00}+\bra{11}) + \frac{1}{2} I_2 \otimes \ket{e}\bra{e}
\end{equation}
has rank $3$. Nevertheless, $\Ehalf$ admits \emph{no} representation with three real-rational Kraus operators: any three such operators would lie in $\operatorname{span}\{J,F_0,F_1\}$ with rational coordinates by the disjoint entry supports of $J, F_0, F_1$, so their $3\times 3$ rational coefficient matrix $A$ would satisfy $A A^{\mathsf{T}} = I_3/2$, contradicting that $(\det A)^2 = 1/8$ is not a rational square.

Moreover, the two-dimensional subspace spanned by $(\ket{i,e}+\ket{e,i})/\sqrt{2}$ ($i=0,1$) inside $\Sym^2(\mathbb{C}^3)$ realizes $\Ehalf$ directly as an isometric restriction of the three-dimensional symmetric side channel $S_3$. Consequently,
\begin{equation}
  \label{eq:ehalf-s3-chain}
  Q(\mathcal{N}\otimes\Ehalf) \le Q(\mathcal{N}\otimes S_3) \le \Qss(\mathcal{N}\otimes S_3) = \Qss(\mathcal{N}).
\end{equation}

\begin{theorem}[Universal fixed-qubit half-erasure catalysis]
\label{thm:half-erasure-equiv}
For every finite-dimensional quantum channel $\mathcal{N}$, with no rank condition on $\mathcal{N}$ or its outputs,
\begin{align}
  \Qss(\mathcal{N}) > 0
  &\;\Longleftrightarrow\; Q(\mathcal{N}\otimes\Ehalf) > 0 \nonumber\\
  &\;\Longleftrightarrow\; P(\mathcal{N}\otimes\Ehalf) > 0 \nonumber\\
  &\;\Longleftrightarrow\; Q(\mathcal{N}\otimes S_3) > 0.
\end{align}
\end{theorem}

\noindent\textit{Proof strategy.}---Given a finite witness $\Delta_{\mathcal{N}}(R;T) > 0$ from Proposition~\ref{prop:qss-additivity}, Weyl randomization on $R$ decouples $R$ from $A$ without changing $\Delta_{\mathcal{N}}$, so sending $T$ and its purification $U$ through large half-erasure channels produces coherent information $\Delta_{\mathcal{N}}(R;T)/4 > 0$~\cite{SmithYard2008}. We then simulate each large half-erasure channel to vanishing diamond-norm error using $m$ independent copies of $\Ehalf$ via two independent finite-block constructions: (i) Haar-random isometric encoding using~\eqref{eq:two-copy-purity}--\eqref{eq:decoupling-l1} (valid for any fixed alphabet $k\ge 2$), and (ii) random $m$-qubit Clifford stabilizer codes with exact Knill--Laflamme recovery. Combining with~\eqref{eq:ehalf-s3-chain} and the universal bound $Q \le P \le 2\Qss$ closes all four equivalences.

\begin{proof}
We establish the implications in four steps.

\textit{Step 1: From a positive conditional difference to two finite half-erasure registers.}---Suppose $\Qss(\mathcal{N}) > 0$. By Proposition~\ref{prop:qss-additivity}, there exist finite-dimensional registers $R,T$ and a state $\rho_{RAT}$ with $d = \Delta_{\mathcal{N}}(R;T) > 0$. Randomize $R$ by a uniform discrete Weyl unitary on $R$ and adjoin the classical index $K$ to $T$. Conditional on each value of $K$, local unitary invariance leaves $\Delta_{\mathcal{N}}$ unchanged, and the direct-sum entropy formula averages these identical values. After discarding $TK$, the marginal on $RA$ equals $(I_R/\dim R)\otimes\rho_A$. Rename $TK$ as $T$ and purify the full state on $RAT$ by a finite system $U$.

Send $A$ through $\mathcal{N}$, and send $T$ and $U$ through independent half-erasure channels $\mathcal{E}_{1/2}^{(\dim T)}$ and $\mathcal{E}_{1/2}^{(\dim U)}$. The receiver obtains a uniform subset $J \subseteq \{T,U\}$, the environment obtains $J^c$, and both receive orthogonal pattern flags whose entropies cancel. Subtracting the direct-sum entropies yields
\begin{align}
  I_c &= \frac{1}{4}\sum_{J\subseteq\{T,U\}} \bigl[S(BJ) - S(EJ^c)\bigr] \nonumber\\
      &= \frac{1}{4}\sum_{J\subseteq\{T,U\}} F_{\mathcal{N}}(J)
       = \frac{1}{8}\sum_{J\subseteq\{T,U\}} \Delta_{\mathcal{N}}(R;J) = \frac{d}{4} > 0.
  \label{eq:ehalf-ic}
\end{align}
Here the second equality reindexes the environment sum by $J \mapsto J^c$, the third uses $\Delta_{\mathcal{N}}(R;J) = F_{\mathcal{N}}(J) + F_{\mathcal{N}}(J^c)$ from Proposition~\ref{prop:qss-additivity}, and the final equality uses $\Delta_{\mathcal{N}}(R;\varnothing) = \Delta_{\mathcal{N}}(R;TU) = 0$ (since $RA$ is product) together with $\Delta_{\mathcal{N}}(R;T) = \Delta_{\mathcal{N}}(R;U) = d$. The physical channel input is the marginal on $ATU$ of the pure state with reference $R$.

\textit{Step 2: Haar-random simulation by repeated uses of $\mathcal{E}_{1/2}^{(k)}$ ($k \ge 2$).}---Fix any alphabet dimension $k \ge 2$ (in particular $k=2$) and a target dimension $D$. For $m$ with $k^m \ge D$, encode $\mathbb{C}^D$ into $(\mathbb{C}^k)^{\otimes m}$ via the first $D$ columns of a Haar-random unitary, and transmit the $m$ qudits through independent copies of $\mathcal{E}_{1/2}^{(k)}$. For an erasure pattern with $j$ surviving positions, set $b = k^j$, $e = k^{m-j}$, and $L = be = k^m$. Conditional on the pattern, the channel merely partitions the $m$ subsystems into receiver ($B'$) and environment ($E'$) registers. Applying~\eqref{eq:two-copy-purity} with $K=D$ and $\sigma = I_L/L$ (so $\Tr\sigma_{E'}^2 = 1/e$, $\Tr\sigma_{B'}^2 = 1/b$) to the maximally entangled input $\ket{\Phi_D}$ gives
\begin{equation}
  \mathbb{E}\bigl[\Tr(\omega_{RE'}^2)\bigr]
  = \frac{De(b^2 - 1) + D^2 b(e^2 - 1)}{D^2((be)^2 - 1)}.
\end{equation}
Subtracting $1/(De)$ and applying Cauchy--Schwarz yields
\begin{align}
  \mathbb{E}\bigl\|\omega_{RE'} - I/(De)\bigr\|_2^2
  &= \frac{(e^2 - 1)(b - 1/(De))}{(be)^2 - 1} \le \frac{1}{b}, \nonumber\\
  \mathbb{E}\bigl\|\omega_{RE'} - I/(De)\bigr\|_1
  &\le \sqrt{\frac{De}{b}},
  \label{eq:ehalf-decouple}
\end{align}
where the inequality uses $(e^2 - 1)b^2 \le (be)^2 - 1$. Whenever $j \ge m/2 + m^{1/3}$, we have $De/b \le D k^{-2m^{1/3}}$; conditional on such a pattern, apply the Uhlmann recovery map from the proof of Lemma~\ref{lem:coding} for that code and pattern. Concavity of $\sqrt{\cdot}$ bounds the expected normalized Choi trace-norm error on transmission patterns by $2(De/b)^{1/4}$. For every pattern with $j < m/2 + m^{1/3}$, output the erasure state $\ket{e}\bra{e}$.

Let $p_m = \Pr(j \ge m/2 + m^{1/3})$ be the transmission probability. By binomial symmetry, $1 - 2p_m = \Pr(|j - m/2| < m^{1/3})$. For even $m = 2l$, the maximum binomial point mass satisfies
\begin{equation}
  \frac{1}{4^l}\binom{2l}{l}
  = \prod_{i=1}^l \left(1 - \frac{1}{2i}\right)
  \le \exp\!\left(-\frac{1}{2}\sum_{i=1}^l \frac{1}{i}\right)
  \le (l+1)^{-1/2},
\end{equation}
and the odd distribution at $m = 2l+1$ averages adjacent even point masses. Hence the central band of width $2m^{1/3}$ has probability $1 - 2p_m = O(m^{-1/6})$. Averaging over patterns and comparing the flag weights gives for the decoded channel $\widetilde{\mathcal{E}}_m$,
\begin{equation}
  \label{eq:ehalf-choi-err}
  \mathbb{E}\bigl\|\rho_{\widetilde{\mathcal{E}}_m} - \rho_{\mathcal{E}_{1/2}^{(D)}}\bigr\|_1
  \le 2\bigl(D k^{-2m^{1/3}}\bigr)^{1/4} + 2\left|p_m - \frac{1}{2}\right| = o(1).
\end{equation}
Thus some deterministic isometric encoding achieves at most this Choi error. Every pure input with an arbitrary reference can be written $(Z\otimes I)\ket{\Phi_D}$ with $\|Z\| \le \|Z\|_2 = \sqrt{D}$; conjugating the Choi difference by $Z\otimes I$ scales trace norm by at most $D$, and convexity extends the bound to mixed states (and singular value decomposition to arbitrary unit trace-norm operators). Hence $\|\widetilde{\mathcal{E}}_m - \mathcal{E}_{1/2}^{(D)}\|_\diamond \le D \cdot o(1) = o(1)$ for fixed $D$.

Use disjoint groups of $m$ copies of $\mathcal{E}_{1/2}^{(k)}$ to simulate $\mathcal{E}_{1/2}^{(\dim T)}$ and $\mathcal{E}_{1/2}^{(\dim U)}$ in~\eqref{eq:ehalf-ic}. By inserting an intermediate channel with one ideal simulation and using trace-norm contractivity, the two simulation errors add. In $2m$ uses of $\mathcal{N}\otimes\mathcal{E}_{1/2}^{(k)}$, send $A$ through the first copy of $\mathcal{N}$ and feed independent pure states into the remaining $2m-1$ copies of $\mathcal{N}$, discarding their outputs. Since all encoders are isometric, $R$ still purifies the physical input. By~\eqref{eq:afw-continuity}, $-S(R|\text{decoded output}) \to d/4$, and data processing bounds the pre-decoding coherent information from below by this quantity. Fixing a finite $m$ at which it exceeds $d/8$ and repeating that block via Lemma~\ref{lem:coding} yields
\begin{equation}
  Q\bigl(\mathcal{N}\otimes\mathcal{E}_{1/2}^{(k)}\bigr) > \frac{d}{16m} > 0,
\end{equation}
with no rank assumption or output inversion anywhere in the argument.

\textit{Step 3: Independent Clifford stabilizer simulation with exact recovery.}---For $k=2$, an alternative finite-block simulation achieves exact recovery on every good pattern via stabilizer codes~\cite{Gottesman1997,KnillLaflamme1997}. Embed $\mathbb{C}^D$ into $k_0$ qubits, append $m - k_0$ ancilla qubits in $\ket{0}$, and conjugate by a uniformly chosen $m$-qubit Clifford unitary modulo phases. Recall that the $m$-qubit Pauli group consists of tensor products of $\{I,\sigma_x,\sigma_y,\sigma_z\}$ with phases $\{1,-1,\ii,-\ii\}$, and the Clifford group normalizes it under conjugation. This action is transitive on nonidentity Paulis modulo phases: single-qubit Hadamard and phase gates map every nontrivial factor to $\sigma_z$ (or $\sigma_x$), swaps move one nontrivial factor to position $1$, and controlled additions remove all remaining nontrivial factors.

Prior to conjugation, the unrotated code projector $P_0 = I_{2^{k_0}}\otimes\ket{0\cdots 0}\bra{0\cdots 0}$ projects onto the $+1$ eigenspace of the stabilizer $\mathcal{S}_0$ generated by $\sigma_z$ on the last $m-k_0$ qubits. Every Pauli in the normalizer of $\mathcal{S}_0$ must commute with all stabilizer generators (since conjugation only alters signs and $-I$ is excluded), so the last $m-k_0$ positions carry only $I$ or $\sigma_z$; modulo phases there are exactly $4^{k_0} 2^{m-k_0} = 2^{m+k_0}$ normalizer Paulis. Conjugating by a random $m$-qubit Clifford unitary $C$ gives the rotated code projector $P_C = C P_0 C^\dagger$ and stabilizer $C\mathcal{S}_0 C^\dagger$. For any fixed subset of $s \le m/2 - m^{1/3}$ erased qubits, transitivity and a union bound give
\begin{align}
  \Pr\bigl(\text{nonidentity }&\text{normalizer Pauli supported on subset}\bigr) \nonumber\\
  &\le \frac{(4^s - 1)(2^{m+k_0} - 1)}{4^m - 1}
   \le 2^{k_0 - 2m^{1/3}},
  \label{eq:clifford-union}
\end{align}
using $(4^s - 1)/(4^m - 1) \le 4^{s-m}$. Outside this event, every nonidentity Pauli $W$ supported on the erased subset anticommutes with some rotated stabilizer element $S \in C\mathcal{S}_0 C^\dagger$, so $P_C W P_C = P_C S W S P_C = -P_C W P_C = 0$, whereas $I$ compresses to $P_C$. Because the erasure Kraus operators (coordinate bras on the erased subset tensored with $I$ on the retained qubits) have pairwise products $K_\mu^\dagger K_\nu$ spanning the matrix algebra of the erased subset, every $P_C K_\mu^\dagger K_\nu P_C$ is a scalar multiple of $P_C$, guaranteeing exact recovery from the complement on the full $2^{k_0}$-dimensional code (and hence on the desired embedded $D$-dimensional logical subspace) by the Knill--Laflamme criterion~\cite{KnillLaflamme1997} (equivalently, the recovery argument of Lemma~\ref{lem:coding} with $t=0$).

Declare ideal transmission if Bob receives a strict majority of the $m$ qubits, ideal erasure on a strict minority, and break ties by an independent fair coin; by symmetry, the ideal transmission probability is exactly $1/2$. On ideal transmission apply the exact decoder when~\eqref{eq:clifford-union} avoids bad normalizer elements (and output a fixed state otherwise); on ideal erasure output $\ket{e}\bra{e}$. The central window of width $2m^{1/3} + 2$ has probability $O(m^{-1/6})$. Averaging over Cliffords and patterns and fixing one deterministic code no worse than average yields total bad probability at most $O(m^{-1/6}) + 2^{k_0 - 2m^{1/3}}$, hence diamond-norm error at most twice this bound (since any difference of channels has diamond norm at most $2$). Applying this simulation to $T$ and $U$ in~\eqref{eq:ehalf-ic} yields a second self-contained proof that $\Qss(\mathcal{N}) > 0 \implies Q(\mathcal{N}\otimes\Ehalf) > 0$.

\textit{Step 4: Closing the four-way equivalence.}---Steps 1--2 (or 1 and 3) give $\Qss(\mathcal{N}) > 0 \implies Q(\mathcal{N}\otimes\Ehalf) > 0$, and~\eqref{eq:ehalf-s3-chain} gives $Q(\mathcal{N}\otimes\Ehalf) > 0 \implies Q(\mathcal{N}\otimes S_3) > 0 \implies \Qss(\mathcal{N}) > 0$. Next, decomposing any block input state into pure states turns coherent information into private information (since pure inputs have equal receiver and environment output entropies), so $Q^{(1)} \le P^{(1)}$ on every block and hence $Q(\mathcal{N}\otimes\Ehalf) > 0 \implies P(\mathcal{N}\otimes\Ehalf) > 0$. Conversely, if $P(\mathcal{N}\otimes\Ehalf) > 0$, then by the necessity direction of Proposition~\ref{prop:private-key-witness} (proved independently in Appendix~\ref{app:private-key-witness}), there exist a finite $n \ge 1$ and an ensemble $\{(p_x,\rho_x)\}$ on $(\mathcal{N}\otimes\Ehalf)^{\otimes n}$ with strictly positive private information $I(X;B^n) - I(X;E^n) > 0$. By Proposition~\ref{prop:qss-additivity} and $\Qss(\Ehalf) = 0$,
\begin{align}
  0 < I(X;B^n) - I(X;E^n)
  &= \Delta_{(\mathcal{N}\otimes\Ehalf)^{\otimes n}}(X;\varnothing) \nonumber\\
  &\le 2\Qss\bigl((\mathcal{N}\otimes\Ehalf)^{\otimes n}\bigr) \nonumber\\
  &= 2n\Qss(\mathcal{N}),
\end{align}
so $\Qss(\mathcal{N}) > 0$. (The full quantitative inequality $Q \le P \le \Pss \le 2\Qss$ is established in Appendix~\ref{app:private-laws}.)
\end{proof}

\section{Complete-Order Resolvent Criterion, Explicit PPT Compiler, and Proof of Theorem~\ref{thm:superactivation}}
\label{app:ppt-compiler}

This appendix establishes the complete-order quadratic resolvent criterion, encodes an arbitrary rational two-player game $G$ into an explicit real-rational PPT channel $\PG$ via arbitrary-direction centering and a Sylvester--Hadamard signed-swap shield, establishes finite operational witnesses for private capacity and one-way distillable key, and completes the proof of Theorem~\ref{thm:superactivation} together with the witness-size non-computability bounds, the $S_3$ reuse-versus-capacity gap, and the two-way distillable key separation on $\rho_{\PG}$.

\subsection{Complete information comparison and quadratic resolvent criterion}
\label{app:quadratic-criterion}

For two channels $\mathcal{U}:\mathcal{B}(\mathcal{H}_A)\to\mathcal{B}(\mathcal{H}_B)$ and $\mathcal{V}:\mathcal{B}(\mathcal{H}_A)\to\mathcal{B}(\mathcal{H}_C)$ sharing input $A$, write $\mathcal{U} \preceq \mathcal{V}$ if for every finite-dimensional auxiliary pair $R,F$ and every state $\rho_{RAF}$,
\begin{align}
  D_{\mathcal{U},\mathcal{V}}(R;F)
  &:= I(R;BF) - I(R;CF) \nonumber\\
  &= I(R;B|F) - I(R;C|F) \le 0,
\end{align}
where only $A$ passes through the channel. Note that $D_{\mathcal{N},\mathcal{N}^c}(R;F) = \Delta_{\mathcal{N}}(R;F)$. For either channel $\Phi \in \{\mathcal{U},\mathcal{V}\}$, set $\Phi_F = \Phi\otimes\id_F$ and define
\begin{align}
  f_F(\sigma) &= S_{\mathrm{e}}(\mathcal{U}_F\sigma) - S_{\mathrm{e}}(\mathcal{V}_F\sigma), \nonumber\\
  g_t(H;Y) &= \langle Y, (L_H + t R_H)^{-1} Y\rangle \quad (t > 0), \qquad g = g_1.
\end{align}
We abbreviate $g_\Phi(\sigma;Y) = g(\Phi_F\sigma; \Phi_F Y)$ when $F$ is clear from context. For each channel separately, compress its output space to $\supp\Phi(I_A)$: every Kraus range lies in $\supp\Phi(I_A)$ because $\Phi(I_A) = \sum_j K_j K_j^\dagger$, and for every $\sigma > 0$ we have $\Phi_F\sigma \ge \lambda_{\min}(\sigma)\Phi(I_A)\otimes I_F$, so all resolvent inverses exist on these fixed supports. The same convention applies to positive scalar multiples of channels.

For strictly positive (possibly unnormalized) operators $x > 0$ on $AL$ and $y > 0$ on $AR'$, and an arbitrary rectangular operator $W:AR'\to AL$, define the rectangular resolvent form
\begin{equation}
  \label{eq:rect-resolvent}
  q_\Phi(x,y,W) = \bigl\langle \Phi(W),\, (L_{\Phi(x)} + R_{\Phi(y)})^{-1}\Phi(W)\bigr\rangle,
\end{equation}
where $\Phi$ acts on the $A$-blocks while retaining the two auxiliary indices, and the inverse is taken on the rectangular operator space between $\supp\Phi(I_A)\otimes R'$ and $\supp\Phi(I_A)\otimes L$.

\begin{lemma}[Complete-order quadratic resolvent criterion]
\label{lem:quadratic-criterion}
For any two finite-dimensional channels $\mathcal{U},\mathcal{V}$ with common input $A$, the following four conditions are equivalent:
\begin{enumerate}
  \item $\mathcal{U} \preceq \mathcal{V}$.
  \item For every finite auxiliary system $F$, $f_F$ is convex on states on $AF$.
  \item For every finite $F$, every (possibly unnormalized) $\sigma_{AF} > 0$, and every Hermitian $Y_{AF}$,
  \begin{equation}
    \label{eq:square-resolvent}
    g_{\mathcal{U}}(\sigma;Y) \le g_{\mathcal{V}}(\sigma;Y).
  \end{equation}
  \item For all finite $L,R'$, all $x > 0$ on $AL$, $y > 0$ on $AR'$, and all rectangular $W:AR'\to AL$, one has $q_{\mathcal{U}}(x,y,W) \le q_{\mathcal{V}}(x,y,W)$. Moreover, it suffices to test operators satisfying $\Tr_A W = 0$.
\end{enumerate}
Quantitatively, if $D_{\mathcal{U},\mathcal{V}}(R;F) > 0$ for given finite $R,F$, then (a) there exists a strict rectangular reversal $q_{\mathcal{U}}(x,y,W) > q_{\mathcal{V}}(x,y,W)$ with $\dim L = \dim R' = (\dim R)(\dim F)$, and (b) there exists a strict square Hermitian reversal $g_{\mathcal{U}}(\sigma;Y) > g_{\mathcal{V}}(\sigma;Y)$ on auxiliary dimension at most $2(\dim R)(\dim F)$ (or at most $2\dim F$ when a classical ensemble violates Jensen's inequality for $f_F$ on $F$ alone).
\end{lemma}

\noindent\textit{Proof strategy.}---The equivalence of (1) and (2) follows from classical ensembles and Weyl averaging on $R$, while (3) and (4) are linked by subtracting a channel-independent Sylvester term and passing to an off-diagonal Hermitian block matrix. Expressing the Hessian of $\Tr(H\ln H)$ as the weighted integral $\int_0^\infty g_t(H;Y)\,\dd t/(1+t)$ immediately gives $(4)\Rightarrow(2)$, and the converse $(2)\Rightarrow(3)$ is obtained by perturbing a diagonal auxiliary register to localize the integral around $t=1$ via peaking rational functions. Finally, the relative-entropy integral~\eqref{eq:rel-ent-int} and the block embedding yield the explicit auxiliary-dimension bounds.

\begin{proof}
\textit{Equivalence of (1) and (2).}---Taking $R$ classical to record an ensemble of states on $AF$, we have $(\ln 2)D_{\mathcal{U},\mathcal{V}}(R;F) = f_F(\sum_x p_x\rho_x) - \sum_x p_x f_F(\rho_x)$, so (1) implies (2). Conversely, averaging $R$ over its $d_R^2$ discrete Weyl unitaries and using convexity and local unitary invariance of $f_{RF}$ yields
\begin{equation}
  f_F(\rho_{AF}) = f_{RF}\!\left(\frac{I_R}{\dim R}\otimes\rho_{AF}\right) \le f_{RF}(\rho_{RAF}).
\end{equation}
Because $f_F(\rho_{AF}) - f_{RF}(\rho_{RAF}) = (\ln 2) D_{\mathcal{U},\mathcal{V}}(R;F)$ (the common $S_{\mathrm{e}}(\rho_R)$ cancels), (2) implies (1). Since $S_{\mathrm{e}}(cH) = c S_{\mathrm{e}}(H) - c(\ln c)\Tr H$ for $c > 0$, trace preservation makes $f_F$ positively homogeneous of degree one; normalizing two positive summands by their traces extends convexity to the entire positive cone (and to zero by continuity).

\textit{Equivalence of (3) and (4), and reduction to $\Tr_A W = 0$.}---Given $x > 0$ on $AL$, $y > 0$ on $AR'$, and $W:AR'\to AL$, set $X = \Tr_A x > 0$ and $Z = \Tr_A y > 0$. The Sylvester equation $XK + KZ = \Tr_A W$ has a unique solution $K:R'\to L$ because in eigenbases of $X$ and $Z$ the multipliers are strictly positive sums of eigenvalues. Define
\begin{equation}
  W_0 = W - x(I_A\otimes K) - (I_A\otimes K)y,
\end{equation}
so that $\Tr_A W_0 = 0$. For either channel $\Phi$, the removed output $\Phi(W - W_0)$ equals $(L_{\Phi(x)} + R_{\Phi(y)})(I_{\mathrm{out}}\otimes K)$. Because $\Tr_{\mathrm{out}}\Phi(W_0) = \Tr_A W_0 = 0$, the cross inner product vanishes and expansion gives
\begin{equation}
  q_\Phi(x,y,W) = q_\Phi(x,y,W_0) + \langle \Tr_A W, K\rangle,
\end{equation}
where $\langle\Tr_A W, K\rangle$ is real (indeed $\langle XK+KZ, K\rangle = \Tr(K^\dagger X K + K Z K^\dagger) \ge 0$) and independent of $\Phi$. Thus $\Tr_A W = 0$ suffices in (4). On $F = L \oplus R'$, setting
\begin{equation}
  \sigma = \begin{pmatrix} x & 0 \\ 0 & y \end{pmatrix}, \qquad
  Y = \begin{pmatrix} 0 & W \\ W^\dagger & 0 \end{pmatrix}
\end{equation}
gives orthogonal off-diagonal subspaces whose resolvent forms coincide under adjoint, so $g_\Phi(\sigma;Y) = 2 q_\Phi(x,y,W)$, proving $(3)\Rightarrow(4)$. Conversely, setting $x = y = \sigma$ and $W = Y$ gives $(4)\Rightarrow(3)$.

\textit{Hessian integral and $(4)\Rightarrow(2)$.}---For $H > 0$ and $Y = Y^\dagger$, the second directional derivative (Hessian) of $H \mapsto \Tr(H\ln H)$ in direction $Y$ is
\begin{equation}
  \label{eq:bkm-hessian}
  b(H;Y) = \int_0^\infty g_t(H;Y)\,\frac{\dd t}{1+t}.
\end{equation}
Indeed, $\ln H = \int_0^\infty [(1+s)^{-1}I - (H+sI)^{-1}]\,\dd s$ by spectral calculus. Differentiating $(H+sI)^{-1}$ yields $D\ln H[Y] = \int_0^\infty (H+sI)^{-1} Y (H+sI)^{-1}\,\dd s$, with integrand norm uniformly dominated by $\|Y\|/(\lambda_{\min}(H)/2 + s)^2$ in a small neighborhood of $H$. In an eigenbasis of $H$ with eigenvalues $h_i > 0$, the diagonal derivative of $\ln H$ is $Y_{ii}/h_i$, so the first derivative of $\Tr(H\ln H)$ is $\Tr[Y(I+\ln H)]$ and the second derivative is $\Tr(Y\,D\ln H[Y])$. The coefficient of $|Y_{ij}|^2$ equals
\begin{align}
  \int_0^\infty \frac{\dd s}{(h_i+s)(h_j+s)}
  &= \frac{\ln h_i - \ln h_j}{h_i - h_j} \nonumber\\
  &= \int_0^\infty \frac{\dd t}{(h_i + t h_j)(1+t)}
\end{align}
by partial fractions (evaluating to $1/h_i$ when $h_i = h_j$), establishing~\eqref{eq:bkm-hessian}. Because the second derivative of $f_F$ equals $b_{\mathcal{V}} - b_{\mathcal{U}}$, condition (2) is equivalent to $b_{\mathcal{U}}(\sigma;Y) \le b_{\mathcal{V}}(\sigma;Y)$ for all $\sigma > 0$ and $Y = Y^\dagger$ (a nonnegative second derivative along interior segments gives interior convexity, and mixing endpoints with the maximally mixed state together with~\eqref{eq:afw-continuity} extends convexity to the boundary). Applying (4) to $x = \sigma$, $y = t\sigma$, and $W = Y$ gives $g_t(\mathcal{U}_F\sigma;\mathcal{U}_F Y) \le g_t(\mathcal{V}_F\sigma;\mathcal{V}_F Y)$ for every $t > 0$, and integrating against $\dd t/(1+t)$ proves (2).

\textit{Localization and $(2)\Rightarrow(3)$.}---Fix $\sigma > 0$ and $Y = Y^\dagger$ on $AF$, and write $H = \Phi_F\sigma$, $X = \Phi_F Y$ for either channel $\Phi \in \{\mathcal{U},\mathcal{V}\}$. Adjoin an auxiliary register with basis indices $p,q,1,\dots,m$. Set $D = \operatorname{diag}(1,1,a_1,\dots,a_m)$ with $a_j > 0$, and define real symmetric matrices $J,K$ whose only possibly nonzero entries are $J_{pj} = J_{jp} = c_j$ and $K_{jq} = K_{qj} = 1$ ($1 \le j \le m$). Apply $b_{\mathcal{U}} \le b_{\mathcal{V}}$ to background $D\otimes\sigma + z J\otimes Y$ and direction $K\otimes\sigma$ for sufficiently small real $z$ preserving positive definiteness. For each $t > 0$, put
\begin{align}
  A &= L_{D\otimes H} + t R_{D\otimes H}, &
  B &= L_{J\otimes X} + t R_{J\otimes X}, \nonumber\\
  Z &= A^{-1}(K\otimes H), &
  Z_{ij} &= \frac{K_{ij} I}{D_i + t D_j},
\end{align}
where the block formula for $Z$ is verified immediately by applying $A$. On the fixed output supports, $\|A^{-1}\| \le [(1+t)\lambda_{\min}(D)\lambda_{\min}(H)]^{-1}$ and $\|B\| \le (1+t)\|J\|\,\|X\|$. Choosing $|z|$ small enough that $\|z A^{-1}B\| \le 1/2$ uniformly for both channels and all $t > 0$, the Neumann series
\begin{align}
  (A + zB)^{-1} &= A^{-1} - z A^{-1}B A^{-1} \nonumber\\
  &\quad + z^2 A^{-1}B A^{-1}B A^{-1} + O\!\left(\frac{|z|^3}{1+t}\right)
\end{align}
has a tail uniformly integrable against $\dd t/(1+t)$. The $z^0$ term of the quadratic form equals $\sum_{i,j} |K_{ij}|^2 \Tr(H)/(D_i + t D_j)$, which is identical for both channels by trace preservation. In $BZ$, left multiplication by $J$ connects only $p$ to $q$ via $j$, whereas right multiplication connects only $q$ to $p$, leaving sole nonzero blocks
\begin{align}
  (BZ)_{pq} &= r(t) X, \qquad (BZ)_{qp} = r(1/t) X, \nonumber\\
  r(t) &= \sum_{j=1}^m \frac{c_j}{a_j + t},
\end{align}
since $t/(1 + t a_j) = 1/(a_j + 1/t)$. Because $Z$ vanishes on the $(p,q)$ and $(q,p)$ blocks, the $z^1$ term $-\langle Z, BZ\rangle$ vanishes identically. Using $D_p = D_q = 1$, the $z^2$ coefficient equals
\begin{equation}
  \langle BZ, A^{-1}BZ\rangle = \bigl(r(t)^2 + r(1/t)^2\bigr) g_t(H;X).
\end{equation}
Exchanging spectral indices for Hermitian $X$ gives $g_{1/t}(H;X) = t g_t(H;X)$, so the substitution $t \mapsto 1/t$ makes the integrals of the two squared terms equal. Subtracting $\mathcal{V}$ from $\mathcal{U}$, dividing by $2z^2$, and letting $z \to 0$ yields
\begin{equation}
  \label{eq:localized-int}
  \int_0^\infty r(t)^2\, d(t)\,\frac{\dd t}{1+t} \le 0,
\end{equation}
where $d(t) = g_t(\mathcal{U}_F\sigma;\mathcal{U}_F Y) - g_t(\mathcal{V}_F\sigma;\mathcal{V}_F Y)$. Since $d(t) = O((1+t)^{-1})$, the signed measure $d(t)\,\dd t/(1+t)$ has finite total variation. Set $u = 1/(1+t) \in (0,1]$. The $j$th derivative of $(a+t)^{-1}$ with respect to $a$ at $a=1$ equals $(-1)^j j! u^{j+1}$ and is uniformly approximated on $t \ge 0$ by finite differences because the $(j+1)$th derivative is uniformly bounded for $1/2 \le a \le 3/2$. Thus the uniform closure of admissible functions $r$ contains every polynomial in $u$ with zero constant term, and finiteness of the measure passes~\eqref{eq:localized-int} to this closure. If $d(1) > 0$, choose a closed subinterval of $(0,1)$ centered at $u=1/2$ on which $d$ is bounded below by a positive constant. Outside this interval, $4u(1-u)$ has supremum $\alpha < 1$; on a smaller concentric interval its minimum is $\beta > \alpha$. Setting $r(u) = [4u(1-u)]^n$ yields an inner positive integral at least $c\beta^{2n}$ ($c > 0$) and an outer negative part of magnitude at most $C\alpha^{2n}$, contradicting~\eqref{eq:localized-int} for large $n$. Hence $d(1) \le 0$, proving (3).

\textit{Quantitative witness-dimension bounds.}---Suppose $D_{\mathcal{U},\mathcal{V}}(R;F) > 0$. Mixing a sufficiently small fraction of the maximally mixed state into $\rho_{RAF}$ preserves the strict inequality by continuity while making $u = \rho_{RAF}$ and $v = \rho_R \otimes \rho_{AF}$ strictly positive. By~\eqref{eq:rel-ent-int},
\begin{align}
  (\ln 2)&D_{\mathcal{U},\mathcal{V}}(R;F) \nonumber\\
  &= D_{\mathrm{e}}(\mathcal{U}_{RF}(u)\|\mathcal{U}_{RF}(v))
     - D_{\mathrm{e}}(\mathcal{V}_{RF}(u)\|\mathcal{V}_{RF}(v)) \nonumber\\
  &= \int_0^\infty \bigl[q_{\mathcal{U}}(u,tv,u) - q_{\mathcal{V}}(u,tv,u)\bigr]\frac{\dd t}{t} > 0,
\end{align}
because the $(1+t)^{-1}$ subtraction terms cancel. Hence some $t > 0$ gives a strict rectangular witness $(x,y,W) = (u,tv,u)$ with $\dim L = \dim R' = (\dim R)(\dim F)$, proving (a). For (b), Weyl averaging yields a failure of convexity of $f_{RF}$, forcing an interior negative second derivative $b_{\mathcal{V}} - b_{\mathcal{U}} < 0$ on $RF$ and hence a strict reversal of $g_t$ for some $t > 0$; the block embedding $(\sigma, t\sigma)$ on $(RF)\oplus(RF)$ then produces a strict square Hermitian witness~\eqref{eq:square-resolvent} on auxiliary dimension at most $2(\dim R)(\dim F)$. For a classical ensemble violating Jensen's inequality for $f_F$ directly on $F$, the same argument requires auxiliary dimension at most $2\dim F$.
\end{proof}

We record the variational characterization and monotonicity properties of $g(H;Y)$. For $H > 0$ and a Hermitian direction $Y = Y^\dagger$,
\begin{equation}
  \label{eq:g-var-herm}
  g(H;Y) = \sup_{Z = Z^\dagger} \bigl\{2\Tr(YZ) - 2\Tr(HZ^2)\bigr\},
\end{equation}
while for a general complex direction $Y$, the variational formula is
\begin{equation}
  \label{eq:g-var-complex}
  g(H;Y) = \sup_Z \bigl\{2\operatorname{Re}\Tr(Y^\dagger Z) - \Tr\bigl[H(Z Z^\dagger + Z^\dagger Z)\bigr]\bigr\}.
\end{equation}
Indeed, completing the square shows that the maximizer solves $HZ + ZH = Y$, which is Hermitian whenever $Y = Y^\dagger$. For any CPTP map $\Phi$ with Stinespring isometry $V$, its adjoint satisfies $\Phi^*(Z) = V^\dagger(Z\otimes I)V$; for Hermitian $Z = Z^\dagger$ this gives $\Phi^*(Z)^2 \le \Phi^*(Z^2)$ because $VV^\dagger \le I$ (and for general complex $Z$, applying the unital Schwarz inequality separately yields $\Phi^*(Z)^\dagger\Phi^*(Z) \le \Phi^*(Z^\dagger Z)$ and $\Phi^*(Z)\Phi^*(Z)^\dagger \le \Phi^*(Z Z^\dagger)$). Substituting $\Phi^*(Z)$ into~\eqref{eq:g-var-herm} (or~\eqref{eq:g-var-complex}) proves monotonicity $g(\Phi(H);\Phi(Y)) \le g(H;Y)$ under CPTP maps (and the support convention covers singular outputs). Furthermore, $g$ is additive on direct sums of backgrounds and directions and positively homogeneous: $g(cH; cY) = c\,g(H;Y)$ for $c > 0$. In particular, if both channels $\mathcal{U},\mathcal{V}$ first completely dephase a classical label register, testing~\eqref{eq:square-resolvent} reduces to arbitrary label-diagonal positive definite backgrounds $\rho = \bigoplus_i \rho_i$ and label-diagonal Hermitian directions $Y = \bigoplus_i Y_i$, because off-diagonal label blocks affect neither output.

\subsection{Fixed half-erasure equivalence via telescoping and finite stabilizer codes}
\label{app:stabilizer-equiv}

\begin{lemma}[Fixed half-erasure comparison equivalence]
\label{lem:half-erasure-comparison}
For every finite-dimensional channel $\mathcal{N}$,
\begin{equation}
  \label{eq:half-erasure-comparison}
  Q(\Ehalf\otimes\mathcal{N}) = 0 \;\Longleftrightarrow\; \mathcal{N} \preceq \mathcal{N}^c.
\end{equation}
\end{lemma}

\begin{proof}
This equivalence also follows from Proposition~\ref{prop:qss-additivity} and Theorem~\ref{thm:half-erasure-equiv}; we record here the direct blockwise telescoping proof of the converse together with the binary-ensemble stabilizer code construction used in witness-size transfers.

Suppose $\mathcal{N} \preceq \mathcal{N}^c$. Recall that $\Ehalf$ is self-complementary, so $\Ehalf \preceq (\Ehalf)^c$. For any $n$-use block $(\Ehalf\otimes\mathcal{N})^{\otimes n}$ and a reference $R$ purifying any input of $n$ pairs (so the joint input-reference state is pure), number the $2n$ constituent channels in any fixed order with outputs $B_i,E_i$ and put $F_i = B_{<i} E_{>i}$. By global purity and telescoping one channel at a time,
\begin{align}
  2I_c &= I(R; B_1\cdots B_{2n}) - I(R; E_1\cdots E_{2n}) \nonumber\\
  &= \sum_{i=1}^{2n} \bigl[I(R; B_i | F_i) - I(R; E_i | F_i)\bigr].
  \label{eq:telescoping}
\end{align}
Because $F_i$ can be prepared before the $i$th channel acts, every summand is nonpositive (each erasure term vanishes identically). Lemma~\ref{lem:coding} yields $Q(\Ehalf\otimes\mathcal{N}) = 0$.

Conversely, suppose $\mathcal{N} \not\preceq \mathcal{N}^c$. By Lemma~\ref{lem:quadratic-criterion}, $f_F$ is nonconvex for some finite $F$. Midpoint convexity would imply convexity at all dyadic weights by bisection and at all real weights by continuity, so there exist two states $\rho_{AF}^0, \rho_{AF}^1$ such that the equiprobable ensemble with classical register $X \in \{0,1\}$ satisfies $\Delta = \chi(X;BF) - \chi(X;EF) > 0$. Replace each state by $\frac{1}{2}\sum_{l=0,1} \rho_{AF}^{x\oplus l}\otimes\ket{l}\bra{l}$ and absorb the bit $l$ into $F$: conditioned on $l$, the labels are merely permuted and $l$ is independent of $X$, leaving $\Delta$ unchanged while making the two $A$-marginals coincide. Purify each conditional state and include an orthogonal classical copy of $x$ in the purifying register, calling the combined register $T$. For the equiprobable mixture of these two pure inputs, send $A$ through $\mathcal{N}$ and $F,T$ through independent half-erasure channels of their respective dimensions. Conditioned on $x$, receiver and environment output entropies are equal by purity, so subtracting the two Holevo quantities yields the coherent information. Reindexing complementary erasure subsets gives
\begin{equation}
  I_c = \frac{1}{4}\sum_{Z\in\{\varnothing,F,T,FT\}} \bigl[\chi(X;BZ) - \chi(X;EZ)\bigr] = \frac{\Delta}{4} > 0,
\end{equation}
because terms containing $T$ vanish (both Holevo quantities equal $1$ bit) and the empty term vanishes (the $A$-marginals coincide).

Now simulate the two half-erasure channels on $F$ and $T$ by independent $m$-qubit random Clifford stabilizer codes as in Step 3 of Theorem~\ref{thm:half-erasure-equiv} (embedding each register into $k_0$ qubits and applying~\eqref{eq:clifford-union}). On each pattern, take the smaller side as lost and the larger as retained, breaking ties by an independent fair bit. Outside the central band of probability $O(m^{-1/6})$, the union bound~\eqref{eq:clifford-union} bounds the probability of a nonidentity normalizer Pauli supported on the lost set by $O(2^{k_0 - 2m^{1/3}}) = o(1)$. When no such normalizer element occurs, every nonidentity Pauli on the lost side anticommutes with some stabilizer and compresses to zero, so the lost side sees the constant maximally mixed channel (even with arbitrary references), while the retained side recovers the input exactly (via the recovery proof of Lemma~\ref{lem:coding} with $t=0$ on the maximally entangled input, equating Choi states and hence all matrix units). Averaging over codes and patterns yields a deterministic pair of codes whose joint bad-pattern probability tends to zero. On every good pattern, data processing in both directions identifies the Holevo quantities (retaining all correlated systems) with those of the ideal independent uniform allocations. Since on every pattern the Holevo difference lies in $[-1,1]$, bad patterns alter the average by at most twice their probability. Because the pattern flags have input-independent probabilities and the conditional code inputs are pure, the averaged Holevo difference equals the physical coherent information, which converges to $\Delta/4$. Choosing a finite $m$ for which it is strictly positive, filling the remaining $2m-1$ copies of $\mathcal{N}$ with pure states, and invoking Lemma~\ref{lem:coding} proves $Q(\Ehalf\otimes\mathcal{N}) > 0$.
\end{proof}

\subsection{Game polynomial and uniform operator separation}
\label{app:game-poly}

Let $G = (X,Y,A,B,\pi,V)$ be a rational two-player game, with $u = |X|$, $v = |Y|$, and $w_{xyab} = V_{xyab} \in [0,1]\cap\mathbb{Q}$. Form the disjoint label set
\begin{align}
  \mathcal{I} &= (X \times A) \sqcup (Y \times B) \sqcup \{+,-\}, \nonumber\\
  k &= |\mathcal{I}| = u|A| + v|B| + 2,
\end{align}
denoting game labels by $xa$ and $yb$. Fix the computable rational parameters
\begin{align}
  m &= k + u + v + 2, & C &= 512 m^4, \nonumber\\
  K &= 4 C^2, & r &= \frac{1}{256(1 + K(u+v))}.
  \label{eq:game-params}
\end{align}
For any finite auxiliary space $F$ and strictly positive operators $\{\rho_i\}_{i\in\mathcal{I}}$ on $F$, set $\sigma = \sum_{i\in\mathcal{I}} \rho_i > 0$. Using row-major vectorization $|X\rangle\rangle = \sum_{\alpha,\beta} X_{\alpha\beta}\ket{\alpha}\ket{\bar{\beta}} \in F \otimes \overline{F}$, left and right multiplication correspond to $L_M = M\otimes I$ and $R_M = I\otimes M^{\mathsf{T}}$. On $F \otimes \overline{F}$, define
\begin{align}
  h &= L_\sigma + R_\sigma, &
  P_i &= h^{-1/2} L_{\rho_i} h^{-1/2}, \nonumber\\
  Q_i &= h^{-1/2} R_{\rho_i} h^{-1/2}, &
  S &= \sum_{i\in\mathcal{I}} P_i, \nonumber\\
  T &= \sum_{i\in\mathcal{I}} Q_i = I - S, &
  D &= S - \frac{I}{2}.
  \label{eq:pqstd-defs}
\end{align}
Because $\sum_i (P_i + Q_i) = I$ and every $P_i, Q_i \ge 0$, all $P_i, Q_i, S, T$ are positive contractions, and $D$ is self-adjoint satisfying $-I/2 \le D \le I/2$ and $0 \le D^2 \le I/4$. Note that $D$ may have both positive and negative eigenvalues, and $P_i, Q_j$ need not commute in general. Putting $P_x = \sum_{a\in A} P_{xa}$ and $Q_y = \sum_{b\in B} Q_{yb}$, define the Hermitian game polynomial
\begin{align}
  H_G &= 16uv \sum_{x,y,a,b} \pi_{xy} w_{xyab} \frac{P_{xa} Q_{yb} + Q_{yb} P_{xa}}{2} \nonumber\\
      &\quad - \frac{3}{4} I - K \mathcal{L}_G, \nonumber\\
  \mathcal{L}_G &= D^2 + \sum_{x\in X}\!\left(P_x - \frac{I}{4u}\right)^{\!2}
                 + \sum_{y\in Y}\!\left(Q_y - \frac{I}{4v}\right)^{\!2} \nonumber\\
                &\quad + \sum_{x,a} P_{xa} D^2 P_{xa}
                 + \sum_{y,b} Q_{yb} D^2 Q_{yb},
  \label{eq:HG-def}
\end{align}
where in the final sum we express $D^2 = (T - I/2)^2$ so that every penalty term is purely one-sided.

\begin{lemma}[Uniform operator separation for $H_G$]
\label{lem:game-poly}
Let $G$ be a rational game with $H_G$ defined by~\eqref{eq:game-params}--\eqref{eq:HG-def}.
\begin{enumerate}
  \item \textup{(NO bound)} If $\omega^*(G) \le 1/2$, then $H_G \le -\frac{3}{16} I$ in every finite auxiliary dimension $F$ and for every family $\{\rho_i > 0\}_{i\in\mathcal{I}}$.
  \item \textup{(YES bound)} If $G$ admits a finite-dimensional pure quantum strategy scoring strictly above $63/64$ (in particular in the \textup{YES} case of Proposition~\ref{prop:rationalization}), then there exist a finite auxiliary space $F$, operators $\{\rho_i\}_{i\in\mathcal{I}}$ with $\sigma = I$, $\rho_i \ge (r/k)I$ for all $i$, and $\rho_+ = \rho_- = (r/k)I$, and a Hermitian matrix $X$ on $F$ with $\|X\|_2 = 1$ whose vectorization $\xi = |X\rangle\rangle$ satisfies $\langle\xi, H_G\xi\rangle > 3/16$.
\end{enumerate}
\end{lemma}

\noindent\textit{Proof strategy.}---For the NO bound, noncommuting resolvent weights $P_i = \sqrt{S}A_i\sqrt{S}$ and $Q_i = \sqrt{T}B_i\sqrt{T}$ are decoupled into genuine commuting local POVMs $\widetilde{A}_i,\widetilde{B}_i$ via entrywise Schur multiplication by the $L^2(0,\infty)$ Gram matrix of $u_\lambda(t) = \sqrt{2\lambda}\ee^{-\lambda t}$, with all approximation errors controlled linearly in $d_0 = \langle\xi,\mathcal{L}_G\xi\rangle^{1/2}$ and absorbed by completing the square against $-K d_0^2$. For the YES bound, a strategy $(\psi,M,N)$ scoring $>63/64$ directly defines smoothed weights $\rho_i$ with $\sigma = I$, $D = 0$, and cross-commuting left and right operators $[P_i,Q_j]=0$ (no commutation within either list is required), and vectorizing $X_{(\alpha,\beta),(\gamma,\delta)} = \psi_{\alpha\delta}\overline{\psi_{\gamma\beta}}$ yields $\langle\xi, H_G\xi\rangle > 3/16$.

\begin{proof}
\textit{Proof of the NO bound.}---Fix any unit vector $\xi \in F\otimes\overline{F}$ and set $d_0 = \langle\xi, \mathcal{L}_G \xi\rangle^{1/2} \ge 0$. Because every summand of $\mathcal{L}_G$ has the form $Z^\dagger Z$, each of $\|D\xi\|$, $\|(P_x - I/(4u))\xi\|$, $\|(Q_y - I/(4v))\xi\|$, $\|D P_{xa}\xi\|$, and $\|D Q_{yb}\xi\|$ is at most $d_0$.

Work in an eigenbasis of $\sigma$ with positive eigenvalues $\{\lambda_\alpha\}$, in which $S$ is diagonal with entries $s_{\alpha\beta} = \lambda_\alpha / (\lambda_\alpha + \lambda_\beta)$. Define commuting local POVMs
\begin{equation}
  A_i = (\sigma^{-1/2}\rho_i\sigma^{-1/2}) \otimes I, \qquad
  B_i = I \otimes (\sigma^{-1/2}\rho_i\sigma^{-1/2})^{\mathsf{T}},
\end{equation}
each summing to $I$ over $i\in\mathcal{I}$. Since $\sqrt{S} = h^{-1/2} L_{\sigma^{1/2}}$ and $\sqrt{T} = h^{-1/2} R_{\sigma^{1/2}}$, we have $P_i = \sqrt{S} A_i \sqrt{S}$ and $Q_i = \sqrt{T} B_i \sqrt{T}$.

Apply the local entrywise Schur multiplier
\begin{equation}
  c_{\alpha\alpha'} = \frac{2\sqrt{\lambda_\alpha \lambda_{\alpha'}}}{\lambda_\alpha + \lambda_{\alpha'}}
\end{equation}
to the active tensor factor of each $A_i$ and $B_i$, producing $\widetilde{A}_i$ and $\widetilde{B}_i$. Because
\begin{align}
  \int_0^\infty u_{\lambda_\alpha}(t)\, u_{\lambda_{\alpha'}}(t)\,\dd t &= c_{\alpha\alpha'}, \nonumber\\
  u_\lambda(t) &= \sqrt{2\lambda}\,\ee^{-\lambda t} \in L^2(0,\infty),
\end{align}
the multiplier is the Gram matrix of unit vectors in the finite-dimensional span of $\{u_{\lambda_\alpha}\}$. Define isometries $J_L, J_R$ appending $u_{\lambda_\alpha}$ and $u_{\lambda_\beta}$, respectively, to each basis vector $\ket{\alpha,\bar{\beta}}$. Then $\widetilde{A}_i = J_L^\dagger (A_i\otimes I) J_L$ and $\widetilde{B}_i = J_R^\dagger (B_i\otimes I) J_R$ remain local positive contractions summing to $I$ on their respective tensor factors, and
\begin{equation}
  J_L^\dagger J_R = J_R^\dagger J_L = f(S) := 2\sqrt{ST} = \sqrt{I - 4D^2}.
\end{equation}
By the scalar inequality $1 - \sqrt{1-t} \le t$ for $t \in [0,1]$,
\begin{equation}
  \|(J_L - J_R)\xi\|^2 = 2\langle\xi, (I - f(S))\xi\rangle \le 8\|D\xi\|^2 \le 8 d_0^2.
\end{equation}
Because $(A_i\otimes I)J_R = J_R A_i$, replacing the rightmost $J_L$ in $\widetilde{A}_i\xi$ by $J_R$ incurs norm error at most $\sqrt{8}\,d_0$ and yields $J_L^\dagger J_R A_i\xi = f(S) A_i\xi$. Next, using the identity $f(S) A_i \sqrt{2S} = 2\sqrt{2T} P_i$ and the bound $|\sqrt{2s} - 1| = 2|s - 1/2|/(\sqrt{2s}+1) \le 2|s - 1/2|$, inserting $\sqrt{2S}$ costs at most $2\|D\xi\| \le 2d_0$ (as $f(S)$ and $A_i$ are contractions), and replacing $2\sqrt{2T} P_i\xi$ by $2P_i\xi$ costs at most $4\|D P_i\xi\| \le 4d_0$. Symmetrically, $(B_j\otimes I)J_L = J_L B_j$ and $f(S) B_j \sqrt{2T} = 2\sqrt{2S} Q_j$ give costs $\sqrt{8}\,d_0$, $2\|D\xi\|$, and $4\|D Q_j\xi\|$. Since $\sqrt{8} + 2 + 4 < 9$, every game label satisfies
\begin{equation}
  \label{eq:tilde-AB-approx}
  \|(\widetilde{A}_{xa} - 2P_{xa})\xi\| \le 9 d_0, \qquad
  \|(\widetilde{B}_{yb} - 2Q_{yb})\xi\| \le 9 d_0.
\end{equation}

Set $U_{xa} = 2u \widetilde{A}_{xa}$, $W_{yb} = 2v \widetilde{B}_{yb}$, and let $U_x = \sum_a U_{xa}$, $W_y = \sum_b W_{yb}$. In~\eqref{eq:HG-def}, the mixed score involves $\operatorname{Re}\langle P_{xa}\xi, Q_{yb}\xi\rangle$. Adding and subtracting $\langle 2P_{xa}\xi, \widetilde{B}_{yb}\xi\rangle$ and using~\eqref{eq:tilde-AB-approx} with $\|\widetilde{B}_{yb}\|\le 1$ and $\|2P_{xa}\|\le 2$ bounds $|\langle\widetilde{A}_{xa}\xi, \widetilde{B}_{yb}\xi\rangle - \langle 2P_{xa}\xi, 2Q_{yb}\xi\rangle|$ by $(9 + 18)d_0 = 27 d_0$. Taking real parts, multiplying by $4uv$, summing over at most $m^2$ answer pairs, and averaging over $\pi_{xy}$ replaces the mixed score by $\sum_{x,y,a,b} \pi_{xy} w_{xyab}\langle\xi, U_{xa}W_{yb}\xi\rangle$ at cost at most $4uv \cdot m^2 \cdot 27 d_0 \le 108 m^4 d_0$.

Because $\sum_i \widetilde{A}_i = \sum_i \widetilde{B}_i = I$, we have $\|U_x\| \le 2u \le 2m$ and $\|W_y\| \le 2v \le 2m$. Moreover,~\eqref{eq:tilde-AB-approx} and the question-sum penalties yield
\begin{align}
  \|(U_x - I)\xi\| &\le 2u|A|\cdot 9 d_0 + 4u d_0 \le 22 m^2 d_0, \nonumber\\
  \|(W_y - I)\xi\| &\le 2v|B|\cdot 9 d_0 + 4v d_0 \le 22 m^2 d_0.
\end{align}
On $\supp U_x$, define normalized effects $U_x^{-1/2} U_{xa} U_x^{-1/2}$, completing with an arbitrary POVM on $\ker U_x$; since $0 \le U_{xa} \le U_x$, each $U_{xa}$ vanishes on $\ker U_x$ and is recovered by conjugating with $\sqrt{U_x}$. Normalize $W_{yb}$ by $W_y$ identically. This yields genuine finite-dimensional local POVMs whose weighted score operator $D_{xy}$ for pair $(x,y)$ satisfies $0 \le D_{xy} \le I$. The replacement score on $(x,y)$ equals $\langle\xi_{xy}, D_{xy}\xi_{xy}\rangle$ with $\xi_{xy} = \sqrt{U_x}\sqrt{W_y}\xi$. Using $|\sqrt{t} - 1| \le |t - 1|$ for $t \ge 0$,
\begin{align}
  \|\xi_{xy} - \xi\| &\le \|\sqrt{U_x}\|\,\|(\sqrt{W_y} - I)\xi\| + \|(\sqrt{U_x} - I)\xi\| \nonumber\\
                     &\le (\sqrt{2m} + 1)\cdot 22 m^2 d_0 \le 66 m^3 d_0, \\
  \|\xi_{xy}\| + 1 &\le 2m + 1 \le 3m. \nonumber
\end{align}
Expanding $\langle\xi_{xy}, D_{xy}\xi_{xy}\rangle - \langle\xi, D_{xy}\xi\rangle$ bounds its magnitude by $\|\xi_{xy} - \xi\|(\|\xi_{xy}\| + 1) \le 198 m^4 d_0$. Averaging $\langle\xi, D_{xy}\xi\rangle$ over $\pi_{xy}$ yields at most $\omega^*(G) \le 1/2$. Because $108 + 198 < 512$, $C = 512 m^4$, and $K = 4C^2$, completing the square gives
\begin{align}
  \langle\xi, H_G\xi\rangle
  &\le \omega^*(G) - \frac{3}{4} + C d_0 - K d_0^2 \nonumber\\
  &\le \frac{1}{2} - \frac{3}{4} + \frac{C^2}{4K}
  = -\frac{1}{4} + \frac{1}{16} = -\frac{3}{16}.
\end{align}
Since $\xi$ was arbitrary, $H_G \le -\frac{3}{16} I$.

\textit{Proof of the YES bound.}---Let $(\psi, \{M_{xa}\}, \{N_{yb}\})$ be a finite-dimensional pure strategy on $A_0 \otimes B_0$ achieving score $p > 63/64$. On $F = A_0 \otimes B_0$, set
\begin{equation}
  \rho_{xa}^0 = \frac{M_{xa}\otimes I}{2u}, \qquad
  \rho_{yb}^0 = \frac{I\otimes N_{yb}^{\mathsf{T}}}{2v}, \qquad
  \rho_\pm^0 = 0,
\end{equation}
and define $\rho_i = (1-r)\rho_i^0 + (r/k)I$ for all $i\in\mathcal{I}$. Then $\sum_{xa} \rho_{xa}^0 = \sum_{yb} \rho_{yb}^0 = I/2$, so $\sigma = I$, $\rho_i \ge (r/k)I$, $\rho_\pm = (r/k)I$, $h = 2I$, $S = T = I/2$, $D = 0$, and every $P_i = \rho_i/2 \otimes I$ commutes with every $Q_j = I \otimes \rho_j^{\mathsf{T}}/2$. In product bases define the matrix $X$ on $F$ by
\begin{equation}
  X_{(\alpha,\beta),(\gamma,\delta)} = \psi_{\alpha\delta}\overline{\psi_{\gamma\beta}},
  \qquad \xi = |X\rangle\rangle.
\end{equation}
Swapping $(\alpha,\beta)$ with $(\gamma,\delta)$ conjugates the entry, so $X = X^\dagger$, and $\|X\|_2^2 = \sum |\psi_{\alpha\delta}|^2 |\psi_{\gamma\beta}|^2 = \|\psi\|^4 = 1$. Reordering the four tensor factors identifies $\xi$ with $\psi$ on the left $A_0$ and right $\overline{B_0}$ factors tensored with $\bar{\psi}$ on the remaining two factors; because $Q_{yb}^0 = R_{\rho_{yb}^0}/2 = \frac{1}{2} I_F \otimes (\rho_{yb}^0)^{\mathsf{T}} = I_F \otimes (I_{A_0}\otimes N_{yb})/(4v)$ by~\eqref{eq:pqstd-defs}, the transpose from right multiplication undoes the transpose on $N_{yb}$. Hence before smoothing, the active operators are $M_{xa}/(4u)$ and $N_{yb}/(4v)$ and the score equals $p$. Because all extra smoothing terms are positive semidefinite and commuting, the smoothed score is at least $(1-r)^2 p$. Moreover $D = 0$, while the question-sum deviations are scalar:
\begin{equation}
  P_x - \frac{I}{4u} = r\!\left(\frac{|A|}{2k} - \frac{1}{4u}\right)\! I, \qquad
  Q_y - \frac{I}{4v} = r\!\left(\frac{|B|}{2k} - \frac{1}{4v}\right)\! I,
\end{equation}
each of operator norm at most $r$. Setting $A_* = K(u+v)$, definition~\eqref{eq:game-params} gives $r \le 1/256$ and $A_* r \le 1/256$, whence
\begin{equation}
  \langle\xi, H_G\xi\rangle
  \ge (1-r)^2 p - \frac{3}{4} - A_* r^2
  > \frac{63}{64} - \frac{3}{4} - \frac{2}{256} - \frac{1}{256^2}
  > \frac{3}{16}.
\end{equation}
\end{proof}

\subsection{Arbitrary-direction centering, compressed inverses, and real-rational preparation channels}
\label{app:centering-prep}

We next compile the polynomial $H_G$ into two explicit measure-and-prepare channels $\mathcal{W},\mathcal{V}$ that measure the input label $i\in\mathcal{I}$ and prepare real-rational density matrices $\omega_i,\nu_i$ (whose local probe blocks $\tau_{\ell i}$ are strictly positive definite).

\begin{proposition}[Real-rational preparation channels with arbitrary-direction centering]
\label{prop:centering-prep}
From any rational game $G$, one can effectively compute two real-rational measure-and-prepare channels $\mathcal{W},\mathcal{V}$ with input label set $\mathcal{I}$ (preparing real-rational density matrices $\omega_i, \nu_i$ built from positive definite local probe blocks $\tau_{\ell i}$ together with a classical merged-label branch) and a positive rational constant $\kappa > 0$, depending only on $G$, with the following properties:
\begin{enumerate}
  \item \textup{(NO comparison)} If $\omega^*(G) \le 1/2$, then for every finite auxiliary space $F$, every label-diagonal $\rho = \bigoplus_i \rho_i > 0$, and every label-diagonal Hermitian $Y = \bigoplus_i Y_i$,
  \begin{equation}
    g_{\mathcal{W}}(\rho;Y) - g_{\mathcal{V}}(\rho;Y) \le -\frac{\kappa}{8}\|\eta\|^2 \le 0,
  \end{equation}
  where $Z = h^{-1}\sum_i Y_i$, $Y_i' = Y_i - \rho_i Z - Z\rho_i$, and $\eta = h^{-1/2}(Y_+' - Y_-')$. Consequently $\mathcal{W} \preceq \mathcal{V}$.
  \item \textup{(YES witness)} On the background $\rho = \bigoplus_i \rho_i$ of Lemma~\ref{lem:game-poly}(2) and diagonal Hermitian direction
  \begin{equation}
    \label{eq:yes-direction}
    Y_+ = \frac{X}{2}, \qquad Y_- = -\frac{X}{2}, \qquad Y_i = 0 \quad (i \ne +,-),
  \end{equation}
  one has $Z = 0$, $\eta = h^{-1/2}X = X/\sqrt{2}$ ($\|\eta\|^2 = 1/2$), and
  \begin{equation}
    g_{\mathcal{W}}(\rho;Y) - g_{\mathcal{V}}(\rho;Y)
    = \frac{\kappa}{2}\sum_\ell \alpha_\ell\langle\xi, R_\ell\xi\rangle
    \ge \frac{\kappa}{8}\|\eta\|^2.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
The construction proceeds in three stages: compressed resolvent approximation of $H_G$, preparation channel assembly, and arbitrary-direction centering.

\textit{Stage 1: Finite list of compressed inverses.}---We construct a finite list of rational tuples $(\alpha_\ell, A_{\ell i}, B_{\ell i}, C_\ell)$ ($i\in\mathcal{I}$) such that, suppressing $\ell$, $A_i$ and $B_i$ are real symmetric matrices with spectra in $[1/2, 3/2]$ whose sizes sum to at most $6$, $C$ is a real rectangular matrix of those row and column dimensions whose row-major vectorization $c$ satisfies $\|c\|^2 \le 2$, and
\begin{align}
  J &= \sum_{i\in\mathcal{I}} \bigl(A_i\otimes I\otimes P_i + I\otimes B_i^{\mathsf{T}}\otimes Q_i\bigr), \nonumber\\
  R_\ell &= (c^\dagger\otimes I) J^{-1} (c\otimes I)
\end{align}
satisfy uniformly across all auxiliary dimensions $F$ and all $\{\rho_i > 0\}$,
\begin{equation}
  \label{eq:compressed-approx}
  0 \le R_\ell \le 4I, \qquad \left\|\sum_\ell \alpha_\ell R_\ell - H_G\right\| \le \frac{1}{32}.
\end{equation}
Indeed, the spectral bounds on $A_i, B_i$ imply $I/2 \le J \le 3I/2$ by summing against positive $P_i,Q_i$ summing to $I$, giving $0 \le R_\ell \le 2\|c\|^2 I \le 4I$.

Expand $H_G$ in~\eqref{eq:HG-def} as a rational linear combination of the constant $I$, Hermitian parts $(w + w^\dagger)/2$ of purely one-sided words $w$ of length $j \le 4$, and Hermitian parts of mixed quadratic words $P_{xa} Q_{yb}$, using $D^2 = (T - I/2)^2$ in the right-side penalties and averaging with the adjoint. Retain $S, T, P_x, Q_y$ as single letters denoting sums over their respective label subsets; in particular, the two signal labels $+,-$ occur together or are both absent in every letter. Let $L$ be the sum of absolute values of the resulting rational coefficients and put
\begin{equation}
  e = \frac{1}{65536(1 + L)}.
\end{equation}
Represent the constant $I$ by $1\times 1$ blocks $A_i = B_i = [1]$ and $c = 1$. For a left one-sided word of length $j \in \{1,2,3,4\}$, form a path graph on vertices $0,\dots,j$ whose edges are labeled by the successive letter subsets in word order; let $\mathrm{Adj}_i$ be the symmetric adjacency matrix retaining each edge whose subset contains $i$, and put $A_i = I + e\,\mathrm{Adj}_i$, $B_i = [1]$ (size sum $j+2 \le 6$). For a right word set $A_i = [1]$, $B_i = I + e\,\mathrm{Adj}_i$. For a mixed quadratic term $P_i Q_{j'}$, use a single edge on each side labeled by $i$ and $j'$, respectively, with endpoints $s = (0,0)$ and $t = (1,1)$ in the product square (size sum $2+2 = 4$). Every adjacency matrix is real symmetric with maximum absolute row sum at most $2$, hence operator norm at most $2$; therefore $J = I + eZ$ with $-2I \le Z \le 2I$, which also guarantees all spectra lie in $[1-2e, 1+2e] \subset [1/2, 3/2]$.

Take endpoints $s=0, t=j$ on a path (suppressing the singleton factor) and $s=(0,0), t=(1,1)$ on a square (with $j=2$). In $(J^{-1})_{st} = \sum_{n\ge 0} (-e)^n (Z^n)_{st}$, all terms $n < j$ vanish by graph distance. At $n = j$, the unique shortest path yields the ordered one-sided word, while the two shortest paths on the square yield $P_i Q_{j'} + Q_{j'} P_i$. Taking $c_\pm = e_s \pm e_t$ (so $\|c_\pm\|^2 = 2$), subtracting the two compressions and dividing by $4$ gives $((J^{-1})_{st} + (J^{-1})_{ts})/2$. Thus, for a Hermitian word with coefficient $\lambda$, the two list weights are
\begin{equation}
  \alpha_\pm = \frac{\pm\lambda}{4(-e)^j} \quad \text{(path)}, \qquad
  \alpha_\pm = \frac{\pm\lambda}{8(-e)^2} \quad \text{(square)},
\end{equation}
reshaping $c_\pm$ into the corresponding rectangular matrix $C$, keeping the constant coefficient unchanged, and omitting zero weights. After dividing by $e^j$, the tail norm is bounded by
\begin{equation}
  e^{-j}\sum_{n=j+1}^\infty (2e)^n = \frac{2^{j+1} e}{1 - 2e} \le \frac{32 e}{1 - 2e}.
\end{equation}
Taking Hermitian parts (and the extra factor $1/2$ for mixed words) cannot increase this bound. Summing over all terms yields error at most $32Le/(1-2e) \le 32/(65536 - 2) < 1/32$, proving~\eqref{eq:compressed-approx} without any commutation assumption on $P_i, Q_j$.

\textit{Stage 2: Preparation channels.}---Set
\begin{align}
  T_0 &= 2\Bigl(1 + \sum_\ell |\alpha_\ell|\Bigr), &
  p_\ell &= \frac{|\alpha_\ell|}{T_0}, &
  a &= \frac{1}{64}, \nonumber\\
  b &= \frac{1}{65536 T_0}, &
  \gamma &= 4b, &
  \kappa &= \frac{2 a b^2}{T_0}.
  \label{eq:prep-params}
\end{align}
For each list entry $\ell$, define the measure-and-prepare channel $\mathcal{D}_\ell$ preparing on label $i$ the real-rational matrix
\begin{equation}
  \label{eq:tau-prep}
  \tau_{\ell i} = a\begin{pmatrix} A_{\ell i} & b s_i C_\ell \\ b s_i C_\ell^{\mathsf{T}} & B_{\ell i} \end{pmatrix}
  \oplus \bigl[1 - a\Tr(A_{\ell i} \oplus B_{\ell i})\bigr],
\end{equation}
where $s_+ = 1$, $s_- = -1$, and $s_i = 0$ for $i \ne +,-$. Let $\tau_{\ell i}^0$ be the block-diagonal part obtained by zeroing the off-diagonal blocks. Since the diagonal block sizes sum to at most $6$ and their eigenvalues lie in $[1/2, 3/2]$, $\tau_{\ell i}^0$ has trace $1$, scalar remainder at least $1 - 9a = 55/64 > 0$, and matrix-block eigenvalues at least $a/2$. The off-diagonal perturbation has norm at most $ab\|C_\ell\| \le ab\sqrt{2}$, so relative to $\tau_{\ell i}^0$ its quadratic form lies within $\pm 2\sqrt{2}\,b\,\tau_{\ell i}^0$. Since $\gamma = 4b < 1$,
\begin{equation}
  \label{eq:tau-sandwich}
  (1 - \gamma)\tau_{\ell i}^0 \le \tau_{\ell i} \le (1 + \gamma)\tau_{\ell i}^0,
\end{equation}
so every $\tau_{\ell i}$ is positive definite, trace one, and real-rational. Furthermore, because $+,-$ always co-occur in every letter, $A_{\ell +} = A_{\ell -}$ and $B_{\ell +} = B_{\ell -}$, whence $\tau_{\ell +}^0 = \tau_{\ell -}^0$.

Assemble $\mathcal{W}$ and $\mathcal{V}$ using common input-independent orthogonal flags:
\begin{itemize}
  \item At flag $\ell$ of weight $p_\ell$, place $\mathcal{D}_\ell$ in $\mathcal{W}$ and a constant scalar state $[1]$ in $\mathcal{V}$ if $\alpha_\ell > 0$, reversing the roles if $\alpha_\ell < 0$.
  \item At a dedicated flag of weight $1/2$, place in $\mathcal{V}$ the classical channel $\mathcal{D}_0$ outputting the label $i$ with $+,-$ merged into a single symbol, and place the constant state $[1]$ in $\mathcal{W}$.
  \item At a final flag of remaining weight $1 - 1/2 - \sum_\ell p_\ell = 1/T_0$, place the constant state $[1]$ in both $\mathcal{W}$ and $\mathcal{V}$.
\end{itemize}
Each channel measures the computational basis label and prepares a real-rational density matrix ($\omega_i$ for $\mathcal{W}$, $\nu_i$ for $\mathcal{V}$), so both are CPTP (factoring each density matrix as $\sum_\mu \ket{v_{i\mu}}\bra{v_{i\mu}}$ gives Kraus operators $\ket{v_{i\mu}}\bra{i}$ with adjoint products summing to $I$).

\textit{Stage 3: Arbitrary-direction centering and bounds.}---Because both channels first dephase the input label, it suffices to test arbitrary label-diagonal $\rho = \bigoplus_i \rho_i > 0$ and $Y = \bigoplus_i Y_i$ ($Y_i = Y_i^\dagger$) on $F$. Using $\sigma = \sum_i \rho_i$ and $h = L_\sigma + R_\sigma$, define
\begin{align}
  Z &= h^{-1}\sum_i Y_i, & Y_i' &= Y_i - \rho_i Z - Z\rho_i, \nonumber\\
  \eta &= h^{-1/2}(Y_+' - Y_-'), & q &= g_{\mathcal{D}_0}(\rho; Y').
\end{align}
Uniqueness of the solution of $\sigma Z + Z\sigma = \sum_i Y_i$ ensures $Z = Z^\dagger$, and summing gives $\sum_i Y_i' = 0$. For any label-preparation channel $\mathcal{D}$ preparing $\{\theta_i\}$, put $H = \sum_i \theta_i \otimes \rho_i$ and $Y_{\mathrm{out}}' = \sum_i \theta_i \otimes Y_i'$. The removed output direction equals $(L_H + R_H)(I\otimes Z)$, whose inner product against $Y_{\mathrm{out}}'$ in the resolvent form is $\Tr[(\sum_i Y_i') Z] = 0$, and whose own value is $\Tr[(\sum_i Y_i) Z] = g(\sigma; \sum_i Y_i)$. Therefore
\begin{equation}
  g_{\mathcal{D}}(\rho; Y) = g\!\left(\sigma; \sum_i Y_i\right) + g_{\mathcal{D}}(\rho; Y'),
\end{equation}
so the first term cancels identically between $\mathcal{W}$ and $\mathcal{V}$, and every constant branch contributes zero on $Y'$.

Fix $\ell$, and first replace only the background by $H^0 = \sum_i \tau_{\ell i}^0 \otimes \rho_i$ while keeping the true centered direction $\sum_i \tau_{\ell i}\otimes Y_i'$. The upper off-diagonal rectangular block of the direction is $ab C_\ell \otimes (Y_+' - Y_-')$. After permuting the auxiliary indices behind the rectangular indices, the operator $L_{H^0} + R_{H^0}$ acts on this block as
\begin{equation}
  a\sum_i \bigl(A_{\ell i}\otimes I\otimes L_{\rho_i} + I\otimes B_{\ell i}^{\mathsf{T}}\otimes R_{\rho_i}\bigr)
  = a(I\otimes h^{1/2}) J (I\otimes h^{1/2}).
\end{equation}
Inverting this congruence yields a factor $1/a$ and two factors $h^{-1/2}$, so the upper rectangle contributes $a b^2 \langle\eta, R_\ell\eta\rangle$, and its adjoint lower rectangle contributes identically. All remaining blocks of the direction are block diagonal, orthogonal to the rectangles, and invariant under $(L_{H^0}+R_{H^0})^{-1}$; because $\tau_{\ell +}^0 = \tau_{\ell -}^0$, the diagonal preparation factors through $\mathcal{D}_0$, so monotonicity of $g$ bounds their nonnegative contribution $d_\ell$ by $0 \le d_\ell \le q$. Thus the changed-background form equals $t_\ell + d_\ell$, where $t_\ell = 2 a b^2 \langle\eta, R_\ell\eta\rangle \in [0, 8 a b^2 \|\eta\|^2]$.

Restoring the actual background $H = \sum_i \tau_{\ell i}\otimes\rho_i$, inequality~\eqref{eq:tau-sandwich} gives $(1-\gamma)H^0 \le H \le (1+\gamma)H^0$, and hence the same order bounds for $L_H + R_H$. Because inversion reverses positive operator order,
\begin{equation}
  \frac{t_\ell + d_\ell}{1 + \gamma} \le g_{\mathcal{D}_\ell}(\rho; Y') \le \frac{t_\ell + d_\ell}{1 - \gamma}.
\end{equation}
Evaluating $g_{\mathcal{W}}(\rho;Y) - g_{\mathcal{V}}(\rho;Y) = \sum_\ell \operatorname{sign}(\alpha_\ell) p_\ell g_{\mathcal{D}_\ell}(\rho;Y') - q/2$ by applying the upper bound when $\alpha_\ell > 0$ and the lower bound (dropping nonpositive $-d_\ell$) when $\alpha_\ell < 0$, and noting that $|(1\pm\gamma)^{-1} - 1| \le \gamma/(1-\gamma)$ and $t_\ell \le 8ab^2\|\eta\|^2$, yields
\begin{align}
  g_{\mathcal{W}}(\rho;Y) - g_{\mathcal{V}}(\rho;Y)
  &\le \kappa\!\left(\left\langle\eta, \sum_\ell \alpha_\ell R_\ell \eta\right\rangle + \epsilon_0\|\eta\|^2\right) \nonumber\\
  &\quad + \left(\frac{\sum_{\alpha_\ell > 0} p_\ell}{1 - \gamma} - \frac{1}{2}\right) q,
  \label{eq:wv-upper}
\end{align}
where
\begin{equation}
  \epsilon_0 = \frac{4\gamma\sum_\ell|\alpha_\ell|}{1 - \gamma} < \frac{1}{32}.
\end{equation}
Indeed, $\gamma = 1/(16384 T_0)$, $\sum_\ell |\alpha_\ell| = T_0/2 - 1$, and $T_0 \ge 2$ give $\epsilon_0 \le 2/(16384(1 - 1/32768)) < 1/32$, while the coefficient of $q$ is at most $((1/2 - 1/T_0) - (1-\gamma)/2)/(1-\gamma) = (\gamma/2 - 1/T_0)/(1-\gamma) \le 0$. Whenever $q = 0$, every $d_\ell = 0$ and reversing the upper/lower choices gives the lower bound
\begin{equation}
  g_{\mathcal{W}}(\rho;Y) - g_{\mathcal{V}}(\rho;Y)
  \ge \kappa\!\left(\left\langle\eta, \sum_\ell \alpha_\ell R_\ell \eta\right\rangle - \epsilon_0\|\eta\|^2\right).
\end{equation}

In the NO case, combining~\eqref{eq:compressed-approx}, \eqref{eq:wv-upper}, and Lemma~\ref{lem:game-poly}(1) yields
\begin{align}
  g_{\mathcal{W}}(\rho;Y) - g_{\mathcal{V}}(\rho;Y)
  &\le \kappa\!\left(-\frac{3}{16} + \frac{1}{32} + \frac{1}{32}\right)\!\|\eta\|^2 \nonumber\\
  &= -\frac{\kappa}{8}\|\eta\|^2 \le 0
\end{align}
(including $\eta = 0$), so Lemma~\ref{lem:quadratic-criterion} gives $\mathcal{W}\preceq\mathcal{V}$. In the YES case, direction~\eqref{eq:yes-direction} satisfies $Z = 0$, $q = 0$, and $\eta = X/\sqrt{2}$ ($\|\eta\|^2 = 1/2$); moreover, $\rho_+ = \rho_-$ cancels the off-diagonal blocks of $H$ exactly so $H = H^0$ and $g_{\mathcal{W}} - g_{\mathcal{V}} = (\kappa/2)\sum_\ell \alpha_\ell\langle\xi, R_\ell\xi\rangle$. By~\eqref{eq:compressed-approx} and Lemma~\ref{lem:game-poly}(2), this is at least $\kappa(3/16 - 1/32 - 1/32)\|\eta\|^2 = (\kappa/8)\|\eta\|^2$.
\end{proof}

\subsection{Rational factorization, Sylvester--Hadamard PPT shield, and explicit channel \texorpdfstring{$\PG$}{P\_G}}
\label{app:ppt-channel}

We first record an elementary terminating algorithm for exact rational Gram factorization $M = T T^{\mathsf{T}}$ of any positive semidefinite real-rational matrix $M \ge 0$, together with a self-contained four-square bound on the column count.

\textit{Rational $LDL^{\mathsf{T}}$ and Lagrange four-square factorization.}---If $M \ne 0$, it has a strictly positive diagonal entry $p > 0$ (otherwise every entry vanishes by $2\times 2$ principal minors). Permuting that coordinate first and writing the first column as $v = \binom{p}{x}$, subtract $v v^{\mathsf{T}}/p$. The remaining Schur complement is positive semidefinite because evaluating the original quadratic form at $\binom{-x^{\mathsf{T}}y/p}{y}$ gives $y^{\mathsf{T}}(M_{22} - xx^{\mathsf{T}}/p)y \ge 0$. Iterating and undoing permutations produces $M = \sum_j d_j l_j l_j^{\mathsf{T}}$ with rational vectors $l_j$ and positive rational pivots $d_j = p_j/q_j$ ($p_j, q_j \in \mathbb{Z}_{>0}$). Expanding $p_j q_j = \sum_t a_t 4^t$ ($a_t \in \{0,1,2,3\}$) gives $d_j = \sum_t \sum_{h=1}^{a_t} (2^t/q_j)^2$, immediately yielding $M = T T^{\mathsf{T}}$ over $\mathbb{Q}$.

To guarantee at most four columns per pivot (and hence at most $4\dim C$ columns for a state on $C$), we include the self-contained arithmetic proof of Lagrange's four-square theorem~\cite{HardyWright2008}. For $a = (a_0,\mathbf{a})$ and $b = (b_0,\mathbf{b})$ in $\mathbb{R}\times\mathbb{R}^3$, define
\begin{equation}
  a\bar{b} = \bigl(a_0 b_0 + \mathbf{a}\cdot\mathbf{b},\; b_0\mathbf{a} - a_0\mathbf{b} - \mathbf{a}\times\mathbf{b}\bigr).
\end{equation}
Since $\mathbf{a}\times\mathbf{b}$ is orthogonal to $\mathbf{a},\mathbf{b}$ and $\|\mathbf{a}\times\mathbf{b}\|^2 = \|\mathbf{a}\|^2\|\mathbf{b}\|^2 - (\mathbf{a}\cdot\mathbf{b})^2$, direct expansion gives $\|a\bar{b}\|^2 = \|a\|^2\|b\|^2$, so sums of four integer squares are closed under multiplication. For any odd prime $p$, the sets $\{x^2 \bmod p\}$ and $\{-1 - y^2 \bmod p\}$ ($0 \le x,y \le (p-1)/2$) each have $(p+1)/2$ distinct residues and therefore intersect; hence $1 + x^2 + y^2 = m_0 p$ for some integer $1 \le m_0 < p$. Choose the minimal integer $m \ge 1$ such that $mp = \|a\|^2$ for some $a \in \mathbb{Z}^4$ (so $m < p$). If $m$ is even, pair coordinates of matching parity and replace each pair $(x,y)$ by $((x+y)/2, (x-y)/2)$, halving $\|a\|^2$ and contradicting minimality. If $m > 1$ is odd, choose $b \in \mathbb{Z}^4$ with $b \equiv a \pmod{m}$ and $|b_\nu| \le (m-1)/2$. Then $\|b\|^2 = mn < m^2$, with $n > 0$ (as $b=0$ would force $m^2 \mid mp$ and hence $m\mid p$). Since $a\bar{b} \equiv b\bar{b} = (\|b\|^2, \mathbf{0}) \pmod{m}$, the integer vector $a\bar{b}/m \in \mathbb{Z}^4$ has squared norm $pn$, contradicting minimality of $m$. Thus $m = 1$. Together with $2 = 1^2 + 1^2$, every positive integer $p_j q_j$ is a sum of four integer squares found by finite search, and dividing the four roots by $q_j$ realizes $p_j/q_j$ with four rational squares. Reshaping columns of $T$ for a Choi matrix yields exact real-rational Kraus operators; vectorizing $T$ for a state yields a real-rational purification.

\textit{Shield construction and channel definition.}---Apply the four-square factorization to each output state $\nu_i$ of $\mathcal{V}$ on $C$, padding with zero columns to a common positive dimension $l = \dim K_0$ (e.g., $l = 4\dim C$), to obtain real-rational unit vectors $\ket{v_i}_{CK_0}$ purifying $\nu_i = \Tr_{K_0}\ket{v_i}\bra{v_i}$. After fixing $l$, increase the integer $n \ge 1$ for $d = 4^n$ until the rational inequalities
\begin{equation}
  \label{eq:shield-choice}
  s = \frac{(k-1)l}{d}, \qquad 0 < s < \frac{1}{64}, \qquad
  s\!\left(3 + \frac{k}{r}\right)\!\frac{k}{2r} < \frac{\kappa}{16}
\end{equation}
both hold. (Because $\kappa = 2ab^2/T_0 \ll 1$, $r \le 1/256$, and $k \ge 4$, the second inequality automatically implies $s < 1/64 < 1$; stating $s < 1/64$ explicitly is convenient for Proposition~\ref{prop:kd-positive} below.) Since $s \to 0$ as $n\to\infty$, this search terminates independently of any game strategy.

Let the shield input be $U = (\mathbb{C}^d)^{\otimes k}$ of dimension $D_* = d^k$ (note $\sqrt{D_*} = 2^{nk}$ is rational), with isomorphic copies $U', Z', Z$. Let $H_d = \begin{pmatrix}1 & 1 \\ 1 & -1\end{pmatrix}^{\otimes 2n}$ be the $d\times d$ Sylvester--Hadamard matrix, satisfying $H_d = H_d^{\mathsf{T}}$ and $H_d^2 = dI$. Define the real symmetric signed swap $A$ on $\mathbb{C}^d \otimes \mathbb{C}^d$ and the diagonal projector $\Pi$:
\begin{align}
  A &= \sum_{a,b=1}^d (H_d)_{ab} \ket{ab}\bra{ba}, &
  A^{\Gamma_2} &= \sum_{a,b=1}^d (H_d)_{ab} \ket{aa}\bra{bb}, \nonumber\\
  \Pi &= \sum_{a=1}^d \ket{aa}\bra{aa}, &
  |A^{\Gamma_2}| &= \sqrt{d}\,\Pi.
  \label{eq:hadamard-swap}
\end{align}
Because $(H_d)_{ab}(H_d)_{ba} = 1$, $A^2 = I$; transposing the second tensor factor yields $A^{\Gamma_2}$ supported on $\ran\Pi$ with $(A^{\Gamma_2})^\dagger A^{\Gamma_2} = A^{\Gamma_2}(A^{\Gamma_2})^\dagger = d\Pi$, proving $|A^{\Gamma_2}| = \sqrt{d}\,\Pi$. Let $O_i$ act by $A$ on the $i$th shield pair $U'_i Z'_i$ and by the identity on all other $k-1$ pairs.

The channel input is $IU$, where $I$ is the $k$-dimensional label register. Set $\mathcal{W}' = \mathcal{W}\circ\Tr_U$, and define the real-rational isometry
\begin{multline}
  \label{eq:shield-isom}
  \ket{i}_I\ket{u}_U \longmapsto
  \ket{i}_J \ket{v_i}_{CK_0} (O_i\otimes I_Z) \\
  \times\left(\ket{u}_{U'} \otimes \frac{1}{\sqrt{D_*}}\sum_z \ket{z}_{Z'}\ket{z}_Z\right).
\end{multline}
Distinct labels are orthogonal in $J$, and for fixed $i$ unitarity of $O_i$ preserves inner products on $U$. Let $\mathcal{T}_1$ denote its output on $CU'Z'$ and $\mathcal{B}_1 = \mathcal{T}_1^c$ its output on $JK_0Z$. Next define the wrong-label repair channel $\Lerr$: it measures the input label $i$ in the computational basis, draws $j \ne i$ uniformly from $\mathcal{I}\setminus\{i\}$, outputs $\ket{j}\bra{j}$ on $J$ and $I_{K_0}/l$ on $K_0$, measures shield factors $U_i$ and $U_j$ in the computational basis and places those classical outcomes in $Z_i$ and $Z_j$, and prepares $I_d/d$ independently on the remaining $k-2$ factors of $Z$. Finally define
\begin{equation}
  \label{eq:PG-def}
  \PG = \frac{1}{2+s}\bigl(\mathcal{W}' \oplus [\mathcal{B}_1 + s\Lerr]\bigr),
\end{equation}
where the outer direct sum carries an explicit orthogonal branch flag visible to both receiver and environment, while $\mathcal{B}_1$ and $s\Lerr$ share the same output space $JK_0Z$ with no distinguishing flag at the receiver (the dilation of $(\mathcal{B}_1 + s\Lerr)/(1+s)$ takes the orthogonal direct sum of the two isometries in the environment with amplitudes $1/\sqrt{1+s}$ and $\sqrt{s/(1+s)}$).

\begin{proposition}[Explicit real-rational PPT channel $\PG$]
\label{prop:ppt-channel}
For every rational game $G$, the channel $\PG$ in~\eqref{eq:PG-def} is effectively computable as an explicit finite real-rational Kraus table and satisfies:
\begin{enumerate}
  \item $J_{\PG}^{\Gamma_B} \ge 0$ (exact PPT), and consequently $Q(\PG) = 0$.
  \item If $\omega^*(G) \le 1/2$, then $\PG \preceq \PG^c$, and hence $\Qss(\PG) = Q(\MG) = 0$.
  \item If $G$ admits a finite-dimensional pure strategy scoring strictly above $63/64$ (in particular in the \textup{YES} case of Proposition~\ref{prop:rationalization}), then on the background of Lemma~\ref{lem:game-poly}(2) tensored with $I_U/D_*$ and direction~\eqref{eq:yes-direction} tensored with $I_U/D_*$,
  \begin{equation}
    \label{eq:yes-margin}
    (2+s)\bigl(g_{\PG} - g_{\PG^c}\bigr) > \frac{\kappa}{16}\|\eta\|^2 > 0,
  \end{equation}
  whence $\PG \not\preceq \PG^c$, $\Qss(\PG) > 0$, and $Q(\MG) > 0$.
\end{enumerate}
\end{proposition}

\begin{proof}
Complete positivity follows from sums and direct sums, and the three branch traces sum to $2+s$ times the input trace. Every entry of~\eqref{eq:shield-isom}, the preparations $\omega_i$, the measurement-preparation map $\Lerr$, and the weights $1/(2+s), s/(2+s)$ is real-rational, so $J_{\PG}$ is real-rational and the rational factorization above produces an explicit finite real-rational Kraus table.

\textit{Proof of (1): Exact PPT and $Q(\PG) = 0$.}---The branch $\mathcal{W}'$ measures and prepares, so its Choi matrix is a sum of transposed positive input effects tensored with positive output states, which stays positive under output transposition. For the bracketed branch $\mathcal{B}_1 + s\Lerr$, order rows and columns of the unnormalized Choi matrix by ordered pairs $(i,j)$ of input and output labels, with uniform factor order $K_0$, input Choi shield $U$, and output shield $Z$ inside each block. For $\mathcal{B}_1$, only diagonal label pairs $(i,i)$ occur in rows and $(j,j)$ in columns, and the block between $(i,i)$ and $(j,j)$ is
\begin{equation}
  \label{eq:B1-choi-block}
  M_{ij} \otimes \frac{(O_j^\dagger O_i)^{\mathsf{T}}}{D_*},
  \qquad M_{ij} = \Tr_C \ket{v_i}\bra{v_j}.
\end{equation}
Indeed, contracting~\eqref{eq:shield-isom} across $CU'Z'$ yields shield entry $D_*^{-1}\bra{u',z'}O_j^\dagger O_i\ket{u,z}$ at row $(u,z)$ and column $(u',z')$, giving the transpose. Writing $\ket{v_i}$ as a $K_0\times C$ matrix $V_i$ of Hilbert--Schmidt norm $1$, we have $M_{ij} = V_i V_j^\dagger$, so $M_{ii} \ge 0$ and $\|M_{ij}\| \le \|V_i\|_2 \|V_j\|_2 = 1$.

Applying output partial transposition $\Gamma_B$ across $JK_0Z$ keeps every $(i,i),(i,i)$ diagonal block $M_{ii}^{\mathsf{T}}\otimes I/D_* \ge 0$. For each unordered pair $i \ne j$, the $(i,i),(j,j)$ block moves to the off-diagonal position $(i,j),(j,i)$ (with its adjoint at $(j,i),(i,j)$); denote this transformed block by $X_{ij}$. Since $O_j^\dagger O_i$ is the tensor product of two copies of the real symmetric operator $A$ on distinct positions $i,j$, its full transpose equals itself, and partial transposition on $Z$ replaces each $A$ by $A^{\Gamma_2}$. By~\eqref{eq:hadamard-swap} and $\|M_{ij}\| \le 1$,
\begin{align}
  \|X_{ij}\| &\le \frac{d}{D_*}, \qquad X_{ij} = P_{ij} X_{ij} P_{ij}, \nonumber\\
  P_{ij} &= I_{K_0}\otimes\Pi_i\otimes\Pi_j\otimes I_{\mathrm{rest}},
\end{align}
where $\Pi_i$ projects onto the maximally correlated diagonal subspace pairing $U_i$ with $Z_i$. Meanwhile, the unnormalized Choi matrix of $s\Lerr$ is block-diagonal in the label pairs $(i,j)$ ($i\ne j$); measuring $U_i, U_j$ and placing their outcomes in $Z_i, Z_j$ produces $\Pi_i\otimes\Pi_j$ (with identity on unobserved input shield positions), while the uniform wrong label $1/(k-1)$, $I_{K_0}/l$, and the $k-2$ maximally mixed factors $I_d/d$ contribute to each of the two diagonal blocks $(i,j),(i,j)$ and $(j,i),(j,i)$ precisely
\begin{equation}
  \frac{s}{(k-1)l\, d^{k-2}}\, P_{ij} = \frac{d}{D_*}\, P_{ij}
\end{equation}
by~\eqref{eq:shield-choice}. For any vectors $x,y$ in the $(i,j)$ and $(j,i)$ blocks, the repaired quadratic form is at least
\begin{equation}
  \frac{d}{D_*}\bigl(\|P_{ij}x\|^2 + \|P_{ij}y\|^2 - 2\|P_{ij}x\|\,\|P_{ij}y\|\bigr) \ge 0.
\end{equation}
Different unordered pairs $\{i,j\}$ occupy orthogonal label blocks, so these bounds sum without interference, proving $J_{\PG}^{\Gamma_B} \ge 0$ exactly.

Every PPT channel has zero quantum capacity~\cite{HHH1998}: tensor powers of $\PG^\Gamma$ remain completely positive, so the receiver-reference state after transmitting any encoded input through $\PG^{\otimes n}$ is PPT across the receiver-reference cut, and any local decoder preserves PPT (conjugating a channel by input and output transposition merely complex-conjugates its Kraus operators entrywise). For any PPT state $\theta$ on two $K'$-dimensional systems, $\Phi_{K'}^\Gamma = F_{K'}/K'$ and $F_{K'} \le I$ imply
\begin{equation}
  \Tr(\Phi_{K'}\theta) = \Tr\!\left(\frac{F_{K'}}{K'}\,\theta^\Gamma\right) \le \frac{1}{K'},
\end{equation}
precluding positive-rate entanglement transmission. Hence $Q(\PG) = 0$.

\textit{Proof of (2): NO comparison.}---In~\eqref{eq:shield-isom}, tracing $J$ removes label coherences in $\mathcal{T}_1$, and tracing $U'Z'$ leaves $\mathcal{V}\circ\Tr_U$. In the NO case, Proposition~\ref{prop:centering-prep}(1) gives $\mathcal{W}\preceq\mathcal{V}$; applying it after $\Tr_U$ and using data processing on $\mathcal{T}_1$ yields $\mathcal{W}' \preceq \mathcal{T}_1$. Set $\mathcal{N}_0 = \frac{1}{2}\mathcal{W}' \oplus \frac{1}{2}\mathcal{B}_1$ with orthogonal branch flags visible to both receiver and environment. For any input state on $RIUF$, purify it by $G'$. Using the direct-sum entropy identity and pure-state duality $I(R;X) + I(R;Y) = 2S(R)$ (giving $I(R;\mathcal{B}_1 F) = 2S(R) - I(R;\mathcal{T}_1 G')$ and $I(R;(\mathcal{W}')^c F) = 2S(R) - I(R;\mathcal{W}' G')$), the $2S(R)$ terms cancel to yield
\begin{equation}
  \label{eq:N0-duality}
  2 D_{\mathcal{N}_0,\mathcal{N}_0^c}(R;F)
  = D_{\mathcal{W}',\mathcal{T}_1}(R;F) + D_{\mathcal{W}',\mathcal{T}_1}(R;G') \le 0,
\end{equation}
valid for all inputs, including coherent superpositions across labels and shields.

Next, any measure-and-prepare channel satisfies $\Lerr \preceq \Lerr^c$: refining measurement effects and prepared states into rank-one terms yields Kraus operators $\ket{a_\mu}\bra{b_\mu}$ ($\|a_\mu\|=1$), so measuring the environment Kraus index yields probabilities $\bra{b_\mu}\rho\ket{b_\mu}$ and preparing $\ket{a_\mu}\bra{a_\mu}$ simulates the receiver (also with arbitrary references by linearity). Mixing $\mathcal{N}_0$ and $\Lerr$ with weights $2/(2+s)$ and $s/(2+s)$ and flags visible to both sides averages their nonpositive $D$-values. Finally, forgetting the distinction between $\mathcal{B}_1$ and $\Lerr$ at the receiver produces $\PG$ while preserving $\preceq$ to the complement, because receiver postprocessing cannot increase $I(R;\text{receiver}|F)$ and the old environment is a marginal of the new environment. Thus $\PG \preceq \PG^c$. By Lemma~\ref{lem:half-erasure-comparison} and Proposition~\ref{prop:qss-additivity}, $Q(\MG) = \Qss(\PG) = 0$.

\textit{Proof of (3): YES margin.}---Take the label background $\rho = \bigoplus_i \rho_i$ of Lemma~\ref{lem:game-poly}(2) and direction~\eqref{eq:yes-direction}, tensoring each block with $I_U/D_*$. On this label-diagonal product family, tensoring with $I_U/D_*$ and tracing out $U$ are mutually inverse CPTP maps, so the full input resolvent value equals the label value
\begin{equation}
  g_{\mathrm{lab}} = \sum_{i\in\mathcal{I}} g(\rho_i; Y_i)
  = 2\cdot\frac{k}{2r}\cdot\frac{\|X\|_2^2}{4} = \frac{k}{2r}\|\eta\|^2,
\end{equation}
since only $i = +,-$ carry nonzero direction $Y_\pm = \pm X/2$ on background $\rho_\pm = (r/k)I$ and $\|\eta\|^2 = 1/2$. On this input, $g_{\mathcal{W}'} = g_{\mathcal{W}}$. Choose the dilation of $\mathcal{W}'$ that hands the environment a copy of the label $i$, the discarded shield $U$, and a purification of $\omega_i$; on the diagonal family the environment recovers $i$ by measurement and cannot exceed the full input value $g_{\mathrm{lab}}$, so CPTP monotonicity in both directions gives $g_{(\mathcal{W}')^c} = g_{\mathrm{lab}}$. In~\eqref{eq:shield-isom}, conditioned on $i$, $U'Z'$ is maximally mixed before and after $O_i$ (as $U$ is maximally mixed and $Z$ is traced out), so $\mathcal{T}_1$ outputs $\nu_i \otimes I_{U'Z'}/D_*^2$ and hence $g_{\mathcal{T}_1} = g_{\mathcal{V}}$.

In the merged branch $(\mathcal{B}_1 + s\Lerr)/(1+s)$, retain the unnormalized weight $1+s$ by homogeneity of $g$. For each fixed input label $i$, $\mathcal{B}_1$ puts $J = i$ while $\Lerr$ puts $J \ne i$; these orthogonal receiver supports force all environmental cross terms between $\mathcal{B}_1$ and $\sqrt{s}\Lerr$ to vanish on every label-diagonal input block. Hence the weighted complementary value on this diagonal input equals exactly
\begin{equation}
  g_{\mathcal{V}} + s g_{\Lerr^c} \le g_{\mathcal{V}} + s g_{\mathrm{lab}}.
\end{equation}
On the receiver side of the merged branch, discarding $K_0 Z$ and retaining only $J$ gives a lower bound by monotonicity. Output label $i$ receives background and direction
\begin{align}
  \widehat{\rho}_i &= \rho_i + \frac{s}{k-1}\sum_{j\ne i} \rho_j \le \left(1 + \frac{sk}{r}\right)\!\rho_i, \nonumber\\
  \widehat{Y}_i &= Y_i + \frac{s}{k-1}\sum_{j\ne i} Y_j = \left(1 - \frac{s}{k-1}\right)\! Y_i,
\end{align}
using $\sum_j \rho_j = I$, $\rho_i \ge (r/k)I$, $k-1 \ge 1$, and $\sum_j Y_j = 0$. Reversal of positive operator order under inversion gives receiver value at least
\begin{equation}
  \frac{(1 - s/(k-1))^2}{1 + sk/r}\, g_{\mathrm{lab}}
  \ge \left[1 - s\!\left(2 + \frac{k}{r}\right)\right] g_{\mathrm{lab}},
\end{equation}
since $1 - (1-x)^2/(1+y) = (2x - x^2 + y)/(1+y) \le 2x + y$ for $0 \le x \le 1$, $y \ge 0$. Combining both branches of~\eqref{eq:PG-def} yields
\begin{align}
  (2+s)\bigl(g_{\PG} - g_{\PG^c}\bigr)
  &\ge g_{\mathcal{W}} - g_{\mathrm{lab}}
       + \left[1 - s\!\left(2 + \frac{k}{r}\right)\right] g_{\mathrm{lab}} \nonumber\\
  &\quad - g_{\mathcal{V}} - s g_{\mathrm{lab}} \nonumber\\
  &= g_{\mathcal{W}} - g_{\mathcal{V}} - s\!\left(3 + \frac{k}{r}\right)\! g_{\mathrm{lab}} \nonumber\\
  &> \frac{\kappa}{16}\|\eta\|^2 > 0,
\end{align}
where the strict inequality applies Proposition~\ref{prop:centering-prep}(2) and~\eqref{eq:shield-choice}. By Lemma~\ref{lem:quadratic-criterion}, $\PG \not\preceq \PG^c$; Lemma~\ref{lem:half-erasure-comparison} and Theorem~\ref{thm:half-erasure-equiv} conclude $\Qss(\PG) > 0$ and $Q(\MG) > 0$.
\end{proof}

\subsection{Finite witnesses for private capacity and one-way distillable key}
\label{app:private-key-witness}

Recall that the private capacity $P(\mathcal{M})$ is the supremum of asymptotically achievable classical rates through $\mathcal{M}^{\otimes n}$ with vanishing average decoding error and vanishing trace distance between the joint message-environment state and the product of its uniform message and environment marginals, while the one-way distillable key $\Kto(\rho_{AB})$ is the supremum of secret-key rates from $\rho_{AB}^{\otimes n}$ using local operations and one-way authenticated public communication from $A$ to $B$ (with Eve holding a purification and the public transcript). For a finite input ensemble $\{(p_x,\rho_x)\}$ to $\mathcal{M}^{\otimes n}$, its private information is
\begin{align}
  &I(X; B^n) - I(X; E^n), \nonumber\\
  &P^{(1)}(\mathcal{M}^{\otimes n}) = \sup_{\{(p_x,\rho_x)\}} \bigl[I(X;B^n) - I(X;E^n)\bigr].
  \label{eq:P1-def}
\end{align}
For a purification $\ket{\psi}_{ABE}$ of $\rho_{AB}$, a finite POVM $\{M_{xt}\}$ on $A^n$ with private label $X$ and public label $T$ has one-way key information
\begin{equation}
  \label{eq:P2-def}
  I(X; B^n | T) - I(X; E^n | T).
\end{equation}

\begin{proposition}[Finite witnesses for $P$ and $\Kto$ and Choi-state equivalence~\cite{Devetak2005,DevetakWinter2005}]
\label{prop:private-key-witness}
For every finite-dimensional channel $\mathcal{M}$ and bipartite state $\rho_{AB}$:
\begin{enumerate}
  \item $P(\mathcal{M}) = \sup_{n\ge 1} \frac{1}{n} P^{(1)}(\mathcal{M}^{\otimes n})$; in particular, $P(\mathcal{M}) > 0$ if and only if some finite $n\ge 1$ admits an input ensemble with strictly positive~\eqref{eq:P1-def}.
  \item $\Kto(\rho_{AB}) = \sup_{n\ge 1} \frac{1}{n} \sup_{\{M_{xt}\}} [I(X;B^n|T) - I(X;E^n|T)]$; in particular, $\Kto(\rho_{AB}) > 0$ if and only if some finite $n\ge 1$ admits a POVM with strictly positive~\eqref{eq:P2-def}.
  \item For every fixed blocklength $n \ge 1$, $\mathcal{M}^{\otimes n}$ admits a strictly positive private-information ensemble~\eqref{eq:P1-def} if and only if $\rho_{\mathcal{M}}^{\otimes n}$ admits a strictly positive one-way key-information POVM~\eqref{eq:P2-def}. Furthermore,
  \begin{equation}
    \label{eq:kto-p-equiv}
    \Kto(\rho_{\mathcal{M}}) \le P(\mathcal{M}), \qquad
    P(\mathcal{M}) > 0 \;\Longleftrightarrow\; \Kto(\rho_{\mathcal{M}}) > 0.
  \end{equation}
\end{enumerate}
\end{proposition}

\noindent\textit{Proof strategy.}---Necessity combines Alice's one-way operations into a single POVM and applies Fano's inequality together with~\eqref{eq:afw-continuity}. Sufficiency reduces to a classical-quantum source with $S(X|B) < S(X|E)$ and applies random binning $(f,g)$ for simultaneous reconciliation and privacy amplification, using the Hayashi--Nagaoka operator inequality for pretty-good decoding and a second-moment trace-norm estimate for secrecy; conditioning on a winning bin $f$ removes public communication for private coding. Finally, Choi-state transpose duality maps POVM effects on $\rho_{\mathcal{M}}^{\otimes n}$ directly onto ensembles for $\mathcal{M}^{\otimes n}$ at the exact same blocklength $n$.

\begin{proof}
\textit{Necessity (converse).}---In an $n$-use private communication code with uniform $K$-valued message $X$ and trivial transcript $T$, take the uniform message directly as the classical variable $X$ and the possibly mixed encoder outputs as its $n$-use input ensemble $\{(1/K,\rho_x)\}$ (with Bob decoding on $B^n$ and Eve holding $E^n$). In an $n$-copy one-way key protocol on $\rho_{AB}^{\otimes n}$ with key $X$ and public transcript $T$, every sequence of Alice's local operations ending in $(X,T)$ corresponds to a trace-nonincreasing completely positive map whose adjoint applied to $I$ gives a positive effect; summing over all histories yielding the same $(X,T)$ produces a single POVM $\{M_{xt}\}$ on $A^n$, while Bob's operations defer to a $T$-controlled decoder and Eve keeps her purification. In either setting, if Bob's estimate $\widehat{X}$ errs with probability $\epsilon$, conditioning on the error indicator gives Fano's inequality $S(X|B^n T) \le S(X|\widehat{X}) \le h_2(\epsilon) + \epsilon\log_2 K$. If the trace distance $\|\cdot\|_1/2$ from the ideal uniform product on $X E^n T$ is $\delta$, then~\eqref{eq:afw-continuity} gives $S(X|E^n T) \ge \log_2 K - f_K(\delta)$. Subtracting yields
\begin{align}
  I(X;B^n|T) &- I(X;E^n|T) = S(X|E^n T) - S(X|B^n T) \nonumber\\
  &\ge (1-\epsilon)\log_2 K - h_2(\epsilon) - f_K(\delta),
\end{align}
which is strictly positive for sufficiently reliable and secret positive-rate blocks (and dividing by $n$ as $\epsilon,\delta\to 0$ yields the converse upper bounds in (1) and (2)).

\textit{Sufficiency for a classical-quantum source.}---Consider a finite classical-quantum state $\theta_{XBE} = \sum_x p_x \ket{x}\bra{x}\otimes\theta_x^{BE}$ with $0 \le H_B := S(X|B) < S(X|E) =: H_E$. Fix $R_0 > H_B$, $R_1 > 0$ with $R_0 + R_1 < H_E$, and choose $\delta > 0$ such that $R_0 > H_B + 2\delta$ and $R_0 + R_1 < H_E - 2\delta$. On $m$ independent copies, assign to each string $x$ independently and uniformly a pair $(f(x), g(x))$ in alphabets of sizes $L_0 = \lceil 2^{mR_0}\rceil$ and $L_1 = \lfloor 2^{mR_1}\rfloor$, writing $p_x, \theta_x^B, \theta_x^E$ for the $m$-fold product probabilities and states.

We first establish the Hayashi--Nagaoka operator inequality~\cite{HayashiNagaoka2003}: for $0 \le S \le I$, $T \ge 0$, and $R = S + T$ (with $R^{-1/2}$ supported on $\ran R$ and zero on $\ker R$),
\begin{equation}
  \label{eq:hayashi-nagaoka}
  I - R^{-1/2} S R^{-1/2} \le 2(I - S) + 4T.
\end{equation}
Let $\Pi$ project onto $\ran R$. Then $I - R^{-1/2} S R^{-1/2} = I - \Pi + R^{-1/2} T R^{-1/2}$. Writing $R^{-1/2} = \Pi + (R^{-1/2} - \Pi)$, using $(U+V)^\dagger(U+V) \le 2 U^\dagger U + 2 V^\dagger V$, and bounding $T \le R$ in the second term gives
\begin{align}
  I - \Pi + R^{-1/2} T R^{-1/2}
  &\le I - \Pi + 2\Pi T \Pi + 2(\Pi - \sqrt{R})^2 \nonumber\\
  &\le 2T + 2(I - \sqrt{R})^2,
\end{align}
because $I - \Pi$ and $\Pi - \sqrt{R}$ have orthogonal supports and $I-\Pi \le 2(I-\Pi)^2$. By the integral identity $\sqrt{a} = \pi^{-1}\int_0^\infty a(a+t)^{-1} t^{-1/2}\,\dd t$ ($a \ge 0$, proved via $t = a u^2$ for $a > 0$), operator monotonicity of $a \mapsto a(a+tI)^{-1} = I - t(a+tI)^{-1}$ gives $\sqrt{R} \ge \sqrt{S} \ge S$. Expanding $2T + 2(I-\sqrt{R})^2 \le 2T + 2(I-S) + 2(R - S) = 2(I-S) + 4T$ (using $(I-\sqrt{R})^2 = I - 2\sqrt{R} + R \le I - 2S + S + T = I - S + T$) proves~\eqref{eq:hayashi-nagaoka}.

Let $\Pi_B$ be the typical projector of $\theta_B^{\otimes m}$ and $\bigoplus_x \Pi_x$ the joint typical projector of $\theta_{XB}^{\otimes m}$ (with window $\delta$ as in Lemma~\ref{lem:coding}), and put $S_x = \Pi_B \Pi_x \Pi_B$. Purifying a state $\rho$ and applying the outer-product bound from Lemma~\ref{lem:coding} shows $\|\rho - P\rho P\|_1 \le 2\sqrt{\Tr[(I-P)\rho]}$ for any projector $P$; applying this to $\Pi_B$ and then testing $\bigoplus_x \Pi_x$ yields $\sum_x p_x \Tr(S_x \theta_x^B) \to 1$. Moreover, $\sum_x \Tr S_x \le 2^{m(S(XB)+\delta)}$ and $\Pi_B \theta_B^{\otimes m} \Pi_B \le 2^{-m(S(B)-\delta)}\Pi_B$. Within each bin $f$, let $R$ sum $S_x$ over strings in that bin and decode via the POVM $R^{-1/2} S_x R^{-1/2}$ (assigning $I - \Pi$ arbitrarily). Applying~\eqref{eq:hayashi-nagaoka} with $S = S_x$ and $T = \sum_{y \ne x: f(y)=f(x)} S_y$, since each $y \ne x$ collides with $x$ with probability $1/L_0$, the expected average decoding error is at most
\begin{align}
  2\sum_x p_x \bigl(1 - \Tr(S_x\theta_x^B)\bigr)
  &+ \frac{4}{L_0}\sum_y \Tr(S_y \theta_B^{\otimes m}) \nonumber\\
  &\le o(1) + \frac{4}{L_0} 2^{m(H_B + 2\delta)} = o(1).
\end{align}

For secrecy, project $\theta_{XE}^{\otimes m}$ first onto its joint typical subspace and then onto the typical $E^m$ subspace, obtaining a subnormalized classical-quantum operator $\bigoplus_x A_x$. The first projection commutes with $\theta_{XE}^{\otimes m}$ and removes $o(1)$ trace; the second changes trace norm by $o(1)$ via the projection estimate and trace-norm contractivity of $X \mapsto PXP$. All blocks $A_x$ share a support of dimension at most $e = 2^{m(S(E)+\delta)}$, obey $\|A_x\| \le 2^{-m(S(XE)-\delta)}$, and have total trace at most $1$. Putting $L = L_0 L_1$, $h = (f,g)$, and $D_j = \sum_x (\mathbf{1}_{h(x)=j} - 1/L) A_x$, pairwise independence eliminates cross expectations for distinct $x$, yielding
\begin{equation}
  \mathbb{E}\sum_j \Tr(D_j^2) = \left(1 - \frac{1}{L}\right)\sum_x \Tr(A_x^2) \le 2^{-m(S(XE)-\delta)}.
\end{equation}
Applying Cauchy--Schwarz over the $Le$ total singular values gives
\begin{align}
  \mathbb{E}\sum_j \|D_j\|_1 &\le \sqrt{L e\, 2^{-m(S(XE)-\delta)}} \nonumber\\
  &\le \sqrt{L\, 2^{-m(H_E - 2\delta)}} = o(1).
\end{align}
Restoring the unprojected state and true marginal $\theta_E^{\otimes m}$ adds $o(1)$ by contractivity and the triangle inequality. Hence there exists a deterministic pair $(f,g)$ achieving simultaneously vanishing decoding error and vanishing joint trace distance of $(f,g,E^m)$ from the uniform product on $(f,g)$ tensored with $\theta_E^{\otimes m}$. Announcing $f$ publicly allows Bob to decode $x$ and hence $g$, while the trace distance of $(g,f,E^m)$ from a uniform key $g$ independent of the actual $(f,E^m)$ is at most twice the joint distance (by tracing out $g$ and applying the triangle inequality), achieving secret key rate $R_1$ (arbitrarily close to $H_E - H_B$ by taking $R_0 \downarrow H_B$ and $R_1 \uparrow H_E - H_B$).

\textit{Lifting to~\eqref{eq:P2-def} and~\eqref{eq:P1-def}.}---For~\eqref{eq:P2-def}, for each transcript value $t$ of positive probability $p_t = \Pr(T=t)$, define
\begin{equation*}
  \Delta_t = S(X|E^n, T=t) - S(X|B^n, T=t), \qquad
  J = \{t : p_t > 0,\; \Delta_t > 0\}.
\end{equation*}
If $J = \varnothing$, then $I(X;B^n|T) - I(X;E^n|T) = \sum_{p_t > 0} p_t \Delta_t \le 0$. Otherwise fix $0 < \eta < \min_{t\in J}\{p_t, \Delta_t\}$. Perform the $n$-copy POVM independently on $N$ blocks and announce $T^N$. For every $t \in J$, retain the first $m_t = \lfloor N(p_t - \eta)\rfloor$ blocks with transcript $t$. By the weak law of large numbers and finiteness of $J$, the shortfall probability $\varepsilon_N$ that any $t \in J$ occurs fewer than $m_t$ times tends to zero as $N \to \infty$; on the shortfall event, output a fixed-length default key. Conditional on any non-shortfall transcript string $t^N$, the retained positions for each $t \in J$ form $m_t$ independent copies of the conditional source at $T=t$, and the $|J|$ selected groups are mutually independent (with Eve's remaining unselected blocks independent of all selected groups). Running the preceding classical-quantum source protocol independently on each selected group $t \in J$ at rate $\Delta_t - \eta$ and concatenating the resulting keys yields a joint key whose reliability error is at most $\varepsilon_N$ plus the sum of the $|J|$ group decoding errors (by the union bound). Writing $\omega_t$ for the joint key--public--Eve state of group $t$ and $\omega_t^{\mathrm{id}}$ for its ideal uniform-product counterpart, a product telescoping bound gives
\begin{equation*}
  \left\|\bigotimes_{t\in J}\omega_t - \bigotimes_{t\in J}\omega_t^{\mathrm{id}}\right\|_1
  \le \sum_{t\in J} \|\omega_t - \omega_t^{\mathrm{id}}\|_1,
\end{equation*}
so averaging over $T^N$ bounds the overall secrecy trace distance by the sum of the $|J|$ vanishing group distances plus $2\varepsilon_N = o(1)$. The achieved secret-key rate per original copy of $\rho_{AB}$ tends, as $N\to\infty$ and then $\eta \downarrow 0$, to
\begin{equation*}
  \frac{1}{n}\sum_{t\in J} p_t \Delta_t
  \ge \frac{1}{n}\bigl[I(X;B^n|T) - I(X;E^n|T)\bigr],
\end{equation*}
establishing (2). (For strict positivity alone, keeping a single favorable outcome $t\in J$ with threshold $\lfloor N p_t/2\rfloor$ already suffices.)

For~\eqref{eq:P1-def}, the trace-norm distance $\|\cdot\|_1$ from the uniform product on $(f,g,E^m)$ equals the uniform average over $j = (f,g)$ of $\|L\Pr(j)\theta_j^E - \theta_E^{\otimes m}\|_1$ (assigning a fixed fallback input to any empty label $j$). Taking traces bounds the uniform average of $|L\Pr(j) - 1|$ by the same $o(1)$ quantity, so removing the factor $L\Pr(j)$ and switching from true label weights to uniform labels alters both secrecy distance and average decoding error by $o(1)$. Averaging over $f$ selects a single deterministic bin $f_*$ whose uniform averages over $g$ for decoding error and secrecy distance are both $o(1)$. Fixing $f_*$ eliminates public communication: to transmit uniform message $g$, Alice samples an input string from the conditional ensemble given $(f_*,g)$ (or sends the fallback if empty), Bob decodes with the $f_*$-bin POVM, and Eve's average trace distance to $\theta_E^{\otimes m}$ (hence also to the true average) is $o(1)$, achieving rate arbitrarily close to $R_1/n$ and proving (1).

\textit{Block-by-block Choi equivalence (3).}---Set $D = d_A^n$ and purify $\rho_{\mathcal{M}}^{\otimes n}$ by applying $V_{\mathcal{M}}^{\otimes n}$ to half of $\ket{\Phi_D}$. Any POVM effect $M_{xt}$ on the reference half prepares the subnormalized channel input
\begin{equation}
  \frac{1}{D}\sum_{i,j} \bra{j}M_{xt}\ket{i}\,\ket{i}\bra{j} = \frac{1}{D} M_{xt}^{\mathsf{T}}
\end{equation}
prior to $V_{\mathcal{M}}^{\otimes n}$, supplying both Bob's and Eve's true outputs. Thus each positive-probability $t$ in~\eqref{eq:P2-def} induces an $n$-use ensemble for $\mathcal{M}^{\otimes n}$ of private information at most $P^{(1)}(\mathcal{M}^{\otimes n})$; averaging over $t$ and regularizing proves $\Kto(\rho_{\mathcal{M}}) \le P(\mathcal{M})$, and a strictly positive~\eqref{eq:P2-def} forces a strictly positive summand in~\eqref{eq:P1-def} at the same $n$. Conversely, given an $n$-use ensemble $\{(p_x,\rho_x)\}$ for $\mathcal{M}^{\otimes n}$ with private information $\lambda > 0$ and average $\bar{\rho} = \sum_x p_x\rho_x$, define the POVM on $A^n$ by
\begin{equation}
  M_x = p_x \rho_x^{\mathsf{T}}, \qquad M_\bot = I - \bar{\rho}^{\mathsf{T}} \ge 0.
\end{equation}
Publishing only success versus failure (with a constant private label on failure) yields outcome $x$ with probability $p_x/D$, hence success probability $1/D$ with conditional ensemble $\{(p_x,\rho_x)\}$. The resulting~\eqref{eq:P2-def} equals $\lambda/D > 0$, giving $\Kto(\rho_{\mathcal{M}}) \ge \lambda/(nD) > 0$ and proving~\eqref{eq:kto-p-equiv}.
\end{proof}

Applying Proposition~\ref{prop:private-key-witness} to $\MG = \Ehalf\otimes\PG$ and $\rho_{\MG}$: in the YES case, $Q(\MG) > 0$ implies $P(\MG) > 0$ (by decomposing any block input into pure states) and hence $\Kto(\rho_{\MG}) > 0$. In the NO case, the telescoping identity~\eqref{eq:telescoping} holds with any reference $X$, including the classical label of any mixed $n$-use ensemble (purity was used only to identify the difference with $2I_c$), so~\eqref{eq:P1-def} is nonpositive for every $n \ge 1$; block-by-block equivalence forces~\eqref{eq:P2-def} to be nonpositive for every $n \ge 1$ as well, proving $P(\MG) = \Kto(\rho_{\MG}) = 0$. (Note that $\MG$ itself is not PPT: fixing the second input and discarding the second output recovers $\Ehalf$, whose transmitted Choi block has partial transpose proportional to the swap operator with a negative eigenvalue.)

\subsection{\texorpdfstring{$\mathrm{RE}$}{RE}-completeness, elementary real quantifier elimination, and non-computable witness bounds}
\label{app:re-qe-witness}

\textit{Decidable domains and $\mathrm{RE}$-membership.}---Channel validity (CPTP), state validity, and the PPT condition are all decidable in exact rational arithmetic: check Hermiticity and linear trace identities, then execute positive diagonal pivoting and Schur complements as in Appendix~\ref{app:ppt-channel} (using adjoints over $\mathbb{Q} + \ii\mathbb{Q}$); a negative pivot or an all-zero diagonal with a nonzero off-diagonal entry certifies failure of positivity.

For any density matrix $X$ in dimension $D$ and integer $m \ge 1$, define the rational polynomial approximation to nat entropy
\begin{align}
  H_m(X) &= \sum_{j=1}^m \frac{\Tr\bigl[X(I-X)^j\bigr]}{j}, \nonumber\\
  0 &\le S_{\mathrm{e}}(X) - H_m(X) \le \frac{D}{m+1}.
  \label{eq:entropy-series}
\end{align}
Indeed, integrating the geometric series on $0 < \lambda \le 1$ gives $-\lambda\ln\lambda = \lambda\sum_{j\ge 1}(1-\lambda)^j/j$, with tail bounded by $\lambda\sum_{j>m}(1-\lambda)^j/(m+1) = (1-\lambda)^{m+1}/(m+1)$; at $\lambda = 0$ both sides vanish, so summing over eigenvalues proves~\eqref{eq:entropy-series} including singular states.

Given a rational channel $\mathcal{M}$, compute its rational Kraus table if needed and dovetail over $n \ge 1$, nonzero matrices $Z \in (\mathbb{Q}+\ii\mathbb{Q})^{d_A^n \times d_A^n}$, and $m \ge 1$. Form the rational states $\rho = ZZ^\dagger/\Tr(ZZ^\dagger)$ (dense by approximating $\sqrt{\rho}$ and normalizing) with rational outputs $B_n, E_n$, and accept when
\begin{equation}
  H_m(B_n) - H_m(E_n) - \frac{\dim E_n}{m+1} > 0.
\end{equation}
By~\eqref{eq:entropy-series}, any accepted triple certifies $I_c(\mathcal{M}^{\otimes n},\rho) > 0$; conversely, if $Q(\mathcal{M}) > 0$, Lemma~\ref{lem:coding}, continuity~\eqref{eq:afw-continuity}, and~\eqref{eq:entropy-series} guarantee eventual acceptance. Thus $\{Q > 0\}$ (and by Theorem~\ref{thm:half-erasure-equiv} also $\{\Qss > 0\}$ and $\{Q(\Ehalf\otimes\mathcal{P}) > 0\}$) belongs to $\mathrm{RE}$.

For $P(\mathcal{M}) > 0$, dovetail over $n \ge 1$, finite ensemble sizes, rational probability vectors, dense rational inputs, and precision $m$. For $\Kto(\rho_{AB}) > 0$, purify the rational state as in Appendix~\ref{app:ppt-channel} and dovetail over $n \ge 1$, finite private/public alphabets, and rational complex POVMs. To verify density of rational POVMs of size $L \ge 2$, replace each effect $M_j$ by $(1-\epsilon)M_j + (\epsilon/L)I$ (eigenvalues $\ge \epsilon/L$), approximate the first $L-1$ effects by Hermitian rational matrices within operator norm $< \epsilon/(2L^2)$ each, and set the $L$th effect to the residual to $I$; its perturbation has norm $< \epsilon/(2L)$, keeping all $L$ effects positive ($L=1$ needs only $I$). Writing~\eqref{eq:P1-def} and~\eqref{eq:P2-def} as signed sums of marginal entropies (requiring no division on zero-probability blocks) and bounding positive terms from below and negative terms from above via~\eqref{eq:entropy-series} certifies strict positivity without ever testing equality of entropies. Hence $\{P > 0\}$ and $\{\Kto > 0\}$ belong to $\mathrm{RE}$.

Composing the $\mathrm{MIP}^* = \mathrm{RE}$ game reduction~\cite{JNVWY2020}, Proposition~\ref{prop:rationalization}, Proposition~\ref{prop:centering-prep}, Proposition~\ref{prop:ppt-channel}, Theorem~\ref{thm:half-erasure-equiv}, and Proposition~\ref{prop:private-key-witness} yields a total computable many-one reduction from the halting problem to each of the four positivity languages in Theorem~\ref{thm:superactivation} (even on pairs promised to have individually zero quantum capacity, and on normalized Choi states $\rho_{\MG}$). Together with $\mathrm{RE}$-membership, this proves $\mathrm{RE}$-completeness of strict positivity and $\mathrm{coRE}$-completeness of vanishing on the respective decidable rational domains.

\textit{Elementary real quantifier elimination and non-computable witness sizes.}---Setting an empty minimum to $+\infty$, define
\begin{align}
  n_{\min}^Q(\mathcal{M}) &= \min\{n\ge 1 : Q^{(1)}(\mathcal{M}^{\otimes n}) > 0\}, \nonumber\\
  n_{\min}^P(\mathcal{M}) &= \min\{n\ge 1 : P^{(1)}(\mathcal{M}^{\otimes n}) > 0\}, \nonumber\\
  n_{\min}^{\Kto}(\rho) &= \min\bigl\{n\ge 1 : \exists\,\text{POVM on }A^n\text{ with~\eqref{eq:P2-def}} > 0\bigr\}, \nonumber\\
  \Dside(\mathcal{N}) &= \min\{D\ge 1 : Q^{(1)}(\mathcal{N}\otimes S_D) > 0\}, \nonumber\\
  \Dres(\mathcal{N}) &= \min\bigl\{\max(\dim L, \dim R') : \nonumber\\
  &\qquad\qquad q_{\mathcal{N}}(x,y,W) > q_{\mathcal{N}^c}(x,y,W)\bigr\},
\end{align}
and let $\Dres^{\mathrm{sq}}(\mathcal{N}) = \min\{\dim F : g_{\mathcal{N}}(\sigma;Y) > g_{\mathcal{N}^c}(\sigma;Y)\}$ denote the corresponding square Hermitian resolvent witness dimension (note $\Dres(\mathcal{N}) \le \Dres^{\mathrm{sq}}(\mathcal{N}) \le 2\Dres(\mathcal{N})$ by Lemma~\ref{lem:quadratic-criterion}).

\begin{proposition}[Bounded resolvent decidability and non-computable witness sizes]
\label{prop:qe-witness-bounds}
\leavevmode
\begin{enumerate}
  \item For every fixed cutoff $D \ge 1$ and every rational channel $\mathcal{N}$, deciding whether $\Dres(\mathcal{N}) \le D$ (and likewise whether $\Dres^{\mathrm{sq}}(\mathcal{N}) \le D$) is decidable by elementary real quantifier elimination.
  \item For every finite-dimensional channel $\mathcal{N}$ with input dimension $d = d_A$ and a computable dilation of receiver dimension $b = d_B$ and environment dimension $e = d_E$, setting $\mathcal{M} = \Ehalf\otimes\mathcal{N}$:
  \begin{align}
    \Dres(\mathcal{N}) < \infty &\;\Longleftrightarrow\; \Qss(\mathcal{N}) > 0, \nonumber\\
    \Delta_{\mathcal{N}}(R;T) > 0 &\;\Longrightarrow\; \Dres(\mathcal{N}) \le d_R d_T, \label{eq:dres-rt}\\
    \Delta_{\mathcal{N}}(X;F) > 0\;(X\text{ classical}) &\;\Longrightarrow\; \Dres(\mathcal{N}) \le \dim F, \label{eq:dres-cl}\\
    \Dres(\mathcal{N}) &\le \Dside(\mathcal{N}), \label{eq:dres-dside}\\
    \Dres(\mathcal{N}) &\le 3^n \max(b,e)^{n-1}, \label{eq:dres-nqp}
  \end{align}
  where~\eqref{eq:dres-nqp} holds for every finite blocklength $n \ge 1$ witnessing $Q^{(1)}(\mathcal{M}^{\otimes n}) > 0$ or $P^{(1)}(\mathcal{M}^{\otimes n}) > 0$ (in particular $n = n_{\min}^Q(\mathcal{M})$ and $n = n_{\min}^P(\mathcal{M})$), with $n_{\min}^{\Kto}(\rho_{\mathcal{M}}) = n_{\min}^P(\mathcal{M})$, and for square Hermitian witnesses $\Dres^{\mathrm{sq}}(\mathcal{N}) \le 2\Dres(\mathcal{N})$ (giving $\Dres^{\mathrm{sq}}(\mathcal{N}) \le 2\Dside(\mathcal{N})$ and $\Dres^{\mathrm{sq}}(\mathcal{N}) \le 2\cdot 3^n\max(b,e)^{n-1}$).
  \item Assuming the standard tensor-product game gap of Theorem~\ref{thm:superactivation}, no total computable function of the input description (nor of the physical dimensions and bit-length) upper-bounds $n_{\min}^Q(\MG)$, $n_{\min}^P(\MG)$, $n_{\min}^{\Kto}(\rho_{\MG})$, $\Dside(\PG)$, $\Dres(\PG)$, or $\Dres^{\mathrm{sq}}(\PG)$ on positive instances. In particular, no total computable algorithm chooses a finite side dimension preserving positivity of $\Qss(\mathcal{P})$ on all real-rational PPT channels, no algorithm produces from the dimensions rational polynomial sign formulas for the zero sets of Theorem~\ref{thm:superactivation} across varying dimensions, and for every total computable cutoff $h$ some halting instance satisfies $P^{(1)}(\PG^{\otimes n}) = 0$ for all $1 \le n \le h(\PG)$.
\end{enumerate}
\end{proposition}

\begin{proof}
\textit{Proof of (1): Existential formulation and elementary real quantifier elimination.}---We formulate $\Dres^{\mathrm{sq}}(\mathcal{N}) \le D$ explicitly (the rectangular test $\Dres(\mathcal{N}) \le D$ is identical, using $x,y$ on $AL,AR'$ and arbitrary complex $W:AR'\to AL$). For each dimension $\dim F \le D$ separately, split all complex matrix entries into real and imaginary parts as real variables. Impose the Hermitian constraint $\sigma = \sigma^\dagger$ (equivalently, parameterize Hermitian real coordinates with $\sigma_{ii}\in\mathbb{R}$ and $\sigma_{ji} = \overline{\sigma_{ij}}$ for $i < j$), require $\sigma > 0$ by Sylvester's criterion of strict positivity of all leading principal minors, and impose $Y = Y^\dagger$. For each endpoint $\Phi \in \{\mathcal{N}, \mathcal{N}^c\}$ with $H = \Phi_F\sigma$ and $X = \Phi_F Y$, introduce a Hermitian matrix variable $Z_\Phi$ satisfying the linear Sylvester equation
\begin{equation}
  H Z_\Phi + Z_\Phi H = X.
\end{equation}
By the support convention of Appendix~\ref{app:quadratic-criterion}, a solution exists on the full output space (extending the unique support solution by zero on $\ker H$), and any undetermined kernel block pairs to zero with $X$ (since $X$ is supported on $\ran H$). Hence $\Tr(X Z_\Phi) = g_\Phi(\sigma;Y)$ exactly without needing a rational orthonormal basis of $\supp\Phi(I_A)$. (For the rectangular equation $\Phi(x)Z_\Phi + Z_\Phi\Phi(y) = \Phi(W)$, the same zero extension yields $\operatorname{Re}\Tr[\Phi(W)^\dagger Z_\Phi] = q_\Phi(x,y,W)$ identically.) Testing strict inequality $g_{\mathcal{N}}(\sigma;Y) > g_{\mathcal{N}^c}(\sigma;Y)$ therefore produces a finite existential system of rational polynomial sign conditions in real variables (decidable by Tarski--Seidenberg quantifier elimination~\cite{Tarski1951,Seidenberg1954}).

For self-containment, we include the elementary real quantifier elimination procedure for one real variable $t$. View all test polynomials $p_i(t)$ as univariate in $t$ with the remaining variables as parameters. Branch on vanishing coefficients to fix exact degrees and identify identically zero polynomials (recording their signs separately). If all remaining polynomials have degree $0$ in $t$, their signs suffice. Otherwise let $P(t)$ be the product of the remaining nonconstant polynomials. Every sign pattern realized on $\mathbb{R}$ occurs at a real root of $P$, at a real root of $P'$ between consecutive distinct real roots of $P$ by Rolle's theorem, or on an unbounded tail $t \to \pm\infty$ whose signs are determined by degrees and leading coefficients (which also cover $\mathbb{R}$ when $P$ has no real roots).

For either nonconstant root polynomial ($P$ or $P'$), compute its square-free part $q(t)$ via the Euclidean algorithm with its derivative, branching on leading coefficients to make $q$ monic. In the finite-dimensional real algebra $\mathbb{R}[t]/(q)$, let $M_f$ denote multiplication by $f$ in the power basis. For any polynomial $f$, the symmetric bilinear form $(u,v) \mapsto \Tr(M_{fuv})$ has signature
\begin{equation}
  \operatorname{sig}\bigl(\Tr M_{fuv}\bigr) = \sum_{\alpha\in\mathbb{R}:\, q(\alpha)=0} \operatorname{sign} f(\alpha).
\end{equation}
Indeed, evaluation at the distinct roots decomposes $\mathbb{R}[t]/(q)$ as a direct product of copies of $\mathbb{R}$ (one per real root) and copies of $\mathbb{C}$ (one per conjugate pair): each real root $\alpha$ contributes $\operatorname{sign} f(\alpha)$, whereas each complex root pair contributes $2\operatorname{Re}(f(\alpha)uv)$, whose $2\times 2$ matrix in basis $\{1,\ii\}$ has opposite eigenvalues when $f(\alpha)\ne 0$ (signature $0$) and vanishes when $f(\alpha) = 0$. The signature is computed by real symmetric elimination, branching on pivot signs; if the remaining diagonal vanishes while an off-diagonal entry is nonzero, the sum of the two basis vectors provides a nonzero diagonal pivot.

Applying this signature computation to all products $f = \prod_i p_i^{e_i}$ with $e_i \in \{0,1,2\}$ (with $p_i^0 \equiv 1$) evaluates the sums over real roots of all products of $\{1, s_i, s_i^2\}$ where $s_i = \operatorname{sign} p_i(\alpha) \in \{-1,0,1\}$. Expanding the exact sign indicators $(s^2-s)/2$ (for $-1$), $1-s^2$ (for $0$), and $(s^2+s)/2$ (for $+1$) recovers the exact root count for every sign pattern, and the desired Boolean condition is tested on all occurring patterns and both tails. Every step uses rational functions of the remaining parameters with nonzero denominators on its branch; multiplying by squared denominators restores polynomial sign conditions, with finitely many branches because degrees, matrix orders, and Euclidean steps are uniformly bounded. Iterating eliminates all variables down to exact rational sign checks, proving (1).

\textit{Proof of (2): Witness-dimension transfers.}---Proposition~\ref{prop:qss-additivity} and Lemma~\ref{lem:quadratic-criterion}(a) immediately yield~\eqref{eq:dres-rt}.
\begin{itemize}
  \item \textit{Classical label costs no auxiliary dimension~\eqref{eq:dres-cl}:} Suppose $X$ is classical and $\Delta_{\mathcal{N}}(X;F) > 0$. Write $\rho_x$ for the conditional states on $AF$ and $\bar{\rho} = \sum_x p_x \rho_x$. For $f_F(\sigma) = S_{\mathrm{e}}(\mathcal{N}_F\sigma) - S_{\mathrm{e}}(\mathcal{N}_F^c\sigma)$, we have
  \begin{equation*}
    f_F(\bar{\rho}) - \sum_x p_x f_F(\rho_x) = (\ln 2)\Delta_{\mathcal{N}}(X;F) > 0.
  \end{equation*}
  Mixing each $\rho_x$ with a common sufficiently small fraction of the maximally mixed state on $AF$ preserves strict positivity by continuity while making every state strictly positive definite. If every second directional derivative of $f_F$ on every interior segment were nonnegative, then $f_F$ would be convex on the interior, a contradiction. Hence there exist $\sigma > 0$ and Hermitian $Y = Y^\dagger$ on $AF$ with $D^2 f_F(\sigma)[Y,Y] = b_{\mathcal{N}^c}(\sigma;Y) - b_{\mathcal{N}}(\sigma;Y) < 0$. By~\eqref{eq:bkm-hessian}, some $t > 0$ satisfies $q_{\mathcal{N}}(\sigma, t\sigma, Y) > q_{\mathcal{N}^c}(\sigma, t\sigma, Y)$ on auxiliary spaces $L = R' = F$, so $\Dres(\mathcal{N}) \le \dim F$ without $X$ entering the auxiliary dimension count.
  \item \textit{Single-use symmetric side channel~\eqref{eq:dres-dside}:} If $Q^{(1)}(\mathcal{N}\otimes S_D) > 0$, decompose a witnessing input state into a pure-state ensemble indexed by a classical register $X$. Each pure signal has zero coherent information, so for the side outputs $V, V'$ ($\dim V = \dim V' = D$) we obtain
  \begin{equation*}
    0 < I(X;BV) - I(X;EV') = I(X;B|V) - I(X;E|V),
  \end{equation*}
  where the equality uses that the two marginal maps of $S_D$ coincide identically even with arbitrary references (so $I(X;V) = I(X;V')$). Applying~\eqref{eq:dres-cl} gives $\Dres(\mathcal{N}) \le D$, and minimizing over $D$ proves~\eqref{eq:dres-dside}.
  \item \textit{$n$-use quantum, private, and one-way key witnesses~\eqref{eq:dres-nqp}:} Proposition~\ref{prop:private-key-witness}(3) gives $n_{\min}^{\Kto}(\rho_{\mathcal{M}}) = n_{\min}^P(\mathcal{M})$. If $Q^{(1)}(\mathcal{M}^{\otimes n}) > 0$, decomposing a witnessing input into pure states yields a classical ensemble with positive private information $P^{(1)}(\mathcal{M}^{\otimes n}) \ge Q^{(1)}(\mathcal{M}^{\otimes n}) > 0$. Thus in either case there is a classical ensemble $X$ on $\mathcal{M}^{\otimes n}$ with $I(X;B_1\cdots B_{2n}) - I(X;E_1\cdots E_{2n}) > 0$. Telescoping~\eqref{eq:telescoping} with reference $X$ cancels all $n$ self-complementary $\Ehalf$ summands and yields some copy of $\mathcal{N}$ with $\Delta_{\mathcal{N}}(X;F_i) > 0$, where $F_i$ collects one output (dimension $3$) from each of the $n$ copies of $\Ehalf$ and one output (dimension $\le \max(b,e)$) from each of the remaining $n-1$ copies of $\mathcal{N}$, so $\dim F_i \le 3^n\max(b,e)^{n-1}$. Applying~\eqref{eq:dres-cl} proves~\eqref{eq:dres-nqp} (eliminating ensemble-size and input-dimension factors).
\end{itemize}

\textit{Proof of (3): Non-computability.}---Suppose a total computable function $h$ upper-bounded any one of the witness sizes on positive instances of $\PG$ or $\MG$ (or $\rho_{\MG}$). Given a Turing machine and input, compute $\mathcal{N} = \PG$ and $\mathcal{M} = \MG$ via Propositions~\ref{prop:rationalization}, \ref{prop:centering-prep}, and~\ref{prop:ppt-channel}. Evaluating the computable right-hand side of~\eqref{eq:dres-dside}--\eqref{eq:dres-nqp} at the proposed cutoff (taking the maximum over $1 \le n \le h(\mathcal{M})$ if $h$ is nonmonotone, or over smaller description lengths) produces a finite cutoff $D$; running the decision procedure of part (1) on $\PG$ then decides $\Qss(\PG) > 0$ and hence decides halting (since on NO instances~\eqref{eq:dres-rt} rules out every violation), a contradiction. (As a remark distinguishing this from bare undecidability of positivity, note that the sequence $a_e = 2^{-t}$ if machine $e$ halts at step $t$ and $0$ otherwise makes $n a_e > 0$ undecidable yet always witnessed at $n=1$; the decidable finite test of part (1) together with~\eqref{eq:dres-rt}--\eqref{eq:dres-nqp} is what rules out computable witness bounds here, strengthening the unboundedness of~\cite{Cubitt2015} to non-computability.)

Likewise, any total computable selector choosing a finite side dimension $D(\mathcal{P})$ preserving positivity of $\Qss(\mathcal{P})$ on real-rational PPT channels would supply a cutoff $D(\PG)$ for part (1) via~\eqref{eq:dres-dside} and decide halting, and any algorithm computing from the physical dimensions rational polynomial sign formulas for the zero sets of Theorem~\ref{thm:superactivation} would decide halting on rational inputs by substitution. Finally, for the bare PPT family $\PG$ and any total computable cutoff $h$, if every halting instance had $P^{(1)}(\PG^{\otimes n}) > 0$ for some $1 \le n \le h(\PG)$, then telescoping~\eqref{eq:telescoping} without $\Ehalf$ and applying~\eqref{eq:dres-cl} would yield cutoff $\max_{1\le n\le h(\PG)}\max(b,e)^{n-1}$ for part (1), again deciding halting. Thus some halting instance satisfies $P^{(1)}(\PG^{\otimes n}) = 0$ for every $1 \le n \le h(\PG)$. This completes the proof of Theorem~\ref{thm:superactivation}.
\end{proof}

\subsection{Side-channel restrictions, the \texorpdfstring{$S_3$}{S\_3} reuse-versus-capacity gap, and two-way key on \texorpdfstring{$\rho_{\PG}$}{rho\_\{P\_G\}}}
\label{app:s3-kd}

We next separate three distinct regimes of finite symmetric side-channel assistance and record the strict positivity of two-way distillable key $\KD$ on the bare PPT Choi state $\rho_{\PG}$.

\begin{proposition}[Three side-channel regimes and the $S_3$ reuse-versus-capacity gap]
\label{prop:s3-gap}
For every finite-dimensional channel $\mathcal{N}$ and every integer $D \ge 1$:
\begin{enumerate}
  \item \textup{(Single $S_D$ per $n$-use block)} For all $n \ge 1$,
  \begin{equation}
    Q^{(1)}(\mathcal{N}^{\otimes n}) \le Q^{(1)}(\mathcal{N}^{\otimes n}\otimes S_D) \le Q^{(1)}(\mathcal{N}^{\otimes n}) + 2\log_2 D,
  \end{equation}
  so dividing by $n$ and letting $n\to\infty$ recovers the unassisted capacity $Q(\mathcal{N})$.
  \item \textup{(Fresh $S_D$ at every channel use)} One has
  \begin{equation}
    \label{eq:fresh-SD-bound}
    Q(\mathcal{N}\otimes S_D) \le Q(\mathcal{N}) + 2\log_2 D,
  \end{equation}
  while at $D=3$, $Q(\mathcal{N}\otimes S_3) > 0 \iff \Qss(\mathcal{N}) > 0$ by Theorem~\ref{thm:half-erasure-equiv}.
  \item \textup{(Strict $S_3$ capacity gap)} For the explicit real-rational PPT channel $\HR$ constructed in Appendix~\ref{app:private-laws} (which satisfies $Q(\HR) = 0$ and $\Qss(\HR) > 0.004573$) and $\mathcal{N} = \HR^{\otimes 700}$,
  \begin{align}
    0 < Q(\mathcal{N}\otimes S_3) &\le 2\log_2 3 < 3.19 \nonumber\\
    &< 3.199 < 700\,\Qss(\HR) = \Qss(\mathcal{N}).
    \label{eq:s3-capacity-gap}
  \end{align}
\end{enumerate}
\end{proposition}

\begin{proof}
For (1), tensoring any $n$-use input with a pure state on $S_D$ achieves $Q^{(1)}(\mathcal{N}^{\otimes n})$. Conversely, for any input to $\mathcal{N}^{\otimes n}\otimes S_D$ with symmetric outputs $V,V'$ of dimension $D$, rewrite the coherent information as
\begin{align}
  S(B^n V) - S(E^n V') &= \bigl[S(B^n) - S(E^n)\bigr] \nonumber\\
  &\quad + S(V|B^n) - S(V'|E^n).
\end{align}
The bracketed term is at most $Q^{(1)}(\mathcal{N}^{\otimes n})$ on the main input marginal, and $|S(V|B^n)|, |S(V'|E^n)| \le \log_2 D$, proving (1). For (2), applying the same bound to $(\mathcal{N}\otimes S_D)^{\otimes n}$ uses side dimension $D^n$, yielding $Q^{(1)}((\mathcal{N}\otimes S_D)^{\otimes n}) \le Q^{(1)}(\mathcal{N}^{\otimes n}) + 2n\log_2 D$; dividing by $n$ and taking the supremum gives~\eqref{eq:fresh-SD-bound}. For (3), since $\HR$ is PPT, $\mathcal{N} = \HR^{\otimes 700}$ is also PPT and has $Q(\mathcal{N}) = 0$, while exact additivity (Proposition~\ref{prop:qss-additivity}) gives $\Qss(\mathcal{N}) = 700\,\Qss(\HR) > 700 \times 0.004573 = 3.2011 > 3.199$. Theorem~\ref{thm:half-erasure-equiv} gives $Q(\mathcal{N}\otimes S_3) > 0$, and~\eqref{eq:fresh-SD-bound} gives $Q(\mathcal{N}\otimes S_3) \le 2\log_2 3$. Finally, the exact integer inequality $3^{17} = 129\,140\,163 < 134\,217\,728 = 2^{27}$ implies $2\log_2 3 < 54/17 < 3.19$, establishing~\eqref{eq:s3-capacity-gap}. Thus repeated access to $S_3$ captures positivity exactly yet can fall strictly below $\Qss$.
\end{proof}

Finally, we establish the strict separation between one-way key $\Kto$ and two-way key $\KD$ (distillable secret key allowing arbitrary finite-round two-way authenticated public communication~\cite{HHHO2005}) on the bare PPT family $\rho_{\PG}$, together with a single-use diagonal obstruction and $\mathrm{RE}$-membership of finite-round $\KD > 0$.

\begin{proposition}[Two-way distillable key on $\rho_{\PG}$ and single-use diagonal obstruction]
\label{prop:kd-positive}
\leavevmode
\begin{enumerate}
  \item For every rational game $G$, $\KD(\rho_{\MG}) \ge 1/2$, and even the bare PPT Choi state $\rho_{\PG}$ satisfies
  \begin{equation}
    \label{eq:kd-PG-lower}
    \KD(\rho_{\PG}) \ge \frac{2}{k}\frac{1+s}{2+s}\!\left[\frac{1}{2(1+s)} - h_2\!\left(\frac{s}{1+s}\right)\right] > 0,
  \end{equation}
  where the bracket strictly exceeds $32/65 - h_2(1/65) > 37/100$.
  \item For the preparation channels of Proposition~\ref{prop:centering-prep}, every single-use ensemble diagonal in the input labels (with arbitrary states inside each shield block) has nonpositive private information through $\PG$.
  \item General two-way distillable key positivity $\KD(\rho) > 0$ in the finite-round public-discussion model belongs to $\mathrm{RE}$.
\end{enumerate}
\end{proposition}

\begin{proof}
\textit{Proof of (1).}---For $\rho_{\MG} = \rho_{\Ehalf\otimes\PG}$, discard the second factor ($\PG$); Bob announces which copies of the first factor ($\Ehalf$) are unerased (probability $1/2$). Each unerased pair is a pure maximally entangled qubit pair independent of Eve, giving $\KD(\rho_{\MG}) \ge 1/2$ bit per copy.

For $\rho_{\PG}$, Alice measures the reference label $i\in\mathcal{I}$, privately discards the reference shield, and announces only whether $i\in\{+,-\}$ (probability $2/k$). Conditioned on success, $i\in\{+,-\}$ is uniform and prepares $\ket{i}\bra{i}\otimes I_U/D_*$. Bob announces whether his output branch in~\eqref{eq:PG-def} is the bracketed branch $\mathcal{B}_1 + s\Lerr$ (probability $(1+s)/(2+s)$, independent of $i$). On that branch, Bob measures $J$ and guesses randomly whenever $J \notin \{+,-\}$; this errs only on the $\Lerr$ component, with probability at most $s/(1+s)$. By Fano's inequality~\cite{CoverThomas2006}, $I(i;J) \ge 1 - h_2(s/(1+s))$.

For each $i \in \{+,-\}$, the $\mathcal{B}_1$ and $\Lerr$ supports on $J$ are disjoint, so environmental cross terms vanish upon tracing out Bob. The $\mathcal{B}_1$ environment receives $\nu_i \otimes \tau_{U'}\otimes\tau_{Z'}$; because the $\mathcal{D}_0$ branch of $\mathcal{V}$ (weight $1/2$) merges $+,-$ into a single symbol and carries zero information about $i$, while all remaining branches carry at most $1$ bit, the $\mathcal{B}_1$ environment gains at most $1/2$ bit. The $\Lerr$ environment gains at most $1$ bit, so conditioned on the branch announcements, $I(i;E) \le (1/2 + s)/(1+s)$. Subtracting yields
\begin{equation}
  I(i;J) - I(i;E) \ge \frac{1}{2(1+s)} - h_2\!\left(\frac{s}{1+s}\right).
\end{equation}
By the law of large numbers and one-way key distillation (Proposition~\ref{prop:private-key-witness}) on the retained independent samples,~\eqref{eq:kd-PG-lower} follows. Because $s < 1/64$ by~\eqref{eq:shield-choice} and $s \mapsto \frac{1}{2(1+s)} - h_2(\frac{s}{1+s})$ is strictly decreasing on $(0,1/64)$, the bracket strictly exceeds $32/65 - h_2(1/65) > 37/100$; expanding $h_2(1/65)$ and clearing denominators reduces the latter inequality to the exact integer bound $65^{1300} < 2^{7839}$. (Note that Bob's public announcement is essential here; in the NO case $P(\PG) = 0$.)

\textit{Proof of (2): Single-use label-diagonal obstruction.}---First consider $\mathcal{W},\mathcal{V}$ on an interior classical label distribution $p_i > 0$ ($\sum_i p_i = 1$) and real direction $y_i$ with $\sum_i y_i = 0$. Set $\delta = y_+ - y_-$ and $q_0 = \sum_c (\sum_{i\in c} y_i)^2 / \sum_{i\in c} p_i$ over the merged label classes $c$ of $\mathcal{D}_0$. Substituting $z = 1/(1+t)$ into the Hessian integral~\eqref{eq:bkm-hessian} yields
\begin{equation}
  b(H;X) = \int_0^1 \bigl\langle X, \bigl(z L_H + (1-z) R_H\bigr)^{-1} X\bigr\rangle\,\dd z.
\end{equation}
For each preparation branch $\ell$ with block-diagonal background $\sum_i p_i \tau_{\ell i}^0$, data processing of relative entropy from $\mathcal{D}_0$ to the diagonal preparation applied to $(p+\epsilon y, p)$ at order $\epsilon^2/2$ bounds the diagonal-direction contribution to $[0, q_0]$. The upper rectangular direction is $ab\delta C_\ell$, and the lower rectangle contributes equally via $z \mapsto 1-z$, giving together
\begin{equation}
  2 a b^2 \delta^2 \int_0^1 R_\ell(z)\,\dd z,
\end{equation}
where $R_\ell(z) = c_\ell^\dagger [z\sum_i p_i A_{\ell i}\otimes I + (1-z) I \otimes \sum_i p_i B_{\ell i}^{\mathsf{T}}]^{-1} c_\ell$. Restoring the true background via~\eqref{eq:tau-sandwich} introduces the same $(1\pm\gamma)^{-1}$ factors as in~\eqref{eq:wv-upper} for every $z\in[0,1]$, giving
\begin{align}
  b_{\mathcal{W}} - b_{\mathcal{V}}
  &\le \kappa\delta^2\!\left(\int_0^1 \sum_\ell \alpha_\ell R_\ell(z)\,\dd z + \epsilon_0\right) \nonumber\\
  &\quad + \left(\frac{\sum_{\alpha_\ell > 0} p_\ell}{1-\gamma} - \frac{1}{2}\right) q_0.
\end{align}
Because the proof of~\eqref{eq:compressed-approx} uses only positivity and $\sum_i (P_i + Q_i) = I$, it applies to the commuting scalars $P_i = z p_i$, $Q_i = (1-z) p_i$. Retaining only the penalty $D^2 = (z-1/2)^2$ in~\eqref{eq:HG-def} and using $\sum_{a,b} w_{xyab} p_{xa} p_{yb} \le 1$ bounds the first parenthesis above by
\begin{align}
  \frac{1}{32} &+ \epsilon_0 + 16uv\int_0^1 z(1-z)\,\dd z - \frac{3}{4} - K\int_0^1 \!\left(z - \frac{1}{2}\right)^{\!2}\!\dd z \nonumber\\
  &= \frac{1}{32} + \epsilon_0 + \frac{8uv}{3} - \frac{3}{4} - \frac{K}{12} < 0,
\end{align}
using $uv \le m^2$ and $K = 4(512 m^4)^2$. The $q_0$ coefficient is nonpositive. Thus $p \mapsto S(\mathcal{W}(p)) - S(\mathcal{V}(p))$ is convex on the interior and by continuity on the closed simplex, so Jensen's inequality gives $\chi_{\mathcal{W}} \le \chi_{\mathcal{V}}$. For any classical message $X$ and label-diagonal signals to $\PG$ (with arbitrary shield states per label), \eqref{eq:shield-isom} gives $I(X;\mathcal{B}_{1,\mathrm{out}}) \le I(X;I)$ (the conditional output depends only on $I$), $(\mathcal{W}')^c$ reads $I$, and $\mathcal{T}_1$ dominates $\mathcal{V}$, yielding $2(\chi_{\mathcal{N}_0} - \chi_{\mathcal{N}_0^c}) \le \chi_{\mathcal{W}} - \chi_{\mathcal{V}} \le 0$. Adding $s\Lerr$ and forgetting the receiver branch distinction extends nonpositivity to $\PG$.

\textit{Proof of (3): $\mathrm{RE}$-membership of finite-round $\KD > 0$.}---On an explicit rational bipartite state $\rho_{AB}$ (purified to $E$ in rational arithmetic as above), enumerate finite blocklengths $n$ and finite public-discussion protocol trees per block terminating in Alice's key $X$, Bob's key $Y$, and the actual public transcript $T$ (with Eve holding $E^n$ and $T$), and test the strict inequality $S(X|E^n T) - S(X|Y T) > 0$. Sufficiency follows by block repetition and the classical-quantum source protocol of Proposition~\ref{prop:private-key-witness} (and the same source protocol also justifies~\eqref{eq:kd-PG-lower} in part (1)). Conversely, if a finite $l$-bit protocol ($l \ge 1$) achieves disagreement probability at most $\epsilon$ and trace distance at most $\epsilon$ from a uniform key independent of $E^n T$, then Fano's inequality and~\eqref{eq:afw-continuity} yield
\begin{equation}
  S(X|E^n T) - S(X|Y T) \ge (1 - 3\epsilon)l - h_2(\epsilon) - (1+\epsilon)h_2\!\left(\frac{\epsilon}{1+\epsilon}\right),
\end{equation}
which is strictly positive uniformly over $l \ge 1$ for sufficiently small $\epsilon$; any positive rate $\KD(\rho) > 0$ supplies such a finite protocol. At each tree node, approximate its local quantum instrument by complex-rational Kraus matrices $T_i$ right-multiplied by $(\sum_j T_j^\dagger T_j)^{-1/2}$ (with $\sum_j T_j^\dagger T_j > 0$), grouped by classical outcome. These algebraic instruments are dense by square-root approximation, finite protocol compositions and joint output states (including Eve's purification $E^n$ and the transcript $T$) depend continuously on the instruments, and interleaving strict lower bounds via~\eqref{eq:entropy-series} (or algebraic-spectrum interval bounds) recognizes $\KD(\rho) > 0$ in $\mathrm{RE}$ (including the closure of finite-round protocols under joint output approximation).
\end{proof}

\section{Cubic Entropy Remainder, Rational Localization Window, Tensor Amplification, and Proof of Theorem~\ref{thm:qss-additive}}
\label{app:qss-additive}

This appendix provides the complete proof of Theorem~\ref{thm:qss-additive} together with the quantitative rate-dilution and block-recovery bounds for unassisted transmission over $\MG = \Ehalf \otimes \PG$. We retain the global conventions established in Appendices~\ref{app:coding} and~\ref{app:ppt-compiler}: all Hilbert spaces are finite dimensional with no uniform dimension cap in suprema; $|A| = \dim\mathcal{H}_A$; identity maps on auxiliary systems are suppressed; $J_{\mathcal{N}} = \sum_{i,j} \ket{i}\bra{j} \otimes \mathcal{N}(\ket{i}\bra{j})$ denotes the unnormalized Choi matrix with positive partial transpose (PPT) condition $J_{\mathcal{N}}^{\Gamma_B} \ge 0$; $\|\cdot\| = \|\cdot\|_\infty$ is the operator norm, $\|\cdot\|_2$ is the Hilbert--Schmidt norm, and vectors carry the Euclidean norm. Complementary channels are $\mathcal{N}(X) = \Tr_E(V_{\mathcal{N}} X V_{\mathcal{N}}^*)$ and $\mathcal{N}^c(X) = \Tr_B(V_{\mathcal{N}} X V_{\mathcal{N}}^*)$ for a Stinespring isometry $V_{\mathcal{N}} : \mathcal{H}_A \to \mathcal{H}_B \otimes \mathcal{H}_E$. The von Neumann entropy $S(\rho) = -\Tr(\rho\log_2\rho)$, conditional entropy $S(A|B) = S(AB) - S(B)$, mutual information $I(A;B) = S(A) - S(A|B)$, and conditional mutual information $I(A;B|T) = S(A|T) - S(A|BT)$ are measured in bits, whereas $S_{\ee}(H) = -\Tr(H\ln H)$ denotes the unnormalized entropy functional in nats on positive semidefinite matrices (with $0\ln 0 = 0$), so $S(\rho) = S_{\ee}(\rho)/\ln 2$ on states. We rely on strong subadditivity and its consequences, concavity of conditional entropy and data processing~\cite{LiebRuskai1973}.

From Appendix~\ref{app:coding} we recall the regularized quantum capacity theorem~\cite{Lloyd1997,Devetak2005},
\begin{equation}
  Q(\mathcal{N})
  = \lim_{j\to\infty}\frac{Q^{(1)}(\mathcal{N}^{\otimes j})}{j}
  = \sup_{j\ge 1}\frac{Q^{(1)}(\mathcal{N}^{\otimes j})}{j},
  \label{eq:appc-q-coding}
\end{equation}
and the single-letter characterization and additivity of the symmetric-side-channel-assisted quantum capacity~\cite{SSW2008}: writing $f_{\mathcal{N}}(T) = S(B|T) - S(E|T)$ and $\Delta_{\mathcal{N}}(R;T) = I(R;BT) - I(R;ET)$,
\begin{equation}
  2\Qss(\mathcal{N})
  = \sup_{\rho_{RAT}} \Delta_{\mathcal{N}}(R;T)
  = \sup_{\rho_{ATU}} \bigl(f_{\mathcal{N}}(T) + f_{\mathcal{N}}(U)\bigr),
  \label{eq:appc-qss-identity}
\end{equation}
where $\Qss$ is strictly additive under tensor products and satisfies $0 \le Q(\mathcal{N}) \le \Qss(\mathcal{N})$. Note that a single conditional term $f_{\mathcal{N}}(T)$ alone cannot replace Eq.~\eqref{eq:appc-qss-identity}: for complete erasure of a $d$-dimensional input, a maximally entangled state on $AT$ gives $f_{\mathcal{N}}(T) = \log_2 d$, whereas $\Delta_{\mathcal{N}}(R;T) = I(R;T) - I(R;AT) \le 0$. For a uniform binary classical register $X_0$ indexing two states $\rho_+, \rho_-$ on $AT$ with midpoint $\bar{\rho} = (\rho_+ + \rho_-)/2$, the direct-sum entropy identity yields the midpoint difference
\begin{equation}
  \Delta_{\mathcal{N}}(X_0; T)
  = f_{\mathcal{N}}(T)_{\bar{\rho}}
    - \frac{1}{2}\bigl(f_{\mathcal{N}}(T)_{\rho_+} + f_{\mathcal{N}}(T)_{\rho_-}\bigr),
  \label{eq:appc-midpoint}
\end{equation}
so the second-order curvature entering Eq.~\eqref{eq:appc-midpoint} is the receiver's negative entropy Hessian minus that of the environment. We also record the continuity lower bound on decoded coherent information used in Proposition~\ref{prop:block-recovery-barrier}: when half of a maximally entangled state of Schmidt rank $d \ge 2$ is transmitted with overlap $1 - \epsilon$ ($\epsilon \in [0, 1]$), the decoded coherent information is at least
\begin{equation}
  \log_2 d - h_2(\epsilon) - 2\epsilon\log_2 d,
  \label{eq:appc-overlap-ic}
\end{equation}
where $h_2(x) = -x\log_2 x - (1-x)\log_2(1-x)$. Indeed, averaging the decoded bipartite state over $U \otimes \overline{U}$ preserves the overlap with the maximally entangled state while making the output marginal maximally mixed; convexity of negative conditional entropy and unitary invariance lower-bound the original coherent information by that of the twirled state, and pinching the twirled state into the target line and its orthogonal complement increases entropy by concavity to at most $h_2(\epsilon) + \epsilon\log_2(d^2 - 1)$, yielding Eq.~\eqref{eq:appc-overlap-ic} upon subtraction.

\subsection{Dimension-independent third-order output entropy remainder}
\label{app:subsec:cubic-remainder}

\begin{lemma}[Dimension-independent cubic entropy remainder]
\label{lem:cubic-remainder}
Suppose $\rho \ge 0$, $\Tr\rho = 1$, $Y = Y^*$, $L \ge 0$, and $-L\rho \le Y \le L\rho$. On the support of $\rho$, for every real $t$ with $L|t| < 1$,
\begin{equation}
  \begin{aligned}
    S_{\ee}(\rho + tY)
    &= S_{\ee}(\rho) - t\Tr\bigl[Y(\ln\rho + I)\bigr]\\
    &\quad - \frac{t^2}{2}\mathsf{B}(\rho, Y) + R_3(t),\\
    |R_3(t)| &\le \frac{L^3 |t|^3}{6(1 - L|t|)},
  \end{aligned}
  \label{eq:appc-cubic-rem}
\end{equation}
where $\mathsf{B}$ is the Bogoliubov--Kubo--Mori (BKM) quadratic form defined in Eq.~\eqref{eq:appc-bkm-forms}. The same bound holds at both outputs of any isometry, including with an arbitrary auxiliary system of dimension $D$.
\end{lemma}

\begin{proof}
\textit{Proof strategy.}---We first compress $(\rho, Y)$ to $\supp\rho$, where the relative operator bound $-L\rho \le Y \le L\rho$ keeps the support fixed along the entire segment $L|t| < 1$. Expressing the second derivative of $S_{\ee}$ via the BKM integral of reciprocal resolvent forms $q_p$, we apply operator order reversal to sandwich the BKM curvature along the path between $(1 \pm L|v|)^{-1}\mathsf{B}(\rho, Y)$ and integrate the second-order Taylor remainder directly.

If $L = 0$, then $Y = 0$ and Eq.~\eqref{eq:appc-cubic-rem} is trivial. For any $w \in \ker\rho$, the two nonnegative numbers $\braket{w, (L\rho \pm Y)w}$ sum to zero. A positive semidefinite operator with vanishing quadratic form on $w$ annihilates $w$, as follows by taking its positive square root; hence $(L\rho \pm Y)w = 0$ and $Yw = 0$. Hermiticity therefore allows compression of both matrices to $\supp\rho$. More generally, whenever $H \ge 0$ and $-LH \le X = X^* \le LH$, on $\supp H$ we have
\begin{equation}
  \begin{gathered}
    X = H^{1/2} K H^{1/2}, \quad K = H^{-1/2} X H^{-1/2}, \quad \|K\|_\infty \le L,\\
    (1 - \theta)H \le H + vX \le (1 + \theta)H, \quad \theta = L|v| < 1.
  \end{gathered}
  \label{eq:appc-rel-order}
\end{equation}
The support remains constant along this open segment. All inverses below are taken on the indicated support, and a zero block with zero direction contributes zero.

On the matrix space equipped with the Hilbert--Schmidt inner product $\langle U, V\rangle = \Tr(U^* V)$, define left and right multiplication superoperators $L_H U = HU$ and $R_H U = UH$. For $0 \le p \le 1$ and $\tau \ge 0$, set
\begin{equation}
  \begin{aligned}
    q_p(H, X) &= \bigl\langle X, \bigl(p L_H + (1-p) R_H\bigr)^{-1} X \bigr\rangle,\\
    g_\tau(H; X) &= \bigl\langle X, (L_H + \tau R_H)^{-1} X \bigr\rangle,
  \end{aligned}
  \label{eq:appc-qp-gtau}
\end{equation}
both of which also apply to non-Hermitian $X$. In an eigenbasis where $H = \operatorname{diag}(\lambda_i) > 0$, the $(i,j)$ summand of $q_p(H, X)$ has numerator $|X_{ij}|^2$ and denominator $p\lambda_i + (1-p)\lambda_j$. For Hermitian $X$, exchanging indices $i \leftrightarrow j$ gives $q_{1-p} = q_p$. Convexity of the reciprocal together with Eq.~\eqref{eq:appc-rel-order} implies
\begin{equation}
  \begin{aligned}
    0 \le q_p &\le p q_1 + (1-p) q_0,\\
    q_1 = q_0 &= \sum_{i,j} \lambda_j |K_{ij}|^2 = \Tr(H K^2) \le L^2 \Tr H.
  \end{aligned}
  \label{eq:appc-qp-convex}
\end{equation}
Subtracting the two reciprocal denominators at $p$ and $1/2$ and dividing the absolute difference by the reciprocal at $p$ gives
\begin{equation}
  \frac{|p - 1/2|\,|\lambda_i - \lambda_j|}{(\lambda_i + \lambda_j)/2}
  \le 2|p - 1/2|,
\end{equation}
and summing over $(i,j)$ yields
\begin{equation}
  |q_p - q_{1/2}| \le 2|p - 1/2|\,q_p.
  \label{eq:appc-qp-lip}
\end{equation}

For $x > 0$, integrating $(1 + u)^{-1} - (x + u)^{-1}$ over $u \ge 0$ produces $\ln x$. Spectral calculus and differentiation of the matrix inverse therefore give
\begin{equation}
  D\ln H[X] = \int_0^\infty (H + uI)^{-1} X (H + uI)^{-1}\,\dd u.
\end{equation}
Locally on the support the eigenvalues stay above some $\lambda > 0$, so $\|X\|_\infty / (\lambda + u)^2$ dominates the integrand. In the eigenbasis of $H$, the diagonal entries are $X_{ii}/\lambda_i$, giving $\Tr(H D\ln H[X]) = \Tr X$. Consequently, for $f(v) = S_{\ee}(H + vX)$,
\begin{equation}
  f'(0) = -\Tr\bigl[X(\ln H + I)\bigr], \qquad
  -f''(v) = \mathsf{B}(H + vX, X),
\end{equation}
where the BKM quadratic form admits the equivalent representations
\begin{equation}
  \begin{aligned}
    \mathsf{B}(H, X)
    &= \Tr\bigl(X D\ln H[X]\bigr)
     = \sum_{i,j} |X_{ij}|^2 \frac{\ln\lambda_i - \ln\lambda_j}{\lambda_i - \lambda_j}\\
    &= \int_0^1 q_p(H, X)\,\dd p
     = \int_0^\infty g_\tau(H; X)\,\frac{\dd\tau}{1+\tau}.
  \end{aligned}
  \label{eq:appc-bkm-forms}
\end{equation}
Here the divided difference follows by integrating $[(x+u)(y+u)]^{-1}$ via partial fractions; it also equals $\int_0^1 (px + (1-p)y)^{-1}\,\dd p$, with both integrals reducing to $1/x$ at $x = y$. The last identity uses the substitution $p = (1+\tau)^{-1}$, under which $g_\tau = p q_p$ and $\dd\tau/(1+\tau) = -\dd p/p$.

For any $D_1 \ge 0$, both $\Tr(U^* D_1 U)$ and $\Tr(U^* U D_1)$ are nonnegative. Hence Eq.~\eqref{eq:appc-rel-order} bounds $p L_{H+vX} + (1-p) R_{H+vX}$ above and below by $(1 \pm \theta)$ times its value at $v = 0$. Inversion reverses positive definite operator order, as follows by conjugating by the inverse square root of the smaller operator and inverting the resulting eigenvalues. Taking quadratic forms and integrating over $p \in [0, 1]$ gives
\begin{equation}
  \frac{\mathsf{B}(H, X)}{1 + \theta}
  \le \mathsf{B}(H + vX, X)
  \le \frac{\mathsf{B}(H, X)}{1 - \theta}.
  \label{eq:appc-bkm-sandwich}
\end{equation}
For $r_t = |t| > 0$, integrate $f''(\operatorname{sgn}(t)v) - f''(0)$ against $(r_t - v)$ from $0$ to $r_t$. Taking $H = \rho$ and $X = Y$, Eqs.~\eqref{eq:appc-qp-convex} and~\eqref{eq:appc-bkm-sandwich} bound the absolute remainder by
\begin{equation}
  \begin{aligned}
    |R_3(t)|
    &\le \mathsf{B}(\rho, Y) \int_0^{r_t} (r_t - v)\frac{Lv}{1 - Lv}\,\dd v\\
    &\le \frac{L^3}{1 - L r_t}\left(\frac{r_t^3}{2} - \frac{r_t^3}{3}\right)
     = \frac{L^3 |t|^3}{6(1 - L|t|)}.
  \end{aligned}
\end{equation}
At $t = 0$ the remainder vanishes. Because every quantum channel tensored with an identity preserves both the operator order bounds $-L\rho \le Y \le L\rho$ and the trace of the base point, Eq.~\eqref{eq:appc-cubic-rem} holds at either output of any isometry with the same constant $L$. In particular, $\rho \ge (\mu/D)I$ and $\|Y\|_\infty \le \nu/D$ with $\mu > 0$ suffice to take $L = \nu/\mu$ independently of the smallest positive output eigenvalue.
\end{proof}

\begin{remark}[Trace convention and breakdown of uniformity under pointwise renormalization]
\label{rem:trace-renorm}
If $\Tr Y = 0$, the entire segment $\rho + tY$ consists of normalized states; for directions of nonzero trace, Lemma~\ref{lem:cubic-remainder} applies to the unnormalized functional $S_{\ee}$ itself, and the scalar case $\rho = Y = 1$ attains the leading cubic constant $1/6$ at $t = 0$. Renormalizing each point separately along a varying-trace path destroys dimension independence. Indeed, for $0 < p < 1$ with $p \ne 1/2$, take
\begin{equation}
  \begin{aligned}
    \rho &= \operatorname{diag}\!\bigl(p,\, (1-p)I_D/D\bigr),\\
    Y &= \operatorname{diag}\!\bigl(p,\, -(1-p)I_D/D\bigr),
  \end{aligned}
\end{equation}
which satisfies $-\rho \le Y \le \rho$. The renormalized first weight is $p(t) = p(1+t)/[1 + (2p-1)t]$, and the entropy of the renormalized state in nats equals the binary entropy at $p(t)$ plus $(1 - p(t))\ln D$. While the binary entropy term is independent of $D$, expanding the reciprocal in $(1 - p(t))\ln D$ through degree two leaves a cubic remainder
\begin{equation}
  -\frac{2p(1-p)(2p-1)^2 t^3 \ln D}{1 + (2p-1)t}
\end{equation}
that diverges with $\ln D$. All state perturbations used for information differences below have trace zero and a common normalization.
\end{remark}

\subsection{Resolvent--BKM sign reversal and the explicit rational localization window}
\label{app:subsec:localization}

For a fixed pair $(\rho, Y)$, abbreviate $g_\Phi = g_1(\Phi\rho; \Phi Y)$ and $\mathsf{B}_\Phi = \mathsf{B}(\Phi\rho, \Phi Y)$. Both forms are additive over matching diagonal blocks and homogeneous of degree one under simultaneous scaling of the two arguments, directly from their eigenbasis formulas. Tensoring both arguments with a fixed state also leaves each form unchanged, because a basis diagonalizing that state yields scaled blocks whose weights sum to one.

A measure-and-prepare channel measuring an orthogonal label $i$ and preparing $\tau_i$ admits an isometry $\ket{i} \mapsto \ket{v_i}_{BK}\ket{i}_J$, where $\ket{v_i}$ purifies $\tau_i$. On label-diagonal inputs with auxiliary blocks $\rho_i$, the complementary output is $\bigoplus_i \Tr_B(\ket{v_i}\bra{v_i}) \otimes \rho_i$; its quadratic forms on label-diagonal directions equal those of the full label and auxiliary independently of the preparations $\tau_i$. For a random choice of channels with fixed probabilities, recording orthogonal copies of the choice flag at both outputs produces the direct sum of the weighted channels and the direct sum of their weighted complements, since the isometry sums the branch isometries weighted by square roots of probabilities and matched flag copies, and tracing either flag eliminates all cross terms.

\begin{proposition}[Single-point resolvent versus BKM curvature sign reversal]
\label{prop:bkm-counterexample}
Let $X_1 = \bigl(\begin{smallmatrix} 0 & 1 \\ 1 & 0 \end{smallmatrix}\bigr)$, and define two measure-and-prepare channels $\mathcal{W}, \mathcal{V}$ on a binary label preparing $H_\Phi \pm Z_\Phi$, where
\begin{equation}
  \begin{aligned}
    (H_{\mathcal{W}}, Z_{\mathcal{W}}) &= \bigl(I_2/2,\, 7 X_1/32\bigr),\\
    (H_{\mathcal{V}}, Z_{\mathcal{V}}) &= \bigl(\operatorname{diag}(15/16,\, 1/16),\, 3 X_1/16\bigr).
  \end{aligned}
\end{equation}
For the doubly flagged real-rational channel $\mathcal{N} = \frac{1}{2}\mathcal{W} \oplus \frac{1}{2}\mathcal{V}^c$ and the input pair $\rho = I_2/2$, $Y = \operatorname{diag}(1, -1)/2$, one has
\begin{equation}
  \begin{aligned}
    g_{\mathcal{N}} - g_{\mathcal{N}^c}
    &= \left(\frac{7}{32}\right)^2 - \left(\frac{3}{16}\right)^2
     = \frac{13}{1024} > 0,\\
    \mathsf{B}_{\mathcal{N}} - \mathsf{B}_{\mathcal{N}^c}
    &= \frac{49}{512} - \frac{9}{224}\ln 15 < 0.
  \end{aligned}
  \label{eq:appc-bkm-reversal}
\end{equation}
\end{proposition}

\begin{proof}
Each prepared matrix $H_\Phi \pm Z_\Phi$ has trace $1$, with determinants $1/4 - 49/1024 > 0$ for $\mathcal{W}$ and $(15 - 9)/256 > 0$ for $\mathcal{V}$. Real-rational purifications exist by the rational factorization in Appendix~\ref{app:ppt-compiler}. The input pair $(\rho, Y)$ produces $(H_\Phi, Z_\Phi)$ at each preparation channel, while the complementary label contributions cancel between $\mathcal{N}$ and $\mathcal{N}^c$. For $H = \operatorname{diag}(x, 1-x)$ and $Z = y X_1$, the two off-diagonal summands yield $g_1(H; Z) = 2y^2$ and $\mathsf{B}(H, Z) = 2y^2 [\ln x - \ln(1-x)]/(2x - 1)$, with limiting quotient $2$ at $x = 1/2$. Evaluating at $\mathcal{W}$ and $\mathcal{V}$ and multiplying by $1/2$ gives the two expressions in Eq.~\eqref{eq:appc-bkm-reversal}. Integrating the geometric series for $2/(1 - x^2)$ yields $\ln 15 = 2\sum_{j=0}^\infty (7/8)^{2j+1}/(2j+1)$; already the first three terms exceed $343/144 = (49/512)(224/9)$, proving $\mathsf{B}_{\mathcal{N}} - \mathsf{B}_{\mathcal{N}^c} < 0$.
\end{proof}

Proposition~\ref{prop:bkm-counterexample} demonstrates that a strictly positive single-point resolvent gap $g_{\mathcal{N}} - g_{\mathcal{N}^c} > 0$ does not automatically imply a positive BKM curvature difference on the same input. The next lemma overcomes this sign reversal by explicitly localizing the BKM integral around $p = 1/2$ using an auxiliary register of size independent of the original auxiliary dimension $|T|$.

\begin{lemma}[Explicit rational localization window]
\label{lem:rational-localization}
Let $\rho$ be a state on $AT$, let $Y = Y^*$, and suppose that for rational numbers $L \ge 1$ and $0 < a \le 1$,
\begin{equation}
  -L\rho \le Y \le L\rho, \qquad g_{\mathcal{N}} - g_{\mathcal{N}^c} \ge a.
  \label{eq:appc-loc-hyp}
\end{equation}
Define the explicit rational parameters
\begin{equation}
  \begin{gathered}
    n = \left\lceil\left(\frac{8L^2}{a}\right)^2\right\rceil, \qquad
    m = 2n, \qquad
    N_0 = 8n^2,\\
    M = m\,8^n N_0^m, \qquad
    z = \frac{a}{16 m L^3},\\
    \beta = \frac{z^2 a}{8n M^2 (2m + 2)},\\
    b = b(a, L) = \frac{\beta^3}{2^{14}}, \qquad
    c(a, L) = \frac{b}{2} = \frac{\beta^3}{2^{15}}.
  \end{gathered}
  \label{eq:appc-loc-params}
\end{equation}
Then there exists a uniform binary ensemble with auxiliary dimension $(m + 2)|T|$ achieving $\Delta_{\mathcal{N}} \ge b$ bits, and consequently $\Qss(\mathcal{N}) \ge c(a, L) > 0$.
\end{lemma}

\begin{proof}
\textit{Proof strategy.}---We first build a rational weight $\phi(p) = [4p(1-p)]^n / D_0(p)$ whose square concentrates around $p = 1/2$ so tightly that $\int_0^1 \phi(p)^2 d(p)\,\dd p \ge (7a/4)W$, and expand $\phi(p)$ in partial fractions with explicit poles $A_j = 1 + j/N_0$ and bounded residues $c_j$. We next embed those poles and residues into an $(m+2)$-dimensional auxiliary block state $H_z$ and traceless direction $Z$ so that the second-order resolvent expansion of $g_\tau(\Phi H_z; \Phi Z)$ integrates directly to a localized BKM gap $\ge \beta$. Finally, integrating the BKM curvature across a finite segment of half-width $h = \beta/64$ yields a uniform binary ensemble with $\Delta_{\mathcal{N}} \ge b$ bits.

\emph{Step 1: Rational localization weight and partial fractions.}
Set $d(p) = q_p(\mathcal{N}\rho, \mathcal{N}Y) - q_p(\mathcal{N}^c\rho, \mathcal{N}^c Y)$. Since $g_1 = q_{1/2}/2$, Eqs.~\eqref{eq:appc-qp-convex} and~\eqref{eq:appc-qp-lip} at both outputs together with Eq.~\eqref{eq:appc-loc-hyp} give
\begin{equation}
  d(1/2) \ge 2a, \qquad d(p) \ge 2a - 4L^2 |p - 1/2|.
  \label{eq:appc-dp-lip}
\end{equation}
For $1 \le j \le m$, define
\begin{equation}
  \begin{gathered}
    d_j = \frac{j}{N_0}, \qquad A_j = 1 + d_j, \qquad
    D_0(p) = \prod_{j=1}^m (1 + d_j p),\\
    \phi(p) = \frac{[4p(1-p)]^n}{D_0(p)}, \qquad
    W = \int_0^1 \phi(p)^2\,\dd p.
  \end{gathered}
\end{equation}
We have $\sum_{j=1}^m d_j = m(m+1)/(16n^2) = 1/4 + 1/(8n) \le 3/8$. Bounding the exponential series by the geometric series gives
\begin{equation}
  1 \le D_0(p) \le \exp\!\Bigl(\sum_{j=1}^m d_j\Bigr)
  \le \Bigl(1 - \sum_{j=1}^m d_j\Bigr)^{-1}
  \le \frac{8}{5} < 2.
\end{equation}
On the interval $|p - 1/2| \le 1/(4n)$, the squared numerator satisfies $[4p(1-p)]^{2n} \ge (1 - 1/(4n^2))^{2n} \ge 1 - 1/(2n) \ge 1/2$; since this interval has length $1/(2n)$ and $D_0(p)^2 < 4$, we obtain $W \ge 1/(16n)$.

For the probability density proportional to $[4p(1-p)]^{2n}$, symmetry gives mean $1/2$. Integration by parts yields $\int_0^1 p^j (1-p)^k\,\dd p = j!\,k!/(j+k+1)!$ for nonnegative integers by reducing $j$ by one, raising $k$ by one, and multiplying by $j/(k+1)$ until $j = 0$. The second moment of this density is therefore $(2n+1)(2n+2)/[(4n+2)(4n+3)]$ and its central second moment about $1/2$ is $1/[4(4n+3)]$. Dividing by $D_0(p)^2 \in [1, 4)$ cannot increase the unnormalized moment about $1/2$ and retains at least one quarter of the total mass. By Cauchy--Schwarz and Eq.~\eqref{eq:appc-dp-lip},
\begin{equation}
  \begin{aligned}
    \int_0^1 \phi(p)^2 d(p)\,\dd p
    &\ge \left(2a - \frac{4L^2}{\sqrt{4n + 3}}\right) W\\
    &\ge \left(2a - \frac{2L^2}{\sqrt{n}}\right) W
     \ge \frac{7a}{4} W,
  \end{aligned}
  \label{eq:appc-loc-int}
\end{equation}
using $n \ge (8L^2/a)^2$ (no symmetry of $\phi$ is required).

Because the numerator of $\phi(p)/p$ has degree $2n - 1 = m - 1$, canceling the factor $1 + d_j p$ from its denominator and evaluating at $p = -1/d_j$ yields the exact partial-fraction decomposition
\begin{equation}
  \begin{gathered}
    c_j = \frac{(-1)^{n-1} 4^n (1 + d_j)^n}{\prod_{i \ne j} (d_j - d_i)},\\
    \phi(p) = \sum_{j=1}^m \frac{c_j p}{1 + d_j p}
            = \sum_{j=1}^m \frac{c_j}{A_j + \tau},
    \qquad p = (1 + \tau)^{-1}.
  \end{gathered}
  \label{eq:appc-partial-frac}
\end{equation}
Indeed, after clearing denominators in $\phi(p)/p$, the difference of the two sides is a polynomial of degree at most $m - 1$ vanishing at all $m$ distinct points $p = -1/d_j$. Since $1 + d_j \le 2$ and $|d_j - d_i| \ge 1/N_0$ for $i \ne j$, we obtain
\begin{equation}
  |c_j| \le 8^n N_0^{m-1}, \qquad \sum_{j=1}^m |c_j| \le M.
\end{equation}

\emph{Step 2: Auxiliary block-state realization.}
Append an auxiliary register of dimension $m + 2$ indexed by $u, v, 1, \ldots, m$, and set
\begin{equation}
  \begin{gathered}
    D_{\mathrm{w}} = \operatorname{diag}(1, 1, A_1, \ldots, A_m),\\
    J_{uj} = J_{ju} = 1, \qquad K_{vj} = K_{jv} = \frac{c_j}{M}
    \quad (1 \le j \le m),
  \end{gathered}
\end{equation}
with all other entries of $J$ and $K$ zero. Each of $J, K$ couples one basis vector to a vector on the $m$ remaining indices, so its nonzero eigenvalues are $\pm$ the Euclidean norm of that vector; thus $\|J\|_\infty = \sqrt{m} \le m$ and $\|K\|_\infty = \|c\|_2/M \le 1$. Define
\begin{equation}
  \begin{gathered}
    H_0 = D_{\mathrm{w}} \otimes \rho, \qquad
    H_z = H_0 + z J \otimes Y, \qquad
    Z = K \otimes \rho,\\
    T_z = \Tr H_z = m + 2 + \frac{m(m+1)}{16n^2} \le 2m + 2.
  \end{gathered}
\end{equation}
Both $J$ and $K$ are traceless, so $\Tr Z = 0$ and the formula for $T_z$ holds even if $\Tr Y \ne 0$. Conjugating by $H_0^{-1/2}$ and using $D_{\mathrm{w}} \ge I$ gives
\begin{equation}
  \begin{gathered}
    \delta = z m L = \frac{a}{16 L^2} \le \frac{1}{16},\\
    (1 - \delta)H_0 \le H_z \le (1 + \delta)H_0,\\
    -H_0 \le Z \le H_0, \qquad
    -2 H_z \le Z \le 2 H_z,
  \end{gathered}
  \label{eq:appc-hz-bounds}
\end{equation}
where the final inequality uses $(1 - \delta)^{-1} \le 2$.

Fix $\Phi \in \{\mathcal{N}, \mathcal{N}^c\}$, write $H = \Phi\rho$ and $X = \Phi Y$, and compress to $\supp H$. For each $\tau \ge 0$, define the superoperators
\begin{equation}
  \begin{aligned}
    \mathsf{A} &= L_{D_{\mathrm{w}} \otimes H} + \tau R_{D_{\mathrm{w}} \otimes H}, &
    \mathsf{D} &= L_{J \otimes X} + \tau R_{J \otimes X},\\
    V_0 &= K \otimes H, &
    U_0 &= \mathsf{A}^{-1} V_0.
  \end{aligned}
\end{equation}
Writing $D_i$ for the diagonal entries of $D_{\mathrm{w}}$, the block equation $D_i H (U_0)_{ij} + \tau D_j (U_0)_{ij} H = K_{ij} H$ has the unique solution $(U_0)_{ij} = K_{ij} I / (D_i + \tau D_j)$, because every scalar denominator in an eigenbasis of $H$ is strictly positive. Applying the resolvent identity twice yields
\begin{equation}
  (\mathsf{A} + z\mathsf{D})^{-1}
  = \mathsf{A}^{-1} - z \mathsf{A}^{-1}\mathsf{D}\mathsf{A}^{-1}
    + z^2 \mathsf{A}^{-1}\mathsf{D}(\mathsf{A} + z\mathsf{D})^{-1}\mathsf{D}\mathsf{A}^{-1},
\end{equation}
and hence
\begin{equation}
  \begin{aligned}
    g_\tau(\Phi H_z; \Phi Z)
    &= \langle V_0, U_0\rangle - z\langle U_0, \mathsf{D}U_0\rangle\\
    &\quad + z^2 \langle \mathsf{D}U_0, (\mathsf{A} + z\mathsf{D})^{-1} \mathsf{D}U_0\rangle.
  \end{aligned}
  \label{eq:appc-gtau-exp}
\end{equation}
The leading term $\langle V_0, U_0\rangle = \sum_{i,j} |K_{ij}|^2 \Tr(H)/(D_i + \tau D_j)$ is identical for $\Phi = \mathcal{N}$ and $\Phi = \mathcal{N}^c$. In $(J \otimes X)U_0$ only the path $u \to j \to v$ contributes, while in $\tau U_0 (J \otimes X)$ only $v \to j \to u$ contributes. Using Eq.~\eqref{eq:appc-partial-frac}, the only possibly nonzero blocks of $\mathsf{D}U_0$ are
\begin{equation}
  \begin{aligned}
    (\mathsf{D}U_0)_{uv}
    &= \frac{X}{M}\sum_{j=1}^m \frac{c_j}{A_j + \tau} = \frac{\phi(p)}{M} X,\\
    (\mathsf{D}U_0)_{vu}
    &= \frac{X}{M}\sum_{j=1}^m \frac{\tau c_j}{1 + \tau A_j} = \frac{\phi(1-p)}{M} X.
  \end{aligned}
\end{equation}
These two blocks are orthogonal to the block support of $U_0$, so the linear term $-z\langle U_0, \mathsf{D}U_0\rangle$ vanishes identically.

On the $(u,v)$ and $(v,u)$ blocks, $\mathsf{A}$ acts as $L_H + \tau R_H$. Replacing $(\mathsf{A} + z\mathsf{D})^{-1}$ in Eq.~\eqref{eq:appc-gtau-exp} by $\mathsf{A}^{-1}$ yields $(z^2/M^2)[\phi(p)^2 + \phi(1-p)^2] g_\tau(H; X)$. By Eq.~\eqref{eq:appc-bkm-forms} and $q_{1-p} = q_p$, integrating this expression against $\dd\tau/(1+\tau)$ produces $2z^2 I_\Phi / M^2$, where
\begin{equation}
  I_\Phi = \int_0^1 \phi(p)^2 q_p(H, X)\,\dd p, \qquad 0 \le I_\Phi \le L^2 W.
\end{equation}
By Eq.~\eqref{eq:appc-hz-bounds}, $(1 - \delta)\mathsf{A} \le \mathsf{A} + z\mathsf{D} \le (1 + \delta)\mathsf{A}$. Inversion bounds the nonnegative quadratic integral on each channel separately; taking the lower bound on $\mathcal{N}$ and the upper bound on $\mathcal{N}^c$ gives
\begin{equation}
  \begin{aligned}
    \frac{I_{\mathcal{N}}}{1 + \delta} - \frac{I_{\mathcal{N}^c}}{1 - \delta}
    &\ge I_{\mathcal{N}} - I_{\mathcal{N}^c} - \frac{2 L^2 \delta}{1 - \delta} W\\
    &\ge \left(\frac{7}{4} - \frac{2}{15}\right) a W > a W,
  \end{aligned}
\end{equation}
by Eq.~\eqref{eq:appc-loc-int} and $\delta = a/(16 L^2) \le 1/16$. Dividing both base and direction by $T_z$ divides the quadratic form by $T_z$. Setting $\widehat{\rho} = H_z/T_z$ and $\widehat{Y} = Z/T_z$ and canceling the common leading term in Eq.~\eqref{eq:appc-gtau-exp} gives
\begin{equation}
  \begin{aligned}
    \mathsf{B}(\mathcal{N}\widehat{\rho}, \mathcal{N}\widehat{Y})
    &- \mathsf{B}(\mathcal{N}^c\widehat{\rho}, \mathcal{N}^c\widehat{Y})\\
    &\ge \frac{2 z^2 a W}{M^2 T_z}
     \ge \frac{z^2 a}{8n M^2 (2m + 2)} = \beta.
  \end{aligned}
  \label{eq:appc-bkm-beta}
\end{equation}

\emph{Step 3: Finite midpoint difference.}
By Eq.~\eqref{eq:appc-loc-params}, $0 < \beta < 1$. Set $h = \beta/64$, $\rho(v) = \widehat{\rho} + v\widehat{Y}$, and $\rho_\pm = \rho(\pm h)$. By Eq.~\eqref{eq:appc-hz-bounds} and $\Tr Z = 0$, $\rho(v)$ is a valid density matrix for $|v| \le h$ satisfying $-2\widehat{\rho} \le \widehat{Y} \le 2\widehat{\rho}$. Each output BKM form at $v = 0$ is at most $4$ by Eq.~\eqref{eq:appc-qp-convex} with $L = 2$. By Eq.~\eqref{eq:appc-bkm-sandwich}, the BKM difference across $[-h, h]$ deviates from its value at $v = 0$ by at most $(4 + 4)\frac{2h}{1 - 2h} \le 32h = \beta/2$. Thus $F_0(v) = S_{\ee}(\mathcal{N}\rho(v)) - S_{\ee}(\mathcal{N}^c\rho(v))$ satisfies $-F_0''(v) \ge \beta/2$ on $[-h, h]$. Integrating twice cancels the linear terms and yields
\begin{equation}
  \begin{aligned}
    F_0(0) &- \frac{1}{2}\bigl(F_0(h) + F_0(-h)\bigr)\\
    &= \frac{1}{2}\int_{-h}^h (h - |v|)\bigl(-F_0''(v)\bigr)\,\dd v
     \ge \frac{h^2 \beta}{4} = \frac{\beta^3}{2^{14}} = b.
  \end{aligned}
\end{equation}
Equivalently, Lemma~\ref{lem:cubic-remainder} bounds the same midpoint difference below by $h^2\beta/2 - 2(2h)^3/[6(1 - 2h)] \ge h^2\beta/4$ since $h = \beta/64$ and $1 - 2h \ge 1/2$. Converting from nats to bits divides by $\ln 2 < 1$, so Eqs.~\eqref{eq:appc-midpoint} and~\eqref{eq:appc-qss-identity} yield $\Delta_{\mathcal{N}} \ge b$ bits and $\Qss(\mathcal{N}) \ge b/2 = c(a, L)$ with auxiliary dimension $(m + 2)|T|$.
\end{proof}

\begin{remark}[Explicit $1500$-term exact integer finite difference for Proposition~\ref{prop:bkm-counterexample}]
\label{rem:1500-term}
The sign reversal in Proposition~\ref{prop:bkm-counterexample} can also be resolved directly by a compact localization window tuned to those matrices. Take $n = 1$, $m = 2$ (so $N_0 = 8$, $A_1 = 9/8$, $A_2 = 5/4$, $c_1 = -36$, $c_2 = 40$), and set $M = 76$, $z = 3/50$, and $h = 13/100$; then $K_{vj} = (-9, 10)_j/19$ and $T_z = 35/8$. For $\Phi \in \{\mathcal{W}, \mathcal{V}\}$ and $t \in \{0, h\}$, define
\begin{equation}
  A_{\Phi, t} = D_{\mathrm{w}} \otimes H_\Phi + z J \otimes Z_\Phi + t K \otimes H_\Phi.
\end{equation}
At the input, replacing $(H_\Phi, Z_\Phi)$ by $(\rho, Y)$ gives an operator sandwiched between $(1 - 2z - h)H_0$ and $(1 + 2z + h)H_0$ for either sign of $t$, since $L = 1$, $\|J\| \le 2$, and $\|K\| \le 1$; the same bounds hold at each output. Conjugating by a sign flip on the basis index $v$ reverses $t$, so the two endpoints $t = \pm h$ are isospectral. The inputs remain diagonal in the original label; for each complementary preparation channel, the entropy is the joint label-and-auxiliary entropy plus the label-weighted average of fixed preparation entropies, where the latter is affine in the input and the former is common to both branches. Hence the midpoint difference in nats equals
\begin{equation}
  \begin{aligned}
    \frac{1}{2}\Bigl[
      &S_{\ee}(A_{\mathcal{W},0}/T_z) - S_{\ee}(A_{\mathcal{W},h}/T_z)\\
      &- S_{\ee}(A_{\mathcal{V},0}/T_z) + S_{\ee}(A_{\mathcal{V},h}/T_z)
    \Bigr].
  \end{aligned}
\end{equation}
For all four matrices $A$, the smallest eigenvalue is at least $(1 - 2z - h)/16 \ge 1/25$ and the largest is at most $(1 + 2z + h)(5/4)(15/16) \le 49/25$, so $\|I - A\| \le 24/25$. Expanding $-\ln A$ yields
\begin{equation}
  \begin{aligned}
    S_{\ee}(A/T_z) - \ln T_z
    &= \sum_{j=1}^{1500} \frac{\Tr\bigl[A(I - A)^j\bigr]}{T_z j} + R,\\
    |R| &\le \frac{25}{1501}\left(\frac{24}{25}\right)^{1501} < 10^{-28},
  \end{aligned}
\end{equation}
since $|\Tr[A(I-A)^j]|/T_z \le (24/25)^j$ and the remaining geometric series has ratio $24/25$. For an exact integer enclosure, let $q$ be the least common denominator of the entries of $A$, set $R_0 = qA$ and $R_j = R_{j-1}(qI - R_0)$, and sum the integers
\begin{equation}
  \left\lfloor \frac{8 \cdot 10^{27}\,\Tr R_j}{35 j q^{j+1}} \right\rfloor,
  \qquad 1 \le j \le 1500.
\end{equation}
In the displayed order $(\mathcal{W},0)$, $(\mathcal{W},h)$, $(\mathcal{V},0)$, $(\mathcal{V},h)$, these four integer sums are
\begin{equation}
  \begin{array}{r}
    598815770805747287131053310,\\
    597041879285245042594670474,\\
    139420247560689375380342703,\\
    137646356066150580379663314.
  \end{array}
\end{equation}
Their signed sum is $25963449535703447$. Dividing by $2 \cdot 10^{27}$, the two positive and two negative floor roundings contribute absolute error at most $1500 \cdot 10^{-27}$, and the four series truncations contribute at most $2 \cdot 10^{-28}$. The midpoint difference is therefore rigorously enclosed in $[1298172476785,\, 1298172476786] \times 10^{-23}$ nats, strictly above zero.
\end{remark}

\subsection{Maximally entangled witness, unamplified upper bound, and tensor amplification}
\label{app:subsec:amplification}

\subsubsection{Effective game hypothesis and synchronous-to-maximally-entangled extraction}

A finite rational nonlocal game $G = (X, Y, A, B, \pi, V)$ consists of nonempty finite question and answer sets, a rational distribution $\pi$ on $X \times Y$, and rational acceptance probabilities $V(x, y, a, b) \in [0, 1]$. Its finite-dimensional tensor-product value is
\begin{equation}
  \begin{aligned}
    \omega^*(G) &= \omega_q(G)\\
    &= \sup_{\psi, M, N} \sum_{x, y, a, b} \pi(x, y) V(x, y, a, b)\\
    &\qquad\qquad\qquad \times \bra{\psi} M_{xa} \otimes N_{yb} \ket{\psi},
  \end{aligned}
  \label{eq:appc-omega-star}
\end{equation}
ranging over finite-dimensional unit vectors $\ket{\psi}$ and local POVMs $\{M_{xa}\}_a$, $\{N_{yb}\}_b$ (mixed states are subsumed by purification). When $X = Y$ and $A = B$, a strategy is synchronous if unequal answers occur with probability zero on every equal-question pair; let $\omega_{\mathrm{syn}}^*(G)$ denote the supremum over finite-dimensional synchronous strategies.

Theorem~\ref{thm:qss-additive} uses the maximally entangled / synchronous completeness formulation of $\mathrm{MIP}^* = \mathrm{RE}$~\cite{JNVWY2020,MNY2022}: an effective reduction mapping a Turing machine and input to a finite rational game $G$ satisfying
\begin{equation}
  \begin{aligned}
    \text{halting (YES)} &\quad\Longrightarrow\quad \omega_{\mathrm{syn}}^*(G) = 1,\\
    \text{nonhalting (NO)} &\quad\Longrightarrow\quad \omega^*(G) \le \frac{1}{2},
  \end{aligned}
  \label{eq:appc-game-gap}
\end{equation}
where soundness in the second line ranges over \emph{all} finite-dimensional tensor-product strategies, and in the first line it suffices to assume the existence of a finite-dimensional maximally entangled strategy of score $> 63/64$ on the original constant-gap game before any change to its question law (implied directly by perfect finite PCC completeness in Ref.~\cite{JNVWY2020}, Theorem~12.6, or by synchronous completeness~\cite{MNY2022}).

To extract the maximally entangled completeness witness directly from either perfect finite PCC completeness (Ref.~\cite{JNVWY2020}, Definitions~5.9--5.11 and Theorem~12.6) or synchrony, select a finite-dimensional strategy of score $> 63/64$ (with value~$1$ in the PCC case), purify its state to $\ket{\psi}$, and locally dilate the finitely many POVMs to projective measurements on common enlarged local spaces. Explicitly, the map $w \mapsto \sum_a \sqrt{M_{xa}} w \otimes \ket{a}$ is isometric because $\sum_a M_{xa} = I$; extending this isometry for each $x$ from the fixed-ancilla subspace to a unitary and conjugating coordinate projections yields local projections preserving all joint probabilities, and the same construction applies to $N_{yb}$. In the PCC case, each local projector $M$ satisfies $M S_0 = S_0 M^{\mathsf{T}}$ for the amplitude matrix $S_0$ in the common bases; in the synchronous case, for any equal question and answer with local projections $P$ and $Q$, synchrony gives
\begin{equation}
  \|(P \otimes I - I \otimes Q)\psi\|^2
  = \bigl\langle P \otimes (I - Q) + (I - P) \otimes Q \bigr\rangle_\psi = 0,
\end{equation}
so writing the amplitudes of $\ket{\psi}$ in Schmidt bases as a rectangular diagonal matrix $S_0$ yields $P S_0 = S_0 Q^{\mathsf{T}}$. In either case, multiplying by $S_0^*$ and taking the adjoint shows that Alice's projectors commute with $S_0 S_0^*$ and Bob's transposed projectors commute with $S_0^* S_0$. Thus every projection preserves the paired nonzero singular-value subspaces of each amplitude $\lambda$ of multiplicity $D$. On each such singular-value block the normalized state is
\begin{equation}
  \begin{gathered}
    \Omega_D = D^{-1/2}\sum_{j=1}^D \ket{j, j},\\
    \langle M \otimes N\rangle_{\Omega_D} = D^{-1}\Tr(M N^{\mathsf{T}}).
  \end{gathered}
\end{equation}
Because the original score is the convex combination of block scores with weights $D\lambda^2$ summing to $1$, some Schmidt block achieves score $> 63/64$. Neither attainment of the supremum nor any computable upper bound on $D$ is required.

\subsubsection{Maximally entangled completeness witness with \texorpdfstring{$D$}{D}-independent relative norm}

Recall from Appendix~\ref{app:ppt-compiler} the disjoint label set $\mathcal{I} = (X \times A) \sqcup (Y \times B) \sqcup \{+, -\}$ of size $k = |X||A| + |Y||B| + 2$ on Hilbert space $A_0$, together with the game-dependent rational parameters (subscripted with $0$ here to avoid collision with the localization parameter $m = 2n$ of Lemma~\ref{lem:rational-localization})
\begin{equation}
  \begin{gathered}
    u = |X|, \qquad v = |Y|, \qquad m_0 = k + u + v + 2,\\
    C_0 = 512 m_0^4, \qquad K_0 = 4 C_0^2,\\
    r = \frac{1}{256\bigl(1 + K_0(u + v)\bigr)}.
  \end{gathered}
  \label{eq:appc-game-params}
\end{equation}
For arbitrary positive definite matrices $\rho_i > 0$ ($i \in \mathcal{I}$) on a common auxiliary space, define $\sigma = \sum_i \rho_i$, $\mathsf{H} = L_\sigma + R_\sigma$, $P_i = \mathsf{H}^{-1/2} L_{\rho_i} \mathsf{H}^{-1/2}$, $Q_i = \mathsf{H}^{-1/2} R_{\rho_i} \mathsf{H}^{-1/2}$, $S_1 = \sum_i P_i$, $T_1' = \sum_i Q_i = I - S_1$, $D_1 = S_1 - I/2$, $P_x = \sum_a P_{xa}$, $Q_y = \sum_b Q_{yb}$, $w_{xyab} = \pi(x, y) V(x, y, a, b)$, and the game polynomial $H_G$ of Appendix~\ref{app:ppt-compiler}:
\begin{equation}
  \begin{aligned}
    \mathcal{L}_{\mathrm{pen}}
    &= D_1^2 + \sum_x \bigl(P_x - I/(4u)\bigr)^2
       + \sum_y \bigl(Q_y - I/(4v)\bigr)^2\\
    &\quad + \sum_{x,a} P_{xa} D_1^2 P_{xa}
           + \sum_{y,b} Q_{yb} D_1^2 Q_{yb},\\
    H_G &= 16uv \sum_{x,y,a,b} w_{xyab}\operatorname{Re}(P_{xa} Q_{yb})
           - \frac{3}{4} I - K_0 \mathcal{L}_{\mathrm{pen}},
  \end{aligned}
  \label{eq:appc-hg}
\end{equation}
under row vectorization $\operatorname{vec} Z = \sum_{\alpha,\beta} Z_{\alpha\beta}\ket{\alpha, \beta}$, where $L_M = M \otimes I$ and $R_N = I \otimes N^{\mathsf{T}}$.

\begin{lemma}[Maximally entangled completeness witness]
\label{lem:me-game-poly}
In the NO case of Eq.~\eqref{eq:appc-game-gap}, $H_G \le -3I/16$ for all positive definite blocks $\{\rho_i\}_{i \in \mathcal{I}}$ on every finite auxiliary space. In the YES case, given any maximally entangled strategy of local dimension $D$ and score $> 63/64$, the block-diagonal input $\rho = \bigoplus_i \rho_i$ and Hermitian perturbation $Y = \bigoplus_i Y_i$ (hereafter $Y = \bigoplus_i Y_i$ denotes the Hermitian perturbation operator, distinct from Bob's question set $Y$ in $G = (X, Y, A, B, \pi, V)$) defined on one copy of the local space $\mathbb{C}^D$ by
\begin{equation}
  \begin{gathered}
    R^0_{xa} = \frac{M_{xa}}{2u}, \qquad
    R^0_{yb} = \frac{N_{yb}^{\mathsf{T}}}{2v}, \qquad
    R^0_+ = R^0_- = 0,\\
    R_i = (1 - r) R^0_i + \frac{r}{k} I_D, \qquad
    \rho_i = \frac{R_i}{D},\\
    Y_\pm = \pm\frac{I_D}{2D}, \qquad
    Y_i = 0 \quad (i \ne +, -),
  \end{gathered}
  \label{eq:appc-yes-witness}
\end{equation}
satisfy $\Tr\rho = 1$, $\sigma = I_D/D$, $\sum_i Y_i = 0$, $\langle H_G\rangle_{\Omega_D} > 3/16$, and the $D$-independent normalization and relative bounds
\begin{equation}
  \begin{gathered}
    \eta = \mathsf{H}^{-1/2}\operatorname{vec}(Y_+ - Y_-) = \frac{\Omega_D}{\sqrt{2}}, \qquad
    L = \frac{k}{2r},\\
    -L\rho \le Y \le L\rho, \qquad
    g_{\mathrm{full}} = g_1(\rho; Y) = \frac{k}{4r} = L\|\eta\|^2.
  \end{gathered}
  \label{eq:appc-yes-norm}
\end{equation}
\end{lemma}

\begin{proof}
The NO bound $H_G \le -3I/16$ on arbitrary finite auxiliary spaces is proved in Appendix~\ref{app:ppt-compiler}. For the YES witness in Eq.~\eqref{eq:appc-yes-witness}, the two data families $\{R^0_{xa}\}$ and $\{R^0_{yb}\}$ each sum to $I_D/2$ before mixing. Hence $\sigma = \sum_i \rho_i = I_D/D$, $\Tr\rho = 1$, $\sum_i Y_i = 0$, $\mathsf{H} = (2/D)I$, $S_1 = T_1' = I/2$, $P_i = L_{R_i}/2$, and $Q_i = R_{R_i}/2$. Before mixing, the factors $1/(4u)$ and $1/(4v)$ cancel $16uv$ in Eq.~\eqref{eq:appc-hg}, yielding $\Tr(M_{xa} N_{yb}^{\mathsf{T}})/D$ on $\xi = \Omega_D$. After mixing, all additional cross terms are nonnegative because left and right multiplications by positive semidefinite matrices commute. The $D_1$ penalties vanish identically, and each question sum differs from its target by a scalar multiple of the identity of norm at most $r$, namely $r(|A|/(2k) - 1/(4u))$ and $r(|B|/(2k) - 1/(4v))$. Since $2r \le 1/128$ and $K_0(u + v)r^2 \le 1/65536$,
\begin{equation}
  \begin{aligned}
    \langle H_G\rangle_{\Omega_D}
    &\ge (1 - r)^2 \frac{63}{64} - \frac{3}{4} - K_0(u + v) r^2\\
    &\ge \frac{63}{64} - \frac{1}{128} - \frac{3}{4} - \frac{1}{65536} > \frac{3}{16}.
  \end{aligned}
  \label{eq:appc-yes-hg}
\end{equation}
Finally, $\operatorname{vec}(Y_+ - Y_-) = \operatorname{vec}(I_D/D) = D^{-1/2}\Omega_D$, so $\eta = (2/D)^{-1/2} D^{-1/2} \Omega_D = \Omega_D/\sqrt{2}$ with $\|\eta\|^2 = 1/2$. On the two probe labels, $\rho_\pm = r I_D/(kD)$ and $Y_\pm = \pm I_D/(2D)$, giving the exact relative bound $-L\rho \le Y \le L\rho$ with $L = k/(2r)$. Each probe label contributes $D(1/(2D))^2 / [2r/(kD)] = k/(8r)$ to $g_1(\rho; Y)$, so $g_{\mathrm{full}} = k/(4r) = L\|\eta\|^2$.
\end{proof}

\begin{remark}[Role of maximally entangled completeness]
\label{rem:sqrt-d-lmax}
For a general pure strategy with Schmidt probabilities $\lambda_i$ on a support of dimension $D$, replacing the probe perturbations in Eq.~\eqref{eq:appc-yes-witness} by $\pm\operatorname{diag}(\sqrt{\lambda_i})/(2\sqrt{D})$ produces the strategy vector divided by $\sqrt{2}$ in $\eta$, but its relative norm is $L\sqrt{D\lambda_{\max}}$. Already when $\lambda_1 = 1/2$ and the remaining weight $1/2$ is spread uniformly over $D - 1$ indices, $\sqrt{D\lambda_{\max}}$ grows unboundedly with $D$. Thus the bare assumption $\omega^*(G) = 1$ yields no dimension-independent relative bound $L$ by this argument; this is precisely where maximally entangled completeness enters Theorem~\ref{thm:qss-additive}.
\end{remark}

\subsubsection{Dimension-independent YES gap for \texorpdfstring{$\PG$}{P\_G} and unamplified upper bound}

We apply the exact real-rational compiler and Sylvester--Hadamard PPT shield constructed in Appendix~\ref{app:ppt-compiler}. Writing $A_* = \sum_\ell |\alpha_\ell|$ for the absolute coefficient sum of the compressed-inverse approximation $\|\sum_\ell \alpha_\ell \mathcal{R}_\ell - H_G\| < 1/32$ (with $0 \le \mathcal{R}_\ell \le 4I$), the game-dependent rational parameters (subscripted to avoid conflict with Lemma~\ref{lem:rational-localization}) are
\begin{equation}
  \begin{gathered}
    T_0 = 2(1 + A_*), \quad p_\ell = \frac{|\alpha_\ell|}{T_0}, \quad
    \sum_\ell p_\ell = \frac{1}{2} - \frac{1}{T_0},\\
    a_0 = \frac{1}{64}, \quad b_0 = \frac{1}{65536 T_0}, \quad
    \gamma = 4 b_0, \quad \kappa = \frac{2 a_0 b_0^2}{T_0}.
  \end{gathered}
  \label{eq:appc-compiler-params}
\end{equation}
Each branch preparation channel $\mathcal{D}_\ell$ prepares states $\tau_{\ell i}$ of output dimension at most $7$ obeying $(1 - \gamma)\tau_{\ell i}^0 \le \tau_{\ell i} \le (1 + \gamma)\tau_{\ell i}^0$, where $\tau_{\ell +}^0 = \tau_{\ell -}^0$ so $\mathcal{D}_\ell^0$ is a postprocessing of the probe-merged label channel $\mathcal{D}_{\mathrm{lab}}$. Combining the positive-coefficient branches in $\mathcal{W}$, the negative-coefficient branches and the weight-$1/2$ copy of $\mathcal{D}_{\mathrm{lab}}$ in $\mathcal{V}$, placing a fixed scalar state $[1]$ on every flag unused by $\mathcal{W}$ or $\mathcal{V}$ (including the weight-$1/2$ flag in $\mathcal{W}$), and padding the remaining weight $1/T_0$ with a fixed constant preparation $\mathcal{D}_{\mathrm{const}}$ yields the doubly flagged intermediate channel $\mathcal{N}_G = \frac{1}{2}\mathcal{W} \oplus \frac{1}{2}\mathcal{V}^c$. Padding rational purifications $\ket{v_i}_{CK}$ of $\mathcal{V}$ to a common purifying dimension $l = |K|$, we choose the first power $d = 4^j$ ($j \ge 1$) satisfying
\begin{equation}
  s = \frac{(k - 1)l}{d} < 1, \qquad
  s\left(3 + \frac{k}{r}\right)\frac{k}{2r} < \frac{\kappa}{16},
  \label{eq:appc-shield-s}
\end{equation}
set $U = (\mathbb{C}^d)^{\otimes k}$ of dimension $D_* = d^k$, and define the real-rational PPT channel on input $A = A_0 U$ as in Appendix~\ref{app:ppt-compiler}:
\begin{equation}
  \PG = \frac{\mathcal{W}' \oplus (\mathcal{B}_1 + s\Lerr)}{2 + s},
  \label{eq:appc-pg-def}
\end{equation}
where $\mathcal{W}' = \mathcal{W} \circ \Tr_U$, $\mathcal{B}_1 = \mathcal{T}_1^c$ is the Hadamard-shielded complement of the $\mathcal{V}$-dilation $\mathcal{T}_1$, and $\Lerr$ is the wrong-label PPT repair channel. As proved in Appendix~\ref{app:ppt-compiler}, $\PG$ is real-rational and PPT (so $Q(\PG) = 0$ always), and in the NO case $\mathcal{W} \preceq \mathcal{V}$ and $\PG \preceq \PG^c$, giving
\begin{equation}
  \Qss(\PG) = \Qss(\mathcal{N}_G) = 0 \qquad \text{in NO}.
  \label{eq:appc-no-zero}
\end{equation}

In the YES case, evaluate first the unshielded channels on the maximally entangled witness $(\rho, Y)$ of Lemma~\ref{lem:me-game-poly}. Because $\sum_i Y_i = 0$ and $Y_+ + Y_- = 0$, the centering correction of Appendix~\ref{app:ppt-compiler} vanishes and the probe-merged resolvent value is $q = g_1(\mathcal{D}_{\mathrm{lab}}\rho; \mathcal{D}_{\mathrm{lab}}Y) = 0$. Moreover, $\rho_+ = \rho_-$ cancels the opposite off-diagonal blocks of $\tau_{\ell +}$ and $\tau_{\ell -}$ in the true output background, so there is no $(1 \pm \gamma)$ distortion and
\begin{equation}
  \begin{aligned}
    g_{\mathcal{W}} - g_{\mathcal{V}}
    &= \kappa\left\langle\eta, \sum_\ell \alpha_\ell \mathcal{R}_\ell \eta\right\rangle\\
    &\ge \kappa\left(\frac{3}{16} - \frac{1}{32}\right)\|\eta\|^2
     \ge \frac{\kappa}{8}\|\eta\|^2 = \frac{\kappa}{16},
  \end{aligned}
  \label{eq:appc-yes-wv}
\end{equation}
by Eqs.~\eqref{eq:appc-yes-norm} and~\eqref{eq:appc-yes-hg}. (For $\mathcal{N}_G$, complementary label terms cancel, yielding $g_{\mathcal{N}_G} - g_{\mathcal{N}_G^c} = \frac{1}{2}(g_{\mathcal{W}} - g_{\mathcal{V}}) \ge \kappa/32$.)

Now tensor $(\rho, Y)$ with $I_U/D_*$ as an input to $\PG$. Tensoring with a fixed state leaves the relative bound $L = k/(2r)$ and the input value $g_{\mathrm{full}} = k/(4r) = L\|\eta\|^2$ unchanged. At the receiver $\mathcal{W}'$ gives $g_{\mathcal{W}}$, while its complement retains the discarded shield in a fixed state and the full label with fixed conditional states, contributing $g_{\mathrm{full}}$. For $\mathcal{T}_1$, conditioning on any input label $i$ leaves $U'Z'$ in the fixed maximally mixed state $I_{U'Z'}/D_*^2$ both before and after $O_i$, independent of $C$, so $g_{\mathcal{T}_1} = g_{\mathcal{V}}$.

Write $\Psi = \mathcal{B}_1 + s\Lerr$ for the unnormalized second branch, with environment dilation $\Psi^c$ formed by placing the dilations of $\mathcal{B}_1$ and $\Lerr$ in orthogonal environment summands with amplitudes $1$ and $\sqrt{s}$ and tracing the receiver. For each fixed input label $i$, the outputs of $\mathcal{B}_1$ and $\Lerr$ have orthogonal $J$ supports ($J = i$ versus $J \ne i$), so all off-diagonal environment blocks vanish after tracing the receiver on label-diagonal inputs and directions. By homogeneity and data processing of $g_1$ (Appendix~\ref{app:ppt-compiler}),
\begin{equation}
  g_{\Psi^c} = g_{\mathcal{T}_1} + s g_{\Lerr^c}
  \le g_{\mathcal{V}} + s g_{\mathrm{full}}.
  \label{eq:appc-psi-comp}
\end{equation}
At the receiver of $\Psi$, discarding all registers except $J$ and the auxiliary yields label blocks
\begin{equation}
  \begin{aligned}
    \widetilde{\rho}_i &= \rho_i + \frac{s}{k - 1}(\sigma - \rho_i)
                         \le \left(1 + \frac{sk}{r}\right)\rho_i,\\
    \widetilde{Y}_i &= Y_i + \frac{s}{k - 1}\sum_{j \ne i} Y_j
                      = \left(1 - \frac{s}{k - 1}\right) Y_i,
  \end{aligned}
\end{equation}
using $\sigma = I_D/D$, $\rho_i \ge (r/k)\sigma$, $k \ge 2$, and $\sum_i Y_i = 0$. Data processing and inverse operator order reversal give
\begin{equation}
  g_\Psi \ge \frac{(1 - s/(k - 1))^2}{1 + sk/r}\,g_{\mathrm{full}}
         \ge \left[1 - s\left(2 + \frac{k}{r}\right)\right] g_{\mathrm{full}},
  \label{eq:appc-psi-rec}
\end{equation}
where the second step uses $1 - (1 - x)^2/(1 + y) = (2x - x^2 + y)/(1 + y) \le 2x + y$ for $x = s/(k - 1) \in [0, 1)$ and $y = sk/r \ge 0$. Combining Eqs.~\eqref{eq:appc-yes-norm}, \eqref{eq:appc-shield-s}, \eqref{eq:appc-yes-wv}, \eqref{eq:appc-psi-comp}, and~\eqref{eq:appc-psi-rec} across the orthogonal outer flags of Eq.~\eqref{eq:appc-pg-def} yields
\begin{equation}
  \begin{aligned}
    (2 + s)(g_{\PG} - g_{\PG^c})
    &= g_{\mathcal{W}} - g_{\mathrm{full}} + g_\Psi - g_{\Psi^c}\\
    &\ge g_{\mathcal{W}} - g_{\mathcal{V}}
         - s\left(3 + \frac{k}{r}\right) g_{\mathrm{full}}\\
    &\ge \left[\frac{\kappa}{8} - s\left(3 + \frac{k}{r}\right)L\right]\|\eta\|^2\\
    &> \frac{\kappa}{16}\cdot\frac{1}{2} = \frac{\kappa}{32}.
  \end{aligned}
\end{equation}
Because $2 + s < 3$, both $\PG$ and $\mathcal{N}_G$ satisfy Eq.~\eqref{eq:appc-loc-hyp} of Lemma~\ref{lem:rational-localization} with the common computable rational parameters
\begin{equation}
  a = \frac{\kappa}{96}, \qquad L = \frac{k}{2r},
  \label{eq:appc-common-aL}
\end{equation}
which obey $0 < a \le 1$ and $L \ge 1$ by Eqs.~\eqref{eq:appc-game-params} and~\eqref{eq:appc-compiler-params}. Substituting Eq.~\eqref{eq:appc-common-aL} into Eq.~\eqref{eq:appc-loc-params} of Lemma~\ref{lem:rational-localization} establishes the $D$-independent positive lower bound
\begin{equation}
  \Qss(\PG) \ge c(G) = \frac{\beta^3}{2^{15}} > 0, \qquad
  \Qss(\mathcal{N}_G) \ge c(G)
  \label{eq:appc-yes-cG}
\end{equation}
in the YES case. The enlarged auxiliary dimension is $(m + 2)D$; because the shield $U$ belongs to the channel input rather than the auxiliary, it affects only the game-dependent input size $k D_*$ and not the auxiliary dimension.

Conversely, every unamplified channel $\PG$ has $\Qss$ strictly below $1/4$ bit, regardless of the game promise.

\begin{proposition}[Uniform upper bound on unamplified channels]
\label{prop:unamplified-upper}
For every finite rational game $G$, independently of the promise and of all auxiliary dimensions,
\begin{equation}
  0 \le \Qss(\PG)
  \le \frac{\gamma \log_2 7}{2 + s}
  \le \frac{3}{65536} < \frac{1}{4}.
  \label{eq:appc-unamp-upper}
\end{equation}
\end{proposition}

\begin{proof}
Since $(1 - \gamma)\tau_{\ell i}^0 \le \tau_{\ell i}$, dividing $\tau_{\ell i} - (1 - \gamma)\tau_{\ell i}^0$ by $\gamma$ defines valid density matrices of dimension at most $7$ and hence a preparation channel $\mathcal{D}_\ell^{\mathrm{rem}}$ obeying $\mathcal{D}_\ell = (1 - \gamma)\mathcal{D}_\ell^0 + \gamma \mathcal{D}_\ell^{\mathrm{rem}}$. For fixed $RA_0T$, write $J_T(\Phi) = I(R; \Phi(A_0)|T)$. For any output system $B$, subadditivity yields $S(B|T), S(B|RT) \le \log_2|B|$, and purifying gives the complementary lower bound $-\log_2|B|$; hence $0 \le J_T(\mathcal{D}_\ell^{\mathrm{rem}}) \le 2\log_2 7$. Providing the independent mixture flag to the receiver cannot decrease $J_T$, its conditional mutual information with $R$ given $T$ vanishes, and the chain rule together with the postprocessing property of $\mathcal{D}_\ell^0$ through $\mathcal{D}_{\mathrm{lab}}$ gives
\begin{equation}
  J_T(\mathcal{D}_\ell)
  \le (1 - \gamma) J_T(\mathcal{D}_{\mathrm{lab}}) + 2\gamma \log_2 7.
\end{equation}
Set $p_+ = \sum_{\alpha_\ell > 0} p_\ell \le 1/2$. In $D_{\mathcal{W},\mathcal{V}}(R;T) = I(R; \mathcal{W}(A_0)T) - I(R; \mathcal{V}(A_0)T)$, the common $I(R;T)$ cancels and constant branches contribute zero. Dropping the subtracted nonnegative conditional informations from negative-coefficient branches yields
\begin{equation}
  \begin{aligned}
    D_{\mathcal{W},\mathcal{V}}(R;T)
    &\le \left((1 - \gamma)p_+ - \frac{1}{2}\right) J_T(\mathcal{D}_{\mathrm{lab}})
         + 2\gamma p_+ \log_2 7\\
    &\le \gamma \log_2 7.
  \end{aligned}
\end{equation}
By the purification identity $2\Delta_{\mathcal{N}_G}(R;T) = D_{\mathcal{W},\mathcal{V}}(R;T) + D_{\mathcal{W},\mathcal{V}}(R;U)$ (Appendix~\ref{app:ppt-compiler}), $\Delta_{\mathcal{N}_G} \le \gamma\log_2 7$ and $\Qss(\mathcal{N}_G) \le \gamma\log_2 7/2$. On input $A_0 U$, discarding $U$ in the same bound and using that $\mathcal{V} \circ \Tr_U$ is a postprocessing of $\mathcal{T}_1$ gives $D_{\mathcal{W}', \mathcal{T}_1}(R;T) \le \gamma\log_2 7$, so the equally weighted two-branch channel $\frac{1}{2}\mathcal{W}' \oplus \frac{1}{2}\mathcal{B}_1$ satisfies $\Delta \le \gamma\log_2 7$. Mixing with the measure-and-prepare error channel $\Lerr$ (which satisfies $\Delta_{\Lerr} \le 0$) with weights $2/(2 + s)$ and $s/(2 + s)$ multiplies this upper bound by $2/(2 + s)$, and merging the receiver flags of $\mathcal{B}_1$ and $\Lerr$ cannot increase $\Delta$. Dividing by $2$ in Eq.~\eqref{eq:appc-qss-identity} yields Eq.~\eqref{eq:appc-unamp-upper}, since $T_0 \ge 2$, $\gamma = 4/(65536 T_0) \le 4/(65536 \cdot 2)$, $\log_2 7 < 3$, and $2 + s > 2$ imply
\begin{equation}
  \frac{\gamma \log_2 7}{2 + s}
  \le \frac{4 \cdot 3}{65536 \cdot 2 \cdot 2} = \frac{3}{65536}.
\end{equation}
\end{proof}

\subsubsection{Computable dyadic exponents, tensor amplification, and completion of the proof of Theorem~\ref{thm:qss-additive}}

For any positive rational $x$, let $\ell(x) = \lceil\log_2 x\rceil$ be the least integer $j$ satisfying $2^j \ge x$, computable by exact integer comparisons. With $n, m, z, a$ given by Eqs.~\eqref{eq:appc-loc-params} and~\eqref{eq:appc-common-aL}, define the computable positive integers
\begin{equation}
  \begin{gathered}
    E_* = \ell(m) + 3n + m\bigl(3 + 2\ell(n)\bigr),\\
    B_* = \ell\!\left(\frac{8n(2m + 2)}{z^2 a}\right) + 2E_*, \qquad
    P = 3 B_* + 15.
  \end{gathered}
  \label{eq:appc-dyadic-exps}
\end{equation}
From $M = m\,8^n (8n^2)^m$ it follows that $M \le 2^{E_*}$ and hence $1/\beta = 8n(2m + 2)M^2/(z^2 a) \le 2^{B_*}$, which yields
\begin{equation}
  c(G) \ge 2^{-P}, \qquad b \ge 2^{1 - P}.
  \label{eq:appc-cG-dyadic}
\end{equation}
As a concrete illustration of the exponent magnitude, consider the single-qubit identity channel with $\rho = I_2/2$ and $Y = \operatorname{diag}(1, -1)/2$. The receiver satisfies $g_1 = 1/2$ by Eq.~\eqref{eq:appc-qp-gtau}, while the complementary trace map sends $Y$ to $0$. Thus $a = 1/2$ and $L = 1$ give $n = 256$, $m = 512$, $z = 2^{-14}$, $M = 2^{10505}$, and $8n(2m + 2)/(z^2 a) = 2^{40} \cdot 1026$, resulting in $E_* = 10505$, $B_* = 21061$, and $P = 63198$.

For Eq.~\eqref{eq:appc-common-aL}, every parameter is computable from the finite rational table of $G$ without knowing any strategy. A procedure accepting variable absolute accuracy on the unamplified family $\{\PG\}$ could therefore be queried at accuracy $c(G)/4$ and compared with $c(G)/2$ (or at $2^{-P-2}$ and compared with $2^{-P-1}$) to separate NO from YES. If a precision function depending only on the game description length is desired, one takes the minimum of the positive bounds over the finite set of valid game descriptions of at most that length (taking $1$ on the empty set), as syntactic validity of the rational game table is decidable independently of the promise.

\begin{proof}[Proof of Theorem~\ref{thm:qss-additive}]
Part~(1) (uncomputability of the zero indicator $\mathbf{1}[\Qss(\mathcal{P}) > 0]$ and nonexistence of a total computable positivity-preserving side dimension $D(\mathcal{P})$ under the standard tensor-product gap~\cite{JNVWY2020}) follows directly from Theorem~\ref{thm:superactivation} and Appendix~\ref{app:ppt-compiler}. Part~(3) is proved in Lemma~\ref{lem:cubic-remainder}, and Part~(4) is established in Proposition~\ref{prop:block-recovery-barrier} together with its $d \ge 2$ extension in Subsection~\ref{app:subsec:rate-dilution}.

It remains to complete Part~(2). By Proposition~\ref{prop:unamplified-upper}, outputting the constant $0$ already approximates $\Qss(\PG)$ within $\pm 1/4$ bit on the unamplified family. To achieve a fixed additive gap at tolerance $\pm 1/4$ bit, construct the single new channel
\begin{equation}
  \mathcal{P} = \PG^{\otimes 2^P}.
  \label{eq:appc-amplified-P}
\end{equation}
The tensor product $\mathcal{P}$ is real-rational, and up to a permutation of tensor factors its partially transposed Choi matrix $J_{\mathcal{P}}^{\Gamma_B}$ is the $2^P$-fold tensor power of $J_{\PG}^{\Gamma_B} \ge 0$, so $\mathcal{P}$ is PPT. An explicit finite Choi matrix for $\mathcal{P}$---and hence an explicit real-rational Kraus list or Stinespring isometry via the terminating rational factorization of Appendix~\ref{app:ppt-compiler}---is computable by a Turing machine from the finite description of $G$. By the strict tensor-product additivity of $\Qss$ (Appendix~\ref{app:coding}) together with Eqs.~\eqref{eq:appc-no-zero}, \eqref{eq:appc-yes-cG}, and~\eqref{eq:appc-cG-dyadic},
\begin{equation}
  \Qss(\mathcal{P}) = 2^P \Qss(\PG)
  \begin{cases}
    = 0 & \text{in NO},\\
    \ge 1 & \text{in YES}.
  \end{cases}
\end{equation}
Any rational number $q$ satisfying $|q - \Qss(\mathcal{P})| \le 1/4$ bit per use of $\mathcal{P}$ satisfies $q \le 1/4$ in NO and $q \ge 3/4$ in YES. Comparing $q$ against $1/2$ would therefore decide the halting problem, contradicting its undecidability~\cite{Turing1936}.
\end{proof}

\begin{remark}[Uniformity and lower semicomputability of $\Qss$]
\label{rem:lower-semicomp}
Theorem~\ref{thm:qss-additive} is uniform over varying channel dimensions, and the unit of capacity in the final comparison is one use of the entire tensor-product channel $\mathcal{P}$. The theorem does not exhibit a single fixed channel whose capacity is a noncomputable real number; for comparison, the halting indicator function is noncomputable even though every individual value is rational. In fact, $\Qss$ is uniformly lower semicomputable on real-rational channels. Enumerate finite dimensions of $R$ and $T$ together with states $X X^* / \Tr(X X^*)$ formed from nonzero complex rational matrices $X$, which are dense by rational approximation of square roots. For each candidate state, every finite output entropy can be enclosed to arbitrary prescribed accuracy: real quantifier elimination~\cite{Tarski1951} bisects isolating intervals for the ordered eigenvalues (specifying multiplicities via equality of the characteristic polynomial to the product of linear factors); away from zero, $\ln x$ is enclosed by the series $2\operatorname{artanh}[(x - 1)/(x + 1)]$ with its geometric tail bound, while near zero $\sup_{0 \le x \le \epsilon} (-x\log_2 x) = -\epsilon\log_2\epsilon$ for $0 < \epsilon \le \ee^{-1}$ vanishes effectively. Taking running maxima of successively refined lower endpoints for $\Delta_{\mathcal{N}}(R;T)/2$ converges monotonically from below to $\Qss(\mathcal{N})$ by Eq.~\eqref{eq:appc-qss-identity}.
\end{remark}

\subsection{Quantitative rate dilution and the block-recovery overhead barrier}
\label{app:subsec:rate-dilution}

Let $\mathcal{E}_{1/2}^{(d)}$ denote the half-erasure channel with input dimension $d$ and output dimension $d + 1$, defined with an erasure flag $\ket{e}$ orthogonal to the data space by the Stinespring isometry
\begin{equation}
  \ket{\psi} \longmapsto
  \frac{\ket{\psi}_B\ket{e}_E + \ket{e}_B\ket{\psi}_E}{\sqrt{2}}.
\end{equation}
Receiver and environment observe identical channels $\rho \mapsto (\rho \oplus [\Tr\rho])/2$. In particular, the fixed qubit half-erasure channel $\Ehalf$ maps two dimensions to three with four real-rational Kraus operators: writing $J_2$ for the inclusion into the two-dimensional data subspace,
\begin{equation}
  \begin{gathered}
    K_1 = K_2 = \frac{1}{2} J_2,\\
    K_3 = \frac{1}{2}\ket{e}(\bra{0} + \bra{1}), \qquad
    K_4 = \frac{1}{2}\ket{e}(\bra{0} - \bra{1}).
  \end{gathered}
\end{equation}
Here $K_1, K_2$ produce $\rho/2$ on the data space while $K_3, K_4$ cancel off-diagonal cross terms and produce $(\Tr\rho)\ket{e}\bra{e}/2$, with $\sum_{r=1}^4 K_r^* K_r = I_2$. Equal marginals force $\Delta_{\Ehalf} \equiv 0$, so additivity of $\Qss$ (Appendix~\ref{app:coding}) yields
\begin{equation}
  Q(\mathcal{N} \otimes \Ehalf)
  \le \Qss(\mathcal{N} \otimes \Ehalf)
  = \Qss(\mathcal{N}),
  \label{eq:appc-erasure-upper}
\end{equation}
which immediately gives $Q(\MG) = Q(\Ehalf \otimes \PG) = Q(\PG \otimes \Ehalf) = 0$ in the NO case.

\begin{proposition}[Quantitative rate dilution for $\MG = \Ehalf \otimes \PG$]
\label{prop:rate-dilution}
In the YES case of Eq.~\eqref{eq:appc-game-gap}, for any maximally entangled strategy of local dimension $D$ and score $> 63/64$, there is an explicit computable positive rational $C(G)$ depending only on $G$ such that
\begin{equation}
  Q(\PG \otimes \Ehalf) = Q(\MG)
  \ge \frac{C(G)}{(1 + \log_2 D)^2}.
  \label{eq:appc-rate-dilution}
\end{equation}
(Here $C(G)$ denotes a game-dependent rate constant, distinct from the classical capacity $C(\mathcal{N})$ of a channel.)
\end{proposition}

\begin{proof}
\textit{Proof strategy.}---Starting from a uniform binary witness $\Delta_{\mathcal{N}}(X; F) \ge b$, we equalize the $A$-marginals with a one-bit classical twist and purify so that transmitting the two auxiliary registers through two independent large half-erasure channels achieves coherent information at least $b/4$. We then simulate each large half-erasure channel using $M_e = 2w + 1$ independent copies of the fixed qubit half-erasure channel $\Ehalf$ via random Clifford stabilizer encoding, bounding the central-band and normalizer-collision error probabilities below $b/32$ to obtain $Q(\mathcal{N} \otimes \Ehalf) \ge b/(16 M_e)$, and finally substitute the parameters of $\PG$.

\emph{Step 1: Two independent erasures of large registers.}
Suppose a channel $\mathcal{N}$ admits a uniform binary witness $\Delta_{\mathcal{N}}(X; F) \ge b$ on states $\rho_0, \rho_1$ of $AF$, with $|F| = f$ and $0 < b \le 1$~\cite{SmithYard2008}. Introduce an independent uniform bit $j$ and, conditional on $X = x$, prepare
\begin{equation}
  \omega^x_{AF'} = \frac{1}{2}\sum_{j=0}^1 \rho_{x \oplus j}^{AF} \otimes \ket{j}\bra{j},
  \qquad F' = FJ.
\end{equation}
The marginal on $A$ is identical for $x = 0, 1$, and conditioning on the retained bit $j$ merely permutes the two equiprobable inputs, so $\Delta_{\mathcal{N}}(X; F') = \Delta_{\mathcal{N}}(X; F)$. Purify each $\omega^x$ on $AF'T$ with an orthogonal copy of $x$ included in $T$. Because $\rank(\omega^x) \le 2|A|f$, we have $|F'| = 2f$ and $|T| \le 4|A|f$, so
\begin{equation}
  k_{\mathrm{q}} = \left\lceil\log_2(4|A|f)\right\rceil
  \label{eq:appc-kq}
\end{equation}
qubits suffice to embed either $F'$ or $T$. Feed the equal mixture of these two pure vectors into the channel, sending $A$ through $\mathcal{N}$ and $F', T$ through independent half-erasure channels of their respective dimensions.

For each $x$, the joint receiver-environment output before tracing either side is pure, so conditional output entropies match on both sides; subtracting their averages from the marginal entropies identifies the coherent information with the difference of Holevo quantities $I(X; B_{\mathrm{tot}}) - I(X; E_{\mathrm{tot}})$. Each of the four erasure patterns is independently flagged with probability $1/4$, and whenever the receiver gets $Z \subseteq \{F', T\}$ the environment gets the complement. Reindexing the environment sum by complementary patterns gives
\begin{equation}
  \begin{aligned}
    I_c &= \frac{1}{4}\sum_{Z \in \{\varnothing, F', T, F'T\}}
           \bigl[I(X; BZ) - I(X; EZ)\bigr]\\
        &= \frac{1}{4}\Delta_{\mathcal{N}}(X; F') \ge \frac{b}{4}.
  \end{aligned}
  \label{eq:appc-two-erasure-ic}
\end{equation}
Indeed, the $Z = \varnothing$ term vanishes because $XA$ is a product, and both terms with $T \subseteq Z$ vanish because $T$ reveals $x$ so both mutual informations equal $H(X) = 1$, leaving solely $Z = F'$.

\emph{Step 2: Stabilizer encoding for independent qubit erasures.}
Set
\begin{equation}
  \begin{gathered}
    H_{\mathrm{q}} = k_{\mathrm{q}} + \left\lceil\log_2(256/b)\right\rceil,\\
    w = \left\lceil\left(\frac{128(H_{\mathrm{q}} + 1)}{b}\right)^2\right\rceil, \qquad
    M_e = 2w + 1.
  \end{gathered}
  \label{eq:appc-Me-def}
\end{equation}
(For the dyadic choice $b = 2^{1 - P}$ from Eq.~\eqref{eq:appc-cG-dyadic}, these give $H_{\mathrm{q}} = k_{\mathrm{q}} + 7 + P$ and $w = [128(H_{\mathrm{q}} + 1)]^2 2^{2(P-1)}$.) Note that $M_e \ge k_{\mathrm{q}}$. Embed each of $F'$ and $T$ into $k_{\mathrm{q}}$ qubits, append $M_e - k_{\mathrm{q}}$ qubits initialized in $\ket{0}$, independently conjugate each block by a uniformly random Clifford unitary modulo global phase, and transmit every physical qubit through an independent copy of $\Ehalf$.

We recall the stabilizer counting and exact recovery argument for one block~\cite{Gottesman1997,KnillLaflamme1997}. There are $4^{M_e}$ tensor products of single-qubit Pauli operators modulo phase, and the Clifford group modulo phase is finite (since its conjugation action on the finite set of signed Paulis determines the unitary up to phase by linear span) and acts transitively on nonidentity Paulis modulo phase. Indeed, on computational basis states $\ket{a}$ ($a \in \{0, 1\}$), $X\ket{a} = \ket{a \oplus 1}$, $Z\ket{a} = (-1)^a\ket{a}$, and $Y = \ii XZ$; the Hadamard gate $H_2/\sqrt{2}$ exchanges $X$ and $Z$, the phase gate $\operatorname{diag}(1, \ii)$ maps $X \mapsto Y$ while fixing $Z$, and the controlled-NOT gate $\ket{a, b} \mapsto \ket{a, b \oplus a}$ maps $X \otimes I \mapsto X \otimes X$, $I \otimes X \mapsto I \otimes X$, $Z \otimes I \mapsto Z \otimes I$, and $I \otimes Z \mapsto Z \otimes Z$ (since $(-1)^{a \oplus b} = (-1)^a (-1)^b$). Local Hadamard and phase gates convert every nonidentity factor to $X$, swaps move one occupied factor to the first position, and controlled-NOT gates from the first position eliminate all remaining $X$ factors; reversing these transformations reaches any other nonidentity Pauli.

Before conjugation, the code space is the joint $+1$ eigenspace of the $Z$ operators on the $M_e - k_{\mathrm{q}}$ appended qubits, which generate its stabilizer group. Every Pauli commutes or anticommutes with each generator; a negative generator acts as $-1$ on the code, so the Pauli normalizer modulo phase consists precisely of operators with arbitrary logical Paulis on the first $k_{\mathrm{q}}$ qubits and only $I$ or $Z$ on the appended positions, giving $4^{k_{\mathrm{q}}} 2^{M_e - k_{\mathrm{q}}} = 2^{M_e + k_{\mathrm{q}}}$ elements. Conjugation carries the code and normalizer together. For any specified smaller side of the erasure split containing $s_0$ qubits with $2s_0 \le M_e - H_{\mathrm{q}}$, transitivity and the union bound give
\begin{equation}
  \begin{aligned}
    &\Pr[\text{some nonidentity normalizer Pauli supported there}]\\
    &\qquad \le (4^{s_0} - 1)\frac{2^{M_e + k_{\mathrm{q}}} - 1}{4^{M_e} - 1}\\
    &\qquad \le 2^{1 + 2s_0 + k_{\mathrm{q}} - M_e}
     \le 2^{1 + k_{\mathrm{q}} - H_{\mathrm{q}}} \le \frac{b}{128},
  \end{aligned}
  \label{eq:appc-normalizer-bound}
\end{equation}
using $4^{M_e} - 1 \ge 4^{M_e}/2$.

When this bad event does not occur, every nonidentity Pauli $P$ supported on the smaller side anticommutes with some stabilizer generator $S_0$, so for the code projector $\Pi_{\mathrm{code}}$ we have $\Pi_{\mathrm{code}} P \Pi_{\mathrm{code}} = \Pi_{\mathrm{code}} S_0 P S_0 \Pi_{\mathrm{code}} = -\Pi_{\mathrm{code}} P \Pi_{\mathrm{code}} = 0$. Expanding any operator on the smaller subsystem $L_1$ (of dimension $d_1$) in the Pauli basis shows that its compression to the code is its normalized trace times $\Pi_{\mathrm{code}}$. In particular, for encoded computational basis states $\ket{\psi_i}$, tracing out the larger subsystem gives $\Tr_{\mathrm{large}}(\ket{\psi_i}\bra{\psi_j}) = \delta_{ij} I_{L_1}/d_1$. Writing $\ket{\psi_i} = d_1^{-1/2}\sum_a \ket{a}_{L_1}\ket{u_{ia}}$ yields $\braket{u_{jb} | u_{ia}} = \delta_{ij}\delta_{ab}$, so an isometry mapping $\ket{u_{ia}} \mapsto \ket{i}\ket{a}$ (extended to a CPTP decoder by an arbitrary trace-preserving action on the orthogonal complement) exactly recovers the logical system while preserving all references, whereas the smaller subsystem receives a constant channel.

Let $J \sim \operatorname{Bin}(2w + 1, 1/2)$ count the physical qubits delivered to the receiver in one block. Its maximal point mass is
\begin{equation}
  \frac{\binom{2w+1}{w}}{2^{2w+1}}
  = \frac{2w + 1}{2w + 2}\frac{\binom{2w}{w}}{4^w}
  \le \frac{1}{\sqrt{w + 1}}.
\end{equation}
Indeed, middle binomial coefficients are maximal by consecutive ratios, and for $p_w^{\mathrm{mid}} = \binom{2w}{w}/4^w$ we have $p_0^{\mathrm{mid}} = 1$ and $p_{w+1}^{\mathrm{mid}}/p_w^{\mathrm{mid}} = (2w + 1)/(2w + 2) \le \sqrt{(w + 1)/(w + 2)}$ since $(2w+2)^2(w+1) - (2w+1)^2(w+2) = 3w + 2 \ge 0$, proving the bound by induction. The central band $|2J - M_e| < H_{\mathrm{q}}$ contains at most $H_{\mathrm{q}} + 1$ integer counts and therefore has probability at most $(H_{\mathrm{q}} + 1)/\sqrt{w + 1} \le b/128$ by Eq.~\eqref{eq:appc-Me-def}. Outside this band the minority count $s_0 = \min(J, M_e - J)$ obeys $2s_0 \le M_e - H_{\mathrm{q}}$, so Eq.~\eqref{eq:appc-normalizer-bound} applies. Averaging over codes and erasure patterns and taking a union bound over both blocks bounds the total probability of a central-band event or a failed normalizer test by $2(b/128 + b/128) = b/32$.

Compare each physical pattern against the ideal pattern in which each logical register is routed to its majority side. Because $M_e$ is odd, the two majority choices are independent fair bits \emph{before conditioning on success}. On every good pattern, the smaller side is a constant channel and the larger side admits exact local recovery, so two-way data processing equates both parties' mutual informations with $X$ to those of the ideal pattern (even with the main output and the other block present). On any bad pattern, both actual and ideal Holevo differences lie in $[-1, 1]$ (since conditioning on a classical copy of $X$ bounds each mutual information in $[0, H(X)] = [0, 1]$), so the loss is at most $2$. For every fixed encoding the conditional inputs remain pure and the erasure flags are independent of $X$, so the physical coherent information equals the pattern average of actual Holevo differences. By Eq.~\eqref{eq:appc-two-erasure-ic}, the code average is at least $b/4 - 2(b/32) = 3b/16 \ge b/8$. Choosing a deterministic pair of encoders attaining at least $b/8$, using $2 M_e$ copies of $\mathcal{N} \otimes \Ehalf$ with one active input to $\mathcal{N}$ and independent pure inputs on the remaining $2 M_e - 1$ copies (which add zero coherent information), Eq.~\eqref{eq:appc-q-coding} and Eq.~\eqref{eq:appc-erasure-upper} yield
\begin{equation}
  \frac{b}{16 M_e} \le Q(\mathcal{N} \otimes \Ehalf) \le \Qss(\mathcal{N}).
  \label{eq:appc-b-16Me}
\end{equation}

\emph{Step 3: Evaluation for $\mathcal{N} = \PG$.}
Substitute $f = (m + 2)D$, $|A| = k D_*$, and $b = \beta^3/2^{14}$ from Lemma~\ref{lem:rational-localization} and Eq.~\eqref{eq:appc-common-aL}, and define the computable positive rationals
\begin{equation}
  \begin{aligned}
    A_G &= \left\lceil\log_2\bigl(4 k D_* (m + 2)\bigr)\right\rceil
           + \left\lceil\log_2(256/b)\right\rceil + 2,\\
    C(G) &= \frac{b}{16\bigl[2(128 A_G/b)^2 + 3\bigr]}.
  \end{aligned}
  \label{eq:appc-AG-CG}
\end{equation}
Since $\lceil x + y\rceil \le \lceil x\rceil + y + 1$, we obtain $H_{\mathrm{q}} + 1 \le A_G + \log_2 D \le A_G(1 + \log_2 D)$ (including $D = 1$). Using $\lceil x\rceil \le x + 1$,
\begin{equation}
  \begin{aligned}
    M_e &\le 2\left(\frac{128}{b}\right)^2 (H_{\mathrm{q}} + 1)^2 + 3\\
        &\le \left[2\left(\frac{128 A_G}{b}\right)^2 + 3\right](1 + \log_2 D)^2,
  \end{aligned}
\end{equation}
and inserting this into Eq.~\eqref{eq:appc-b-16Me} proves Eq.~\eqref{eq:appc-rate-dilution}.
\end{proof}

The quadratic overhead $M_e = \Theta((\log_2 D)^2)$ in Proposition~\ref{prop:rate-dilution} is not an artifact of random Clifford codes: any scheme that recovers an entire logical block across independent fixed-alphabet half erasures at a fixed success fraction $p_0 > 0$ independent of $D$ and fixed infidelity $\epsilon < 1/2$ incurs a matching quadratic overhead.

\begin{proposition}[Block-recovery overhead barrier]
\label{prop:block-recovery-barrier}
Encode $k_{\mathrm{q}} \ge 1$ logical qubits into $M_{\mathrm{q}} \ge 1$ physical qubits by any quantum channel (possibly with a discarded environment), and transmit the physical qubits through independent half erasures $\Ehalf$. If a proportion at least $p_0 \in (0, 1)$ of erasure patterns permits exact recovery of the logical block, then
\begin{equation}
  M_{\mathrm{q}} \ge \frac{k_{\mathrm{q}}^2}{2\ln(1/p_0)}.
  \label{eq:appc-block-barrier}
\end{equation}
More generally, if success means that a deterministic decoder for the pattern achieves overlap at least $1 - \epsilon$ with the target maximally entangled state for $0 \le \epsilon \le 1/2$, the same bound holds with $k_{\mathrm{q}}$ replaced by
\begin{equation}
  t_\epsilon = (1 - 2\epsilon)k_{\mathrm{q}} - h_2(\epsilon)
\end{equation}
whenever $t_\epsilon > 0$.
\end{proposition}

\begin{proof}
\textit{Proof strategy.}---Consider the coherent-information functional $F_1(S) = -S(R|B_S)$ on the random surviving subset $S \subseteq \{1, \ldots, M_{\mathrm{q}}\}$ of physical qubits. Complement symmetry and strong subadditivity force $\mathbb{E}[F_1(S)] \le 0$ and limit each coordinate flip to change $F_1$ by at most $2$, so McDiarmid's Doob-martingale tail inequality bounds $\Pr[F_1(S) \ge t] \le \exp[-t^2/(2 M_{\mathrm{q}})]$, yielding the claimed lower bounds upon comparing against exact or approximate recovery.

Encode half of a maximally entangled state of Schmidt rank $2^{k_{\mathrm{q}}}$, keeping reference $R$. On the encoded output, let $B_S$ denote the physical qubits indexed by $S \subseteq \{1, \ldots, M_{\mathrm{q}}\}$, and define $F_1(S) = -S(R|B_S)$. Under independent half erasures, $S$ is generated by independent fair inclusion bits. Purifying $R B_S B_{S^c}$ by an environment $U$, entropy duality and strong subadditivity give
\begin{equation}
  S(R|B_S) = -S(R|B_{S^c} U) \ge -S(R|B_{S^c}),
\end{equation}
so $F_1(S) + F_1(S^c) \le 0$, and complement symmetry implies $\mathbb{E}[F_1(S)] \le 0$. Adding a single qubit $B_i$ increases $F_1$ by
\begin{equation}
  I(R; B_i | B_S) = S(B_i | B_S) - S(B_i | R B_S) \in [0, 2],
\end{equation}
by strong subadditivity and the qubit conditional entropy bounds $[-1, 1]$.

Expose the inclusion bits sequentially and form the Doob martingale $Z_i = \mathbb{E}[F_1(S) \mid \text{first } i \text{ bits}]$, with $Z_0 = \mathbb{E}[F_1(S)] \le 0$. Conditioning on any fixed prefix, averaging over identical future bits shows that the two conditional expectations for the $i$th bit differ by at most $2$. Hence $Z_i - Z_{i-1}$ takes the two values $\pm a_i$ equiprobably for some $a_i \in [0, 1]$, and its conditional exponential moment satisfies $\cosh(\lambda a_i) \le \exp(\lambda^2/2)$ (since $(2j)! \ge 2^j j!$ term by term in the power series). Iterating conditional expectations and applying Markov's inequality yields, for every $\lambda > 0$ and $t > 0$,
\begin{equation}
  \Pr\bigl[F_1(S) \ge t\bigr]
  \le \exp\!\bigl(-\lambda t + M_{\mathrm{q}}\lambda^2/2\bigr).
\end{equation}
Optimizing at $\lambda = t/M_{\mathrm{q}}$ recovers McDiarmid's bounded-differences bound~\cite{McDiarmid1989}:
\begin{equation}
  \Pr\bigl[F_1(S) \ge t\bigr]
  \le \exp\!\left(-\frac{t^2}{2 M_{\mathrm{q}}}\right), \qquad t > 0.
  \label{eq:appc-mcdiarmid}
\end{equation}
On any exactly recoverable pattern, data processing under the decoder gives $F_1(S) \ge k_{\mathrm{q}}$ (and duality plus subadditivity gives $F_1(S) \le S(R) = k_{\mathrm{q}}$). For approximate recovery at overlap $\ge 1 - \epsilon$ with $\epsilon \in [0, 1/2]$, Eq.~\eqref{eq:appc-overlap-ic} with $d = 2^{k_{\mathrm{q}}}$ and monotonicity of $h_2$ on $[0, 1/2]$ give $F_1(S) \ge t_\epsilon$. Substituting $t = k_{\mathrm{q}}$ or $t = t_\epsilon > 0$ into Eq.~\eqref{eq:appc-mcdiarmid} and taking natural logarithms proves both claims. (When $t_\epsilon \le 0$, the tail estimate yields no positive lower bound.)
\end{proof}

At fixed $p_0 > 0$ and fixed $\epsilon < 1/2$, $t_\epsilon$ grows linearly in $k_{\mathrm{q}}$, so recovering a whole logical block of dimension at least $D$ requires $\Omega((\log_2 D)^2)$ independent uses of $\Ehalf$. At the minimum block size $M_{\mathrm{q}} = k_{\mathrm{q}}$, the bound $F_1(S) \le S(B_S) \le |S|$ forces full reception for exact recovery, which occurs with probability $2^{-k_{\mathrm{q}}}$. If each independent half erasure instead acts on a fixed $d$-dimensional register with $d \ge 2$, the one-coordinate increment is at most $2\log_2 d$, and repeating the exponential-moment calculation replaces $M_{\mathrm{q}}$ in Eq.~\eqref{eq:appc-mcdiarmid} by $M_{\mathrm{q}}(\log_2 d)^2$, yielding
\begin{equation}
  M_{\mathrm{q}} \ge \frac{t_\epsilon^2}{2(\log_2 d)^2\ln(1/p_0)}
  \label{eq:appc-block-barrier-d}
\end{equation}
for all $t_\epsilon > 0$ (establishing Part~(4) of Theorem~\ref{thm:qss-additive}). (For $d = 1$, the surviving data Hilbert space on each erasure pattern $S$ is one-dimensional---each output register carries only a classical erasure flag of dimension $d + 1 = 2$---so $F_1(S) = -k_{\mathrm{q}}$ identically and $\Pr[F_1(S) \ge t] = 0$ for all $t > 0$.)

\subsubsection{Consequences for unassisted capacity and computability versus positivity}

The two-erasure construction in Eq.~\eqref{eq:appc-two-erasure-ic} motivates the alphabet-optimized erasure capacity
\begin{equation}
  \mathcal{A}(\mathcal{N})
  = \sup_{f, t \ge 2} Q\bigl(\mathcal{N} \otimes \mathcal{E}_{1/2}^{(f)} \otimes \mathcal{E}_{1/2}^{(t)}\bigr),
\end{equation}
which tightly brackets $\Qss(\mathcal{N})$:
\begin{equation}
  \frac{\Qss(\mathcal{N})}{2} \le \mathcal{A}(\mathcal{N}) \le \Qss(\mathcal{N}).
  \label{eq:appc-A-bracket}
\end{equation}
The upper bound follows directly from additivity of $\Qss$ and $\Qss(\mathcal{E}_{1/2}^{(d)}) = 0$ (Appendix~\ref{app:coding}). For the lower bound, start from any state $\rho_{RAF}$ and average $R$ over its discrete Weyl shift-and-phase unitaries (Appendix~\ref{app:ppt-compiler}), storing the uniformly random unitary index in an appended classical subregister of $F$. The resulting $RA$ marginal is a product state; in $\Delta_{\mathcal{N}}(R; F)$ the mutual information with the classical key cancels, and conditioning on the key leaves the original difference unchanged because each operation on $R$ is unitary. Purify by a system $T$, enlarging either auxiliary by a pure factor if necessary so that $f, t \ge 2$. By the purification identity of Eq.~\eqref{eq:appc-qss-identity}, $\Delta_{\mathcal{N}}(R; F) = \Delta_{\mathcal{N}}(R; T)$ and $\Delta_{\mathcal{N}}(R; FT) = \Delta_{\mathcal{N}}(R; \varnothing) = 0$ (by the product $RA$ marginal). Sending $F$ and $T$ through independent half erasures $\mathcal{E}_{1/2}^{(f)}$ and $\mathcal{E}_{1/2}^{(t)}$, pure-output entropy duality equates $2 I_c$ to the difference of receiver and environment mutual informations with $R$; reindexing the four erasure patterns as in Eq.~\eqref{eq:appc-two-erasure-ic} gives $2 I_c = 2\Delta_{\mathcal{N}}(R; F)/4$, so taking the supremum in Eq.~\eqref{eq:appc-qss-identity} proves Eq.~\eqref{eq:appc-A-bracket}. On the amplified channels $\mathcal{P} = \PG^{\otimes 2^P}$ of Eq.~\eqref{eq:appc-amplified-P}, Eq.~\eqref{eq:appc-A-bracket} separates $\mathcal{A}(\mathcal{P}) = 0$ from $\mathcal{A}(\mathcal{P}) \ge 1/2$ (separable within $\pm 1/8$ bit by comparing against $1/4$), although the supremum over $(f, t)$ is external to any single fixed channel and supplies no finite pair of dimensions realizing it.

In Eq.~\eqref{eq:appc-rate-dilution}, positivity of $Q(\PG \otimes \Ehalf)$ separates the two cases of Eq.~\eqref{eq:appc-game-gap}, and no computable upper bound on the least witness dimension $D$ achieving score $> 63/64$ in YES can exist. Indeed, for each fixed dimension up to such a bound, POVM positivity is expressed by nonnegative principal minors, normalization by linear equations, and the score threshold by a strict polynomial inequality in the real and imaginary entries; real quantifier elimination~\cite{Tarski1951} would then decide existence in each dimension, passing on every YES instance and failing on every NO instance. Moreover, taking direct sums of identical strategies in both local measurements and the maximally entangled state preserves the normalized trace score, so any YES channel admits witnesses of arbitrarily large dimension $D$. Proposition~\ref{prop:block-recovery-barrier} constrains recovery of an entire logical block, whereas a joint code seeking only a positive coherent-information difference need not recover that block; consequently Eq.~\eqref{eq:appc-block-barrier} yields no capacity upper bound decaying with the minimal witness dimension. Likewise, although Eq.~\eqref{eq:appc-q-coding} along multiples of $j$ gives $Q(\mathcal{M}^{\otimes j}) = j Q(\mathcal{M})$, leveraging this scaling for a fixed additive gap still requires a computable positive lower bound in the YES case.

Finally, while unbounded channel uses may be needed to witness $Q > 0$~\cite{Cubitt2015} and positivity of $Q$ is $\mathrm{RE}$-complete (Theorem~\ref{thm:superactivation}), undecidability of positivity alone does not imply additive uncomputability. For instance, define $x_e = 2^{-t}$ if Turing machine $e$ halts at step $t$, and $x_e = 0$ otherwise: simulating $n$ steps and returning $0$ if no halt has occurred approximates $x_e$ uniformly within $2^{-n}$, even though deciding $x_e > 0$ is impossible. Obtaining a dimension-independent positive unassisted rate $Q(\Ehalf\otimes\PG)$ for this fixed-qubit construction---separate from the general unassisted approximation analysis claimed in Ref.~\cite{Wang2026b}---therefore remains open.

\section{Purification Duality, Signed Compiler, Degree-Six Ladder Obstruction, and Proof of Theorem~\ref{thm:nonsemialgebraic}}
\label{app:nonsemialgebraic}

This appendix develops the operator-algebraic and real-algebraic machinery underlying Theorem~\ref{thm:nonsemialgebraic} and Corollary~\ref{cor:fixed-dim-blocklength}. We begin with the rectangular complete-order resolvent characterization of $\Qss(\mathcal{N})=0$ and its dual semidefinite formulation (Proposition~\ref{prop:sdp-order}), establish exact purification duality with kernel defect (Lemma~\ref{lem:purification-duality}) and the signed measure-and-prepare compiler (Proposition~\ref{prop:signed-compiler}), and build a general operator-polynomial compiler via polynomial POVM decoding, spectral binning for noncommuting letters (Lemma~\ref{lem:spectral-binning}), and fixed-size signed paths. Applying this compiler to a degree-six ladder operator relation (Lemma~\ref{lem:finite-ladder}) yields fixed-dimension non-semialgebraicity, fixed-format Gram and sum-of-squares incompleteness, diverging resolvent-test dimensions and unconditional fixed-dimension unbounded positive blocklengths, and convergence to an explicit non-anti-degradable zero-capacity channel (Proposition~\ref{prop:non-antidegradable-zero}). We conclude by contrasting these obstructions with the semialgebraic decidability of $\{C=0\}$ and $\{s=0\}$ (Proposition~\ref{prop:classical-zero-decidable}).

Throughout this appendix, all Hilbert spaces are finite dimensional over $\mathbb{C}$; we write $A, B, E$ for $\mathcal{H}_A, \mathcal{H}_B, \mathcal{H}_E$ and concatenate letters for tensor products. For an isometry $V_{\mathcal{N}}: A \to BE$, the channel and its complement are $\mathcal{N}(X) = \operatorname{Tr}_E(V_{\mathcal{N}} X V_{\mathcal{N}}^*)$ and $\mathcal{N}^c(X) = \operatorname{Tr}_B(V_{\mathcal{N}} X V_{\mathcal{N}}^*)$; enlarging an output by an isometry preserves every test below by restriction to its range. We write $\Phi$ for a generic CPTP map, $J_{\mathcal{N}} = \sum_{a,b} \ket{a}\bra{b}\otimes \mathcal{N}(\ket{a}\bra{b})$ for the unnormalized Choi matrix ($\operatorname{Tr} J_{\mathcal{N}} = d_A$), and $\rho_{\mathcal{N}} = J_{\mathcal{N}}/d_A$ for the normalized Choi state. A star denotes the adjoint of a matrix or linear map with respect to the Hilbert--Schmidt inner product $\langle X,Y\rangle = \operatorname{Tr}(X^* Y)$ with $\|X\|_{\mathrm{HS}}^2 = \langle X,X\rangle$, a bar denotes entrywise complex conjugation, ${}^{\mathsf T}$ denotes transposition in the computational basis, and an unsubscripted norm $\|\cdot\|$ denotes the operator norm on matrices and the Euclidean norm on vectors. We use the additivity of $\Qss$, the variational identity
\begin{equation}
\begin{gathered}
  2\Qss(\mathcal{N}) = \sup_{\rho_{R_0 A T}} \Delta_{\mathcal{N}}(R_0;T), \\
  \Delta_{\mathcal{N}}(R_0;T) = I(R_0:B|T) - I(R_0:E|T),
\end{gathered}
\label{eq:appd-qss-delta}
\end{equation}
and the universal positivity equivalence $\Qss(\mathcal{N})>0 \iff Q(\mathcal{N}\otimes\Ehalf)>0 \iff P(\mathcal{N}\otimes\Ehalf)>0$ proved in Theorem~\ref{thm:half-erasure-equiv} (Appendix~\ref{app:coding}), together with the unconditional Choi-state equivalence $P(\mathcal{M})>0 \iff \Kto(\rho_{\mathcal{M}})>0$ from Proposition~\ref{prop:private-key-witness}(3) (Appendix~\ref{app:ppt-compiler}).

\subsection{Rectangular resolvents and complete-order SDP formulation}
\label{app:sub-sdp}

For nonzero finite-dimensional auxiliary spaces $L, R$, take strictly positive operators $x > 0$ on $AL$ and $y > 0$ on $AR$, and an arbitrary linear map $W : AR \to AL$. An amplified channel acts on each input block while leaving the auxiliary row and column indices unchanged. Compress each output separately to $\operatorname{supp}\Phi(I_A)$, where $\Phi(x) \succeq \lambda_{\min}(x)\Phi(I_A)\otimes I_L$ and the Kraus ranges lie inside this support. With left and right multiplication operators $L_a Z = aZ$ and $R_b Z = Zb$, set
\begin{equation}
\begin{aligned}
  D_\Phi(x,y) &= L_{\Phi(x)} + R_{\Phi(y)}, \\
  q_\Phi(x,y,W) &= \langle \Phi(W), D_\Phi(x,y)^{-1}\Phi(W)\rangle, \\
  g_\Phi &= q_\Phi - q_{\Phi^c}.
\end{aligned}
\label{eq:appd-rect-resolvent}
\end{equation}
(Within this appendix, $g_\Phi := q_\Phi - q_{\Phi^c}$ denotes the signed difference of the single-channel rectangular forms of Sec.~\ref{sec:catalysis}.) For positive semidefinite backgrounds we apply the Moore--Penrose inverse only to directions in the range of the denominator. In eigenbases of the left and right backgrounds the eigenvalues of $D_\Phi(x,y)$ are the pairwise eigenvalue sums, so a direction lies in its range precisely when its coefficients at all double-zero eigenvalue pairs vanish.

We first establish the complete-order rectangular resolvent characterization
\begin{equation}
\begin{aligned}
  \Qss(\mathcal{N}) = 0 \iff {}& g_{\mathcal{N}}(x,y,W) \le 0 \\
  &\forall\,\text{finite } L,R,\; x>0,\; y>0,\; W.
\end{aligned}
\label{eq:appd-qss-zero-iff}
\end{equation}
For any channel $\mathcal{N}$, define the minimal resolvent-test auxiliary dimension $\Dres(\mathcal{N})$ as the minimum of $\max(\dim L, \dim R)$ over all strict violations $g_{\mathcal{N}}(x,y,W) > 0$ of~\eqref{eq:appd-qss-zero-iff}, with $\Dres(\mathcal{N}) = +\infty$ if none exist.

Let $\operatorname{Tr}$ denote the scalar-output trace channel, and set
\begin{equation*}
\begin{gathered}
  X = \operatorname{Tr}_A x, \qquad Y = \operatorname{Tr}_A y, \\
  Z_0 = (L_X + R_Y)^{-1}\operatorname{Tr}_A W, \\
  W_0 = W - x(I_A\otimes Z_0) - (I_A\otimes Z_0)y.
\end{gathered}
\end{equation*}
Then $\operatorname{Tr}_A W_0 = 0$ and $\Phi(W - W_0) = D_\Phi(x,y)(I\otimes Z_0)$. The cross term vanishes because $\langle \Phi(W_0), I\otimes Z_0\rangle = \langle \operatorname{Tr}_A W_0, Z_0\rangle = 0$, while the squared cost of the removed term is $\langle Z_0, X Z_0 + Z_0 Y\rangle = q_{\operatorname{Tr}}(x,y,W)$. Hence
\begin{equation}
  q_\Phi(x,y,W) = q_\Phi(x,y,W_0) + q_{\operatorname{Tr}}(x,y,W).
  \label{eq:appd-trace-removal}
\end{equation}
In particular, $g_\Phi$ and every zero-sum linear combination of channel forms $q_{F_j}$ are invariant under replacing $W$ by its traceless part $W_0$.

To prove sufficiency in~\eqref{eq:appd-qss-zero-iff}, recall that for positive definite density matrices $u, v$, the relative entropy in nats obeys
\begin{equation}
  \operatorname{Tr}\,u(\ln u - \ln v)
  = \int_0^\infty
  \left[\langle u, (L_u + s R_v)^{-1} u\rangle - \frac{1}{1+s}\right]\frac{ds}{s}.
  \label{eq:appd-relent-int}
\end{equation}
In left and right eigenbases of $u$ and $v$, the weights $u_i|\langle i|j\rangle|^2$ sum to $1$, and for each eigenvalue pair the integral of $(u_i/(u_i + s v_j) - 1/(1+s))/s$ equals $\ln(u_i/v_j)$ by subtracting the antiderivatives $\ln(1+s) - \ln(1 + s v_j/u_i)$ at the endpoints. Applying~\eqref{eq:appd-relent-int} to the images of $\rho_{R_0 A T}$ and $\rho_{R_0}\otimes\rho_{AT}$ under $\mathcal{N}$ and $\mathcal{N}^c$ (which have full rank on the compressed output supports whenever $\rho_{R_0 A T} > 0$), the difference of relative entropies equals $(\ln 2)[I(R_0:BT) - I(R_0:ET)] = (\ln 2)\Delta_{\mathcal{N}}(R_0;T)$. Taking $x = \rho_{R_0 A T}$, $y = s(\rho_{R_0}\otimes\rho_{AT})$, and $W = \rho_{R_0 A T}$ makes the integrand nonpositive at every $s > 0$, so $\Delta_{\mathcal{N}}(R_0;T) \le 0$. Mixing in a positive fraction of the maximally mixed state and invoking continuity of entropy extends this to all inputs, whence~\eqref{eq:appd-qss-delta} yields $\Qss(\mathcal{N}) = 0$.

For necessity in~\eqref{eq:appd-qss-zero-iff}, we localize a strict rectangular violation directly to the Bogoliubov--Kubo--Mori (BKM) Hessian. Suppose $g_s := g_{\mathcal{N}}(x, sy, W)$ satisfies $g_1 > 0$, where $\operatorname{Tr}_A W = 0$ by~\eqref{eq:appd-trace-removal}. For $H > 0$ and $J = J^*$ on the same space, the BKM form is
\begin{equation}
\begin{aligned}
  B_\Phi(H,J) &= \langle \Phi(J), d\ln_{\Phi(H)}[\Phi(J)]\rangle \\
  &= \int_0^\infty q_\Phi(H, sH, J)\,\frac{ds}{1+s}.
\end{aligned}
\label{eq:appd-bkm}
\end{equation}
Indeed, differentiating $\ln a = \int_0^\infty [(1+t)^{-1}I - (a+tI)^{-1}]\,dt$ gives the entrywise multiplier $\int_0^\infty dt/((a_i+t)(a_j+t))$, and by partial fractions both this integral and $\int_0^\infty ds/((a_i + s a_j)(1+s))$ equal $(\ln a_i - \ln a_j)/(a_i - a_j)$, with value $1/a_i$ when $a_i = a_j$; this is the Hessian of $\operatorname{Tr}(a\ln a)$ because its first derivative in direction $b$ is $\operatorname{Tr}[b(I+\ln a)]$.

Introduce the enlarged auxiliary space $L \oplus R \oplus \bigoplus_{h=1}^k R_h$, where each $R_h$ is a copy of $R$, and pick $a_h > 0$, $b_h \in \mathbb{R}$. Give $H_\epsilon$ diagonal blocks $x, y, a_1 y, \dots, a_k y$, off-diagonal blocks $(L,R_h)$ equal to $\epsilon W$, and their adjoints at $(R_h,L)$; give $J$ only the off-diagonal blocks $(R_h, R)$ equal to $b_h y$ and their adjoints at $(R, R_h)$. Then $H_\epsilon > 0$ for small $|\epsilon|$ and $\operatorname{Tr} J = 0$. Because $\operatorname{Tr}_A H_\epsilon$ is block diagonal, the trace solution $Z_0$ in~\eqref{eq:appd-trace-removal} for $(H_\epsilon, s H_\epsilon, J)$ has nonzero blocks only $b_h I/(a_h + s)$ at $(R_h, R)$ and $b_h I/(1 + s a_h)$ at $(R, R_h)$. Subtracting $H_\epsilon(I_A\otimes Z_0) + (I_A\otimes Z_0)sH_\epsilon$ cancels the original blocks of $J$ and leaves residual blocks at $(L,R)$ and $(R,L)$ equal to
\begin{equation*}
  -\epsilon f(s)W, \qquad -\epsilon f(1/s)W^*, \qquad
  f(s) = \sum_{h=1}^k \frac{b_h}{a_h + s},
\end{equation*}
using $s/(1 + s a_h) = 1/(a_h + 1/s)$. At $\epsilon = 0$ the $(L,R)$ and $(R,L)$ blocks are orthogonal for the inverse denominator, and taking adjoints and rescaling gives $g_{\mathcal{N}}(y, sx, W^*) = s^{-1} g_{1/s}$. For small $|\epsilon|$ both output backgrounds admit a common positive lower bound on their compressed supports, so the inverse denominators have norm at most a constant multiple of $(1+s)^{-1}$, while $f(s)$ and $f(1/s)$ are bounded. Dividing by $\epsilon^2$, applying dominated convergence, and substituting $s \mapsto 1/s$ in the second term yields
\begin{equation}
  \lim_{\epsilon\to 0}
  \frac{B_{\mathcal{N}}(H_\epsilon, J) - B_{\mathcal{N}^c}(H_\epsilon, J)}{\epsilon^2}
  = 2\int_0^\infty f(s)^2 g_s\,\frac{ds}{1+s}.
  \label{eq:appd-bkm-limit}
\end{equation}
Changing variables to $u = (1+s)^{-1}$ gives $f(s) = u\sum_h b_h / (1 + (a_h - 1)u)$, so the integral carries weight $u\,du$ on $[0,1]$ after factoring out $u^2$. At $a=1$ the $k$th derivative of $(1+(a-1)u)^{-1}$ is $(-1)^k k! u^k$; finite differences with $a > 0$ converge uniformly since all derivatives are continuous on a compact neighborhood of $a=1$, so the linear span of $(1+(a-1)u)^{-1}$ is uniformly dense in $C([0,1])$ by polynomial approximation. Because $g_s$ is bounded on $s>0$ and strictly positive near $s=1$ ($u=1/2$), choosing a nonzero continuous function supported near $u=1/2$ and approximating it closely yields finite parameters $(a_h, b_h)$ and a small $\epsilon\ne 0$ for which $B_{\mathcal{N}}(H_\epsilon,J) - B_{\mathcal{N}^c}(H_\epsilon,J) > 0$. Setting $h_0 = \operatorname{Tr} H_\epsilon$ and feeding the two equiprobable states $(H_\epsilon \pm h J)/h_0$ (positive for small $|h|$) with classical label $R_0$, the common $I(R_0:T)$ cancels in~\eqref{eq:appd-qss-delta}, odd Taylor terms cancel, and
\begin{equation*}
\begin{aligned}
  \Delta_{\mathcal{N}}(R_0; T)
  &= \frac{h^2}{2 h_0 \ln 2}
  \bigl[B_{\mathcal{N}}(H_\epsilon, J) - B_{\mathcal{N}^c}(H_\epsilon, J)\bigr] \\
  &\quad + o(h^2) > 0
\end{aligned}
\end{equation*}
for sufficiently small $h \ne 0$. This proves~\eqref{eq:appd-qss-zero-iff}. Moreover,~\eqref{eq:appd-bkm} shows that a strict BKM difference at a single auxiliary dimension immediately forces a strict resolvent violation at that same auxiliary dimension for some $s > 0$, whereas localization in the reverse direction may enlarge the auxiliary space.

To express~\eqref{eq:appd-qss-zero-iff} as a matrix order, adopt row-first vectorization $\operatorname{vec}(A Z B^*) = (A\otimes \bar B)\operatorname{vec} Z$. Expand $x = \sum_i H_i\otimes x_i$ and $y = \sum_i H_i\otimes y_i$ in a real basis $\{H_i\}$ of Hermitian input matrices with Hermitian coefficients $x_i, y_i$, and let $C_\Phi$ represent $\Phi$ on vectorized matrices. Ordering tensor factors as output, conjugate output, $L$, and $\bar R$, the denominator and pulled-back quadratic form have matrices
\begin{equation*}
\begin{aligned}
  D_\Phi &= \sum_i \bigl[\Phi(H_i)\otimes I\otimes x_i\otimes I
           + I\otimes\overline{\Phi(H_i)}\otimes I\otimes \bar y_i\bigr], \\
  K_\Phi &= (C_\Phi\otimes I)^* D_\Phi^{-1} (C_\Phi\otimes I).
\end{aligned}
\end{equation*}
Thus~\eqref{eq:appd-qss-zero-iff} is equivalent to $K_{\mathcal{N}^c} - K_{\mathcal{N}} \succeq 0$ on all finite spatial tensor products satisfying $x,y > 0$ (equivalently parametrized by $aa^* + \epsilon I$ and $bb^* + \epsilon I$ with $\epsilon > 0$, where variables within each family need not commute while the two families act on disjoint tensor factors); applying~\eqref{eq:appd-trace-removal} compresses this order to the traceless input subspace.

\begin{proposition}[Complete-order SDP characterization]
\label{prop:sdp-order}
Write $C = \mathcal{N}^c$. The condition $\Qss(\mathcal{N}) = 0$ holds if and only if for every pair of finite-dimensional spaces $L, R$ and every linear map $Z : BR \to BL$, there exists $T : ER \to EL$ satisfying
\begin{equation}
\begin{aligned}
  C^*(T) &= \mathcal{N}^*(Z), \\
  C^*(T T^*) &\preceq \mathcal{N}^*(Z Z^*), \\
  C^*(T^* T) &\preceq \mathcal{N}^*(Z^* Z),
\end{aligned}
\label{eq:appd-sdp}
\end{equation}
where the three adjoints act via rectangular, left square, and right square amplifications, respectively.
\end{proposition}

\noindent\textit{Proof strategy.}---For fixed positive weights $(x,y)$, the resolvent inequality~\eqref{eq:appd-qss-zero-iff} yields a contraction between weighted output images whose adjoint produces a weighted witness $T$. Fixing $Z$, we show that the upper set of feasible quadratic pairs $(C^*(TT^*), C^*(T^*T))$ is convex and closed, so Hahn--Banach separation upgrades per-weight existence to a simultaneous witness $T$; conversely, completing the square recovers~\eqref{eq:appd-qss-zero-iff}.

\begin{proof}
Fix $x > 0$ on $AL$ and $y > 0$ on $AR$. By~\eqref{eq:appd-qss-zero-iff}, the linear map $D_C^{-1/2} C(W) \mapsto D_{\mathcal{N}}^{-1/2}\mathcal{N}(W)$ is a well-defined contraction, because a zero on the left forces a zero on the right. Extend it by zero on the orthogonal complement of its domain and denote the resulting contraction by $U$. Setting $T = D_C^{-1/2} U^* D_{\mathcal{N}}^{1/2} Z$, taking the adjoint of the defining relation gives $C^*(T) = \mathcal{N}^*(Z)$, and contractivity of $U^*$ gives
\begin{equation*}
\begin{aligned}
  \operatorname{Tr}[x C^*(T T^*)] &+ \operatorname{Tr}[y C^*(T^* T)]
  = \langle T, D_C T\rangle \\
  &\le \langle Z, D_{\mathcal{N}} Z\rangle \\
  &= \operatorname{Tr}[x \mathcal{N}^*(Z Z^*)] + \operatorname{Tr}[y \mathcal{N}^*(Z^* Z)].
\end{aligned}
\end{equation*}
Here $T$ may depend on $(x,y)$.

Now fix $Z : BR \to BL$ and consider the set of all pairs $(C^*(TT^*) + S_1, C^*(T^*T) + S_2)$ where $T$ obeys $C^*(T) = \mathcal{N}^*(Z)$ and $S_1, S_2 \succeq 0$ are arbitrary positive semidefinite slacks. This set is nonempty (choosing any $(x,y)$ above yields a feasible $T$). It is convex: for weight $p \in [0,1]$, the convexity remainder of $TT^*$ is $p(1-p)(T_1-T_2)(T_1-T_2)^* \succeq 0$, the remainder of $T^*T$ has the reversed product, and complete positivity of $C^*$ preserves both inequalities. It is also closed: convergence of a sequence of pairs bounds their traces, and because $C(I_A) \succeq c I$ on its compressed support for some $c > 0$, the first component trace bounds $c\|T\|_{\mathrm{HS}}^2$; passing to a convergent subsequence of witnesses $T$ and then of the slacks confirms membership of the limit. If the target pair $(\mathcal{N}^*(ZZ^*), \mathcal{N}^*(Z^*Z))$ lay outside this closed convex set, strict hyperplane separation would yield Hermitian weights $x, y$ whose inner product has a strictly larger infimum on the upper set than at the target. Because the slacks $S_1, S_2 \succeq 0$ are arbitrary, both $x, y$ must be positive semidefinite. Replacing $(x,y)$ by $(x+\epsilon I, y+\epsilon I)$ raises every feasible cost while raising the target cost by a fixed multiple of $\epsilon$, so sufficiently small $\epsilon > 0$ preserves the strict separation gap and contradicts the weighted inequality proved above. Hence a simultaneous solution $T$ to~\eqref{eq:appd-sdp} exists.

Conversely, completing the square gives the variational formula
\begin{equation}
  q_\Phi(x,y,W)
  = \sup_Z \bigl\{2\operatorname{Re}\langle \Phi(W), Z\rangle
                  - \langle Z, D_\Phi(x,y) Z\rangle\bigr\}.
  \label{eq:appd-var-q}
\end{equation}
For each $Z$, any $T$ satisfying~\eqref{eq:appd-sdp} matches the linear term and decreases the quadratic cost upon passing from $(\mathcal{N}, Z)$ to $(C, T)$. Taking suprema establishes $g_{\mathcal{N}}(x,y,W) \le 0$ and thus $\Qss(\mathcal{N}) = 0$ by~\eqref{eq:appd-qss-zero-iff}. If only traceless directions $W_0$ are tested, the first equation in~\eqref{eq:appd-sdp} may be taken modulo $I_A\otimes K$ (the orthogonal complement of $\ker\operatorname{Tr}_A$): restricting the contraction $U$ to that kernel proves necessity, and~\eqref{eq:appd-var-q} proves sufficiency. On uncompressed spaces one first compresses $Z$ on both sides (preserving the linear term and decreasing both compressed squares) and then extends $T$ by zero.

Finally, for Kraus operators $\{C_h\}$ of $C$, write $C_{h,L} = C_h\otimes I_L$ and $C_{h,R} = C_h\otimes I_R$. The block rows $U_L = [C_{h,L}^* T]_h$ and $U_R = [C_{h,R}^* T^*]_h$ satisfy $U_L U_L^* = C^*(TT^*)$ and $U_R U_R^* = C^*(T^*T)$, so each quadratic constraint $U U^* \preceq M$ is equivalent by Schur complement to the linear matrix inequality
$\begin{psmallmatrix} M & U \\ U^* & I \end{psmallmatrix} \succeq 0$.
Thus~\eqref{eq:appd-sdp} is an explicit semidefinite program for every fixed $Z$.
\end{proof}

The quantifier structure of Proposition~\ref{prop:sdp-order} is $\forall L,R,Z\;\exists T$. Requiring a single fixed linear rule $T = \Theta(Z)$ amplified across all sizes is strictly more restrictive: expanding $Z = \sum_i E_i\otimes Z_i$ in an output matrix basis reduces the right-square inequality to positivity of the finite Gram matrix $G_{ij} = \mathcal{N}^*(E_i^* E_j) - C^*(\Theta(E_i)^*\Theta(E_j))$ (contracting with the column of $Z_i$ gives sufficiency, while $Z_i = \ket{1}\bra{i}$ recovers $[G_{ij}]$), and the left-square inequality similarly uses $E_i E_j^*$ and $Z_i = \ket{i}\bra{1}$. Because the linear equation need only hold on a basis, existence of a linear rule $\Theta$ is semialgebraic; Subsection~\ref{app:sub-ladder} proves that no such fixed-format certificate can be complete.

\subsection{Exact purification duality and signed measure-and-prepare compiler}
\label{app:sub-purification}

Let $x \succeq 0$ on $AL$ and $y \succeq 0$ on $AR$. Choose unnormalized purifications $u \in ALL'$ and $v \in ARR'$ of $x$ and $y$, and a vector $z \in ALR'$ satisfying $\operatorname{Tr}_{R'}\ket{z}\bra{v} = W$. In matrix form these conditions read $u u^* = x$, $v v^* = y$, and $z v^* = W$; the last equation is solvable if and only if $W \ker y = 0$ (since $\ker v^* = \ker y$), in which case taking $v = \sqrt{y}$ and $z = W(\sqrt{y})^+$ (with ${}^+$ the Moore--Penrose inverse, reducing to $W y^{-1/2}$ for $y > 0$) solves it. Note that the condition $W \ker y = 0$ can fail even when the input Sylvester denominator is invertible, as shown by $x = I$, $y = \ket{0}\bra{0}$, $W = \ket{0}\bra{1}$. Define the channel-independent dual triple on new auxiliary spaces $R', L'$ (in that order):
\begin{equation}
  \hat{x} = \operatorname{Tr}_R\ket{v}\bra{v}, \qquad
  \hat{y} = \operatorname{Tr}_L\ket{u}\bra{u}, \qquad
  \hat{W} = \operatorname{Tr}_L\ket{z}\bra{u}.
  \label{eq:appd-hat-triple}
\end{equation}

\begin{lemma}[Exact purification duality with kernel defect]
\label{lem:purification-duality}
Apply a Stinespring isometry of $\Phi$ to the $A$ index of $u, v, z$ and flatten the resulting tensors into matrices $U, V, Z$ with row and column spaces $(EL, BL')$, $(ER, BR')$, and $(EL, BR')$, respectively. Then
\begin{equation}
  q_{\Phi^c}(x,y,W) + q_\Phi(\hat{x},\hat{y},\hat{W})
  = \|z\|^2 - \|\Pi_{\ker U^*} Z \Pi_{\ker V}\|_{\mathrm{HS}}^2,
  \label{eq:appd-purif-duality}
\end{equation}
where $\Pi_K$ denotes the orthogonal projection onto $K$ and $\|z\|$ is the Hilbert-space norm of $z$ before flattening. Whenever the original backgrounds have full rank ($x, y > 0$), the right-hand side equals $\|z\|^2$, even if the dual backgrounds $\hat{x}, \hat{y}$ are singular.
\end{lemma}

\begin{proof}
The output triple for $\Phi^c(x,y,W)$ is $(U U^*, V V^*, Z V^*)$, while the output triple for $\Phi(\hat{x},\hat{y},\hat{W})$ is $(V^{\mathsf T}\bar{V}, U^{\mathsf T}\bar{U}, Z^{\mathsf T}\bar{U})$; for example, the $(br', b'l')$ entry of $\Phi(\hat{W})$ is $\sum_{e,l} Z_{el,br'}\overline{U_{el,b'l'}}$. Take full rectangular singular value decompositions $U = A_1 \Sigma C_1^*$ and $V = B_1 \Theta D_1^*$, and define $Z' = A_1^* Z D_1$. Write $a_i = (\Sigma\Sigma^*)_{ii}$ indexed by all rows of $U$ and $b_j = (\Theta^*\Theta)_{jj}$ indexed by all columns of $V$. In the bases $A_1, B_1$ the first output direction is $Z' \Theta^*$; in the bases $\bar{D}_1, \bar{C}_1$ the second output direction is $Z'^{\mathsf T}\Sigma$. Unpaired rectangular indices contribute zeros. Consequently, the two resolvent costs equal
\begin{equation*}
  \sum_{a_i + b_j > 0} |Z'_{ij}|^2 \frac{b_j}{a_i + b_j},
  \qquad
  \sum_{a_i + b_j > 0} |Z'_{ij}|^2 \frac{a_i}{a_i + b_j}.
\end{equation*}
Both directions lie in the ranges of their respective denominators because double-zero components vanish after multiplication by the singular values. Adding the two sums leaves precisely the omitted double-zero block $\Pi_{\ker U^*} Z \Pi_{\ker V}$, and since the Stinespring isometry and tensor flattening preserve norm ($\|Z\|_{\mathrm{HS}} = \|z\|$), this proves~\eqref{eq:appd-purif-duality}. If $x > 0$, then $U U^* = \Phi^c(x) \succeq \lambda_{\min}(x)\Phi^c(I_A)\otimes I_L$, so $\ker U^* = \{0\}$ on the compressed output support and the defect vanishes. More generally, even for singular $x$, if $\operatorname{ran} W \subseteq \operatorname{ran} x$ and $W\ker y = 0$, then the canonical $z = W(\sqrt{y})^+$ satisfies $z z^* \preceq c x$ for some finite $c$; applying $\Phi^c$ gives $Z Z^* \preceq c U U^*$, which again kills the kernel defect.
\end{proof}

We repeatedly apply a fixed-direction regularization limit. If $A \succeq 0$ and $D > 0$ are written in the block decomposition $\operatorname{ran} A \oplus \ker A$ with invertible block $A_1 > 0$, the Schur complement of $\epsilon D_{22}$ shows that the top-left block of $(A + \epsilon D)^{-1}$ equals
\begin{equation}
  \bigl[A_1 + \epsilon(D_{11} - D_{12} D_{22}^{-1} D_{21})\bigr]^{-1}
  \longrightarrow A_1^{-1}
  \qquad (\epsilon \downarrow 0).
  \label{eq:appd-schur-limit}
\end{equation}
When $\ker A = \{0\}$ this is ordinary inverse continuity, and when $\operatorname{ran} A = \{0\}$ the only admissible direction is zero. Adding $\epsilon I$ to each background supplies such a $D > 0$ after output compression, so any strict comparison in fixed admissible directions persists at full-rank backgrounds of the same dimensions.

Now let $\{F_j\}$ be finitely many measure-and-prepare channels on a common $n$-dimensional input,
\begin{equation*}
  F_j(\rho) = \sum_{i=1}^n \rho_{ii}\,\sigma_{ji},
  \qquad \sigma_{ji} \succeq 0, \quad \operatorname{Tr}\sigma_{ji} = 1,
\end{equation*}
with possibly varying output dimensions. Fix real weights $c_j$ satisfying $\sum_j c_j = 0$, and define $H = \sum_j c_j q_{F_j}$ and $C_* = \sum_j |c_j|$. On amplified inputs, $F_j$ acts only on the diagonal blocks $(x_i, y_i, W_i)$, producing $(\sum_i \sigma_{ji}\otimes x_i, \sum_i \sigma_{ji}\otimes y_i, \sum_i \sigma_{ji}\otimes W_i)$.

\begin{proposition}[Signed measure-and-prepare compiler]
\label{prop:signed-compiler}
There exists a single finite-dimensional CPTP map $\mathcal{N}$ such that
\begin{equation}
\begin{aligned}
  \Qss(\mathcal{N}) > 0 \iff {}&
  \exists\,\text{finite } L,R,\; x_i > 0,\; y_i > 0, \\
  &W_i : R \to L \text{ with } H(x,y,W) > 0,
\end{aligned}
\label{eq:appd-compiler-iff}
\end{equation}
where one may additionally require $\sum_i W_i = 0$. When all weights $c_j$ and prepared states $\sigma_{ji}$ are real-rational, $\mathcal{N}$ can be realized by a real-rational Stinespring isometry. The real-weight duality identity~\eqref{eq:appd-compiler-duality} below is exact without arithmetic hypotheses.
\end{proposition}

\begin{proof}
If $C_* = 0$, take the self-complementary copying isometry $\ket{i}\mapsto \ket{i,i}$, whose outputs coincide. Otherwise discard zero-weight terms and put $p_j = |c_j|/C_*$. Purify each $\sigma_{ji}$ to a unit vector $\psi_{ji} \in B_j E_{ji}$ with mutually orthogonal subspaces $E_{ji} \subset E_j$ for distinct $i$. Mapping $\ket{i} \mapsto \psi_{ji}$ is isometric by normalization and orthogonality, and tracing out $E_j$ kills off-diagonal input matrix units. Use this isometry directly when $c_j > 0$, and swap its two output factors when $c_j < 0$; denote the resulting maps by $\widetilde{V}_j$ with output spaces relabeled after the swap. On the orthogonal direct sums of all receiver and environment spaces, define
\begin{equation*}
  V_{\mathcal{N}} = \sum_j \sqrt{p_j}\,(\iota_{B_j}\otimes \iota_{E_j})\widetilde{V}_j,
\end{equation*}
where $\iota_{B_j}, \iota_{E_j}$ are the summand inclusions. Then $V_{\mathcal{N}}^* V_{\mathcal{N}} = \sum_j p_j I = I$. Either partial trace eliminates all cross terms between distinct flags, including for rectangular directions; within flag $j$ both the direction and the denominator acquire the factor $p_j$, contributing $p_j q$ while off-diagonal flag blocks carry zero direction. For any common purification triple $(u,v,z)$ of $(x,y,W)$, let $\ell_{F_j}$ denote the squared kernel defect in~\eqref{eq:appd-purif-duality}. Whenever the triples exist and all costs are admissible, Lemma~\ref{lem:purification-duality} and $\sum_j c_j = 0$ cancel the common $-\|z\|^2\sum_j c_j$ term and yield
\begin{equation}
\begin{aligned}
  C_* g_{\mathcal{N}}(x,y,W)
  &= \sum_j c_j \bigl(q_{F_j}(x,y,W) - q_{F_j^c}(x,y,W)\bigr) \\
  &= H(x,y,W) + H(\hat{x},\hat{y},\hat{W}) + \sum_j c_j \ell_{F_j}.
\end{aligned}
\label{eq:appd-compiler-duality}
\end{equation}
In particular, on full-rank original backgrounds $x, y > 0$,
\begin{equation}
  C_* g_{\mathcal{N}}(x,y,W) = H(x,y,W) + H(\hat{x},\hat{y},\hat{W}).
  \label{eq:appd-compiler-fullrank}
\end{equation}

Suppose the right-hand existence condition in~\eqref{eq:appd-compiler-iff} fails. On any full-rank (possibly coherent) input $(x,y,W)$, the diagonal blocks $x_i, y_i$ are strictly positive, so $H(x,y,W) \le 0$. For the second term $H(\hat{x},\hat{y},\hat{W})$, Lemma~\ref{lem:purification-duality} places every output direction in range; applying~\eqref{eq:appd-schur-limit} with fixed $\hat{W}$ expresses $H(\hat{x},\hat{y},\hat{W})$ as a limit of full-rank comparisons, each nonpositive by hypothesis, so $H(\hat{x},\hat{y},\hat{W}) \le 0$ as well. Hence $g_{\mathcal{N}}(x,y,W) \le 0$ for all full-rank inputs, and~\eqref{eq:appd-qss-zero-iff} yields $\Qss(\mathcal{N}) = 0$.

Conversely, suppose $H(x,y,W) > 0$ for diagonal blocks $x_i > 0, y_i > 0, W_i : R\to L$, and assemble them into block-diagonal inputs on the $n$-dimensional input register. For each $i$, the complementary channel $F_j^c$ outputs the blocks $(x_i, y_i, W_i)$ tensored with $\tau_{ji} = \operatorname{Tr}_{B_j}\ket{\psi_{ji}}\bra{\psi_{ji}}$ on orthogonal subspaces $E_{ji}$. Each positive eigenvalue $s$ of $\tau_{ji}$ contributes $s\langle W_i, (L_{x_i} + R_{y_i})^{-1} W_i\rangle$ and zero eigenvalues contribute zero, so summing over $i$ gives
\begin{equation*}
  q_{F_j^c}(x,y,W) = \sum_{i=1}^n \langle W_i, (L_{x_i} + R_{y_i})^{-1} W_i\rangle,
\end{equation*}
independent of $j$. Because $\sum_j c_j = 0$, the complementary sum cancels identically and $C_* g_{\mathcal{N}}(x,y,W) = H(x,y,W) > 0$, whence $\Qss(\mathcal{N}) > 0$ by~\eqref{eq:appd-qss-zero-iff}. Equation~\eqref{eq:appd-trace-removal} preserves block diagonality and enforces the optional trace constraint $\sum_i W_i = 0$.
\end{proof}

Proposition~\ref{prop:signed-compiler} has a quantitative dimension-transfer consequence used repeatedly below: any strict violation of~\eqref{eq:appd-qss-zero-iff} for $\mathcal{N}$ with $D = \max(\dim L, \dim R)$ yields a strict full-rank comparison $H > 0$ on two auxiliary spaces of dimensions at most $nD$. Indeed,~\eqref{eq:appd-compiler-fullrank} forces at least one of $H(x,y,W)$ and $H(\hat{x},\hat{y},\hat{W})$ to be strictly positive; using canonical square-root purifications gives $\dim L' = n\dim L$ and $\dim R' = n\dim R$, the second summand uses $(R', L')$, and~\eqref{eq:appd-schur-limit} preserves these dimensions.

\paragraph*{Singular counterexample to naive duality.}
The full-rank hypothesis in~\eqref{eq:appd-compiler-fullrank} cannot be dropped. Take $L = R = \mathbb{C}$, $x = y = \ket{0}\bra{0}$, and $W = \ket{1}\bra{0}$ on a qubit, with one-dimensional purifying spaces $u = v = \ket{0}$ and $z = \ket{1}$; the dual triple $(\hat{x},\hat{y},\hat{W})$ coincides with $(x,y,W)$. For the dephasing channel $F_1: \ket{a}\mapsto \ket{a,a}$, both outputs vanish on $W$, while $U = V = \ket{0}\bra{0}$ and $Z = \ket{1}\bra{1}$ in Lemma~\ref{lem:purification-duality} yield kernel defect $1$, so the sum of the two costs is $0$ despite $\|z\|^2 = 1$ (replacing $y$ by $I$ still leaves kernel defect $1$ under canonical purifications, because the column of $Z$ carries output index $1$ and reference index $0$ whereas $V$ carries only matched indices). Taking $F_2 = \operatorname{Tr}$, $F_2^c = \operatorname{id}$, and $c_1 = 1, c_2 = -1$ gives $H(x,y,W) = H(\hat{x},\hat{y},\hat{W}) = 0$, whereas
\begin{equation*}
  2 g_{\mathcal{N}} = q_{F_1} - q_{F_1^c} - q_{\operatorname{Tr}} + q_{\operatorname{id}}
  = 0 - 0 - 0 + 1 = 1,
\end{equation*}
with denominator eigenvalue $0+1$ on the identity branch so all directions are admissible (repeating each flag twice with amplitude $1/2$ gives a rational isometry). Perturbing both backgrounds to $\operatorname{diag}(1,\epsilon)$ leaves $H(x,y,W) = 0$ and changes the identity cost to $1/(1+\epsilon)$, which~\eqref{eq:appd-compiler-fullrank} assigns to the varying hatted comparison $H(\hat{x}_\epsilon, \hat{y}_\epsilon, \hat{W}_\epsilon)$ (whose limit differs from the fixed-direction limit~\eqref{eq:appd-schur-limit} at the singular triple).

\paragraph*{Rational factorization and arithmetic.}
To complete the real-rational assertion of Proposition~\ref{prop:signed-compiler}, apply symmetric pivoting and rational $LDL^*$ elimination to each real-rational positive semidefinite $k\times k$ state $\sigma_{ji}$ (as in Appendix~\ref{app:ppt-compiler}): each positive diagonal pivot $d$ subtracts a rank-one rational outer product leaving a positive semidefinite Schur complement, and if all remaining diagonal entries vanish then every off-diagonal entry vanishes by $2\times 2$ principal minors. By Lagrange's four-square theorem (proved explicitly in Appendix~\ref{app:ppt-compiler}), each nonnegative rational pivot $p/q$ ($p,q\in\mathbb{Z}$, $q>0$) satisfies $pq = \sum_{\nu=1}^4 a_\nu^2$ for integers $|a_\nu| \le \sqrt{pq}$ found by finite search, giving $p/q = \sum_{\nu=1}^4 (a_\nu/q)^2$ and hence $\sigma_{ji} = T T^*$ with at most $4k$ rational columns; vectorizing $T$ purifies $\sigma_{ji}$. Splitting each rational branch probability $p_j$ into four rational squares in the same way, realized via four mutually orthogonal copies on both output sides with the four signed rational amplitudes, reproduces the exact weighted cost $p_j q$ while keeping every isometry entry in $\mathbb{Q}$. Swapping outputs preserves rationality, and padding zero columns and unused flags bounds all output and environment dimensions independently of bit lengths. Gaussian-rational data work identically via Hermitian $LDL^*$ elimination with real pivots. For arbitrary real weights and real prepared states, Proposition~\ref{prop:signed-compiler} defines the finite channel over $\mathbb{R}$ (and over $\mathbb{C}$ in general).

\subsection{Operator-polynomial decoding, spectral binning, and fixed-size signed-path compilation}
\label{app:sub-poly-compiler}

We now construct a general fixed-size compiler translating an operator-polynomial separation on finite-dimensional bipartite POVM strategies into a single channel $\mathcal{N}$ via Proposition~\ref{prop:signed-compiler}. Let $F$ be a self-adjoint noncommutative polynomial in two commuting finite families of POVM effects $\{M_{q,a}\}$ and $\{N_{q',b}\}$ (preserving product order within each party). For a threshold $0 < \gamma \le 1$, consider the alternative hypotheses
\begin{equation}
\begin{aligned}
  \text{(high case)} &\quad \exists\,\text{finite strategy with } \langle \psi, F\psi\rangle \ge \gamma, \\
  \text{(low case)}  &\quad \forall\,\text{finite strategies, } \langle \psi, F\psi\rangle \le -\gamma.
\end{aligned}
\label{eq:appd-high-low}
\end{equation}
As verified below, the low-case proof remains valid when the low-case bound is assumed only on the two tested auxiliary dimensions and their interchange.

\subsubsection{Normalization and polynomial POVM decoding}

Assign one data label to every triple of party, question, and answer, together with two probe labels $+, -$, for a total of $n$ labels. Given diagonal blocks $x_i > 0$ on $L$, $y_i > 0$ on $R$, and $W_i : R\to L$, define locally on $L\otimes \bar{R}$:
\begin{equation}
\begin{gathered}
  X = \sum_i x_i, \qquad Y = \sum_i y_i, \qquad S = X\otimes I + I\otimes \bar{Y}, \\
  w_i = S^{-1/2}\operatorname{vec} W_i, \qquad
  P_i = S^{-1/2}(x_i\otimes I)S^{-1/2}, \\
  Q_i = S^{-1/2}(I\otimes \bar{y}_i)S^{-1/2}, \qquad
  P = P_0 = \sum_i P_i, \\
  Q = Q_0 = \sum_i Q_i = I - P, \qquad
  A_i = X^{-1/2} x_i X^{-1/2}, \\
  B_i = \bar{Y}^{-1/2} \bar{y}_i \bar{Y}^{-1/2}.
\end{gathered}
\label{eq:appd-norm-data}
\end{equation}
Here $0$ denotes the sum letter without an input position. Because $X\otimes I$ and $I\otimes \bar{Y}$ commute with $S$,
\begin{equation*}
  P_i = \sqrt{P}(A_i\otimes I)\sqrt{P}, \qquad
  Q_i = \sqrt{Q}(I\otimes B_i)\sqrt{Q},
\end{equation*}
where $\{A_i\}$ and $\{B_i\}$ are local POVMs and $P_i, Q_i$ are contractions with generally nonzero cross commutators. Consider first the probe subspace $w_+ = w$, $w_- = -w$, and $w_i = 0$ on all data labels. The antiunitary $J\operatorname{vec} W = \operatorname{vec} W^*$ maps $L\otimes\bar{R}$ to $R\otimes\bar{L}$; exchanging backgrounds and taking adjoints defines the mirror data
\begin{equation}
  (P_i, Q_i, w)^\# = (J Q_i J^{-1}, J P_i J^{-1}, J w).
  \label{eq:appd-mirror}
\end{equation}

To decode $s \ge 1$ questions on one side from a single POVM $\{A_i\}$, set $m = k = 4s$. For each question $q$, put
\begin{equation*}
\begin{gathered}
  D_a = m A_{q,a}, \qquad T = \sum_a D_a, \\
  h(T) = \left(I - \frac{T-I}{2k}\right)^k, \qquad M_a = h(T) D_a h(T).
\end{gathered}
\end{equation*}
Here $0 \preceq T \preceq mI$. The sum $\sum_a M_a$ equals $g(T)$ for $g(t) = t(1 + (1-t)/(2k))^{2k}$, whose derivative is $g'(t) = (1+(1-t)/(2k))^{2k-1}(1 + 1/(2k))(1-t)$. Because the base $1 + (1-t)/(2k)$ is strictly positive on $[0,m]$, we have $0 \le g(t) \le g(1) = 1$, so adding $I - g(T)$ to the first effect produces a valid POVM. Conversely, encoding any desired local POVM effects divided by $m$ yields $T = I$ for every question and recovers the effects exactly, using total operator weight $sI/m = I/4$. Apply the same decoder on the opposite side.

Substituting both decoders into $F$, expressing each underlying POVM effect as twice a formal variable, and separating left and right parties by tensor commutation before any substitution of~\eqref{eq:appd-norm-data} gives
\begin{equation}
\begin{gathered}
  f = \operatorname{Re}\sum_{u,v} c_{uv}\, u\, v, \qquad
  d \ge \max\Bigl(1, \max_{u,v}(|u|+|v|)\Bigr), \\
  C \ge 1 + \sum_{u,v}(|\operatorname{Re} c_{uv}| + |\operatorname{Im} c_{uv}|),
\end{gathered}
\label{eq:appd-decoded-f}
\end{equation}
where each word $u$ is a left-party ordered product, $v$ is a right-party ordered product (the empty word being $I$), and $\operatorname{Re} T = (T + T^*)/2$. Evaluating $f$ on half of each true local POVM recovers the decoded score of $F$.

In the high case of~\eqref{eq:appd-high-low}, both orientations can be realized simultaneously. Given a finite strategy $(\psi, M, N)$ on $\mathsf{A}\otimes \mathsf{B}$, take $L = \mathsf{A}\otimes\overline{\mathsf{B}}$, $\bar{R} = \mathsf{B}\otimes\overline{\mathsf{A}}$, and
\begin{equation*}
  w_{(a,d),(b,c)} = \psi_{ab}\overline{\psi_{cd}},
\end{equation*}
a reordering of the unit vector $\psi\otimes\bar{\psi}$. Place $M/m_1$ and $\bar{N}/m_2$ on the two factors of $L$, and $N/m_2$ and $\bar{M}/m_1$ on the two factors of $\bar{R}$ (where $m_1, m_2$ are the two decoder scales), giving each probe label $I/4$ on both sides. Setting $x_i = A_i$ and $\bar{y}_i = B_i$ gives $X = Y = I$ and $P = Q = I/2$. The first orientation acts on $(a,b)$; in the mirror~\eqref{eq:appd-mirror} the coefficients on $(c,d)$ are $\psi_{cd}$ and the conjugated measurements become $M, N$, so both orientations achieve the original score even when $F$ has complex coefficients. Mixing each block with $I/n$ by a common small positive fraction preserves $X = Y = I$ while making all blocks strictly positive definite.

\subsubsection{Spectral binning for noncommuting letters}

Let $\operatorname{Sh}_{P,Q}(u,v)$ denote the arithmetic mean of the $\binom{|u|+|v|}{|u|}$ interleavings of $u$ and $v$ that preserve both internal orders (counted by positions); a pure word has a single interleaving. Replacing $uv$ by $\operatorname{Sh}_{P,Q}(u,v)$ in~\eqref{eq:appd-decoded-f} produces $f_{\mathrm{sh}}$. Let $\mathcal{U}$ consist of the empty word and all pure data words on either side of length at most $d$, set $N = |\mathcal{U}|$, and define
\begin{equation}
\begin{gathered}
  E(w) = \sum_{U\in\mathcal{U}} \|(P - I/2) U w\|^2, \qquad
  b = \frac{\gamma}{200 C (d+1)^2}, \\
  \tau = \frac{b^6}{36 N}, \qquad
  \lambda = \frac{C+2}{\tau}, \qquad
  p(w) = \langle w, f_{\mathrm{sh}} w\rangle - \lambda E(w).
\end{gathered}
\label{eq:appd-penalized-p}
\end{equation}
Because $(P - I/2)^2 = (Q - I/2)^2$, every term in $E(w)$ is the expectation of a pure polynomial involving the sum letter $0$, of degree at most $2d + 2$.

\begin{lemma}[Spectral binning for noncommuting letters]
\label{lem:spectral-binning}
In the low case of~\eqref{eq:appd-high-low} (even when assumed only on the spaces $L, \bar{R}$ and their interchange), every normalized datum~\eqref{eq:appd-norm-data} satisfies $p(w) \le -3\gamma\|w\|^2/4$. In the high-case construction prior to full-rank perturbation, the specified unit vector $w$ satisfies $p(w), p(w^\#) \ge \gamma$.
\end{lemma}

\noindent\textit{Proof strategy.}---In the low case with small penalty $E(w) < \tau$, we partition the spectra of $\ln X$ and $\ln\bar{Y}$ by a common randomly shifted logarithmic grid of width $b$. Averaging over the shift yields a matched-bin projection $M$ with leakage at most $b$ on every short pure word; pinching $A_i, B_i$ inside each bin creates commuting local POVMs whose letters approximate $P_i, Q_i$ on short words and nearly commute with opposite-side words, allowing right-to-left replacement in every interleaved monomial.

\begin{proof}
In the high construction, opposite letters commute, carry scaling $1/2$, and satisfy $P = I/2$, so $E(w) = 0$ and both orientations give at least $\gamma$. For the low case, homogeneity reduces to $\|w\| = 1$. If $E(w) \ge \tau$, contractivity of all letters gives $p(w) \le C - \lambda\tau = -2 < -3\gamma/4$. Assume therefore that $E(w) < \tau$.

Partition the spectra of $\ln X$ and $\ln\bar{Y}$ using the same half-open grid of width $b$ shifted uniformly at random in $[0,b)$. Let $D_j$ and $F_j$ be the spectral projections onto interval $j$, and set $M = \sum_j D_j\otimes F_j$. For logarithmic eigenvalues $s, t$, the corresponding eigenvalue of $P$ is $r = (1 + e^{t-s})^{-1}$. The probability that $s$ and $t$ fall in different bins equals $\min(1, |s-t|/b) \le 6|r - 1/2|/b$, because the derivative of $\ln(r/(1-r))$ on $[1/4, 3/4]$ is at most $16/3 < 6$, while outside $[1/4, 3/4]$ the bound $6|r - 1/2|/b > 1$. Spectral decomposition and two applications of Cauchy--Schwarz give
\begin{equation*}
\begin{aligned}
  \mathbb{E}\sum_{U\in\mathcal{U}} \|(I - M) U w\|^2
  &\le \frac{6}{b}\sum_{U\in\mathcal{U}} \langle U w, |P - I/2| U w\rangle \\
  &\le \frac{6}{b}\sum_{U\in\mathcal{U}} \|U w\|\,\|(P - I/2) U w\| \\
  &\le \frac{6}{b}\sqrt{N E(w)} < b^2.
\end{aligned}
\end{equation*}
Fix one grid shift achieving $\sum_{U\in\mathcal{U}} \|(I-M)Uw\|^2 \le b^2$; then $\|(I-M)Uw\| \le b$ for every $U \in \mathcal{U}$, including $U = I$.

Define commuting pinched operators
\begin{equation*}
  \widetilde{P}_i = \frac{1}{2}\Bigl(\sum_j D_j A_i D_j\Bigr)\otimes I,
  \qquad
  \widetilde{Q}_i = \frac{1}{2}\, I\otimes\Bigl(\sum_j F_j B_i F_j\Bigr).
\end{equation*}
Doubling these families produces local POVMs on $L$ and $\bar{R}$, and $\widetilde{P}_i, \widetilde{Q}_j$ commute across parties and with $M$. Write $\widetilde{T}_i$ for the pinched replacement of $T_i \in \{P_i, Q_i\}$. The derivatives of $\sqrt{r}$ and $\sqrt{1-r}$ with respect to $s-t$ have absolute values $\sqrt{r}(1-r)/2$ and $r\sqrt{1-r}/2$, both at most $1$, so on the matched-bin subspace $\operatorname{ran} M$ both $\sqrt{P}$ and $\sqrt{Q}$ differ from $I/\sqrt{2}$ by at most $b$ in operator norm. Since $M(A_i\otimes I)M = \sum_j D_j A_i D_j\otimes F_j$ and $M(I\otimes B_i)M = \sum_j D_j\otimes F_j B_i F_j$ by orthogonality of distinct bins, replacing each square root in turn gives $\|M(T_i - \widetilde{T}_i)M\| \le 2b$.

If $U$ and $T_i U$ are both in $\mathcal{U}$ on the same side, put $h = U w$ and decompose
\begin{equation*}
\begin{aligned}
  (T_i - \widetilde{T}_i)h
  &= (I-M)T_i h - (I-M)\widetilde{T}_i h \\
  &\quad + M T_i(I-M)h + M(T_i - \widetilde{T}_i)M h.
\end{aligned}
\end{equation*}
The four terms have norms at most $b, b, b, 2b$ (from output leakage, commutation with $M$, input leakage, and the compressed bound), yielding
\begin{equation}
  \|(T_i - \widetilde{T}_i) U w\| \le 5b, \qquad
  \|(U - \widetilde{U}) w\| \le 5|U|b,
  \label{eq:appd-pure-word-bound}
\end{equation}
where the second bound follows by replacing letters from left to right so that each unchanged suffix lies in $\mathcal{U}$ and each replaced prefix is a contraction.

For mixed suffixes, let $V'$ be any opposite-side word of replaced letters. For a left letter $P_i$, replacing $t$ in $\sqrt{P}$ everywhere by the center of its right bin alters $\sqrt{P}$ by at most $b$ in norm (by the derivative bound) and yields a matrix that is scalar on each right bin for every fixed left eigenvalue, hence commutes with $V'$; thus $\|[\sqrt{P}, V']\| \le 2b$. Because $A_i\otimes I$ commutes with $V'$, the product commutator expansion gives $\|[P_i, V']\| \le 4b$. Replacing $s$ by its left bin center in $\sqrt{Q}$ analogously yields $\|[Q_i, V']\| \le 4b$.

Now replace every letter in an interleaving of $(u,v)$ from right to left. At each step the already replaced suffix commutes across sides and reorders as $V'\widetilde{U}$ with $U$ on the current side ($|T_i U| \le d$). Setting $D_i = T_i - \widetilde{T}_i$ (so $\|D_i\| \le 2$ and $[\widetilde{T}_i, V'] = 0$),
\begin{equation*}
\begin{aligned}
  \|D_i V' \widetilde{U} w\|
  &\le \|[T_i, V']\| + \|D_i U w\| + \|D_i\|\,\|(\widetilde{U} - U)w\| \\
  &\le 4b + 5b + 10 d b.
\end{aligned}
\end{equation*}
Because unreplaced prefixes are contractions, summing over positions, averaging over interleavings, and summing against $|c_{uv}|$ changes $\langle w, f_{\mathrm{sh}} w\rangle$ by at most
\begin{equation*}
  C d (9 + 10 d) b
  = \frac{d(9 + 10 d)}{200(d+1)^2}\,\gamma < \frac{\gamma}{20} < \frac{\gamma}{4}.
\end{equation*}
The replaced letters decode to a valid bipartite POVM strategy on $L\otimes\bar{R}$, whose score is at most $-\gamma$ by the low-case hypothesis. Subtracting $\lambda E(w) \ge 0$ gives $p(w) \le -3\gamma/4$, with no spectral lower bound on $X$ or $Y$ entering the estimates.
\end{proof}

\subsubsection{Signed paths and finite step size}

We compile any real linear combination of terms of the form
\begin{equation}
  r(w) = \operatorname{Re}\bigl(z\langle w, \operatorname{Sh}_{P,Q}(u,v)w\rangle\bigr),
  \qquad z \in \{1, \mathrm{i}\},
  \label{eq:appd-signed-term}
\end{equation}
where $u$ and $v$ are words in data and sum letters; this covers both~\eqref{eq:appd-penalized-p} and the seven-label ladder polynomial of Subsection~\ref{app:sub-ladder}. We first allow unnormalized positive preparation matrices of common trace $k_0$; dividing each matrix by $k_0$ divides the resulting resolvent form by $k_0$.

Write $l = |u|$, $h = |v|$, and $m = l + h$. For $m \ge 1$, take two disjoint paths $a_0,\dots,a_l$ and $b_0,\dots,b_h$ with $k_0 = m + 2$ vertices in total (either path may be a single vertex), labeling their edges sequentially by the letters of $u$ and $v$. Assign each edge $e$ an independent uniform sign $\epsilon_e \in \{\pm 1\}$. For each input label $i$, let $K_i$ be the real symmetric adjacency matrix carrying entry $\epsilon_e$ on each edge labeled $i$ or $0$ and zero elsewhere; in particular $K_+ = K_-$. For $0 < t \le 1/16$, set
\begin{equation}
\begin{gathered}
  T_0 = \ket{a_0}\bra{b_0} + z\ket{a_l}\bra{b_h}, \qquad T = T_0 + T_0^*, \\
  \delta = t^{m+1}, \qquad s_+ = 1, \quad s_- = -1, \quad s_{\mathrm{data}} = 0, \\
  \sigma_i = I + t K_i + \delta s_i T.
\end{gathered}
\label{eq:appd-path-prep}
\end{equation}
All perturbations have zero diagonal. Absolute row sums bound $\|K_i\|, \|T\| \le 2$ (even if the two bridges share an endpoint), the two bridges are distinct so $\|T\|_{\mathrm{HS}}^2 = 4$, every eigenvalue of $\sigma_i$ lies in $1 \pm 2(t+\delta) \subset [1/2, 2]$, and $\operatorname{Tr}\sigma_i = k_0$.

Let $q_\epsilon$ be the resulting unnormalized resolvent form, ordering output row and conjugate column ahead of the auxiliary pair. Applying the congruence $C_S = I\otimes I\otimes S^{-1/2}$ to both the denominator $D$ and direction vector $v_0$ gives $\langle v_0, D^{-1} v_0\rangle = \langle C_S v_0, (C_S D C_S)^{-1} C_S v_0\rangle$. On the probe subspace ($\sigma_+ - \sigma_- = 2\delta T$), the transformed direction is $2\delta\operatorname{vec}(T)\otimes w$, and the transformed denominator is $I + t H_\epsilon + \delta G_0$, where
\begin{equation*}
\begin{aligned}
  H_\epsilon &= \sum_i (K_i\otimes I\otimes P_i + I\otimes \bar{K}_i\otimes Q_i), \\
  G_0 &= \sum_i (s_i T\otimes I\otimes P_i + I\otimes \overline{s_i T}\otimes Q_i).
\end{aligned}
\end{equation*}
Tensoring $-2I \preceq K_i, s_i T \preceq 2I$ with positive contractions summing to $\sum_i(P_i + Q_i) = I$ gives $\|H_\epsilon\|, \|G_0\| \le 2$, hence $\|t H_\epsilon + \delta G_0\| \le 4t \le 1/4$.

Define the real signed average
\begin{equation}
  D_{u,v,z} = \frac{\mathbb{E}_\epsilon\bigl[(\prod_e \epsilon_e)\, q_\epsilon / (4\delta^2)\bigr]}
                   {4(-t)^m \binom{m}{l}}.
  \label{eq:appd-Duvz}
\end{equation}
We verify that on the probe subspace,
\begin{equation}
  \left|D_{u,v,z} - \frac{1}{2}\bigl(r(w) + r(w^\#)\bigr)\right|
  \le (16 + 2\cdot 4^{m+1}) t\,\|w\|^2.
  \label{eq:appd-Duvz-err}
\end{equation}
Removing $\delta G_0$ from $(I + t H_\epsilon + \delta G_0)^{-1}$ changes the inverse by at most $16\delta$ in norm (each inverse has norm at most $2$, using the relaxed bound $\|G_0\|\le 4$). Truncating the Neumann series of $(I + t H_\epsilon)^{-1}$ after degree $m$ leaves remainder norm at most $(4t)^{m+1}/(1 - 4t) \le 2(4t)^{m+1}$. After dividing by $4\delta^2$ the squared direction norm is $4\|w\|^2$, and the absolute weights in the signed expectation sum to $1$, bounding the error in~\eqref{eq:appd-Duvz} by
\begin{equation*}
  \frac{16\delta + 2(4t)^{m+1}}{t^m\binom{m}{l}}\,\|w\|^2
  \le (16 + 2\cdot 4^{m+1}) t\,\|w\|^2.
\end{equation*}
For the retained Neumann polynomial, write $H_\epsilon = \sum_e \epsilon_e H_e$. By independence of $\epsilon_e$ and the multiplier $\prod_e \epsilon_e$, an ordered product has nonzero expectation only if every edge appears an odd number of times. Hence all degrees below $m$ vanish, and at degree $m$ every edge appears exactly once with coefficient $(-t)^m$; each sum-letter edge contributes $P$ or $Q$ because it occurs in every $K_i$. In the $a\otimes\bar{b}$ block, reading the matrix entry from $(a_0, b_0)$ to $(a_l, b_h)$ forces monotonic traversal of both paths (a walk returning to its starting endpoint would traverse an edge twice), producing all $\binom{m}{l}$ interleavings in row-to-column order; together with the adjoint reverse entry, the endpoint weights $1, z$ contribute $2\binom{m}{l}\operatorname{Re}(z\langle w, \operatorname{Sh}_{P,Q}(u,v)w\rangle) = 2\binom{m}{l}r(w)$. In the $b\otimes\bar{a}$ block the endpoint weights are $1, \bar{z}$ and $P, Q$ are interchanged, contributing $2\binom{m}{l}\operatorname{Re}(\bar{z}\langle w, \operatorname{Sh}_{Q,P}(u,v)w\rangle) = 2\binom{m}{l}r(w^\#)$ by antiunitarity of $J$ in~\eqref{eq:appd-mirror}. No edges connect the two blocks (and if one path has length $0$, the other is still forced to its opposite end). Dividing by $4(-t)^m\binom{m}{l}$ proves~\eqref{eq:appd-Duvz-err}. For $m = 0$, the imaginary constant contributes zero; for $z = 1$, use two vertices, a single bridge $T = \ket{a}\bra{b} + \ket{b}\bra{a}$, $K_i = 0$, and $\delta = t$, where $\|T\|_{\mathrm{HS}}^2 = 2$ and $q/(8\delta^2)$ has target $\|w\|^2$ with error at most $16 t\|w\|^2$ by the same inverse-difference bound.

Expanding~\eqref{eq:appd-penalized-p} (including $\lambda E$) into terms of the form~\eqref{eq:appd-signed-term}, let $M$ be a positive integer bounding all word lengths and let $L_0$ be (an upper bound on) one plus the sum of absolute real coefficients. Taking a working margin $\delta \in (0,\gamma]$ (with $\delta = \gamma$ in the semialgebraic parameterization, and a positive rational $\delta \le \gamma$ together with a rational $L_0$ when rational channel data are required, keeping the score polynomial fixed), set
\begin{equation}
  t = \frac{\delta}{64 L_0 (16 + 4^{M+1})} \le \frac{1}{16}.
  \label{eq:appd-step-t}
\end{equation}
Summing the signed combinations defines $H_0$ on all directions and satisfies on the probe subspace
\begin{equation}
\begin{aligned}
  \left|H_0 - \frac{1}{2}\bigl(p(w) + p(w^\#)\bigr)\right|
  &\le L_0 (16 + 2\cdot 4^{M+1}) t\,\|w\|^2 \\
  &\le \frac{\delta}{32}\|w\|^2 \le \frac{\delta}{8}\|w\|^2 \le \frac{\gamma}{8}\|w\|^2,
\end{aligned}
\label{eq:appd-H0-err}
\end{equation}
uniformly in auxiliary dimensions and in the spectra of the positive backgrounds.

\subsubsection{Free directions and fixed-size semialgebraic parameterization}

Write $H_0 = \sum_j \alpha_j q_j^{\mathrm{un}} = \sum_j \alpha_j k_j q_{F_j}$ after dividing each preparation by its trace $k_j$, and define
\begin{equation*}
  H_1 = H_0 - \Bigl(\sum_j \alpha_j k_j\Bigr) q_{\operatorname{Tr}},
  \qquad
  K = 1 + 8n \sum_j |\alpha_j| k_j.
\end{equation*}
By~\eqref{eq:appd-trace-removal} we may test $H_1$ on $\sum_i W_i = 0$ (equivalently $\sum_i w_i = 0$), where $H_1 = H_0$. For any tuple $\mathbf{w} = (w_i)_i$, decompose
\begin{equation*}
\begin{gathered}
  w = \frac{w_+ - w_-}{2}, \qquad \mathbf{u} = (w, -w, 0, \dots, 0), \qquad \mathbf{e} = \mathbf{w} - \mathbf{u}, \\
  a^2 = \|\mathbf{e}\|^2 = \frac{1}{2}\|w_+ + w_-\|^2 + \sum_{\mathrm{data}} \|w_i\|^2.
\end{gathered}
\end{equation*}
Let $D$ be the classical channel merging the two probe labels $+, -$ and keeping every data label distinct. For each output class $J_0$, the class denominator $S_{J_0} = \sum_{i\in J_0}(x_i\otimes I + I\otimes \bar{y}_i)$ obeys $0 < S_{J_0} \preceq S$, so conjugation by $S^{-1/2}$ and inversion yield $S_{J_0}^{-1} \succeq S^{-1}$. Because the class direction is $\sum_{i\in J_0}\operatorname{vec} W_i$, on the trace-zero constraint we obtain
\begin{equation}
  q_D - q_{\operatorname{Tr}} = q_D
  \ge \|w_+ + w_-\|^2 + \sum_{\mathrm{data}} \|w_i\|^2 \ge a^2,
  \label{eq:appd-probe-penalty}
\end{equation}
while both $q_D$ and $q_{\operatorname{Tr}}$ vanish on the probe subspace. For each unnormalized term of trace $k_j$, the normalized direction map $\mathbf{w} \mapsto \sum_i \operatorname{vec}(\sigma_i)\otimes w_i$ has norm at most $(\sum_i \|\sigma_i\|_{\mathrm{HS}}^2)^{1/2} \le 2\sqrt{n k_j}$, and the normalized denominator is at least $I/2$ by $\sigma_i \succeq I/2$ and~\eqref{eq:appd-norm-data}; hence each term has operator norm at most $8n k_j$, and $\|H_0\| \le K$.

Form the zero-sum comparison
\begin{equation}
  H = H_1 - \left(K + \frac{8K^2}{\delta} + 1\right)(q_D - q_{\operatorname{Tr}}).
  \label{eq:appd-H-final}
\end{equation}
In the low case of~\eqref{eq:appd-high-low},~\eqref{eq:appd-H0-err} and Lemma~\ref{lem:spectral-binning} yield $H_0(\mathbf{u}) \le -(3\gamma/4 - \delta/8)\|w\|^2 \le -5\delta\|w\|^2/8 \le -\delta\|w\|^2/2$. The error quadratic term is bounded by $K a^2$, and the cross term is bounded by $2\sqrt{2} K \|w\| a \le (\delta/4)\|w\|^2 + (8K^2/\delta)a^2$; subtracting the penalty in~\eqref{eq:appd-H-final} gives $H \le -(\delta/4)\|w\|^2 - a^2 \le 0$ on $\sum_i W_i = 0$ (including when $w = 0$). In the high case, taking $\operatorname{vec} W_i = S^{1/2} w_i$ on the probe subspace gives zero penalty and at least $(\gamma - \delta/8)\|w\|^2 \ge 7\gamma/8 > 0$ on the unit vector by~\eqref{eq:appd-H0-err}. At the possibly singular initial blocks, the path denominators remain strictly positive because $X = Y = I$ and $\sigma_i \succeq I/2$, so mixing each block with a small positive multiple of $I/n$ preserves $H > 0$ by continuity while keeping the probe penalty zero. Proposition~\ref{prop:signed-compiler} therefore outputs a single channel $\mathcal{N}$ with $\Qss(\mathcal{N}) = 0$ in the low case and $\Qss(\mathcal{N}) > 0$ in the high case.

The construction~\eqref{eq:appd-signed-term}--\eqref{eq:appd-H-final} applies identically to any homogeneous probe score obeying the two orientation bounds of Lemma~\ref{lem:spectral-binning}, including bounds restricted to specified auxiliary dimensions. For fixed measurement alphabets and degree bound $M$, one pre-lists all word pairs of length at most $M$, both phases $z \in \{1, \mathrm{i}\}$, and all $2^m$ sign configurations (largest preparation size $M+2$), reserves both positive and negative sign slots for every coefficient with weights proportional to $(|c_j| \pm c_j)/2$ while retaining unused slots, and keeps the two penalty channels $D$ and $\operatorname{Tr}$ distinct so that $C_* > 0$. This fixes the input, output, and environment dimensions of $\mathcal{N}$ independently of parameter precision.

We separate two realizations of the same signed comparison list $H$. First, for the semialgebraic parameterization (denoted $\mathcal{N}_{\mathrm{sa}}$ below), take $\delta = \gamma$ and use the unique positive semidefinite square root $R \succeq 0$ ($R^2 = \sigma$) to purify each prepared state; then every Choi entry of $\mathcal{N}_{\mathrm{sa}}$ is a semialgebraic function of the real input parameters (involving only absolute values, positive roots, finite sums, products, and divisions by strictly positive quantities), while the logarithmic grid and strategy choices appear only in the analysis. Second, for effective rational sequences, assume the expanded probe coefficients are rational (with phases $1$ or $\mathrm{i}$) and choose rational $L_0$ and a positive rational working margin $\delta \le \gamma$ in~\eqref{eq:appd-step-t}--\eqref{eq:appd-H-final} (in our applications below, $\gamma_j$ is dyadic or $\delta = \gamma = 1/4$); applying the rational four-square factorizations of Subsection~\ref{app:sub-purification} with fixed padding and flag splitting produces a Gaussian-rational Stinespring isometry (and a real-rational Stinespring isometry whenever all prepared states are real, $z = 1$), avoiding irrational canonical square-root blocks such as $\sqrt{1-t^2}\,I/2$ that can appear when a negative flag swaps outputs of $\mathcal{N}_{\mathrm{sa}}$. Crucially, for any fixed signed list $H$, both realizations have the exact same $g_{\mathcal{N}}$ on every full-rank triple $(x,y,W)$: indeed,~\eqref{eq:appd-compiler-fullrank} expresses $C_* g_{\mathcal{N}}$ solely in terms of $H(x,y,W) + H(\hat{x},\hat{y},\hat{W})$, and splitting a flag of weight $p$ into orthogonal copies of weights $p_a$ preserves its contribution since $\sum_a p_a = p$ (equivalently, changing purifications acts by output isometries on the relevant supports). Consequently, both realizations agree identically on $\Qss > 0$ and on the minimum rectangular witness dimension $\Dres(\mathcal{N})$.

\subsubsection{Sylvester semialgebraic test and uniform continuity bound}

For any fixed pair of auxiliary dimensions $(L, R)$, strict positivity of $g_{\mathcal{N}}(x,y,W)$ in~\eqref{eq:appd-qss-zero-iff} is an existential first-order condition over the real closed field: split all matrix entries into real and imaginary parts, express $x > 0$ and $y > 0$ via positivity of leading principal minors, and replace each resolvent inversion by the linear Sylvester equation
\begin{equation*}
  \Phi(x) Z_\Phi + Z_\Phi \Phi(y) = \Phi(W).
\end{equation*}
A solution $Z_\Phi$ exists on the compressed output support, and every solution gives the same value of $\operatorname{Re}\langle \Phi(W), Z_\Phi\rangle$ because any ambiguity lies in the orthogonal kernel. Using the unique positive semidefinite square root of the unnormalized Choi matrix $J_{\mathcal{N}}$ to specify $\mathcal{N}^c$, Tarski--Seidenberg real quantifier elimination~\cite{Tarski1951,Seidenberg1954} implies that for every fixed $(L,R)$ the strict test locus is semialgebraic in the Choi coordinates of $\mathcal{N}$ and decidable on algebraic channel descriptions. In particular, enumerating $(L,R)$ halts precisely when $\Qss(\mathcal{N}) > 0$ (certifying $\mathrm{RE}$-membership of $\{\Qss > 0\}$ on algebraic descriptions).

The same finite-size quantifier-elimination argument applies to detecting a strict violation in some finite dimension $k$ under algebraic polynomial matrix and trace constraints (at each order $k$, the normalized trace $\tau_k = k^{-1}\operatorname{Tr}$ introduces only $1/k$, with no promise needed on the magnitude of a strict violation). We note that an unconstrained single-trace homogeneous quadratic form $\sum_{i,j} a_{ij}\tau_k(X_i X_j)$ ($a_{ij}\in\mathbb{R}$) in Hermitian variables reduces by expansion in a real orthonormal Hermitian basis to a sum of copies of the scalar coefficient form, with scalar counterexamples already possible in dimension one (by contrast, products of traces such as $\tau_k(X^2) - 2\tau_k(X)^2$ do not reduce to dimension one).

We also record a uniform regularization estimate needed for channel limits in Subsection~\ref{app:sub-accum}. Fix $x > 0$, $y > 0$, and $W$, and let $c > 0$ be any upper bound on $\|x^{-1/2} W y^{-1/2}\|$. By Schur complement, $\begin{psmallmatrix} c x & W \\ W^* & c y \end{psmallmatrix} \succeq 0$. Complete positivity of $\Phi$ transfers this block inequality to the output triple $(a,b,d) = (\Phi(x), \Phi(y), \Phi(W))$, which forces the kernel rows and columns of $d$ to vanish (testing scalar two-dimensional restrictions) and gives $d = a^{1/2} K b^{1/2}$ with $\|K\| \le c$ upon inverting on the supports. Evaluating in eigenbases of $a$ and $b$, for every $\epsilon > 0$,
\begin{equation}
\begin{aligned}
  0 &\le q_\Phi(x,y,W) - \langle d, (L_a + R_b + \epsilon I)^{-1} d\rangle \\
  &\le \sum_{a_i + b_j > 0} \frac{c^2 a_i b_j \epsilon}{(a_i + b_j)(a_i + b_j + \epsilon)}
  \le \frac{c^2 \epsilon}{4}(\dim a)(\dim b),
\end{aligned}
\label{eq:appd-unif-reg}
\end{equation}
where $\dim a$ and $\dim b$ denote the matrix orders of $a$ and $b$ and we used $a_i b_j \le (a_i+b_j)^2/4$. Because the regularized denominator is at least $\epsilon I$, the regularized form is continuous in the channel $\Phi$ with certified error bound~\eqref{eq:appd-unif-reg} uniform over all channels of fixed dimensions (avoiding any discontinuous output-rank computation). In particular, for any finite computable real coefficients and computable preparation states, strict positivity of a signed comparison~\eqref{eq:appd-compiler-iff} persists on the dense set of Gaussian-rational $(x_i > 0, y_i > 0, W_i)$ (by continuity on fixed output supports under positive input lower bounds), so a search interleaving auxiliary dimensions, Gaussian-rational entries, and regularization precision $\epsilon$ semidecides strict positivity; applying Theorem~\ref{thm:superactivation}'s game reduction to this search machine then produces a real-rational channel preserving the yes/no decision (though not necessarily the dimensions or numerical costs).

\subsection{Degree-six ladder obstruction, fixed-dimension non-semialgebraicity, and proof of Theorem~\ref{thm:nonsemialgebraic}}
\label{app:sub-ladder}

We now apply the compiler of Subsections~\ref{app:sub-sdp}--\ref{app:sub-poly-compiler} to explicit operator polynomials, completely independently of $\mathrm{MIP}^* = \mathrm{RE}$.

\subsubsection{A degree-six finite ladder operator relation}

On each side introduce four binary POVMs with first effects $H, P, C, D$ and $H', P', C', D'$ (notation local to the ladder), where each effect satisfies $0 \preceq G \preceq I$ and its complement is $I - G$. Set
\begin{equation*}
  U = (2C - I) + \mathrm{i}(2D - I), \qquad 0 < r \le 1.
\end{equation*}
For any unit vector $\xi$ on the bipartite space, define the penalty $\sum_R \|R\xi\|^2$ summed over the nine residuals (with a right identity understood on each left-only operator)
\begin{equation}
\begin{gathered}
  G\otimes I - I\otimes G' \quad (G = H, P, C, D), \\
  P^2 - P, \qquad H P - P, \qquad U^* U - I, \qquad U U^* - I, \\
  U^* H U - \bigl[H + r(I - P) - P\bigr].
\end{gathered}
\label{eq:appd-ladder-res}
\end{equation}
Let $e(r)$ be the infimum of this penalty over all finite dimensions, local effects, and unit vectors $\xi$. Each residual has degree at most $3$, so $\sum_R R^* R$ is a polynomial of degree at most $6$.

\begin{lemma}[Degree-six finite ladder obstruction]
\label{lem:finite-ladder}
On $0 < r \le 1$, the finite-dimensional infimal penalty satisfies
\begin{equation}
  e(r) = 0 \iff r \in \bigl\{1/j : j = 1, 2, \dots\bigr\}.
  \label{eq:appd-ladder-iff}
\end{equation}
\end{lemma}

\noindent\textit{Proof strategy.}---When $r = 1/j$, a $(j+1)$-dimensional cyclic shift with uniform diagonal staircase $H e_a = (a/j)e_a$ and top-level projection $P = \ket{e_j}\bra{e_j}$ realizes zero penalty exactly. Conversely, when $e(r) = 0$, diagonal subsequence extraction yields a tracial state on the four-generator polynomial algebra whose GNS representation enforces all left-only residuals as exact operator identities; unitary conjugation then imposes the spectral shift equation $\{1\}\cup S_0 = \{0\}\cup (S_0 + r)$, which forces $1/r \in \mathbb{N}$.

\begin{proof}
For $r = 1/j$ ($j \ge 1$), act on an orthonormal basis $e_0, \dots, e_j$ by
\begin{equation*}
  H e_a = \frac{a}{j} e_a, \qquad P = \ket{e_j}\bra{e_j}, \qquad
  U e_a = e_{(a+1)\bmod(j+1)}.
\end{equation*}
Then $U$ is unitary, so $\operatorname{Re} U = (U+U^*)/2$ and $\operatorname{Im} U = (U-U^*)/(2\mathrm{i})$ are self-adjoint contractions; setting $C = (I + \operatorname{Re} U)/2$ and $D = (I + \operatorname{Im} U)/2$ yields valid effects realizing $U$ (at $j = 1$, $\operatorname{Im} U = 0$ and $D = I/2$). On every basis vector, $P^2 = P$, $HP = P$, and $U^* H U e_a$ equals $((a+1)/j)e_a$ for $a < j$ and $0$ for $a = j$, matching $H + r(I-P) - P$. Setting $G' = G^{\mathsf T}$ and $\xi = \operatorname{vec}(I)/\sqrt{j+1}$ eliminates all four consistency residuals via $(G\otimes I)\operatorname{vec}(I) = (I\otimes G^{\mathsf T})\operatorname{vec}(I)$, giving $e(1/j) = 0$.

Conversely, suppose $e(r) = 0$, and pick a sequence of finite-dimensional strategies whose penalties converge to $0$. Every squared residual norm tends to $0$. Because every word in the four contractive generators has expectation bounded in modulus by $1$ and the set of words is countable, diagonal subsequence extraction yields a single sequence along which every word expectation converges. Extending linearly defines a unital functional $\tau$ on the complex polynomial algebra in four self-adjoint generators satisfying $\tau(I) = 1$ and $\tau(W^* W) \ge 0$, with every fixed polynomial uniformly bounded in operator norm along the sequence by its coefficient $\ell_1$ sum.

For any generator $G \in \{H,P,C,D\}$ and left word $W$ (suppressing local identities),
\begin{equation*}
  |\langle \xi, (G W - W G)\xi\rangle|
  \le 2\|W\|\,\|(G\otimes I - I\otimes G')\xi\|:
\end{equation*}
moving $G$ to the bra by self-adjointness and replacing it by $G'$ costs at most $\|W\|\|(G\otimes I - I\otimes G')\xi\|$, commuting $G'$ past $W$ is exact, and replacing $G'$ back by $G$ on the ket incurs the same bound. Taking limits gives $\tau(GW) = \tau(WG)$, and iterating across generators proves traciality $\tau(AB) = \tau(BA)$.

Equip the polynomial algebra with the positive semidefinite sesquilinear form $\langle V, W\rangle = \tau(V^* W)$; Cauchy--Schwarz follows from $\tau((V+tW)^*(V+tW)) \ge 0$ for all $t \in \mathbb{C}$, so quotienting by null vectors and completing yields a Hilbert space with unit cyclic vector $\Omega = [I]$. Passing to limits along the sequence preserves
\begin{equation*}
  \tau(W^* G^2 W) \le \tau(W^* W), \qquad
  0 \le \tau(W^* G W) \le \tau(W^* W),
\end{equation*}
so left multiplication by each generator descends to a bounded positive contraction on the completion, with adjoints given by polynomial involution. Every left-only residual $R$ in~\eqref{eq:appd-ladder-res} satisfies $\tau(R^* R) = 0$, and traciality gives
\begin{equation*}
\begin{aligned}
  \|R W \Omega\|^2
  &= \tau(W^* R^* R W) = \tau(R W W^* R^*) \\
  &\le \|W\|^2 \tau(R R^*) = \|W\|^2 \tau(R^* R) = 0,
\end{aligned}
\end{equation*}
using $W W^* \preceq \|W\|^2 I$ in the operator norm of the representation. Each bounded residual therefore vanishes on a dense subspace and holds as an exact operator identity.

In this nonzero (possibly infinite-dimensional) representation, $P = P^* = P^2$ and $HP = P = PH$, so $P$ reduces $H$ and $H = I$ on $\operatorname{ran} P$; moreover $U^* U = U U^* = I$, so $U$ is unitary. If $P = 0$, then $U^* H U = H + rI$, contradicting the boundedness of the spectrum of $H$ since $r > 0$. If $P = I$, then $H = I$ and $U^* H U = 0$, another contradiction. Hence the spectrum $S_0$ of $H|_{\operatorname{ran}(I-P)}$ is a nonempty compact subset of $[0,1]$. On $\operatorname{ran} P$ the operator $H + r(I-P) - P$ acts as $0$, and on $\operatorname{ran}(I-P)$ it acts as $H + rI$. Unitary equivalence with $H$ yields
\begin{equation}
  \{1\} \cup S_0 = \{0\} \cup (S_0 + r).
  \label{eq:appd-spec-eq}
\end{equation}
Thus $S_0 + r \subseteq [0,1]$, meaning $S_0 \subseteq [0, 1-r]$, and $0 \in S_0$. For any $s \in S_0$,~\eqref{eq:appd-spec-eq} implies $s + r \in S_0$ unless $s + r = 1$. If $1/r \notin \mathbb{Z}$, put $k = \lfloor 1/r\rfloor$: every $a r$ with $0 \le a \le k$ is strictly less than $1$, so induction puts $k r \in S_0$, contradicting $(k+1)r > 1$ (i.e., $k r > 1-r$). When $1/r = j \in \mathbb{N}$, the same induction forces $\{0, 1/j, \dots, (j-1)/j\} \subseteq S_0$ alongside the spectral point $1$ on $\operatorname{ran} P$. This proves~\eqref{eq:appd-ladder-iff} for the infimum $e(r)$ without assuming attainment (at the excluded endpoint $r = 0$, taking $P = 0, U = I$ would give additional solutions).
\end{proof}

\subsubsection{Quantifier elimination, fixed-dimension non-semialgebraicity, and Gram/SOS incompleteness}

Apply the operator-polynomial compiler of Subsection~\ref{app:sub-poly-compiler} to
\begin{equation*}
  F_{r,\gamma} = 2\gamma I - \sum_{R\text{ in }\eqref{eq:appd-ladder-res}} R^* R,
  \qquad 0 < r, \gamma \le 1.
\end{equation*}
There are $2\cdot 4\cdot 2 + 2 = 18$ labels ($s = 4$ binary questions per side, so $k = 4s = 16$). The formal degree after decoding is bounded independently of $(r, \gamma)$: each decoded effect has degree at most $2k + 1 = 33$, so $d = 6(2\cdot 16 + 1) = 198$ suffices in~\eqref{eq:appd-decoded-f} and $M = 2d + 2$ suffices in~\eqref{eq:appd-step-t}. Retaining every word position (including zero-weight slots) and using the canonical positive-square-root realization of Subsection~\ref{app:sub-poly-compiler} with the displayed coefficient bounds produces a fixed-size semialgebraic map $(r,\gamma) \mapsto \mathcal{N}_{\mathrm{sa}}(r,\gamma)$ whose defining constants are real algebraic.

If $e(r) = 0$, then for every $\gamma \in (0,1]$ there exists a finite strategy with penalty strictly below $\gamma$, hence $\langle F_{r,\gamma}\rangle > \gamma$ (high case). If $e(r) > 0$, choosing $0 < \gamma < \min(1, e(r)/3)$ gives $\langle F_{r,\gamma}\rangle \le 2\gamma - e(r) < -\gamma$ for all finite strategies (low case). By~\eqref{eq:appd-high-low} and Subsection~\ref{app:sub-poly-compiler},
\begin{equation}
  e(r) = 0 \iff \forall\,\gamma\in(0,1]\quad \Qss\bigl(\mathcal{N}_{\mathrm{sa}}(r,\gamma)\bigr) > 0,
  \label{eq:appd-qe-equiv}
\end{equation}
without making any inference when the score lies between $-\gamma$ and $+\gamma$.

Identify a channel with the real and imaginary parts of its unnormalized Choi matrix $J_{\mathcal{N}}$. The set of channels of fixed dimensions is semialgebraic, being cut out by $J_{\mathcal{N}} \succeq 0$ and $\operatorname{Tr}_B J_{\mathcal{N}} = I_A$. By Tarski--Seidenberg quantifier elimination~\cite{Tarski1951,Seidenberg1954}, semialgebraic sets are closed under projections, Boolean operations, and first-order real quantification. If either $\{\Qss = 0\}$ or its relative complement $\{\Qss > 0\}$ were semialgebraic at the fixed dimensions of $\mathcal{N}_{\mathrm{sa}}(r,\gamma)$, pulling back along the semialgebraic map $(r,\gamma)\mapsto \mathcal{N}_{\mathrm{sa}}(r,\gamma)$ and eliminating $\gamma$ in~\eqref{eq:appd-qe-equiv} would render $\{1/j : j \ge 1\}$ semialgebraic by Lemma~\ref{lem:finite-ladder}. Yet the real roots of finitely many nonzero polynomials partition $\mathbb{R}$ into finitely many points and intervals of constant sign, contradicting the infinitely many isolated reciprocals. Thus neither $\{\Qss = 0\}$ nor $\{\Qss > 0\}$ is semialgebraic (nor definable in any fixed o-minimal expansion of the real field, by one-dimensional finiteness).

The map $\mathcal{N} \mapsto \mathcal{N}\otimes\Ehalf$ is linear in unnormalized Choi coordinates up to factor permutation, and at fixed input dimension $d_A$ the normalized Choi state $\rho_{\mathcal{M}} = J_{\mathcal{M}}/d_A$ is a fixed linear rescaling of $J_{\mathcal{M}}$. By the unconditional equivalences of Theorem~\ref{thm:half-erasure-equiv} (Appendix~\ref{app:coding}) and Proposition~\ref{prop:private-key-witness}(3) (Appendix~\ref{app:ppt-compiler}),
\begin{equation*}
\begin{aligned}
  \Qss(\mathcal{N}) = 0
  &\iff Q(\mathcal{N}\otimes\Ehalf) = 0 \\
  &\iff P(\mathcal{N}\otimes\Ehalf) = 0 \\
  &\iff \Kto(\rho_{\mathcal{N}\otimes\Ehalf}) = 0.
\end{aligned}
\end{equation*}
Pulling back along these linear maps immediately proves that at fixed finite dimensions none of $\{Q = 0\}$, $\{P = 0\}$, $\{\Kto = 0\}$, or their relative complements is semialgebraic (or definable in any fixed o-minimal expansion of $\mathbb{R}$). Note that these fixed-dimension geometric obstructions are unconditional (independent of $\mathrm{MIP}^* = \mathrm{RE}$) and do not by themselves imply algorithmic undecidability at a single fixed dimension pair.

By Subsection~\ref{app:sub-poly-compiler}, the strict resolvent test in~\eqref{eq:appd-qss-zero-iff} at each fixed pair $(L,R)$ is semialgebraic, hence so is any finite union over $\max(\dim L, \dim R) \le D$. A dimension-dependent upper bound on $\Dres(\mathcal{N})$ would therefore make $\{\Qss > 0\}$ semialgebraic at the fixed dimensions just ruled out; the remark after~\eqref{eq:appd-bkm-limit} likewise rules out a uniform bound on the auxiliary dimension of strict BKM witnesses. Even a uniform cutoff restricted to all algebraic parameters of~\eqref{eq:appd-qe-equiv} is impossible: if such a cutoff existed, its pullback $T(r,\gamma)$ would be semialgebraic over the real algebraic numbers, every $1/j$ would satisfy $T(1/j,\gamma)$ for all algebraic $\gamma \in (0,1]$ and hence for all real $\gamma \in (0,1]$ by real-closed-field quantifier elimination, whereas every non-reciprocal algebraic $r \in (0,1]$ fails for a small rational $\gamma$ in the low case; the real semialgebraic set $\{r \in (0,1] : \forall\,\gamma\in(0,1]\; T(r,\gamma)\}$ would then have precisely $\{1/j : j\ge 1\}$ as its algebraic points, which no finite union of points and intervals can satisfy.

Furthermore, any sound Gram or sum-of-squares zero-capacity certificate hierarchy with a fixed finite list of variables, fixed degree, and semialgebraic side conditions has a semialgebraic feasibility locus: finitely many words occur through the fixed degree, arbitrarily many squared polynomials combine into a single finite positive semidefinite Gram matrix $\sum a a^*$ whose factorization recovers a finite sum of squares, and coefficient matching plus fixed matrix constraints remain semialgebraic after projecting out the certificate variables. Consequently every sound fixed-format level misses genuine zero-capacity channels, and no finite truncation is complete---including the fixed linear rule $T = \Theta(Z)$ of Proposition~\ref{prop:sdp-order}. Because anti-degradability ($\exists\,\mathcal{D}$ CPTP with $\mathcal{N} = \mathcal{D}\circ\mathcal{N}^c$, which implies $\Qss(\mathcal{N}) = 0$ by data processing in~\eqref{eq:appd-qss-delta}) is itself semialgebraic, adjoining anti-degradability to any sound fixed-format certificate still misses non-anti-degradable zero-capacity channels. Across unrestricted dimensions, Theorem~\ref{thm:superactivation}'s $\mathrm{RE}$-completeness additionally precludes any sound, complete, effectively enumerable family of verifiable finite zero certificates, which would semidecide zero capacity and hence decide halting.

\subsubsection{Dimension transfer and the 18-label family}

Fix $j \ge 1$ and $r = 1/j$. Over all pairs of local dimensions at most $j$, the minimum penalty $\eta_j$ of~\eqref{eq:appd-ladder-res} is attained by compactness of effect intervals and unit spheres and continuity of the penalty. If $\eta_j = 0$, flattening a minimizing unit vector $\xi$ to $\Psi$ gives $G\Psi = \Psi (G')^{\mathsf T}$, so $\operatorname{ran}\Psi$ is nonzero, invariant, and (by self-adjointness) reducing for all left generators; every left-only residual $R$ obeys $R\Psi = 0$, so the restricted relations hold as operator identities on $\operatorname{ran}\Psi$, where~\eqref{eq:appd-spec-eq} requires at least $j + 1$ distinct eigenvalues, contradicting $\dim(\operatorname{ran}\Psi) \le j$. Hence $\eta_j > 0$.

Testing $k = 1, 2, \dots$ by real quantifier elimination until the penalty strictly exceeds $3\cdot 2^{-k}$ in all dimension pairs at most $j$ terminates by compactness and $\eta_j > 0$. Let $\gamma_j = 2^{-k}$ at the first success, and define $\mathcal{N}_j^{[18]}$ as the Gaussian-rational implementation (via Subsection~\ref{app:sub-purification} with fixed padding and flag splitting) of the same signed comparison list $H$ used for $\mathcal{N}_{\mathrm{sa}}(1/j, \gamma_j)$ (here $r = 1/j$ and $\gamma_j$ are rational, so all expanded coefficients, rational $L_0$, and working margin $\delta = \gamma_j$ are rational). Because both realizations share the exact same $g_{\mathcal{N}}$ on every full-rank triple by~\eqref{eq:appd-compiler-fullrank}, Lemma~\ref{lem:finite-ladder} yields $\Qss(\mathcal{N}_j^{[18]}) > 0$. If $\mathcal{N}_j^{[18]}$ had a strict violation of~\eqref{eq:appd-qss-zero-iff} with $18 D \le j$, the dimension-transfer consequence of Proposition~\ref{prop:signed-compiler} would give $H > 0$ on two spaces of dimensions at most $18 D \le j$. Because the low-case proof of Lemma~\ref{lem:spectral-binning} and Subsection~\ref{app:sub-poly-compiler} uses only those two spaces and their interchange (spectral binning compresses within existing spaces, and the two-copy enlargement was used only in the high case), the penalty bound $> 3\gamma_j$ forces $H \le 0$, a contradiction. Therefore
\begin{equation}
  \Dres\bigl(\mathcal{N}_j^{[18]}\bigr) \ge \lfloor j/18\rfloor + 1 > \frac{j}{18},
  \label{eq:appd-18label-bound}
\end{equation}
realized directly by fixed-dimension Gaussian-rational Stinespring isometries.

\subsubsection{Seven-label real ladder, compact comparison set, and \texorpdfstring{$\Dres(\mathcal{N}_j) > j/14$}{Dres(Nj) > j/14}}

To make every entry real-rational and reduce the input labels from $18$ to $7$, introduce four self-adjoint matrices $H, P_{\mathrm{top}}, R_0, S_0$ and the five residuals
\begin{equation}
\begin{aligned}
  F_1 &= R_0^2 - I, \qquad F_2 = S_0^2 - I, \qquad F_3 = P_{\mathrm{top}}^2 - P_{\mathrm{top}}, \\
  F_4 &= H P_{\mathrm{top}} - P_{\mathrm{top}}, \\
  F_5 &= R_0 H R_0 - S_0\bigl(H + (I - P_{\mathrm{top}})/j - P_{\mathrm{top}}\bigr)S_0.
\end{aligned}
\label{eq:appd-real-ladder-res}
\end{equation}
On any nonzero $m$-dimensional solution, $R_0$ and $S_0$ are unitary involutions and $P_{\mathrm{top}}$ is a projection; taking the trace of $F_5 = 0$ and cycling $R_0, S_0$ gives
\begin{equation}
  0 = \frac{m - \operatorname{rank} P_{\mathrm{top}}}{j} - \operatorname{rank} P_{\mathrm{top}},
  \qquad m = (j + 1)\operatorname{rank} P_{\mathrm{top}},
  \label{eq:appd-real-ladder-dim}
\end{equation}
forcing $\operatorname{rank} P_{\mathrm{top}} \ge 1$ and hence $m \ge j + 1$. Conversely, on $e_0, \dots, e_j$ take $H_{aa} = a/j$, $P_{\mathrm{top}} = \ket{e_j}\bra{e_j}$, and the two real symmetric permutation involutions
\begin{equation*}
  R_0 e_a = e_{1-a}, \qquad S_0 e_a = e_{-a}
  \qquad (\text{indices modulo } j + 1).
\end{equation*}
Because $R_0 S_0 e_a = e_{a+1}$, the exact shift computation of Lemma~\ref{lem:finite-ladder} gives $S_0 R_0 H R_0 S_0 = H + (I - P_{\mathrm{top}})/j - P_{\mathrm{top}}$, and conjugating by $S_0$ satisfies $F_5 = 0$ alongside $F_1 = \dots = F_4 = 0$.

Use the seven labels $1,2,3,4,5,+,-$ and the normalized data~\eqref{eq:appd-norm-data} with $D_0 = P - I/2$. Substitute
\begin{equation*}
\begin{aligned}
  H &= 8(2P_1), & P_{\mathrm{top}} &= 8(2P_2), \\
  R_0 &= 16(2P_3) - I, & S_0 &= 16(2P_4) - I
\end{aligned}
\end{equation*}
into~\eqref{eq:appd-real-ladder-res} and define the positive polynomial
\begin{equation}
\begin{aligned}
  \mathfrak{L}_j
  &= \sum_{a=1}^5 F_a^* F_a
  + \sum_{i=1}^4 \bigl((P_i - Q_i)^2 + Q_i D_0^2 Q_i\bigr) \\
  &\quad + \sum_{|u|\le 3} u(P)^* D_0^2 u(P),
\end{aligned}
\label{eq:appd-7label-poly}
\end{equation}
where the final sum ranges over all words $u$ in $P_1,\dots,P_4$ of length at most $3$ (including the empty word). Here $F_a^* F_a$ has degree at most $6$, $D_0^2 = (Q - I/2)^2$ handles the right penalty, $(P_i - Q_i)^2 = P_i^2 + Q_i^2 - 2\operatorname{Sh}_{P,Q}(i,i)$, and the last sum has degree at most $8$. Thus~\eqref{eq:appd-7label-poly} is a real combination of~\eqref{eq:appd-signed-term} with $z = 1$ and maximum path size $8 + 2 = 10$.

For the exact $(j+1)$-dimensional solution of~\eqref{eq:appd-real-ladder-res}, set
\begin{equation*}
\begin{gathered}
  \rho_1 = \frac{H}{8}, \quad \rho_2 = \frac{P_{\mathrm{top}}}{8}, \quad
  \rho_3 = \frac{I + R_0}{16}, \quad \rho_4 = \frac{I + S_0}{16}, \\
  \rho_5 = I - \sum_{i=1}^4 \rho_i \succeq \frac{I}{2}, \qquad \rho_+ = \rho_- = 0.
\end{gathered}
\end{equation*}
Taking $x_i = y_i = \rho_i$ gives $X = Y = I$, $S = 2I$, $D_0 = 0$, and $2P_i, 2Q_i$ representing left and right multiplication by $\rho_i$. At $w = \operatorname{vec}(I)/\sqrt{j+1}$ ($Jw = w$), left and right actions coincide and $\langle w, \mathfrak{L}_j w\rangle = 0$ in both orientations; replacing $\rho_i$ by $(1-\lambda)\rho_i + \lambda I/7$ ($0 < \lambda < 1$) makes all blocks strictly positive definite while keeping $X = Y = I$ and sending the penalty to $0$ as $\lambda \downarrow 0$.

Because $x_i, y_i > 0$ is an open condition, we obtain an effective small-size gap by embedding all actual points into a larger compact semialgebraic set. First, we establish the local approximation estimate: for any normalized datum~\eqref{eq:appd-norm-data}, there exist local POVMs $\{\widehat{A}_i\}$ on $L$ and $\{\widehat{B}_i\}$ on $\bar{R}$ such that for every vector $v \in L\otimes \bar{R}$,
\begin{equation}
\begin{aligned}
  \|(\widehat{A}_i\otimes I - 2P_i)v\| &\le 5\|D_0 v\| + 4\|D_0 P_i v\|, \\
  \|(I\otimes \widehat{B}_i - 2Q_i)v\| &\le 5\|D_0 v\| + 4\|D_0 Q_i v\|.
\end{aligned}
\label{eq:appd-local-est}
\end{equation}
To prove~\eqref{eq:appd-local-est}, set $f_a(t) = \sqrt{2a}e^{-at}$ on $t \ge 0$ for $a > 0$, so $\|f_a\| = 1$ and $\langle f_a, f_b\rangle = 2\sqrt{ab}/(a+b)$ (only the finite span for the two finite spectra enters). In an eigenbasis of $X$, define the isometry $V_X : e_a \mapsto e_a\otimes f_a$ (using the same $f_a$ on repeated eigenvalues) and set $\widehat{A}_i = V_X^*(A_i\otimes I)V_X$, which is a POVM; define $\widehat{B}_i$ analogously from $\bar{Y}, B_i$. On the slice of a fixed eigenvalue $b$ of $\bar{Y}$, $P$ is diagonal with entries $p = a/(a+b)$ and $P_i = \sqrt{P} A_i \sqrt{P}$. Putting $V_b h = h\otimes f_b$, on each basis vector the squared norm of $V_X - V_b$ equals
\begin{equation*}
  2 - 4\sqrt{p(1-p)} = 2\bigl(1 - \sqrt{1 - 4(p - 1/2)^2}\bigr) \le 8(p - 1/2)^2,
\end{equation*}
using $1 - \sqrt{1-u} \le u$ on $[0,1]$. Replacing the right-hand $V_X$ in $\widehat{A}_i$ by $V_b$ therefore costs at most $\sqrt{8}\|D_0 v\|$ and produces $V_X^*(A_i\otimes I)V_b = 2\sqrt{P(I-P)}\,A_i$. Because $|1 - \sqrt{2p}| \le 2|p - 1/2|$ and $|1 - \sqrt{2(1-p)}| \le 2|p - 1/2|$ on $[0,1]$ (by rationalizing each numerator) and $\|2\sqrt{P(I-P)}\| \le 1$, appending $\sqrt{2P}$ on the right costs at most $2\|D_0 v\|$ and gives $\sqrt{2(I-P)}\,2P_i$; removing the leading $\sqrt{2(I-P)}$ costs at most $4\|D_0 P_i v\|$. Summing squared slice errors and taking the triangle inequality yields the first bound in~\eqref{eq:appd-local-est} since $\sqrt{8} + 2 < 5$; interchanging the two factors replaces $(P, P_i, D_0)$ by $(Q, Q_i, -D_0)$, proving the second bound.

For each $1 \le n_0 \le j$, consider on $\mathbb{C}^{n_0}\otimes\overline{\mathbb{C}^{n_0}}$ the set of all tuples consisting of a unit vector $\xi$, positive semidefinite $P_i, Q_i$ with $\sum_i(P_i + Q_i) = I$, and two local seven-outcome POVMs $\widehat{A}_i, \widehat{B}_i$ obeying the first inequality of~\eqref{eq:appd-local-est} for $i \le 4$ and $v = u(P)\xi$ ($|u| \le 2$) and the second for $i \le 4$ and $v = \xi$. This defines a compact semialgebraic set containing every square test datum of size $n_0$ by~\eqref{eq:appd-local-est}. If $\langle \xi, \mathfrak{L}_j \xi\rangle = 0$ on this set, nonnegativity of every term in~\eqref{eq:appd-7label-poly} gives $D_0 u(P)\xi = 0$ ($|u| \le 3$), $D_0 Q_i\xi = 0$, $P_i\xi = Q_i\xi$ ($i \le 4$), and $F_a\xi = 0$. For $v = u(P)\xi$ ($|u| \le 2$), we also have $D_0 P_i v = 0$, so~\eqref{eq:appd-local-est} allows replacing $2P_i$ by $\widehat{A}_i\otimes I$ on every such $v$; replacing letters from left to right leaves every word of length at most $3$ in $2P_1, \dots, 2P_4$ acting on $\xi$ unchanged. At the empty word,~\eqref{eq:appd-local-est} gives $(\widehat{A}_i\otimes I)\xi = 2P_i\xi = 2Q_i\xi = (I\otimes \widehat{B}_i)\xi$ ($i \le 4$). Flattening $\xi$ to $C_0$ yields $\widehat{A}_i C_0 = C_0 \widehat{B}_i^{\mathsf T}$, so $\operatorname{ran} C_0$ is a nonzero reducing subspace of dimension at most $j$ on which the replaced degree-$\le 3$ residuals $F_a$ vanish, contradicting~\eqref{eq:appd-real-ladder-dim}.

The minimum of $\langle \xi, \mathfrak{L}_j \xi\rangle$ over the finite union $1 \le n_0 \le j$ of these compact sets is therefore strictly positive. Define $K_j$ as the first integer $K \ge 1$ for which real quantifier elimination verifies $K\langle \xi, \mathfrak{L}_j \xi\rangle \ge 1$ on all these sets, and define the probe score
\begin{equation}
  p_j(w) = \frac{1}{2}\|w\|^2 - K_j\langle w, \mathfrak{L}_j w\rangle.
  \label{eq:appd-pj}
\end{equation}
Every square comparison of size $n_0 \le j$ (and its mirror) satisfies $p_j(w) \le -\|w\|^2/2$, whereas the exact solution gives $1/2$ in both orientations and a small full-rank perturbation gives strictly more than $1/4$.

Apply the signed-path compiler~\eqref{eq:appd-signed-term}--\eqref{eq:appd-H-final} to~\eqref{eq:appd-pj} with $n = 7$, $M = 8$, $\gamma = 1/4$, $L_0$ equal to one plus the sum of absolute coefficients after expansion into~\eqref{eq:appd-signed-term}, and step size $t$ from~\eqref{eq:appd-step-t}. The resulting zero-sum comparison $H$ is nonpositive on every square test with both dimensions $n_0 \le j$ and strictly positive on the perturbed probe example. Splitting its positive and negative coefficients via $a_* = \sum_{c_\alpha > 0} c_\alpha = -\sum_{c_\alpha < 0} c_\alpha > 0$ into normalized flagged preparation mixtures $W_{\mathrm{p}}$ and $V_{\mathrm{p}}$ (with branch probabilities $|c_\alpha|/a_*$) gives difference $H/a_*$, and Proposition~\ref{prop:signed-compiler} yields
\begin{equation}
  \mathcal{N}_j = \frac{1}{2} W_{\mathrm{p}} \oplus \frac{1}{2} V_{\mathrm{p}}^c
  \label{eq:appd-Nj}
\end{equation}
with flags on both outputs and $\Qss(\mathcal{N}_j) > 0$. Because only real letters, $z = 1$, rational working margin $\delta = \gamma = 1/4$, and rational weights occur, we construct~\eqref{eq:appd-Nj} directly via the real-rational implementation of Subsection~\ref{app:sub-purification} from the outset; enumerating every word pair through length $8$ with all sign choices and both coefficient signs and padding all four-square factorizations fixes all dimensions of $\mathcal{N}_j$ independently of $j$ (with $d_A = 7$).

Let $D = \max(\dim L, \dim R)$ for any strict violation of~\eqref{eq:appd-qss-zero-iff} for $\mathcal{N}_j$. By Proposition~\ref{prop:signed-compiler} and~\eqref{eq:appd-schur-limit}, there exists a strict full-rank preparation comparison $H(x,y,W) > 0$ on $L_1, R_1$ with $\dim L_1, \dim R_1 \le 7D$. On $L_1 \oplus R_1$, form the square background and Hermitian direction
\begin{equation*}
  h_i = \begin{pmatrix} x_i & 0 \\ 0 & y_i \end{pmatrix},
  \qquad
  J_i = \begin{pmatrix} 0 & W_i \\ W_i^* & 0 \end{pmatrix}.
\end{equation*}
For every preparation channel the denominator preserves the four block positions, the diagonal blocks vanish, and the upper-right and lower-left blocks each equal the original cost by adjunction, giving $H(h,h,J) = 2H(x,y,W) > 0$ on a space of dimension $\dim(L_1\oplus R_1) \le 14 D$. If $14 D \le j$, this contradicts the square low-case bound for~\eqref{eq:appd-pj}. Hence
\begin{equation}
  \Dres(\mathcal{N}_j) \ge \lfloor j/14\rfloor + 1 > \frac{j}{14}.
  \label{eq:appd-j14}
\end{equation}

\subsubsection{Derivation of Corollary~\ref{cor:fixed-dim-blocklength}: unconditional fixed-dimension unbounded positive blocklengths}

Let $\mathcal{A}_j \in \{\mathcal{N}_j, \mathcal{L}_j\}$ denote either fixed-dimension sequence (with $\mathcal{N}_j$ from~\eqref{eq:appd-Nj} and $\mathcal{L}_j$ from~\eqref{eq:appd-Lj-seq} below) at its fixed input, output, and dilation environment dimensions $(d_A, d_B, d_E)$, and adjoin the fixed qubit half-erasure channel $\Ehalf : 2 \to 3$ to form $\mathcal{M}_j = \Ehalf\otimes\mathcal{A}_j$ of fixed input dimension $2d_A$ and fixed output dimension $3d_B$. Because $\Qss(\mathcal{A}_j) > 0$, the unconditional equivalences of Theorem~\ref{thm:half-erasure-equiv} (Appendix~\ref{app:coding}) and Proposition~\ref{prop:private-key-witness}(3) (Appendix~\ref{app:ppt-compiler}) imply $Q(\mathcal{M}_j) > 0$, $P(\mathcal{M}_j) > 0$, and $\Kto(\rho_{\mathcal{M}_j}) > 0$ for every $j \ge 1$; hence the minimal positive coherent-information blocklength $n_{\min}^Q(\mathcal{M}_j)$, the minimal positive private-information blocklength $n_{\min}^P(\mathcal{M}_j)$ (which equals the minimal positive one-way key-information copy number for $\rho_{\mathcal{M}_j}$), and the minimal single-use symmetric-side-channel output dimension $\Dside(\mathcal{A}_j)$ are all finite for every $j \ge 1$.

Conversely, the unconditional classical-label witness transfers of Proposition~\ref{prop:qe-witness-bounds}(2) (Appendix~\ref{app:ppt-compiler}, Eqs.~\eqref{eq:dres-cl}--\eqref{eq:dres-nqp}) yield
\begin{equation*}
  \Dres(\mathcal{A}_j) \le \Dside(\mathcal{A}_j),
  \qquad
  \Dres(\mathcal{A}_j) \le 3^n \max(d_B, d_E)^{n-1}
\end{equation*}
for both $n = n_{\min}^Q(\mathcal{M}_j)$ and $n = n_{\min}^P(\mathcal{M}_j)$ (without ensemble-size or input-dimension factors). Combining these bounds with~\eqref{eq:appd-j14} and~\eqref{eq:appd-j54} at fixed dimensions $(d_A, d_B, d_E)$ proves unconditionally (independent of $\mathrm{MIP}^* = \mathrm{RE}$) the linear side-dimension lower bounds $\Dside(\mathcal{N}_j) > j/14$ and $\Dside(\mathcal{L}_j) > j/54$ ($\Dside(\mathcal{L}_j) > j/42$ for the seven-label real-rational variant), together with $n_{\min}^Q(\mathcal{M}_j) = \Omega(\log j)$ and $n_{\min}^P(\mathcal{M}_j) = \Omega(\log j)$ as $j \to \infty$, establishing Corollary~\ref{cor:fixed-dim-blocklength}.

\subsubsection{An explicit qubit-to-qutrit non-anti-degradable zero-capacity channel}

We next construct the fixed zero-capacity tensor factor used to build a convergent non-anti-degradable limit sequence. Let $\sigma_0 = I_2$ and let $\sigma_1, \sigma_2, \sigma_3$ be the Pauli matrices satisfying $\sigma_i\sigma_j = \delta_{ij} I + \mathrm{i}\sum_k \varepsilon_{ijk}\sigma_k$ ($1 \le i,j \le 3$, $\varepsilon_{123} = 1$). Define
\begin{equation}
\begin{gathered}
  p = \frac{56}{87}, \qquad e = \frac{31}{87}, \qquad h = \frac{6}{7}, \qquad
  \nu = \frac{e}{p} = \frac{31}{56}, \\
  \mathcal{P}(\rho) = \frac{25\rho + \sum_{i=1}^3 \sigma_i\rho\sigma_i}{28}
  = h\rho + (1-h)\operatorname{Tr}(\rho)\frac{I}{2}, \\
  \mathcal{M}(\rho) = p\mathcal{P}(\rho) \oplus e\operatorname{Tr}(\rho).
\end{gathered}
\label{eq:appd-M-def}
\end{equation}

\begin{proposition}[Explicit qubit-to-qutrit zero-capacity non-anti-degradable channel]
\label{prop:non-antidegradable-zero}
The qubit-to-qutrit channel $\mathcal{M}$ defined in~\eqref{eq:appd-M-def} satisfies $\Qss(\mathcal{M}) = 0$ (hence $Q(\mathcal{M}) = P(\mathcal{M}) = 0$), yet $\mathcal{M}$ is not anti-degradable.
\end{proposition}

\noindent\textit{Proof strategy.}---To prove $\Qss(\mathcal{M}) = 0$, we exhibit an explicit adjoint-preserving linear witness map $Z \mapsto T$ satisfying the trace-removed complete-order SDP conditions of Proposition~\ref{prop:sdp-order}, certifying both quadratic inequalities via an exact positive semidefinite rational Gram matrix. To rule out anti-degradability, we test a hypothetical symmetric extension on a maximally entangled qubit pair against the sum of two singlet-success projectors, whose operator norm $3/2$ produces an exact $1/174$ violation.

\begin{proof}
Because conjugation by $\sigma_i$ fixes $\sigma_i$ and flips the other two Pauli matrices, $\mathcal{P}$ scales traceless matrices by $(25 - 1)/28 = h$ and preserves $I$. With $b_0 = 5$ and $b_1 = b_2 = b_3 = 1$ ($\sum_{a=0}^3 b_a^2 = 28$), $\mathcal{P}$ has Stinespring isometry $V\psi = \sum_{a=0}^3 b_a \sigma_a\psi\otimes\ket{a}/\sqrt{28}$. Placing $\sqrt{p}\,V\psi$ in the success summand on both sides and $\sqrt{e}\,\ket{\mathrm{er}}\otimes\psi$ in the orthogonal erasure summand on both sides realizes $\mathcal{M}$ with complement
\begin{equation}
  \mathcal{M}^c = p\mathcal{P}^c \oplus e\,\operatorname{id}, \qquad
  (\mathcal{P}^c)^*(Y) = \frac{1}{28}\sum_{a,b=0}^3 b_a b_b Y_{ab}\sigma_a\sigma_b.
  \label{eq:appd-Mc}
\end{equation}

\emph{Zero assisted capacity.}---We verify the trace-removed form of Proposition~\ref{prop:sdp-order}. For any $Z$ on the qutrit output, let $Z_s = \sum_{a=0}^3 \sigma_a\otimes Z_a$ be its success-to-success block. On traceless input directions the erasure component of $\mathcal{M}(W)$ vanishes, so only $Z_s$ contributes to the linear term; by block multiplication, the success compressions of $Z^* Z$ and $Z Z^*$ dominate $Z_s^* Z_s$ and $Z_s Z_s^*$, while the erasure compressions are positive. It therefore suffices to dominate the environmental costs by $p$ times those of $Z_s$.

On the four-dimensional environment of $\mathcal{P}$, define
\begin{equation*}
\begin{aligned}
  N_i &= \ket{0}\bra{i} + \ket{i}\bra{0}
       - \mathrm{i}\sum_{a,b=1}^3 \varepsilon_{iab}\ket{a}\bra{b}
       \quad (1 \le i \le 3), \\
  A_0 &= \operatorname{diag}\!\left(\frac{1}{10}, \frac{7}{6}, \frac{7}{6}, \frac{7}{6}\right).
\end{aligned}
\end{equation*}
The matrices $N_i$ represent left multiplication by $\sigma_i$ in the orthonormal basis $\{\sigma_a/\sqrt{2}\}$ (since the $(a,b)$ entry for $a,b \ge 1$ is $\mathrm{i}\varepsilon_{iba} = -\mathrm{i}\varepsilon_{iab}$); hence $N_i = N_i^*$ and $N_i N_j = \delta_{ij} I + \mathrm{i}\sum_k \varepsilon_{ijk} N_k$. Set
\begin{equation*}
\begin{gathered}
  \kappa = \frac{6}{19}, \qquad r_0 = \frac{36}{31}, \qquad
  Y_0 = 3\kappa A_0, \qquad Y_i = \frac{N_i}{2}, \\
  R_0 = 3\kappa r_0 I, \qquad R_i = r_0 \sigma_i \qquad (1 \le i \le 3),
\end{gathered}
\end{equation*}
and define the environmental witness $T = (\sum_{a=0}^3 Y_a\otimes Z_a)\oplus (\sum_{a=0}^3 R_a\otimes Z_a)$. Because all coefficient matrices $Y_a, R_a$ are self-adjoint, this linear rule commutes with taking adjoints on every rectangular amplification.

For the linear identity,~\eqref{eq:appd-Mc} gives
\begin{equation*}
  (\mathcal{P}^c)^*(N_i) = \frac{10 + 2}{28}\sigma_i = \frac{3}{7}\sigma_i
\end{equation*}
(the $(0,i)$ and $(i,0)$ entries contribute $10$ and the two antisymmetric entries each contribute $1$ by the Pauli product). Thus for $1 \le i \le 3$,
\begin{equation*}
\begin{aligned}
  p(\mathcal{P}^c)^*(Y_i) + e R_i
  &= \left(\frac{3p}{14} + e r_0\right)\sigma_i \\
  &= \frac{16}{29}\sigma_i = p h \sigma_i = p\mathcal{P}^*(\sigma_i).
\end{aligned}
\end{equation*}
For $a = 0$, both environmental images are scalar multiples of $I_2$ by diagonality and~\eqref{eq:appd-Mc}, so the mismatch has the permitted form $I_A\otimes K$ orthogonal to traceless directions.

For the right-square inequality, divide by $p$ to form the block Gram matrix
\begin{equation*}
  \mathcal{G}_{ab} = \mathcal{P}^*(\sigma_a\sigma_b)
                   - (\mathcal{P}^c)^*(Y_a Y_b) - \nu R_a R_b,
  \qquad 0 \le a,b \le 3.
\end{equation*}
For $1 \le i,j \le 3$, the product identity for $N_i$ gives
\begin{equation*}
  \mathcal{G}_{ij}
  = \left(1 - \frac{1}{4} - \nu r_0^2\right)\delta_{ij} I
  + \left(h - \frac{3}{28} - \nu r_0^2\right)\mathrm{i}\sum_k \varepsilon_{ijk}\sigma_k.
\end{equation*}
Since $h - 3/28 = 3/4$ and $\nu r_0^2 = 162/217$, both coefficients equal $3/868$, so $\mathcal{G}_{ij} = (3/868)\sigma_i\sigma_j$. Writing $\alpha = 1/10$ and $\beta = 7/6$,~\eqref{eq:appd-Mc} yields
\begin{equation*}
\begin{aligned}
  (\mathcal{P}^c)^*(A_0^2) &= \frac{25\alpha^2 + 3\beta^2}{28}I = \frac{13}{84}I, \\
  (\mathcal{P}^c)^*(A_0 N_i/2) &= \frac{5\alpha + 7\beta}{56}\sigma_i = \frac{13}{84}\sigma_i
\end{aligned}
\end{equation*}
(the $(0,i)$ term gives $5\alpha$, the $(i,0)$ term $5\beta$, and the two vector entries $2\beta$). Setting $m_0 = 9/868$ and $s_0 = 13/84 + 162/217 = 2347/2604$, direct evaluation gives
\begin{equation*}
\begin{gathered}
  \mathcal{G}_{0i} = (h - 3\kappa s_0)\sigma_i = \kappa m_0\sigma_i, \qquad
  \mathcal{G}_{i0} = \mathcal{G}_{0i}^*, \\
  \mathcal{G}_{00} = (1 - 9\kappa^2 s_0)I = \left(\frac{25}{133} + 3\kappa^2 m_0\right)I.
\end{gathered}
\end{equation*}
Define $D\psi = (\sigma_i\psi)_{i=1}^3$, $\Pi = D D^*/3$, and $J = [\,\kappa D \;\; I_6\,]$. Then $D^* D = 3I_2$, so $\Pi$ is an orthogonal projection with $\Pi D = D$ and $(i,j)$ block $\sigma_i\sigma_j/3$. The computed entries assemble exactly as
\begin{equation}
  \mathcal{G}
  = \operatorname{diag}\!\left(\frac{25}{133}I_2,\, 0_6\right)
  + \frac{9}{868} J^* \Pi J \succeq 0,
  \label{eq:appd-gram-pos}
\end{equation}
since $J^*\Pi J$ has top-left block $3\kappa^2 I_2$, top-right block $\kappa D^*$, and bottom-right block $\Pi$. Contracting $\mathcal{G}$ with the column of $Z_a$ gives $\sum_{a,b}\mathcal{G}_{ab}\otimes Z_a^* Z_b \succeq 0$, proving the right-square inequality; applying the same bound to $Z_s^*$ proves the left-square inequality because the rule commutes with adjoints. Proposition~\ref{prop:sdp-order} and~\eqref{eq:appd-trace-removal} therefore yield $\Qss(\mathcal{M}) = 0$.

\emph{Failure of anti-degradability.}---Suppose for contradiction that $\mathcal{M} = \mathcal{D}\circ\mathcal{M}^c$ for a channel $\mathcal{D}$. Applying $\mathcal{D}$ to the environment while keeping the receiver yields a symmetric extension channel with both marginals equal to $\mathcal{M}$. Feed half of the maximally entangled qubit state $\ket{\Omega} = (\ket{00}+\ket{11})/\sqrt{2}$ into this extension, with reference $A_0'$ and outputs $B_1, B_2$. On each pair $(A_0', B_m)$ ($m=1,2$), measure the projection onto $\ket{\Omega}$ inside the qubit success subspace (zero on erasure). By orthonormality of $(I\otimes\sigma_a)\ket{\Omega}$ ($\operatorname{Tr}\sigma_a^*\sigma_b = 2\delta_{ab}$), each expectation equals $p(25/28)$.

The sum of these two projectors is block diagonal in the reception flags: it equals $0$ when neither output succeeds and has norm $1$ when exactly one succeeds. When both succeed, the two projectors have ranges spanned by the isometries
\begin{equation*}
  V_1 u = \ket{\Omega}_{A_0' B_1}\otimes u_{B_2}, \qquad
  V_2 v = \ket{\Omega}_{A_0' B_2}\otimes v_{B_1}
\end{equation*}
in common tensor order. Contracting the sums over the qubit basis gives $V_1^* V_2 = I/2$ under the identification of $B_1$ and $B_2$. The norm of $V_1 V_1^* + V_2 V_2^*$ equals the norm of the Gram matrix $\begin{psmallmatrix} I & I/2 \\ I/2 & I \end{psmallmatrix}$ of $[V_1\;\; V_2]$, whose eigenvalues are $1 \pm 1/2$, so the norm is $3/2$. If $b$ denotes the double-success probability, the two marginals imply $b \ge 2p - 1$, while single-success has probability $2p - 2b$. The sum of the two expectations is thus at most $2p - 2b + 3b/2 = 2p - b/2 \le p + 1/2$, whereas the actual sum exceeds this bound by
\begin{equation}
  2p\cdot\frac{25}{28} - \left(p + \frac{1}{2}\right)
  = \frac{100}{87} - \frac{199}{174} = \frac{1}{174} > 0,
  \label{eq:appd-nonad-gap}
\end{equation}
a contradiction. Thus $\mathcal{M}$ is not anti-degradable.
\end{proof}

\subsubsection{An explicit non-anti-degradable accumulation point \texorpdfstring{$\mathcal{L}_*$}{L*}}
\label{app:sub-accum}

At fixed channel dimensions, any limit of positive-capacity channels with $\Dres \to \infty$ must have zero assisted capacity: choosing Stinespring isometries continuously via the unique positive square root of the Choi matrix, the regularized forms in~\eqref{eq:appd-unif-reg} are continuous in the channel with an error bound uniform over all channels (and their complements) of fixed dimensions, so any strict resolvent violation at the limit would persist along the sequence at the same auxiliary size.

To construct an explicit non-anti-degradable limit, take $n = 18$ and $\mathcal{B}_j = \mathcal{N}_j^{[18]}$ from~\eqref{eq:appd-18label-bound}. Let $\mathcal{C}_n$ be the self-complementary copying channel $\ket{i}\mapsto\ket{i,i}$. With orthogonal flags on both outputs and fixed zero padding, set
\begin{equation}
\begin{gathered}
  \epsilon_j = \frac{1}{j+1}, \qquad
  \mathcal{T}_j = (1-\epsilon_j)\mathcal{C}_n \oplus \epsilon_j\mathcal{B}_j, \qquad
  \mathcal{T}_* = \mathcal{C}_n \oplus 0, \\
  \mathcal{L}_j = \mathcal{T}_j\otimes\mathcal{M}, \qquad
  \mathcal{L}_* = \mathcal{T}_*\otimes\mathcal{M},
\end{gathered}
\label{eq:appd-Lj-seq}
\end{equation}
where $\mathcal{M}$ is the channel of Proposition~\ref{prop:non-antidegradable-zero} and the flags are realized by summing the two isometries with amplitudes $\sqrt{1-\epsilon_j}, \sqrt{\epsilon_j}$ in orthogonal summands on both sides. Since $\mathcal{C}_n$ is self-complementary, the flag calculation yields $g_{\mathcal{T}_j} = \epsilon_j g_{\mathcal{B}_j}$ at every test, so $\Dres(\mathcal{T}_j) = \Dres(\mathcal{B}_j)$ and $\Qss(\mathcal{T}_j) > 0$. By additivity of $\Qss$ (Appendix~\ref{app:coding}) and Proposition~\ref{prop:non-antidegradable-zero}, $\Qss(\mathcal{L}_j) > 0$ and $\Qss(\mathcal{L}_*) = 0$ (hence $Q(\mathcal{L}_*) = 0$). Because $\mathcal{T}_j - \mathcal{T}_*$ is $\epsilon_j$ times a difference of two channels embedded in the same flagged space, complete trace-norm contractivity gives $\|\mathcal{L}_j - \mathcal{L}_*\|_\diamond \le 2\epsilon_j \to 0$.

No product channel $\mathcal{L}_j$ or $\mathcal{L}_*$ is anti-degradable: if $\mathcal{L}_* = \widetilde{\mathcal{D}}\circ\mathcal{L}_*^c$, fixing any pure input state of the first factor, appending its fixed first-environment output to $\mathcal{M}^c(\rho)$, applying $\widetilde{\mathcal{D}}$, and tracing out the first receiver would compose to a channel mapping $\mathcal{M}^c(\rho)$ to $\mathcal{M}(\rho)$ for all $\rho$, contradicting Proposition~\ref{prop:non-antidegradable-zero}.

Finally, adding and subtracting $q_{\mathcal{T}_j^c \otimes \mathcal{M}}$ on any common full-rank triple $(x,y,W)$ yields
\begin{equation}
\begin{aligned}
  g_{\mathcal{L}_j}(x,y,W)
  &= g_{\mathcal{T}_j}(\mathcal{M} x, \mathcal{M} y, \mathcal{M} W) \\
  &\quad + g_{\mathcal{M}}(\mathcal{T}_j^c x, \mathcal{T}_j^c y, \mathcal{T}_j^c W),
\end{aligned}
\label{eq:appd-tensor-g}
\end{equation}
where in each term the first applied map acts on its own input while its output joins the auxiliaries (remaining positive definite after fixed support compression). The second summand is nonpositive by Proposition~\ref{prop:non-antidegradable-zero} and~\eqref{eq:appd-qss-zero-iff}. Because $\mathcal{M}$ has output dimension $3$, any strict violation for $\mathcal{L}_j$ of maximum auxiliary size $D$ induces a strict violation for $\mathcal{T}_j$ of size at most $3D$. By~\eqref{eq:appd-18label-bound},
\begin{equation}
  3D \ge \Dres(\mathcal{T}_j) > \frac{j}{18},
  \qquad \Dres(\mathcal{L}_j) > \frac{j}{54}.
  \label{eq:appd-j54}
\end{equation}
Repeating the identical construction with $n = 7$ and $\mathcal{B}_j = \mathcal{N}_j$ from~\eqref{eq:appd-Nj}--\eqref{eq:appd-j14} yields $\Dres(\mathcal{L}_j) > j/42$ approaching another explicit non-anti-degradable zero-capacity limit $\mathcal{L}_*$. This completes the proof of Theorem~\ref{thm:nonsemialgebraic}.

\subsection{Classical contrast: algebraic decidability of \texorpdfstring{$\{C=0\}$ and $\{s=0\}$}{\{C=0\} and \{s=0\}}}
\label{app:sub-classical-zero}

In sharp contrast to the fixed-dimension non-semialgebraicity of $\{\Qss = 0\}$, $\{Q = 0\}$, $\{P = 0\}$, and $\{\Kto = 0\}$ established in Theorem~\ref{thm:nonsemialgebraic}, the zero loci of the classical capacity $C(\mathcal{N})$ and the regularized minimum output entropy $s(\mathcal{N}) = \lim_{n\to\infty} n^{-1} S_{\min}(\mathcal{N}^{\otimes n})$ (where $S_{\min}(\mathcal{N}) = \min_\rho S(\mathcal{N}(\rho))$) are semialgebraic at every fixed dimension and algebraically decidable.

\begin{proposition}[Algebraic decidability of $\{C=0\}$ and $\{s=0\}$]
\label{prop:classical-zero-decidable}
For every pair of finite dimensions $(d_A, d_B)$, the sets $\{\mathcal{N} : C(\mathcal{N}) = 0\}$ and $\{\mathcal{N} : s(\mathcal{N}) = 0\}$ are semialgebraic in the Choi coordinates of $\mathcal{N}$. Consequently, on explicit algebraic channel descriptions of arbitrary finite dimensions, both $C(\mathcal{N}) = 0$ and $s(\mathcal{N}) = 0$ are algebraically decidable.
\end{proposition}

\noindent\textit{Proof strategy.}---For $C(\mathcal{N}) = 0$, strict concavity of entropy reduces positivity to nonconstancy, which is a linear matrix-unit test. For $s(\mathcal{N}) = 0$, we show that $s(\mathcal{N}) = 0$ holds if and only if the Stinespring image $K \subset B\otimes E$ contains a nonzero product vector: when no product vector lies in $K$, applying local rank-one informationally complete POVMs sequentially across $n$ copies peels off at least a uniform constant $c > 0$ of entanglement entropy per copy, proving $s(\mathcal{N}) \ge c > 0$.

\begin{proof}
Recall from Sec.~\ref{sec:catalysis} that $C(\mathcal{N}) = \sup_{n\ge 1} n^{-1}\chi^{(1)}(\mathcal{N}^{\otimes n})$~\cite{Holevo1998,SW1997}. If $\mathcal{N}$ is not constant on density matrices, then two input states map to distinct outputs, so their uniform binary ensemble has strictly positive Holevo information by strict concavity of von Neumann entropy, giving $C(\mathcal{N}) \ge \chi^{(1)}(\mathcal{N}) > 0$. Conversely, a constant channel maps every density matrix to a fixed state $\tau$, so by linearity $\mathcal{N}(X) = (\operatorname{Tr} X)\tau$ for all $X$; every tensor power $\mathcal{N}^{\otimes n}$ is then constant, giving $C(\mathcal{N}) = 0$. Checking $\mathcal{N}(\ket{i}\bra{j}) = \delta_{ij}\tau$ on matrix units (equivalently $\mathcal{N}(\ket{i}\bra{i}) = \mathcal{N}(\ket{1}\bra{1})$ for all $i$ and $\mathcal{N}(\ket{i}\bra{j}) = 0$ for all $i \ne j$) is a finite system of linear polynomial equations in the Choi entries of $\mathcal{N}$, proving that $\{C(\mathcal{N}) = 0\}$ is semialgebraic and algebraically decidable.

For $s(\mathcal{N}) = 0$, let $K \subset B \otimes E$ be the image of a Stinespring isometry $V_{\mathcal{N}} : A \to B \otimes E$. If $K$ contains a nonzero product vector, then the corresponding normalized pure input produces a pure output state, so $S_{\min}(\mathcal{N}) = 0$ and hence $s(\mathcal{N}) = 0$.

For the converse, suppose $K$ contains no nonzero product vector. Construct a finite rank-one informationally complete POVM separately on $B$ and on $E$ as follows: take the rank-one projectors onto the computational basis vectors $e_i$ and onto $e_i + e_j$ and $e_i + \mathrm{i}e_j$ for all $i < j$, and conjugate each projector by the inverse square root of their sum. The original projectors span the space of Hermitian matrices (via real and imaginary off-diagonal linear combinations), and invertible congruence preserves the span while ensuring that the resulting rank-one positive operators sum to the identity. A product of these two local measurements produces statistically independent outcomes $(X, Y)$ on a bipartite state $\rho_{BE}$ if and only if $\rho_{BE}$ is a product state, because the joint outcome distribution uniquely determines $\rho_{BE}$ and its marginal product $\rho_B \otimes \rho_E$ generates the same probabilities. Because every nonzero product state contains product vectors in its support, no density matrix supported in $K$ is a product state. By compactness of the states supported in $K$ and continuity of classical mutual information, there exists a constant $c > 0$ such that the product measurement outcomes satisfy $I(X:Y) \ge c$ for every state supported in $K$.

Now fix $n \ge 1$ and take any pure state in $K^{\otimes n}$ (by concavity of entropy, $S_{\min}(\mathcal{N}^{\otimes n})$ is attained on a pure input, whose Stinespring image lies in $K^{\otimes n}$). On the first remaining pair $(B_1, E_1)$, measure $B_1$ with the rank-one informationally complete POVM and discard $B_1$. Conditional on outcome $X$, the residual joint state across the remaining $B$ and $E$ systems is pure. The decrease in average entanglement entropy across the $B$ versus $E$ cut equals $I(X : E_{\mathrm{remaining}})$ (where $E_{\mathrm{remaining}}$ includes the current factor $E_1$), because the average reduced state on $E_{\mathrm{remaining}}$ is unchanged by the measurement on $B_1$. Measuring $E_1$ with its rank-one informationally complete POVM to obtain outcome $Y$ yields, by data processing, a lower bound $I(X:Y) \ge c$ on that entropy loss. Moreover, this second rank-one measurement cannot increase the average entanglement entropy across the remaining cut, by concavity of von Neumann entropy on the opposite side (the remaining $B$ factors). For every outcome pair $(x,y)$ of positive probability, the post-measurement pure state still lies in the tensor product of the remaining $n - 1$ copies of $K$, because only the coordinates on the removed pair $(B_1, E_1)$ were contracted. Repeating this peeling step $n$ times shows that the initial entanglement entropy---equal to the output entropy of $\mathcal{N}^{\otimes n}$ on the pure input---is at least $n c$. Minimizing over pure inputs, dividing by $n$, and letting $n \to \infty$ gives $s(\mathcal{N}) \ge c > 0$.

Therefore $s(\mathcal{N}) = 0$ if and only if $K$ contains a normalized product vector. Testing whether the algebraic subspace $K$ contains a normalized product vector---equivalently, directly in the Choi coordinates of $\mathcal{N}$, testing the existential real polynomial condition $\exists\,\ket{\phi}_A$ with $\|\phi\|^2 = 1$ and $\operatorname{Tr}[\mathcal{N}(\ket{\phi}\bra{\phi})^2] = 1$---is an existential real-closed-field formula. By Tarski--Seidenberg quantifier elimination~\cite{Tarski1951,Seidenberg1954}, $\{s(\mathcal{N}) = 0\}$ is semialgebraic at every fixed dimension and algebraically decidable on algebraic channel descriptions.
\end{proof}

\section{Sharp Private--Symmetric Capacity Laws and Explicit Structural Counterexamples (Proof of Theorem~\ref{thm:private-laws})}
\label{app:private-laws}

This appendix establishes the structural laws and explicit counterexamples of Theorem~\ref{thm:private-laws}. Throughout, all Hilbert spaces are finite-dimensional over $\mathbb{C}$, logarithms are base~$2$ ($\log = \log_2$) unless natural logarithms ($\ln$) are indicated explicitly, and all entropies and capacities are measured in bits (with subscript $\ee$ denoting nats, so $D_{\ee} = (\ln 2)D$). We write $[v] = \ket{v}\bra{v}$, $\tau_A = I_A / d_A$, and $\ket{\Phi_d} = d^{-1/2}\sum_{j=1}^d \ket{j,j}$. For any channel $\mathcal{N}: \mathcal{B}(\mathcal{H}_A) \to \mathcal{B}(\mathcal{H}_B)$ with Stinespring isometry $V_{\mathcal{N}}: A \to BE$ and complementary channel $\mathcal{N}^c: A \to E$~\cite{Stinespring1955}, the unnormalized Choi matrix is $J_{\mathcal{N}} = \sum_{i,j}\ket{i}\bra{j}\otimes\mathcal{N}(\ket{i}\bra{j})$ (with $\Tr J_{\mathcal{N}} = d_A$), and the normalized Choi state is $\rho_{\mathcal{N}} = J_{\mathcal{N}} / d_A$~\cite{Choi1975}.

Recall from Appendix~\ref{app:coding} (Proposition~\ref{prop:qss-additivity}) the functionals
\begin{equation}
  F_{\mathcal{N}}(T) = S(BT) - S(ET) = S(B|T) - S(E|T)
\end{equation}
and
\begin{equation}
  \Delta_{\mathcal{N}}(R;T) = I(R:B|T) - I(R:E|T).
\end{equation}
For any pure state on $RATU$, purity of the output on $RBETU$ yields $F_{\mathcal{N}}(RT) = -F_{\mathcal{N}}(U)$ and $\Delta_{\mathcal{N}}(R;T) = F_{\mathcal{N}}(T) - F_{\mathcal{N}}(RT) = F_{\mathcal{N}}(T) + F_{\mathcal{N}}(U)$, and the symmetric-side-channel quantum capacity obeys the single-letter additive identity~\cite{SSW2008,Smith2008}
\begin{align}
  \Qss(\mathcal{N})
  &= \sup_{D\ge 1} Q^{(1)}(\mathcal{N}\otimes S_D) \nonumber\\
  &= \sup_{\rho_{AVV'}:\,\rho_{AV}=\rho_{AV'}} F_{\mathcal{N}}(V) \nonumber\\
  &= \frac{1}{2}\sup_{\rho_{ATU}}\!\bigl\{F_{\mathcal{N}}(T)+F_{\mathcal{N}}(U)\bigr\} \nonumber\\
  &= \frac{1}{2}\sup_{\rho_{RAT}} \Delta_{\mathcal{N}}(R;T),
  \label{eq:appe-qss-var}
\end{align}
with $\Qss(\mathcal{N}_1\otimes\mathcal{N}_2) = \Qss(\mathcal{N}_1) + \Qss(\mathcal{N}_2)$ and $\Qss(\mathcal{S}) = 0$ for every self-complementary channel $\mathcal{S}$ (including $S_D$ and $\Ehalf$). The symmetrically assisted private capacity $\Pss(\mathcal{N})$ is defined correspondingly by adjoining an arbitrary finite-dimensional symmetric side channel $S_D$ to $\mathcal{N}^{\otimes n}$, taking the supremum over $D$ at each blocklength $n\ge 1$, dividing by $n$, and taking the supremum over $n$:
\begin{equation}
  \Pss(\mathcal{N}) = \sup_{n\ge 1}\frac{1}{n}\sup_{D\ge 1} P^{(1)}(\mathcal{N}^{\otimes n}\otimes S_D).
  \label{eq:appe-pss-def}
\end{equation}
Here $P^{(1)}(\mathcal{M}) = \sup_{\mathcal{A}}(\chi_B - \chi_E)$ ranges over finite ensembles $\mathcal{A} = (p_x, \rho_x)$ of possibly mixed input states with average $\bar\rho = \sum_x p_x \rho_x$, where $\chi_B = S(\mathcal{M}(\bar\rho)) - \sum_x p_x S(\mathcal{M}(\rho_x)) = I(X:B)$ and $\chi_E$ is defined analogously with $\mathcal{M}^c$.

\subsection{Universal Purification Identity at Every Blocklength}

\begin{proposition}[Sharp universal private--symmetric inequality]
\label{prop:universal-2qss}
For every finite-dimensional quantum channel $\mathcal{N}: \mathcal{B}(\mathcal{H}_A)\to\mathcal{B}(\mathcal{H}_B)$ and every finite ensemble $\mathcal{A} = (p_x, \rho_x)$ of (possibly mixed) input states with average $\bar\rho = \sum_x p_x\rho_x$, choose purifications $\ket{\phi_x}_{AU}$ of $\rho_x$ in a common space $AU$ and form the coherent ensemble state
\begin{equation}
  \ket{\Psi}_{XX'AU} = \sum_x \sqrt{p_x}\ket{x}_X\ket{x}_{X'}\ket{\phi_x}_{AU}.
  \label{eq:appe-coherent-ens}
\end{equation}
Then the private information of $\mathcal{A}$ satisfies the exact purification identities
\begin{align}
  \chi_B - \chi_E
  &= I_c(\mathcal{N},\bar\rho) - \sum_x p_x I_c(\mathcal{N},\rho_x) \nonumber\\
  &= F_{\mathcal{N}}(\varnothing) - F_{\mathcal{N}}(X)
   = -F_{\mathcal{N}}(XX'U) - F_{\mathcal{N}}(X) \nonumber\\
  &= F_{\mathcal{N}}(\varnothing) + F_{\mathcal{N}}(X'U) \nonumber\\
  &= \Delta_{\mathcal{N}}(X;\varnothing)
   \le 2\Qss(\mathcal{N}).
  \label{eq:appe-purif-id}
\end{align}
Consequently, for every blocklength $n\ge 1$,
\begin{align}
  Q^{(1)}(\mathcal{N}^{\otimes n})
  &\le P^{(1)}(\mathcal{N}^{\otimes n}) \nonumber\\
  &\le 2\Qss(\mathcal{N}^{\otimes n})
   = 2n\Qss(\mathcal{N}),
  \label{eq:appe-block-chain}
\end{align}
and the asymptotic capacities satisfy
\begin{equation}
  Q(\mathcal{N}) \le P(\mathcal{N}) \le \Pss(\mathcal{N}) \le 2\Qss(\mathcal{N}).
  \label{eq:appe-universal-law}
\end{equation}
The universal lower constant~$1$ is optimal, attained by every finite-dimensional identity channel $\id_d$ ($Q(\id_d) = P(\id_d) = \log d$). Moreover, for every finite-dimensional channel $\mathcal{N}$,
\begin{align}
  P(\mathcal{N}\otimes\Ehalf) > 0
  &\;\Longleftrightarrow\; Q(\mathcal{N}\otimes\Ehalf) > 0 \nonumber\\
  &\;\Longleftrightarrow\; \Qss(\mathcal{N}) > 0.
  \label{eq:appe-ehalf-equiv}
\end{align}
\end{proposition}

\begin{proof}
Tracing out $X'$ in~\eqref{eq:appe-coherent-ens} renders $X$ classical with probabilities $p_x$ and conditional input states $\rho_x$. By the direct-sum entropy formula $S(\bigoplus_x p_x \sigma_x) = H(p) + \sum_x p_x S(\sigma_x)$, the classical Shannon entropy $H(p)$ cancels between $BX$ and $EX$, giving
\begin{equation}
  F_{\mathcal{N}}(X) = \sum_x p_x I_c(\mathcal{N},\rho_x),
  \qquad
  F_{\mathcal{N}}(\varnothing) = I_c(\mathcal{N},\bar\rho).
\end{equation}
After applying the Stinespring isometry $V_{\mathcal{N}}: A\to BE$, the global state on $BEXX'U$ is pure. Equality of the nonzero spectra of complementary marginals of a pure state yields $S(BXX'U) = S(E)$, $S(EXX'U) = S(B)$, $S(BX'U) = S(EX)$, and $S(EX'U) = S(BX)$. Subtracting these pairs gives $F_{\mathcal{N}}(\varnothing) = -F_{\mathcal{N}}(XX'U)$ and $-F_{\mathcal{N}}(X) = F_{\mathcal{N}}(X'U)$, which establishes all five equalities in~\eqref{eq:appe-purif-id}. Observe that in $-F_{\mathcal{N}}(XX'U) - F_{\mathcal{N}}(X)$ the two conditioning arguments overlap on $X$; it is the fourth expression $F_{\mathcal{N}}(\varnothing) + F_{\mathcal{N}}(X'U)$ that supplies two disjoint conditioning systems ($\varnothing$ and $X'U$) in the variational characterization~\eqref{eq:appe-qss-var}, immediately giving $\chi_B - \chi_E \le 2\Qss(\mathcal{N})$. (As a concrete illustration, for an identity qubit $\id_2$ with equiprobable computational-basis inputs, the four values $F(\varnothing), F(X), F(XX'U), F(X'U)$ equal $1, 0, -1, 0$, respectively.)

For any input state $\bar\rho$ to $\mathcal{N}^{\otimes n}$, choosing a pure-state decomposition $\bar\rho = \sum_x p_x \rho_x$ ensures that each pure signal has equal nonzero output and environment spectra, hence $I_c(\mathcal{N}^{\otimes n}, \rho_x) = 0$. The first equality of~\eqref{eq:appe-purif-id} then gives $\chi_B - \chi_E = I_c(\mathcal{N}^{\otimes n},\bar\rho)$, so $Q^{(1)}(\mathcal{N}^{\otimes n}) \le P^{(1)}(\mathcal{N}^{\otimes n})$. Applying the upper bound of~\eqref{eq:appe-purif-id} directly to the channel $\mathcal{N}^{\otimes n}$ (permitting arbitrary entanglement across the $n$ uses) and invoking additivity of $\Qss$ (Proposition~\ref{prop:qss-additivity}) yields~\eqref{eq:appe-block-chain}. Dividing by $n$, taking the supremum over $n\ge 1$, and applying the quantum and private coding theorems~\cite{Lloyd1997,Shor2002,Devetak2005} (Lemma~\ref{lem:coding} in Appendix~\ref{app:coding} and Proposition~\ref{prop:private-key-witness} in Appendix~\ref{app:ppt-compiler}) proves $Q(\mathcal{N})\le P(\mathcal{N})\le 2\Qss(\mathcal{N})$. Repeating the same argument with $\mathcal{N}^{\otimes n}\otimes S_D$ and using $\Qss(\mathcal{N}^{\otimes n}\otimes S_D) = n\Qss(\mathcal{N}) + \Qss(S_D) = n\Qss(\mathcal{N})$ (as $S_D$ is self-complementary) gives $P^{(1)}(\mathcal{N}^{\otimes n}\otimes S_D) \le 2n\Qss(\mathcal{N})$; taking the supremum over $D\ge 1$, dividing by $n$, and taking the supremum over $n\ge 1$ in~\eqref{eq:appe-pss-def} completes~\eqref{eq:appe-universal-law}.

For the identity channel $\id_d$, the uniform basis ensemble gives $P(\id_d) \ge \log d$, the maximally mixed input gives $Q(\id_d) \ge \log d$, and the output-dimension bound gives $P(\id_d) \le \log d$, so $Q(\id_d) = P(\id_d) = \log d$ and the constant~$1$ is optimal. Finally,~\eqref{eq:appe-universal-law} yields $Q(\mathcal{N}\otimes\Ehalf) > 0 \implies P(\mathcal{N}\otimes\Ehalf) > 0$, while additivity and self-complementarity of $\Ehalf$ give $P(\mathcal{N}\otimes\Ehalf) \le 2\Qss(\mathcal{N}\otimes\Ehalf) = 2\Qss(\mathcal{N})$, so $P(\mathcal{N}\otimes\Ehalf) > 0 \implies \Qss(\mathcal{N}) > 0$. Combined with Theorem~\ref{thm:half-erasure-equiv} in Appendix~\ref{app:coding}, this establishes~\eqref{eq:appe-ehalf-equiv}.
\end{proof}

\subsection{Explicit $4 \to 8$ Real-Rational Separation $\Lpriv$ ($P > \Qss$)}

Throughout this subsection and Subsection~\ref{subsec:appe-ppt-hr}, we use the standard Pauli matrices
\begin{equation}
  \sigma_x = \begin{pmatrix}0 & 1 \\ 1 & 0\end{pmatrix},\quad
  \sigma_y = \begin{pmatrix}0 & -\ii \\ \ii & 0\end{pmatrix},\quad
  \sigma_z = \begin{pmatrix}1 & 0 \\ 0 & -1\end{pmatrix}.
  \label{eq:appe-paulis}
\end{equation}

\begin{proposition}[Explicit $4\to 8$ channel refuting $P\le \Qss$ and $\Pss = \Qss$]
\label{prop:4to8-counterexample}
Let $X, A$ be qubits and let $\{U_w\}_{w=1}^4 = \{I, \sigma_x, \sigma_z, \sigma_x\sigma_z\}$. Define the $4\to 8$ real-rational channel $\Lpriv: \mathcal{B}(\mathbb{C}^2\otimes\mathbb{C}^2)\to\mathcal{B}(\mathbb{C}^8)$ by the Stinespring isometry $V_{\Lpriv}: XA \to B E_0 E_1$ ($d_B = 8$, $d_{E_0}=4$, $d_{E_1}=2$),
\begin{equation}
  V_{\Lpriv}\ket{x,a}
  = \frac{1}{2}\sum_{w=1}^4 \ket{x,w}_B \ket{w}_{E_0} U_w^x \ket{a}_{E_1},
  \qquad x\in\{0,1\}.
  \label{eq:appe-lpriv-iso}
\end{equation}
Then
\begin{equation}
  \Qss(\Lpriv) \le \frac{511}{512} < 1 = P^{(1)}(\Lpriv) = P(\Lpriv) = C(\Lpriv).
  \label{eq:appe-lpriv-sep}
\end{equation}
In particular, both $P \le \Qss$ and $\Pss = \Qss$ fail in general. Appending $\Ehalf$ preserves this strict separation, and $\Lpriv^{\otimes m}$ exhibits an additive separation $P(\Lpriv^{\otimes m}) - \Qss(\Lpriv^{\otimes m}) \ge m/512$ for every $m\ge 1$.
\end{proposition}

\begin{proof}
\noindent\textit{Proof strategy.}---We first verify isometricity, real-rationality, and the exact capacity equality $P^{(1)}(\Lpriv) = P(\Lpriv) = C(\Lpriv) = 1$ bit using complete depolarization of the four real orthogonal Pauli conjugations and input-independence of the Bob record $w^n$. For $\Qss(\Lpriv)$, dephasing Bob's control qubit reduces any equal-marginal symmetric extension to $F_{\Lpriv}(V) \le H(p) - \sum_x p_x c_x - \mathbb{E}_w \chi_w$ with $c_x \ge 0$ by weak monotonicity. Splitting into three exhaustive cases on $\min_x p_x$ and $t = \tfrac{1}{2}\|\rho^0 - \tau_A\otimes\rho_V^1\|_1$, we apply Winter's conditional entropy continuity bound~\cite{Winter2016} for $t\le 1/16$ and Pinsker's inequality for $t > 1/16$ to enforce a uniform deficit exceeding $1/512$ bit independent of the side dimension.

The four real orthogonal matrices $U_w \in \{I, \sigma_x, \sigma_z, \sigma_x\sigma_z\}$ average under conjugation to complete depolarization: averaging over $\{I,\sigma_z\}$ eliminates all off-diagonal entries, and averaging over $\{I,\sigma_x\}$ equalizes the diagonal entries, so $\frac{1}{4}\sum_{w=1}^4 U_w Z U_w^\dagger = (\Tr Z)\tau_2$ for every $2\times 2$ matrix $Z$. In~\eqref{eq:appe-lpriv-iso}, distinct $x\in\{0,1\}$ map to orthogonal Bob supports, and at fixed $x$ the inner product of two image states is the average of four preserved inner products. Thus $V_{\Lpriv}$ is a real-rational isometry with input dimension~$4$ and both output dimensions equal to~$8$.

For the equiprobable ensemble $\{(1/2, [x]\otimes\tau_A)\}_{x=0,1}$, Bob receives $[x]\otimes\tau_4$ while Eve receives $\tau_4\otimes\tau_2$ independently of $x$, yielding $\chi_B - \chi_E = 1$ bit and hence $P^{(1)}(\Lpriv) \ge 1$. Conversely, at every blocklength $n\ge 1$, the $w^n$ register on Bob's side is uniformly distributed over $\{1,2,3,4\}^n$ independently of the input state: each fixed string $w^n$ acts isometrically before tracing out Eve with squared amplitude $4^{-n}$, and off-diagonal $w^n$ blocks vanish upon tracing out Eve's copy $E_0^n$. Conditioned on $w^n$, Bob's remaining system $X^n$ has dimension $2^n$, so his Holevo information is at most $n$ bits. By the classical and private coding theorems~\cite{Holevo1998,SW1997,Devetak2005},
\begin{equation}
  P^{(1)}(\Lpriv) = P(\Lpriv) = C(\Lpriv) = 1.
  \label{eq:appe-lpriv-cap}
\end{equation}

Now take any extension on $XAVV'$ with equal $XAV$ and $XAV'$ marginals. Measuring $X$ produces probabilities $p_x$ and conditional states $\rho^x_{AV}$ (omitting any $x$ with $p_x = 0$). Eve has already lost coherences across $x\in\{0,1\}$ upon tracing out Bob's $X$ register, while dephasing Bob's $X$ register cannot decrease $S(BV)$ by concavity of entropy under phase averaging. Define
\begin{align}
  \rho_w^x &= (U_w^x\otimes I_V)\rho^x(U_w^x\otimes I_V)^\dagger, &
  \sigma_w &= \sum_x p_x \rho_w^x, \nonumber\\
  c_x &= S(A|V)_{\rho^x}, &
  \chi_w &= S(\sigma_w) - \sum_x p_x S(\rho^x).
\end{align}
Conditioned on each $x$ with $p_x > 0$, the $AVV'$ extension still has equal $AV$ and $AV'$ marginals. Purifying $AVV'$ by $Z$ gives $S(A|V') = -S(A|VZ)$, and strong subadditivity~\cite{LiebRuskai1973} implies weak monotonicity:
\begin{equation}
  2c_x = S(A|V)_{\rho^x} + S(A|V')_{\rho^x} = S(A|V) - S(A|VZ) \ge 0.
\end{equation}
On the dephased Bob output, the entropy is $\log 4 + H(p) + \sum_x p_x S(\rho_V^x)$, whereas Eve's $E_0 E_1 V'$ output (using $\rho_{XAV'} = \rho_{XAV}$) has entropy $\log 4 + \mathbb{E}_w S(\sigma_w)$. Cancelling the common table entropy $\log 4$ and rewriting $S(\rho_V^x) - S(\rho^x) = -c_x$ gives
\begin{align}
  F_{\Lpriv}(V)
  &\le H(p) + \sum_x p_x S(\rho_V^x) - \mathbb{E}_w S(\sigma_w) \nonumber\\
  &= H(p) - \sum_x p_x c_x - \mathbb{E}_w \chi_w.
  \label{eq:appe-lpriv-dephase}
\end{align}

We invoke Winter's conditional entropy continuity bound~\cite{Winter2016}: if two bipartite states on $AV$ have trace distance at most $b\in[0,1]$, then the difference in $S(A|V)$ is at most
\begin{equation}
  w_a(b) = 2b\log a + (1+b)h_2\!\left(\frac{b}{1+b}\right), \qquad a = d_A,
  \label{eq:appe-winter}
\end{equation}
which depends only on the dimension $d_A$ of the conditioned system and is strictly increasing in $b\in[0,1]$. We now divide into three exhaustive cases.

\textit{Case 1: $\min_x p_x < 1/4$.} Since $c_x \ge 0$ and $\chi_w \ge 0$,~\eqref{eq:appe-lpriv-dephase} gives
\begin{equation}
  F_{\Lpriv}(V) \le H(p) < h_2(1/4) = 2 - \frac{3}{4}\log 3 < \frac{7}{8} < \frac{511}{512},
\end{equation}
where the strict bound uses $3^2 = 9 > 8 = 2^3$.

\textit{Case 2: $\min_x p_x \ge 1/4$ and $t \le 1/16$,} where $t = \frac{1}{2}\|\rho^0 - \tau_A\otimes\rho_V^1\|_1$ is the trace distance between $\rho^0$ and the product state $\tau_A\otimes\rho_V^1$. Because $S(A|V)_{\tau_A\otimes\rho_V^1} = \log 2 = 1$, applying~\eqref{eq:appe-winter} with $a = 2$ and $b = 1/16$ gives
\begin{equation}
  c_0 \ge 1 - w_2(1/16) = \frac{7}{8} - \frac{17}{16}h_2\!\left(\frac{1}{17}\right) > \frac{1}{2}.
\end{equation}
The strict step is equivalent to $17 h_2(1/17) < 6$, i.e., $17\log 17 - 16\log 16 < 6$, which reduces to the integer inequality $17^{17} < 2^{70}$. Consequently $p_0 c_0 > 1/8$, and~\eqref{eq:appe-lpriv-dephase} gives $F_{\Lpriv}(V) \le 1 - p_0 c_0 < 7/8 < 511/512$.

\textit{Case 3: $\min_x p_x \ge 1/4$ and $t > 1/16$.} By the relative-entropy representation of Holevo information and Pinsker's inequality in bits,
\begin{align}
  \mathbb{E}_w \chi_w
  &= \mathbb{E}_w \sum_{x=0}^1 p_x D(\rho_w^x \Vert \sigma_w) \nonumber\\
  &\ge \frac{p_0 p_1}{2\ln 2}\,\mathbb{E}_w \|\rho^0 - \rho_w^1\|_1^2 \nonumber\\
  &\ge \frac{2 p_0 p_1}{\ln 2}\,t^2
   > \frac{3}{2048\ln 2} > \frac{1}{512}.
  \label{eq:appe-pinsker-case}
\end{align}
To justify the first inequality, measuring the projector onto the positive part of any state difference $\rho - \sigma$ yields binary distributions differing by $\frac{1}{2}\|\rho - \sigma\|_1$; relative entropy is contractive under measurement~\cite{Lindblad1975}, and the binary relative entropy in nats has second derivative $[q(1-q)]^{-1} \ge 4$ in its first argument, so Taylor's theorem and continuity give $D(\rho\Vert\sigma) \ge \|\rho - \sigma\|_1^2 / (2\ln 2)$. Since $\rho_w^0 - \sigma_w = p_1(\rho^0 - \rho_w^1)$ and $\rho_w^1 - \sigma_w = p_0(\rho_w^1 - \rho^0)$, the weighted sum of squared trace norms equals $(p_0 p_1^2 + p_1 p_0^2)\|\rho^0 - \rho_w^1\|_1^2 = p_0 p_1 \|\rho^0 - \rho_w^1\|_1^2$. The second inequality in~\eqref{eq:appe-pinsker-case} uses convexity of $\|\cdot\|_1^2$ together with $\mathbb{E}_w \rho_w^1 = \tau_A\otimes\rho_V^1$, giving $\mathbb{E}_w\|\rho^0 - \rho_w^1\|_1^2 \ge \|\rho^0 - \tau_A\otimes\rho_V^1\|_1^2 = 4t^2$. Finally, $\min(p_0,p_1)\ge 1/4$ gives $p_0 p_1 \ge 3/16$, and $1 + 3/4 + (3/4)^2/2 = 65/32 > 2$ implies $\ln 2 < 3/4$, yielding $3/(2048\ln 2) > 1/512$. Thus~\eqref{eq:appe-lpriv-dephase} gives $F_{\Lpriv}(V) < 1 - 1/512 = 511/512$.

In all three cases $F_{\Lpriv}(V) \le 511/512$ uniformly over every finite side dimension $d_V$. Taking the supremum in~\eqref{eq:appe-qss-var} and combining with~\eqref{eq:appe-lpriv-cap} proves~\eqref{eq:appe-lpriv-sep}. Since $\Pss(\Lpriv) \ge P(\Lpriv) = 1 > 511/512 \ge \Qss(\Lpriv)$, both $P \le \Qss$ and $\Pss = \Qss$ fail in general. Appending $\Ehalf$ leaves $\Qss(\Lpriv\otimes\Ehalf) = \Qss(\Lpriv) \le 511/512$ by additivity while $P(\Lpriv\otimes\Ehalf) \ge P(\Lpriv) = 1$ by ignoring the added input, and product private coding together with additivity of $\Qss$ yields $P(\Lpriv^{\otimes m}) - \Qss(\Lpriv^{\otimes m}) \ge m/512$ for all $m\ge 1$.
\end{proof}

\subsection{Optimality of the Factor $2$}

\begin{proposition}[Asymptotic saturation of $P \le 2\Qss$]
\label{prop:factor2-optimal}
For each integer $d\ge 2$, let $\mathcal{U}_d$ be the uniform list of all unitaries on $\mathbb{C}^d$ formed by an arbitrary diagonal sign matrix $\operatorname{diag}(s_1,\dots,s_d)$ ($s_j \in \{+1,-1\}$) followed by an arbitrary cyclic shift, repeating each entry as many times as the original list size ($2^d d$) with distinct indices so that $|\mathcal{U}_d| = (2^d d)^2$ and $|\mathcal{U}_d|^{-1/2}$ is rational. Define the real-rational channel $\Lpriv^{(d)}: \mathcal{B}(\mathbb{C}^2\otimes\mathbb{C}^d) \to \mathcal{B}(\mathbb{C}^{2|\mathcal{U}_d|})$ by the Stinespring isometry
\begin{equation}
  V_{\Lpriv^{(d)}}\ket{x,a}
  = |\mathcal{U}_d|^{-1/2}\sum_{w\in\mathcal{U}_d} \ket{x,w}_B \ket{w}_{E_0} U_w^x \ket{a}_{E_1},
  \qquad x\in\{0,1\}.
  \label{eq:appe-lprivd-iso}
\end{equation}
Then $P^{(1)}(\Lpriv^{(d)}) = P(\Lpriv^{(d)}) = C(\Lpriv^{(d)}) = 1$ bit for every $d\ge 2$, and
\begin{equation}
  \lim_{d\to\infty}\Qss(\Lpriv^{(d)}) = \frac{1}{2},
  \qquad
  \lim_{d\to\infty}\frac{P(\Lpriv^{(d)})}{\Qss(\Lpriv^{(d)})} = 2.
  \label{eq:appe-factor2-limit}
\end{equation}
Consequently, the universal constant~$2$ in Proposition~\ref{prop:universal-2qss} is optimal.
\end{proposition}

\begin{proof}
\noindent\textit{Proof strategy.}---Sign averaging followed by cyclic shifts completely depolarizes $\mathbb{C}^d$, so $P(\Lpriv^{(d)})=1$ and the dephased bound~\eqref{eq:appe-lpriv-dephase} persists for every $d$. To bound its right-hand side by $1/2 + o(1)$ uniformly in the side dimension, we first prove a general integral inequality converting relative entropy $D(\rho\Vert\sigma)$ under domination $\rho\preceq M\sigma$ into a hypothesis test $T$ of cost $\Tr(\sigma T)\le 1/K$. Applying this bound to $\rho^0$ and $\rho^1$ against $\tau_A\otimes\bar\rho_V$, truncating the averaged test on $V$ so its twirled operator norm is at most $K^{-1/2}$, and running a three-outcome sequential gentle-measurement POVM forces $\Qss(\Lpriv^{(d)}) \le 1/2 + o(1)$, matching the lower bound $\Qss(\Lpriv^{(d)})\ge P(\Lpriv^{(d)})/2 = 1/2$ from Proposition~\ref{prop:universal-2qss}.

Averaging conjugation over independent diagonal signs kills all off-diagonal entries, and averaging over cyclic shifts equalizes all diagonal entries, giving $\mathbb{E}_w U_w Z U_w^\dagger = (\Tr Z)\tau_A$ for every $d\times d$ matrix $Z$. The argument establishing~\eqref{eq:appe-lpriv-cap} and~\eqref{eq:appe-lpriv-dephase} applies verbatim to~\eqref{eq:appe-lprivd-iso}, yielding $P^{(1)}(\Lpriv^{(d)}) = P(\Lpriv^{(d)}) = C(\Lpriv^{(d)}) = 1$ and, for every equal-marginal extension on $XAVV'$,
\begin{equation}
  F_{\Lpriv^{(d)}}(V) \le H(p) - \sum_{x=0}^1 p_x c_x - \mathbb{E}_w \chi_w,
  \qquad c_x = S(A|V)_{\rho^x} \ge 0.
  \label{eq:appe-lprivd-dephase}
\end{equation}

We first prove an auxiliary hypothesis-testing inequality: for any two states $\rho, \sigma$ with $\rho \preceq M\sigma$ and $M \ge K \ge 1$, working on $\supp\sigma$, there exists a binary test $0 \preceq T \preceq I$ satisfying
\begin{equation}
  \Tr(\sigma T) \le \frac{1}{K}
\end{equation}
and
\begin{equation}
  D(\rho\Vert\sigma) \le \log K + (\Tr\rho T)\log\frac{M}{K} + \frac{1}{\ln 2}.
  \label{eq:appe-relent-ht}
\end{equation}
For $t > 0$, put $H_t = \rho + t\sigma$ and introduce the Fr\'echet derivative of $\ln H$ (also used in Appendix~\ref{app:ppt-compiler}, Lemma~\ref{lem:quadratic-criterion}):
\begin{equation}
  \mathcal{T}_H(Y) = \int_0^\infty (H + sI)^{-1} Y (H + sI)^{-1}\,\dd s,
\end{equation}
together with $T_t = \mathcal{T}_{H_t}(\rho)$ and $u(t) = \Tr(\rho T_t)$. The map $\mathcal{T}_H$ is positive and self-adjoint with respect to the Hilbert--Schmidt inner product, and satisfies $\mathcal{T}_H(H) = I$ by scalar integration. Since $0 \preceq \rho \preceq H_t$, we have $0 \preceq T_t \preceq I$ and $\Tr(H_t T_t) = \Tr[\rho\,\mathcal{T}_{H_t}(H_t)] = \Tr\rho = 1$, whence $t\Tr(\sigma T_t) = 1 - u(t)$. Defining $f(t) = \Tr[\rho(\ln\rho - \ln H_t)]$ (with the support convention $0\ln 0 = 0$ for $\rho\ln\rho$), differentiation yields
\begin{gather}
  f'(t) = -\Tr(\sigma T_t), \nonumber\\
  \frac{\dd}{\dd t}\bigl(f(t) + \ln t\bigr) = \frac{1}{t} - \Tr(\sigma T_t) = \frac{u(t)}{t}.
\end{gather}
Operator monotonicity of $\ln$ applied to $H_K + \epsilon I \succeq \rho + \epsilon I$ gives $\Tr[\rho(\ln(\rho+\epsilon I) - \ln(H_K+\epsilon I))] \le 0$; letting $\epsilon\downarrow 0$ yields $f(K) \le 0$. Moreover, $f(t) + \ln t = \Tr[\rho(\ln\rho - \ln(\sigma + t^{-1}\rho))] \to D_{\ee}(\rho\Vert\sigma)$ as $t\to\infty$ by continuity at $\sigma > 0$. Choose $T$ maximizing $\Tr(\rho T)$ over the compact set $\{0 \preceq T \preceq I : \Tr(\sigma T) \le 1/K\}$. For every $t \ge K$, $\Tr(\sigma T_t) = (1-u(t))/t \le 1/K$, so $T_t$ is feasible and $u(t) \le \Tr(\rho T)$. In addition, $\rho \preceq M\sigma$ gives $u(t) \le M\Tr(\sigma T_t) \le M/t$. Integrating $\frac{\dd}{\dd t}(f(t)+\ln t) = u(t)/t$ from $K$ to $M$ using $\Tr(\rho T)$ and from $M$ to $\infty$ using $M/t$ bounds the tail by $\int_M^\infty M t^{-2}\,\dd t = 1$ nat. Dividing by $\ln 2$ proves~\eqref{eq:appe-relent-ht}.

Returning to~\eqref{eq:appe-lprivd-dephase}, if either $p_x = 0$ then $H(p) = 0$ and $F_{\Lpriv^{(d)}}(V) \le 0$. Assume $p_0, p_1 > 0$, set $\bar\rho_V = \sum_x p_x \rho_V^x$ and $\sigma = \tau_A\otimes\bar\rho_V$, and observe that any positive semidefinite block matrix $Z$ on $AV$ ($d_A = d$) obeys the block domination inequality
\begin{equation}
  Z \preceq d\sum_{i=1}^d [i]\otimes Z_{ii} \preceq d\,I_A\otimes \Tr_A Z.
  \label{eq:appe-block-dom}
\end{equation}
Indeed, decomposing any vector as $\sum_{i=1}^d v_i$ along the $A$-coordinate subspaces and applying Cauchy--Schwarz gives $\|\sum_i \sqrt{Z}v_i\|^2 \le d\sum_i \|\sqrt{Z}v_i\|^2$, proving the first inequality, while $Z_{ii} \preceq \sum_j Z_{jj} = \Tr_A Z$ gives the second. Applying~\eqref{eq:appe-block-dom} to $\rho^x$ together with $p_x \rho_V^x \preceq \bar\rho_V$ yields $\rho^x \preceq (d^2/p_x)\sigma$, so~\eqref{eq:appe-relent-ht} applies with $M_x = d^2/p_x$ for any $K$ satisfying $4 \le K \le d^2$. Let $T_x$ be the resulting tests with $\Tr(\sigma T_x) \le 1/K$, and put $s_x = \Tr(\rho^x T_x)$ and $\bar c = \sum_x p_x c_x$. The identity
\begin{equation}
  D(\rho^x\Vert\sigma) = \log d - c_x + D(\rho_V^x\Vert\bar\rho_V)
\end{equation}
together with $D(\rho_V^x\Vert\bar\rho_V) \ge 0$, $\log(M_x/K) \le 2\log d + \log(1/p_x)$, and $s_x \le 1$ yields, upon averaging~\eqref{eq:appe-relent-ht} over $p_x$,
\begin{equation}
  2\log d\sum_{x=0}^1 p_x s_x \ge \log d - \bar c - \log K - \frac{1}{\ln 2} - H(p).
  \label{eq:appe-sum-sx}
\end{equation}

Define $D_1 = d^{-1}\Tr_A T_1$ and let $\Pi$ project onto the spectral subspace of $D_1$ in $[0, K^{-1/2}]$. Because $\Tr(\bar\rho_V D_1) = \Tr(\sigma T_1) \le 1/K$, Markov's inequality gives $\Tr[\bar\rho_V(I - \Pi)] \le K^{-1/2}$. Compress $T_1$ to $\widetilde{T}_1 = (I_A\otimes\Pi)T_1(I_A\otimes\Pi)$. Its signed-shift average satisfies the operator inequality
\begin{equation}
  \mathbb{E}_w (U_w\otimes I_V)\widetilde{T}_1(U_w^\dagger\otimes I_V)
  = I_A\otimes \Pi D_1 \Pi
  \preceq K^{-1/2} I_{AV},
\end{equation}
which holds against every residual state. Next, for any state $\zeta$ and positive contraction $0 \preceq B \preceq I$, we have the gentle-measurement estimate
\begin{equation}
  \|\zeta - B\zeta B\|_1 \le 2\sqrt{\Tr[\zeta(I - B^2)]},
  \label{eq:appe-gentle}
\end{equation}
obtained by writing $\zeta - B\zeta B = (I-B)\zeta + B\zeta(I-B)$, applying Hilbert--Schmidt Cauchy--Schwarz through $\sqrt{\zeta}$, and using $(I-B)^2 \preceq I - B^2$. Applying~\eqref{eq:appe-gentle} with $\zeta = \rho^1$ and $B = I_A\otimes\Pi$, and using $0 \preceq T_1 \preceq I$ and $p_1\rho_V^1 \preceq \bar\rho_V$, gives
\begin{align}
  p_1\bigl(s_1 - \Tr(\rho^1\widetilde{T}_1)\bigr)
  &\le 2p_1\sqrt{\Tr[\rho_V^1(I-\Pi)]} \nonumber\\
  &\le 2\sqrt{\Tr[\bar\rho_V(I-\Pi)]} \le 2K^{-1/4}.
\end{align}

Consider now the ensemble $(p_x, \rho_w^x)$ on $AV$ conditioned on $w$. Perform a sequential three-outcome measurement: test $T_0$ first, and upon rejection apply $B_0 = \sqrt{I - T_0}$ followed by the test $T_{1,w} = (U_w\otimes I_V)\widetilde{T}_1(U_w^\dagger\otimes I_V)$, outputting the accepted label $Y\in\{0,1\}$ or an erasure symbol $Y = \bot$ if both reject. The three POVM effects $T_0$, $B_0 T_{1,w} B_0$, and $B_0(I - T_{1,w})B_0$ are positive and sum to $I$. Their weighted error probabilities satisfy:
\begin{itemize}
  \item False acceptance of $0$:
  \begin{equation}
    p_1 \mathbb{E}_w \Tr(\rho_w^1 T_0) = p_1\Tr[(\tau_A\otimes\rho_V^1)T_0] \le \frac{1}{K}.
  \end{equation}
  \item False acceptance of $1$: by the averaged operator bound applied to $p_0 B_0 \rho^0 B_0$,
  \begin{equation}
    p_0 \mathbb{E}_w \Tr(B_0 \rho^0 B_0 T_{1,w}) \le K^{-1/2}.
  \end{equation}
  \item True acceptance of $1$: unitary invariance gives $\Tr(\rho_w^1 T_{1,w}) = \Tr(\rho^1 \widetilde{T}_1)$, while~\eqref{eq:appe-gentle} with $B = B_0$ and concavity of the square root bound the disturbance from the first test by
  \begin{equation}
    p_1\mathbb{E}_w \|\rho_w^1 - B_0\rho_w^1 B_0\|_1
    \le 2p_1\sqrt{\mathbb{E}_w \Tr(\rho_w^1 T_0)}
    \le \frac{2}{\sqrt{K}}.
  \end{equation}
\end{itemize}
Since a true~$0$ is accepted with joint probability $p_0 s_0$, the total probability of recovering the correct label is at least $\sum_x p_x s_x - 2K^{-1/4} - 2K^{-1/2}$.

Let $W$ denote the uniform list index and $Y\in\{0,1,\bot\}$ the three-valued measurement outcome. On the rotated ensemble, $H(p) - \mathbb{E}_w\chi_w = S(X|AVW) \le H(X|YW)$ by data processing. Define an error indicator bit equal to $1$ on a non-erasure wrong label and $0$ otherwise (in particular, $0$ on erasure). Given a non-erasure decision, the error bit and $Y$ determine the binary label $X$ uniquely; given an erasure, $X$ has at most $1$ bit of uncertainty. Thus
\begin{equation}
  H(X|YW) \le \Pr(\text{erasure}) + h_2\bigl(\Pr(\text{wrong label})\bigr).
\end{equation}
For $K \ge 16$, the wrong-label bound $K^{-1} + K^{-1/2}$ is strictly below $1/2$, where $h_2$ is increasing. Combining~\eqref{eq:appe-lprivd-dephase}, \eqref{eq:appe-sum-sx}, and the success estimate with $H(p) \le 1$ yields
\begin{align}
  F_{\Lpriv^{(d)}}(V)
  &\le \frac{1}{2} - \left(1 - \frac{1}{2\log d}\right)\bar c
   + \frac{\log K + 1/\ln 2 + 1}{2\log d} \nonumber\\
  &\quad + 2K^{-1/4} + 2K^{-1/2} + h_2(K^{-1} + K^{-1/2}).
\end{align}
For $d\ge 4$, take $K = \max(16, \log d)$ (which satisfies $4 \le K \le d^2$). The $\bar c$ term is nonpositive by weak monotonicity, and all remaining error terms vanish as $d\to\infty$, uniformly over the side dimension $d_V$. Taking the supremum over $V$ in~\eqref{eq:appe-qss-var} gives $\limsup_{d\to\infty} \Qss(\Lpriv^{(d)}) \le 1/2$. Combined with $\Qss(\Lpriv^{(d)}) \ge P(\Lpriv^{(d)})/2 = 1/2$ from Proposition~\ref{prop:universal-2qss}, this proves~\eqref{eq:appe-factor2-limit}.
\end{proof}

\subsection{Explicit Real-Rational PPT Channel $\HR$ with $P(\HR)=0 < \Qss(\HR)$ and Zero-Private-Capacity Superactivation}
\label{subsec:appe-ppt-hr}

\begin{proposition}[Transpose-simulated PPT channel separating $P = 0$ from $\Qss > 0$]
\label{prop:ppt-hr-counterexample}
With parameters $k = 6$, $d = 4^7 = 2^{14}$, $D_* = d^6 = 2^{84}$, and $s_0 = 5/d$, there exists an explicit finite-dimensional real-rational PPT channel $\HR$ of input dimension $12D_*$ and output dimension $12D_* + 4$, constructed via a Gaussian-rational intermediate channel $H$ satisfying $H^\Gamma = \mathcal{D}\circ H^c$ for an explicit CPTP transpose simulator $\mathcal{D}$, such that:
\begin{enumerate}
  \item $\HR^\Gamma = \mathcal{D}_{\mathbb{R}} \circ \HR^c$ for an explicit CPTP map $\mathcal{D}_{\mathbb{R}}$, so $\HR$ is PPT and obeys $P^{(1)}(\HR^{\otimes n}) = 0$ for every $n\ge 1$, hence
  \begin{equation}
    P(\HR) = Q(\HR) = 0;
  \end{equation}
  \item its symmetric-side-channel quantum capacity satisfies the exact rational lower bound
  \begin{equation}
    \Qss(\HR) > \frac{3746879}{819325000} > 0.004573\;\text{bit},
  \end{equation}
  and consequently $Q(\HR\otimes\Ehalf) > 0$.
\end{enumerate}
\end{proposition}

\begin{corollary}[Zero-private-capacity PPT superactivation]
\label{cor:zero-private-superactivation}
The two real-rational channels $\HR$ and $\Ehalf$ each have strictly zero private classical capacity, yet their tensor product has strictly positive quantum and private capacity:
\begin{equation}
  P(\HR) = P(\Ehalf) = 0 < Q(\HR\otimes\Ehalf) \le P(\HR\otimes\Ehalf).
\end{equation}
In particular, $\Qss(\mathcal{P}) > 0 \implies P(\mathcal{P}) > 0$ fails even within the class of real-rational PPT channels, and PPT superactivation does not require positive private capacity on either constituent channel.
\end{corollary}

\begin{proof}[Proof of Proposition~\ref{prop:ppt-hr-counterexample} and Corollary~\ref{cor:zero-private-superactivation}]
\noindent\textit{Proof strategy.}---We first build a Gaussian-rational PPT channel $H$ on the Sylvester--Hadamard shield architecture of Proposition~\ref{prop:ppt-channel} ($k=6$, $d=2^{14}$, $D_*=2^{84}$, $l=1$, $s_0 = 5/d$), taking $\mathcal{V}$ and $\mathcal{W}$ to prepare six unit vectors $[v_i]$ and their transposes $[\bar v_i]$. Measuring the environment branches of $H^c$ and rephasing the $15$ unequal-label shield blocks of $(\mathcal{W}')^c$ via an explicit CPTP map $\mathcal{D}_1$ realizes $H^\Gamma = \mathcal{D}\circ H^c$, which forces $P^{(1)}(H^{\otimes n})=0$ on every tensor power because global output transposition preserves spectra. Retaining a quantum side qubit $F$ prepared along the dual Bloch frame breaks transpose invariance, converting a swap-mixed state into an isotropic state and yielding an exact rational lower bound on $\Qss(H)$; a real-rational conjugation doubling $\HR$ preserves both properties.

\textit{Step 1: Gaussian-rational channel $H$ and exact CPTP transpose simulation.} Set
\begin{gather}
  k = 6,\qquad d = 4^7 = 2^{14},\qquad D_* = d^6 = 2^{84}, \nonumber\\
  l = 1,\qquad s_0 = \frac{5}{d}.
\end{gather}
Index the six labels by $(j,\pm)$ for $j\in\{1,2,3\}$, and define the six unit vectors $v_i \in \mathbb{C}^2$ in successive pairs by
\begin{gather}
  v_{1,+} = \frac{1}{5}\binom{3}{4},\qquad
  v_{1,-} = \frac{1}{5}\binom{-4}{3}, \nonumber\\
  v_{2,+} = \frac{1}{5}\binom{3}{4\ii},\qquad
  v_{2,-} = \frac{1}{5}\binom{4\ii}{3}, \nonumber\\
  v_{3,+} = \binom{1}{0},\qquad
  v_{3,-} = \binom{0}{1}.
  \label{eq:appe-six-vectors}
\end{gather}
Each vector has norm~$1$, and the three paired inner products vanish ($-12 + 12 = 0$, $-12\ii + 12\ii = 0$, and orthogonality of coordinate vectors). Define label measure-and-prepare channels $\mathcal{V}$ and $\mathcal{W}$ preparing $[v_i]$ and $[\bar v_i] = [v_i]^{\mathsf{T}}$, respectively, and let $\mathcal{W}' = \mathcal{W}\circ\Tr_U$ on the input register $IU$ with shield $U = (\mathbb{C}^d)^{\otimes 6}$ of dimension $D_* = 2^{84}$. Using the signed swap $A_d = \sum_{a,b}(-1)^{a\cdot b}\ket{a,b}\bra{b,a}$ (with $a\cdot b$ the binary dot product on $\log d$ bits, $O_i$ acting by $A_d$ on $U'_i Z'_i$ and identity elsewhere), take the exact correct-label isometry of Proposition~\ref{prop:ppt-channel} with trivial $K_0$ ($l=1$),
\begin{equation}
  \ket{i,u} \longmapsto \ket{i}_J \ket{v_i}_C (O_i\otimes I_Z)\bigl(\ket{u}_{U'}\ket{\Phi_{D_*}}_{Z'Z}\bigr),
  \label{eq:appe-hr-iso}
\end{equation}
defining $\mathcal{B}_1: IU \to JZ$ and its complement $\mathcal{T}_1: IU \to CU'Z'$. Let $\Lerr$ be the wrong-label repair channel of Proposition~\ref{prop:ppt-channel} with $l=1$: it measures $i$, draws $j\ne i$ uniformly, and outputs $[j]$ on $J$, the computational-basis measurement results of $U_i, U_j$ on $Z_i, Z_j$, and maximally mixed states on the remaining four factors of $Z$, with its environment retaining all measurement and random choices in an orthogonal record. Define
\begin{equation}
  H = \frac{\mathcal{W}' \oplus (\mathcal{B}_1 + s_0 \Lerr)}{2 + s_0},
  \qquad m_{ij} = \langle v_j | v_i \rangle.
  \label{eq:appe-H-def}
\end{equation}
Dilation of $\mathcal{W}'$ via the isometry $\ket{i,u}\mapsto \ket{\bar v_i}\ket{i,u}$ yields
\begin{equation}
  (\mathcal{W}')^c(\ket{i}\bra{j}\otimes Y) = \overline{m_{ij}}\,\ket{i}\bra{j}\otimes Y.
  \label{eq:appe-Wc}
\end{equation}
Because $\sqrt{D_*} = 2^{42}$, all amplitudes in~\eqref{eq:appe-hr-iso} and all Choi entries of $H$ are Gaussian rationals.

Let $\mathcal{C}_0$ measure the label $i$ and output $[i]\otimes\tau_Z$. Set $\theta_{ij} = m_{ij}/\overline{m_{ij}}$ if $m_{ij}\ne 0$ and $\theta_{ij} = 1$ otherwise, so $\theta_{ji} = \overline{\theta_{ij}}$ and $|\theta_{ij}| = 1$. Recall from Proposition~\ref{prop:ppt-channel} that the $(ii,jj)$ block of the unnormalized Choi matrix $J_{\mathcal{B}_1}$ is $m_{ij}(O_j^\dagger O_i)^{\mathsf{T}}/D_*$. Define the linear map $\mathcal{R}$ by retaining only the unequal-label blocks of $J_{\mathcal{B}_1}^{\Gamma}$ and replacing each scalar $m_{ij}$ by $\theta_{ij}$; explicitly, its $(ij,ji)$ Choi block is
\begin{equation}
  \frac{\theta_{ij}}{D_*}\bigl[(O_j^\dagger O_i)^{\mathsf{T}}\bigr]^{\Gamma_Z},
  \qquad i \ne j.
\end{equation}
On the environment space $IU$ of~\eqref{eq:appe-Wc}, define
\begin{equation}
  \mathcal{D}_1 = (1 - s_0)\mathcal{C}_0 + s_0\Lerr + \mathcal{R}.
\end{equation}
This map preserves trace because every block of $\mathcal{R}$ carries an off-diagonal output label $\ket{j}\bra{i}$ ($j\ne i$) of trace zero, while $s_0 = 5/2^{14}\in(0,1)$. Complete positivity of $\mathcal{D}_1$ (and PPT of $\mathcal{B}_1 + s_0\Lerr$) follows from an explicit block decomposition across all $\binom{6}{2} = 15$ unordered pairs $\{i,j\}$. As established in Proposition~\ref{prop:ppt-channel}, $A_d^{\Gamma_2} = \sum_{a,b}(-1)^{a\cdot b}\ket{a,a}\bra{b,b}$ satisfies $(A_d^{\Gamma_2})^\dagger A_d^{\Gamma_2} = A_d^{\Gamma_2}(A_d^{\Gamma_2})^\dagger = d\Pi$ with $\Pi = \sum_a [a,a]$. Thus, for $i\ne j$, the two signed swaps in $\bigl[(O_j^\dagger O_i)^{\mathsf{T}}\bigr]^{\Gamma_Z}$ form $d$ times a unitary on the support projector $P_{ij} = \Pi_i \otimes \Pi_j \otimes I_{\mathrm{rest}}$ and vanish off $P_{ij}$. Meanwhile, $s_0\Lerr$ contributes to each of the two diagonal blocks $(ij,ij)$ and $(ji,ji)$ exactly $\frac{s_0}{(k-1)d^{k-2}}P_{ij} = \frac{d}{D_*}P_{ij}$. Hence, for each of the $15$ unordered pairs, the supported block is unitarily equivalent to
\begin{gather}
  \frac{d}{D_*}\begin{pmatrix}1 & z \\ \bar z & 1\end{pmatrix}\otimes I, \nonumber\\
  \begin{pmatrix}1 & z \\ \bar z & 1\end{pmatrix}
  = \binom{1}{\bar z}\begin{pmatrix}1 & z\end{pmatrix}
  + \operatorname{diag}(0,\, 1 - |z|^2),
  \label{eq:appe-15pairs}
\end{gather}
with $z = \theta_{ij}$ for $J_{\mathcal{D}_1}$ and $z = m_{ij}$ for $J_{\mathcal{B}_1 + s_0\Lerr}^{\Gamma}$. Both satisfy $|z| \le 1$, so every pair block is positive semidefinite. Distinct unordered pairs occupy mutually orthogonal ordered-label blocks, and the same-label $(ii,ii)$ blocks of $J_{\mathcal{D}_1}$ are positive semidefinite from $(1-s_0)\mathcal{C}_0$. Because the replacement $m_{ij}\mapsto \theta_{ij}$ is performed directly in the explicit scalar formula, zero overlaps ($m_{ij} = 0$) are covered without singularity.

To construct the global transpose simulator $\mathcal{D}$ acting on $H^c$, measure the three direct-sum environment components of $H^c$ (with unnormalized weights $1, 1, s_0$ and common denominator $2+s_0$); this measurement discards any cross terms between $\mathcal{T}_1$ and $\Lerr^c$ inside the merged environment. On the $\mathcal{T}_1$ component, discard $U'Z'$ to obtain $\mathcal{V}\circ\Tr_U = (\mathcal{W}')^\Gamma$. On the $(\mathcal{W}')^c$ component, apply $\mathcal{D}_1$: by~\eqref{eq:appe-Wc}, each unequal-label off-diagonal matrix unit acquires the exact coefficient $\overline{m_{ij}}\theta_{ij} = m_{ij}$ (including when $m_{ij} = 0$), while the diagonal action yields $(1-s_0)\mathcal{C}_0 + s_0\Lerr$. On the $\Lerr^c$ component, read the recorded true label and prepare $\mathcal{C}_0$, supplying the missing $s_0\mathcal{C}_0$. Combining the last two outputs in $JZ$ and using $\mathcal{B}_1^\Gamma = \mathcal{C}_0$ on equal labels together with $\Lerr^\Gamma = \Lerr$, these operations define a CPTP map $\mathcal{D}$ satisfying on every input matrix unit (including coherent off-diagonal units)
\begin{equation}
  H^\Gamma = \mathcal{D} \circ H^c.
  \label{eq:appe-H-sim}
\end{equation}
Equation~\eqref{eq:appe-H-sim} directly certifies that $H$ is PPT. Furthermore, for every blocklength $n\ge 1$, $(H^\Gamma)^{\otimes n} = \mathcal{D}^{\otimes n}\circ (H^c)^{\otimes n}$ transposes the entire $n$-fold output of Bob. Global transposition preserves the spectrum of every signal state and of their average, even for arbitrary entangled $n$-block ensembles. Data processing of Holevo information~\cite{Lindblad1975} therefore gives
\begin{equation}
  \chi_{H^{\otimes n}}
  = \chi_{(H^\Gamma)^{\otimes n}}
  = \chi_{\mathcal{D}^{\otimes n}\circ (H^c)^{\otimes n}}
  \le \chi_{(H^c)^{\otimes n}}.
\end{equation}
Since a constant ensemble achieves zero difference, $P^{(1)}(H^{\otimes n}) = 0$ for every $n\ge 1$, and therefore $P(H) = 0$ (as well as $Q(H) = 0$~\cite{HHH1998}).

\textit{Step 2: Positive conditional advantage $\Qss(H) > 3746879/819325000$ bit.} When a quantum conditioning register is retained, Bob's transposition acts only on part of the joint output state and no longer preserves spectra. Using the Pauli triple $\bm{\sigma} = (\sigma_x, \sigma_y, \sigma_z)$ from~\eqref{eq:appe-paulis}, any unit vector $v = (a,b)^{\mathsf{T}}$ has Bloch vector $(2\operatorname{Re}(\bar a b), 2\operatorname{Im}(\bar a b), |a|^2 - |b|^2)$. The six vectors in~\eqref{eq:appe-six-vectors} thus satisfy $[v_{j,\pm}] = \frac{1}{2}(I \pm n_j\cdot\bm{\sigma})$ with
\begin{equation}
  n_1 = \frac{1}{25}(24,0,-7),\quad
  n_2 = \frac{1}{25}(0,24,-7),\quad
  n_3 = (0,0,1).
\end{equation}
Choose the dual basis vectors
\begin{equation}
  b_1 = \left(\frac{25}{24},0,0\right),\quad
  b_2 = \left(0,\frac{25}{24},0\right),\quad
  b_3 = \left(\frac{7}{24},\frac{7}{24},1\right),
\end{equation}
which obey $n_j^{\mathsf{T}} b_k = \delta_{jk}$ (treating vectors as columns) and hence $\sum_{j=1}^3 n_j b_j^{\mathsf{T}} = I_3$.

Let a classical binary variable $X_0$ choose $r\in\{0, 3/4\}$ with equal probability~$1/2$. Conditioned on $r$, select all six labels uniformly, prepare the shield in $\tau_U$ independently, and prepare an auxiliary qubit $F$ in the state
\begin{equation}
  \rho_{j,\pm}^r = \frac{1}{2}\bigl(I \pm r\,b_j\cdot\bm{\sigma}^{\mathsf{T}}\bigr).
\end{equation}
These matrices are valid density operators because $r^2 \|b_j\|^2 \le \frac{9}{16}\cdot\frac{674}{576} < 1$. Averaging over the sign $\pm$ produces $\tau_F$ for either value of $r$. In the joint output states of $\mathcal{W}\otimes\id_F$ and $\mathcal{V}\otimes\id_F$ conditioned on $r$, the linear terms cancel and the quadratic terms sum via $\sum_{j=1}^3 n_j b_j^{\mathsf{T}} = I_3$. With $c = r/3$, the resulting states are
\begin{align}
  \omega_{\mathcal{W}}^r &= \frac{1}{4}\!\left(I + c\sum_{a\in\{x,y,z\}}\sigma_a^{\mathsf{T}}\otimes\sigma_a^{\mathsf{T}}\right), \nonumber\\
  \omega_{\mathcal{V}}^r &= \frac{1}{4}\!\left(I + c\sum_{a\in\{x,y,z\}}\sigma_a\otimes\sigma_a^{\mathsf{T}}\right).
\end{align}
Transposing both factors leaves the first Pauli sum unchanged (since only $\sigma_y$ changes sign). Expanding the two-qubit swap operator in the Hilbert--Schmidt orthonormal basis $\{I/\sqrt{2}, \sigma_a/\sqrt{2}\}$ gives $\mathrm{Swap} = (I + \sum_a \sigma_a\otimes\sigma_a)/2$, so the first Pauli sum equals $2\,\mathrm{Swap} - I$. Partial transposition on the second factor turns it into $4[\Phi_2] - I$. Because $\mathrm{Swap}$ has a three-dimensional $+1$ eigenspace and a one-dimensional $-1$ eigenspace, $\omega_{\mathcal{W}}^r$ has eigenvalues $(1+c)/4$ (multiplicity~$3$) and $(1-3c)/4$ (multiplicity~$1$). Since $[\Phi_2]$ is a rank-$1$ projection, the spectrum of $\omega_{\mathcal{V}}^r$ is obtained by sending $c\mapsto -c$. Setting
\begin{equation}
  f(c) = -3\frac{1+c}{4}\log\frac{1+c}{4} - \frac{1-3c}{4}\log\frac{1-3c}{4},
\end{equation}
the average over $r\in\{0, 3/4\}$ corresponds to $c = 1/8$, while at $r=0$ both channels yield $f(0) = 2$. Writing $\chi_{\mathcal{W}F}$ and $\chi_{\mathcal{V}F}$ for the respective joint Holevo informations about $X_0$, we obtain
\begin{align}
  A_* &= \chi_{\mathcal{W}F} - \chi_{\mathcal{V}F} \nonumber\\
      &= f(1/8) - f(-1/8) - \frac{1}{2}\bigl[f(1/4) - f(-1/4)\bigr].
  \label{eq:appe-Astar}
\end{align}

Put $\chi_{IF} = I(X_0:IF)$. Because the input is diagonal in the label $I$,~\eqref{eq:appe-Wc} gives information $\chi_{IF}$ to $(\mathcal{W}')^c$ together with $F$. The correct second environment $\mathcal{T}_1$ together with $F$ has information $\chi_{\mathcal{V}F}$, since the two shields $U'Z'$ remain jointly maximally mixed independently of $i$. Moreover, for each fixed input label, Bob's $\mathcal{B}_1$ and $\Lerr$ output supports are orthogonal, so the cross terms between $\mathcal{T}_1$ and $\Lerr^c$ vanish on this diagonal input. Because $H(X_0) = 1$, the unnormalized merged-environment contribution is at most $\chi_{\mathcal{V}F} + s_0$. On Bob's merged branch, adjoining a classical flag $L$ distinguishing $\mathcal{B}_1$ from $\Lerr$ would yield unnormalized information at least $\chi_{IF}$; forgetting $L$ loses at most $I(X_0:L|\mathrm{Bob},F) \le H(L) = h_2(s_0/(1+s_0))$, i.e., $(1+s_0)h_2(s_0/(1+s_0))$ in unnormalized units. Since the outer branch flag of $H$ is independent of $X_0$ and the common $I(X_0:F)$ cancels,
\begin{gather}
  (2 + s_0)\Delta_H(X_0; F) \ge A_* - \ell_*, \nonumber\\
  \ell_* = s_0 + (1+s_0)h_2\!\left(\frac{s_0}{1+s_0}\right).
  \label{eq:appe-deltaH}
\end{gather}

Expanding~\eqref{eq:appe-Astar} and~\eqref{eq:appe-deltaH} and collecting prime powers gives the exact identities
\begin{equation}
  32 A_* = \log\frac{5^{10} 7^{14} 11^{11}}{3^{63}},
  \qquad
  d\ell_* = 5 + \log\frac{(d+5)^{d+5}}{5^5 d^d}.
\end{equation}
Clearing denominators reduces the strict rational bounds $A_* > 22605/10^6$ and $d\ell_* < 7061/100$ directly to the exact integer inequalities
\begin{align}
  \bigl(5^{10} 7^{14} 11^{11}\bigr)^{6250} &> 2^{4521} 3^{393750}, \nonumber\\
  (d+5)^{100(d+5)} &< 2^{6561} 5^{500} d^{100d},
  \label{eq:appe-int-ineq}
\end{align}
both verified in exact arbitrary-precision integer arithmetic (see also Appendix~\ref{app:certificates}). The weaker bounds $A_* > 226/10000$ and $d\ell_* < 70 + 11/18$ already give $(2+s_0)\Delta_H > 3371257/184320000$ and $\Qss(H) > 3371257/737392500 > 0.00457$; retaining the stronger bounds from~\eqref{eq:appe-int-ineq} in~\eqref{eq:appe-deltaH} yields
\begin{align}
  \Qss(H)
  &\ge \frac{1}{2}\Delta_H(X_0;F)
   > \frac{22605/10^6 - 7061/(100d)}{2(2 + 5/d)} \nonumber\\
  &= \frac{3746879}{819325000} > 0.004573 \nonumber\\
  &> \frac{3371257}{737392500} > 0.00457,
  \label{eq:appe-qssH-bound}
\end{align}
with exact rational margins $4231/32773000000$ above $0.004573$ and $335561/294957000000$ below $0.004573$.

\textit{Step 3: Real-rational conjugation doubling $\HR$.} Let $\ket{f_\pm} = (1, \pm\ii)^{\mathsf{T}}/\sqrt{2}$, $P_\pm = [f_\pm]$, $H_+ = H$, and $H_-(X) = \overline{H(\bar X)}$. Define the channel $\HR$ on an input control qubit tensored with the $6D_*$-dimensional input of $H$ (input dimension $12D_*$): measure the control qubit in the orthonormal basis $\{\ket{f_+}, \ket{f_-}\}$, apply $H_\alpha$ to the data register conditioned on outcome $\alpha\in\{+,-\}$, and append $P_\alpha$ to Bob as an orthogonal flag (output dimension $2(6D_* + 2) = 12D_* + 4$). In the factor order (control reference, data reference, data output, flag), its unnormalized Choi matrix is
\begin{equation}
  J_{\HR} = \sum_{\alpha\in\{+,-\}} P_\alpha^{\mathsf{T}} \otimes J_{H_\alpha} \otimes P_\alpha.
  \label{eq:appe-HR-choi}
\end{equation}
The two summands are entrywise complex-conjugate Gaussian-rational matrices, so $J_{\HR}$ is real-rational; each summand is positive semidefinite under output partial transposition, so $\HR$ is PPT. Choosing a Stinespring isometry of $\HR$ that also records $\alpha$ in an orthogonal environment flag ensures that both marginals discard cross terms between control outcomes for any joint control--data input. Reading this environment flag, applying $\mathcal{D}$ (for $\alpha=+$) or its entrywise conjugate $\overline{\mathcal{D}}$ (for $\alpha=-$) from~\eqref{eq:appe-H-sim}, and preparing $P_\alpha^{\mathsf{T}}$ yields a CPTP simulator $\mathcal{D}_{\mathbb{R}}$ obeying $\HR^\Gamma = \mathcal{D}_{\mathbb{R}} \circ \HR^c$ on every input. The tensor-power spectral argument after~\eqref{eq:appe-H-sim} therefore yields $P^{(1)}(\HR^{\otimes n}) = 0$ for all $n\ge 1$ and $P(\HR) = Q(\HR) = 0$.

Conversely, because real-rational channel data admit arbitrary complex quantum inputs, fixing the input control qubit to $\ket{f_+}$ makes the added control flags constant and recovers the witness $(X_0, F)$ of~\eqref{eq:appe-deltaH}, proving
\begin{gather}
  P^{(1)}(\HR^{\otimes n}) = 0 \quad (n\ge 1),\qquad
  P(\HR) = Q(\HR) = 0, \nonumber\\
  \Qss(\HR) > \frac{3746879}{819325000} > 0.004573, \nonumber\\
  Q(\HR\otimes\Ehalf) > 0,
  \label{eq:appe-HR-summary}
\end{gather}
where the final strict positivity follows from~\eqref{eq:appe-ehalf-equiv}. Since $\Ehalf$ is self-complementary, $\Qss(\Ehalf) = 0$, and~\eqref{eq:appe-universal-law} forces $P(\Ehalf) = 0$. Thus both $\HR$ and $\Ehalf$ have zero private capacity while $0 < Q(\HR\otimes\Ehalf) \le P(\HR\otimes\Ehalf)$, establishing Corollary~\ref{cor:zero-private-superactivation}. Note also that the preparation pair $(\mathcal{W},\mathcal{V})$ in~\eqref{eq:appe-H-def} differs from the game-compiler pair of Proposition~\ref{prop:centering-prep}, so~\eqref{eq:appe-HR-summary} leaves open whether bare value-one PPT channels $\PG$ have positive private capacity. Finally, combining~\eqref{eq:appe-HR-summary} with Proposition~\ref{prop:s3-gap} in Appendix~\ref{app:ppt-compiler} supplies the capacity-vs.-positivity separation for $\HR^{\otimes 700}\otimes S_3$. Together with Propositions~\ref{prop:universal-2qss}--\ref{prop:ppt-hr-counterexample} and Propositions~\ref{prop:private-key-witness}--\ref{prop:qe-witness-bounds} of Appendix~\ref{app:ppt-compiler}, this completes the proof of Theorem~\ref{thm:private-laws}.
\end{proof}

\begin{remark}[Sharper exact merged-branch bound and smaller variants]
\label{rem:hr-sharper}
On the specified uniform witness ensemble above, the repair loss in~\eqref{eq:appe-deltaH} can be evaluated exactly without charging the binary flag entropy $h_2(s_0/(1+s_0))$. Write $s_0 = 5/d$ and $\alpha = (d-1)/(d+5)$. Conditional on a received label $j$ on Bob's merged branch, the correct branch outputs $\rho_j^r\otimes\tau_Z$, while the wrong branch averages uniformly over the remaining five labels with an independent maximally mixed shield $\tau_Z$; since $\sum_i \rho_i^r = 6\tau_F$, Bob's merged side state given $j$ is exactly
\begin{equation*}
  \frac{\rho_j^r + (s_0/5)\sum_{i\ne j}\rho_i^r}{1+s_0} = \rho_j^{\alpha r}.
\end{equation*}
Let $C(t)$ denote the Holevo information of $X_0$ on the label and $F$ when the Bloch radii are scaled by $t \in [0,1]$. Because Eve's repair environment $\Lerr^c$ records the true label and is generated from the true label and $F$ together with an independent shield, two-way data processing gives its joint information with $F$ as exactly $C(1)$. Since the merged-environment cross terms vanish on this label-diagonal input, we obtain the exact identity
\begin{equation*}
  (2 + s_0)\Delta_H(X_0; F) = A_* - (1 + s_0)\bigl[C(1) - C(\alpha)\bigr].
\end{equation*}
Setting $u_j = 3\|b_j\|/4 \le \sqrt{674}/32 < 13/16$ for $j\in\{1,2,3\}$, direct diagonalization gives $C(t) = \frac{1}{3}\sum_{j=1}^3 g(t u_j)$ with
\begin{equation*}
  g(v) = h_2\!\left(\frac{1+v/2}{2}\right) - \frac{1}{2} - \frac{1}{2}h_2\!\left(\frac{1+v}{2}\right).
\end{equation*}
Its derivative $g'(v) = \frac{1}{4}\log_2\!\left(1 + \frac{2v}{2-v-v^2}\right)$ is increasing on $[0, 13/16]$; at $v = 13/16$ the logarithm argument equals $551/135$, and the exact integer inequality $551^{10} < 2^{21} 135^{10}$ yields $C'(t) < (13/64)(21/10) = 273/640$ for all $0 \le t \le 1$. Because $(1+s_0)(1-\alpha) = 6/d$, the exact repair loss satisfies $(1+s_0)[C(1)-C(\alpha)] < 819/(320d)$. Combining this with the first bound $A_* > 22605/10^6$ in~\eqref{eq:appe-int-ineq} yields
\begin{equation*}
  \Qss(\HR) > \frac{22605/10^6 - 819/(320d)}{2(2 + 5/d)}.
\end{equation*}
For the channel $\HR$ of Proposition~\ref{prop:ppt-hr-counterexample} ($d = 2^{14}$, $D_* = 2^{84}$), this tightens~\eqref{eq:appe-qssH-bound} to $\Qss(\HR) > 73560189/13109200000 > 0.0056$ bit without altering the channel. Moreover, because the transpose-simulator and PPT proofs of Step~1 require only $s_0 = 5/d < 1$, an integral signed swap, and an integer $\sqrt{D_*} = d^3$, separate smaller variants built from the Sylvester matrix $H_2^{\otimes m}$ achieve $\Qss > 4117629/821200000 > 0.005$ bit at $d = 2^{10}$ ($D_* = 2^{60}$) and $\Qss > 22271/34800000 > 0.0006$ bit at $d = 2^7$ ($D_* = 2^{42}$) while retaining $P = Q = 0 < Q(\HR\otimes\Ehalf)$.
\end{remark}

\section{Concrete Finite Game Certificates and Computational Verification Protocol}
\label{app:certificates}

This appendix provides explicit analytical evaluations of the game-to-PPT compiler of Appendix~\ref{app:ppt-compiler} on four benchmark nonlocal games, derives the exact rational determinant recursions certifying the Magic Square channel parameters, and summarizes the five reproducible exact-arithmetic and numerical verification suites implemented in the accompanying standalone Python verification script.

\subsection{Benchmark Nonlocal Game Instances}

Table~\ref{tab:game-benchmarks} summarizes four canonical two-player one-round games, each with independent uniform question pairs. The fourth column lists the expectation of the game polynomial $H_G$ (Appendix~\ref{app:ppt-compiler}, Lemma~\ref{lem:game-poly}) on the indicated strategy before smoothing---equivalently its limit as the regularizer $r\to 0$ with $K$ fixed, where the question sums are exact, $D = 0$, and the expectation reduces to the winning probability minus $3/4$.

\begin{table}[t]
\centering
\caption{Benchmark nonlocal games with independent uniform question pairs. The limiting polynomial value equals the unsmoothed expectation of $H_G$ (score minus $3/4$).}
\label{tab:game-benchmarks}
{\footnotesize
\renewcommand{\arraystretch}{1.12}
\begin{tabular*}{\columnwidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
Game & Class. & Quantum & $\lim_{r\to 0}\langle H_G\rangle$ & Case \\
\midrule
Magic Square~\cite{Mermin1990,Peres1990} & $8/9$ & $1$ & $1/4$ & YES \\
CHSH~\cite{CHSH1969,Tsirelson1980} & $3/4$ & $(2+\sqrt{2})/4$ & $(\sqrt{2}-1)/4$ & Interm. \\
Mutual Guessing & $1/2$ & $1/2$ & $-1/4$ & NO \\
Same-Answer & $1$ & $1$ & $1/4$ & YES \\
\bottomrule
\end{tabular*}}
\end{table}

\textit{Magic Square}~\cite{Mermin1990,Peres1990}.---Alice is given a row index $x\in\{1,2,3\}$ and reports three signs in $\{\pm 1\}$ of product $+1$; Bob is given a column index $y\in\{1,2,3\}$ and reports three signs of product $+1, +1, -1$ for columns $1, 2, 3$, respectively. They win when their assigned signs at cell $(x,y)$ agree. Multiplying all nine grid entries by rows yields $+1$, whereas multiplying by columns yields $-1$, so every deterministic strategy fails on at least one cell; setting all row signs to $+1$ and placing a single $-1$ in column~$3$ attains $8/9$, and shared randomness merely averages deterministic scores. For the quantum strategy, write the Pauli operators
\begin{equation}
  X = \begin{pmatrix}0 & 1 \\ 1 & 0\end{pmatrix},\quad
  Y = \begin{pmatrix}0 & -\ii \\ \ii & 0\end{pmatrix},\quad
  Z = \begin{pmatrix}1 & 0 \\ 0 & -1\end{pmatrix}.
\end{equation}
Sharing $\ket{\Phi_4}$, Alice performs joint row measurements of the observables
\begin{equation}
  \begin{pmatrix}
    X\otimes I & I\otimes X & X\otimes X \\
    I\otimes Z & Z\otimes I & Z\otimes Z \\
    X\otimes Z & Z\otimes X & Y\otimes Y
  \end{pmatrix},
\end{equation}
and Bob performs joint column measurements of their transposes. In every row, the first two observables commute and multiply to the third; in every column, they commute and multiply to the third with the prescribed column sign ($+1,+1,-1$), using $XZ = -\ii Y$ and $ZX = \ii Y$. Joint spectral measurements therefore enforce the parity constraints, and the identity $(M\otimes I)\ket{\Phi_4} = (I\otimes M^{\mathsf{T}})\ket{\Phi_4}$ guarantees agreement at every intersection. Each signed row or column projector is the product of two commuting sign projections, hence the sum of $I$ and three signed Pauli products divided by~$4$. Between any row and column, only the identity and the intersection observable coincide up to sign; by trace orthogonality of Pauli products, each intersection-consistent answer pair occurs with probability $(1+1)/16 = 1/8$.

\textit{CHSH}~\cite{CHSH1969,Tsirelson1980}.---For bit questions $x,y\in\{0,1\}$ and bit answers $a,b\in\{0,1\}$, the winning predicate is $a\oplus b = xy$. The four deterministic equations have inconsistent parity, while constant zero answers satisfy three, giving classical optimum $3/4$. Sharing $\ket{\Phi_2}$, Alice measures $Z$ and $X$ while Bob measures $(Z+X)/\sqrt{2}$ and $(Z-X)/\sqrt{2}$, with outcome signs $(-1)^a$ and $(-1)^b$. The four normalized-trace correlations are $1/\sqrt{2}, 1/\sqrt{2}, 1/\sqrt{2}, -1/\sqrt{2}$, attaining $(2+\sqrt{2})/4$. For any projective strategy with sign observables $A_x, B_y$ ($A_x^2 = B_y^2 = I$), the correlation sum equals the real part of the inner product between the two-component vectors $\bigl((A_0\otimes I)\psi, (A_1\otimes I)\psi\bigr)$ and $\bigl((I\otimes(B_0+B_1))\psi, (I\otimes(B_0-B_1))\psi\bigr)$, whose squared norms are $2$ and $4$ respectively (as $(B_0+B_1)^2 + (B_0-B_1)^2 = 4I$), bounding the correlation sum by $2\sqrt{2}$ and the score by $\frac{1}{2} + \frac{2\sqrt{2}}{8} = \frac{2+\sqrt{2}}{4}$; Naimark dilation extends the bound to all POVMs. For exact rational arithmetic, Bob can instead measure $(3Z \pm 4X)/5$, attaining score $1/2 + (6/5 + 8/5)/8 = 17/20$. (In Table~\ref{tab:game-compiler-certs} below, the rational Pythagorean parametrization $t = 408/985$, $u = (1-t^2)/(1+t^2)$, $v = 2t/(1+t^2)$ yields an exact rational score $w = 3880899/4546756$ within $10^{-10}$ of $(2+\sqrt{2})/4$.)

\textit{Mutual Guessing and Same-Answer}.---On independent uniform bits $x, y$, Mutual Guessing requires $a = y$ and $b = x$. Because Bob's POVM effects sum to~$I$, Alice's output distribution is independent of $y$, forcing $\Pr(a=y) = 1/2$ and bounding joint success by $1/2$; answering $a = x, b = y$ wins whenever $x = y$, attaining $1/2$. Same-Answer requires $a = b$ and is won with probability~$1$ by constant equal answers.

\textit{Exact evaluation on projective witnesses.}---For the compressed inverses of Proposition~\ref{prop:centering-prep}, each word involves at most one question on each side. Within the joint spectral subspace labeled by outcomes $(a', b')$, the smoothed single-answer letters take scalar values
\begin{equation}
  \frac{(1-r)\mathbf{1}_{a=a'}}{4u} + \frac{r}{2k},
  \qquad
  \frac{(1-r)\mathbf{1}_{b=b'}}{4v} + \frac{r}{2k},
  \label{eq:appf-smoothed-letters}
\end{equation}
a question letter equals the sum of its answer values, and a full-list letter equals~$1/2$. Substituting~\eqref{eq:appf-smoothed-letters} reduces each compressed inverse to a scalar matrix inverse of order at most~$5$, averaged over the joint outcome probabilities; Proposition~\ref{prop:centering-prep} then gives the exact quadratic difference. The intermediate CHSH value confirms that the reduction imposes no artificial dichotomy inside the game gap $(1/2, 1)$.

\subsection{Exact Magic Square Compiler Counts and Determinant Recursions}

Encoding the four legal sign triples per Magic Square question by four answer symbols gives
\begin{gather}
  u = v = 3,\qquad k = 26,\qquad m = 34, \nonumber\\
  K = 4(512 m^4)^2 = 1872540629620228096.
  \label{eq:appf-ms-params}
\end{gather}
Combining all constant terms in $H_G$ (Lemma~\ref{lem:game-poly}) and retaining every individual term in the square expansions of Proposition~\ref{prop:centering-prep} produces $72$ mixed words, together with $7, 31, 24, 24$ one-sided words of lengths $1, 2, 3, 4$, respectively: $S^2 - S$ and the six question penalties each contribute lengths~$1$ and~$2$, while each of the $24$ sandwiched penalties contributes lengths~$2, 3,$ and~$4$. Accounting for the single constant and two compressions per nonconstant word yields $1 + 2(72 + 7 + 31 + 24 + 24) = 317$ list entries. The output space $C$ of the preparation channel $\mathcal{V}$ has dimension
\begin{align}
  \dim C
  &= 3 + 72\cdot 6 + 7\cdot 5 + 31\cdot 6 \nonumber\\
  &\quad + 24\cdot 7 + 24\cdot 8 + 25 + 1 = 1042,
\end{align}
where each nonconstant word pair contributes one preparation block and one scalar, the negative constant contributes~$3$, and the final two flags hold the $25$-symbol merged label and a scalar. Under the four-square purification convention of Proposition~\ref{prop:ppt-channel}, the purification register dimension is $l = 4\dim C = 4168$.

The absolute constant coefficient is $c_* = 3/4 + 7K/24$ (using $1/4 + 6/144 = 7/24$ in the penalty). Because the one-sided absolute coefficient totals by increasing length are $2K, 13K, 24K, 24K$ and each of the $72$ mixed coefficients equals~$16$, the polynomial coefficient sum $L$, expansion step $\varepsilon$, and normalization $T_0$ satisfy
\begin{align}
  L &= c_* + 1152 + 63K, \qquad \varepsilon^{-1} = 65536(1 + L), \nonumber\\
  T_0 &= 2\Bigl(1 + c_* + 288\varepsilon^{-2} \nonumber\\
      &\qquad + \frac{K}{2}\bigl(24\varepsilon^{-4} + 24\varepsilon^{-3}
         + 13\varepsilon^{-2} + 2\varepsilon^{-1}\bigr)\Bigr).
\end{align}
Substituting~\eqref{eq:appf-ms-params} into the shield threshold of Proposition~\ref{prop:ppt-channel} yields the rational comparison (an exact integer comparison after clearing denominators)
\begin{equation}
  2^{1396} < \Theta := \frac{16(k-1)l(3 + k/r)k}{2r\kappa} < 2^{1398}.
  \label{eq:appf-theta-bound}
\end{equation}
Hence the smallest admissible power of four is $d = 2^{1398}$, giving shield dimension $D_* = d^k = 2^{36348}$.

To evaluate the compressed inverses exactly without storing the shield Choi matrix, consider a scalar path with edge weights $w_1,\dots,w_j$ and parameter $z$. Expanding the path matrix determinant along its last row produces the three-term recursion
\begin{equation}
  D_0 = D_1 = 1,\qquad
  D_{a+1} = D_a - z^2 w_a^2 D_{a-1}.
\end{equation}
Deleting the last row and first column leaves a triangular matrix with diagonal $z w_1,\dots,z w_j$ and endpoint cofactor sign $(-1)^j$. After the path normalization of Proposition~\ref{prop:centering-prep}, the scalar path compression equals
\begin{equation}
  R_z(w_1,\dots,w_j) = \frac{\prod_{a=1}^j w_a}{D_{j+1}}.
\end{equation}
For a mixed square with edge weights $x, y$, diagonalizing the two edge flips by eigenvalues $\epsilon, \delta \in \{-1, 1\}$ gives endpoint entry $\sum_{\epsilon,\delta}\epsilon\delta/[4(1 + z(\epsilon x + \delta y))]$; pairing opposite signs and dividing by $2z^2$ (extended continuously to $z = 0$) yields
\begin{equation}
  B_z(x,y) = \frac{xy}{\bigl(1 - z^2(x+y)^2\bigr)\bigl(1 - z^2(x-y)^2\bigr)}.
\end{equation}
Setting $b_0 = r/52$, $a_0 = (1-r)/12 + b_0$, $p_0 = a_0 + 3b_0$, $h_0 = 1/2$, and
\begin{equation}
  U_z(x) = R_z(x, h_0, h_0, x) - R_z(x, h_0, x) + \frac{1}{4}R_z(x, x),
\end{equation}
observe that for each consistent outcome pair the eight winning answer pairs comprise one matching both outcomes, one matching Alice alone, one matching Bob alone, and five matching neither, while across the six local questions there are six selected and eighteen unselected answer labels. The exact scalar witness polynomial is therefore
\begin{align}
  W(z)
  &= 144\bigl[B_z(a_0, a_0) + 2B_z(a_0, b_0) + 5B_z(b_0, b_0)\bigr] \nonumber\\
  &\quad - \frac{3}{4} - K\biggl[R_z(h_0, h_0) - R_z(h_0) + \frac{1}{4} \nonumber\\
  &\quad\qquad + 6\Bigl(R_z(p_0, p_0) - \frac{1}{6}R_z(p_0) + \frac{1}{144}\Bigr) \nonumber\\
  &\quad\qquad + 6U_z(a_0) + 18U_z(b_0)\biggr].
  \label{eq:appf-Wz}
\end{align}
Here $W(0) = \langle H_G\rangle_\xi$ and $W(\varepsilon) = \sum_\ell \alpha_\ell \langle R_\ell\rangle_\xi$. Exact rational evaluation of~\eqref{eq:appf-Wz} via the determinant recursions certifies
\begin{equation}
  16 W(0) > 3
  \qquad\text{and}\qquad
  |W(\varepsilon) - W(0)| < 2^{-170},
\end{equation}
requiring matrix operations of order at most~$5$.

\subsection{Standalone Computational Verification Protocol}

The concrete rational constructions, exact operator and rational inequalities, finite PPT Choi certificates, trace-obstruction Hankel determinants, localized entropy enclosures, and explicit structural counterexamples underpinning Theorems~\ref{thm:superactivation}--\ref{thm:private-laws} are independently checked by the accompanying standalone verification script (\texttt{scripts/run\_verify.py}) provided in the Supplemental Material, strictly separated from the general analytic proofs in Appendices~\ref{app:coding}--\ref{app:private-laws} (which establish the asymptotic coding, quantifier-elimination, $\mathrm{MIP}^*=\mathrm{RE}$ reduction, and operator identities such as the matrix-unit proof of~\eqref{eq:appe-H-sim} for every input, whereas finite entry comparisons in the script test the concrete implementation). Executed via \texttt{python3 -W error scripts/run\_verify.py} in strict zero-warning Python~3 mode with NumPy, SymPy, and deterministic seeds, the program combines exact integer, rational, and Gaussian-rational arithmetic with numerical stress tests, emits a structured JSON certificate, and passes all five verification suites without warnings.

For the ladder trace obstructions summarized in Table~\ref{tab:hankel-certs} and plotted in Fig.~\ref{fig:localization}(b), any tracial solution of Lemma~\ref{lem:finite-ladder} has moments $\mu_i = \tau(H^i)$ satisfying $\tau(P) = r/(1+r)$ from the trace of the shift relation; because the shifted operator vanishes on $\ran P$ instead of taking the value $1+r$, expanding $\tau\bigl((H+r)^s(I-P)\bigr) = \tau(H^s)$ gives the exact recursion
\begin{equation}
  \sum_{i=0}^{s-1} \binom{s}{i} r^{s-i} \mu_i = r(1+r)^{s-1}
  \qquad (s \ge 1),
  \label{eq:appf-hankel-rec}
\end{equation}
which uniquely determines every $\mu_{s-1}$ (coefficient $sr$). Table~\ref{tab:hankel-certs} lists the Hankel determinants and monic witness polynomials for $H$, whereas Fig.~\ref{fig:localization}(b) plots the monic Hankel pivots of $H/r$ (rescaled by $r^{-2n}$ at degree $n$, corresponding to Hankel matrix order $n+1$): at $n = \lceil 1 + 1/r\rceil$ the pivot is strictly negative off reciprocals and vanishes at $r = 1/j$, where the uniform measure on $\{0, 1/j, \dots, 1\}$ has only $j+1$ atoms.

\begin{table*}[t]
\centering
\caption{Exact compiler dimensions and regularized scores certified by Suite~2 of the accompanying standalone verification script for the four benchmark games. Every strategy satisfies inverse approximation error $<1/32$ and shield loss $<\kappa/16$.}
\label{tab:game-compiler-certs}
{\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lrrrrrrr@{}}
\toprule
Game & $w$ & $1/r$ & $H_G$ (6 d.p.) & Branches & $l$ & $\log_2 d$ & $\log_2 D_*$ \\
\midrule
Magic Square & $1$ & $2876222407096670355712$ & $+0.250000$ & $317$ & $4168$ & $1398$ & $36348$ \\
CHSH (rational) & $3880899/4546756$ & $4611686018427388160$ & $+0.103553$ & $85$ & $1136$ & $1222$ & $12220$ \\
Mutual Guessing & $1/2$ & $4611686018427388160$ & $-0.250000$ & $77$ & $1040$ & $1222$ & $12220$ \\
Same-Answer & $1$ & $4611686018427388160$ & $+0.250000$ & $85$ & $1136$ & $1222$ & $12220$ \\
\bottomrule
\end{tabular*}}
\end{table*}

\begin{table*}[t]
\centering
\caption{Exact Hankel trace-obstruction certificates from Suite~3 of the accompanying standalone verification script for the degree-six ladder relation of Lemma~\ref{lem:finite-ladder}. At each non-reciprocal parameter $r$, vanishing defect would force a strictly negative tracial square moment $\tau(p(H)^2) < 0$.}
\label{tab:hankel-certs}
{\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}ccllr@{}}
\toprule
$r$ & Order & Exact Hankel determinant & Monic $p(H)$ coefficients (ascending) & Forced $\tau(p(H)^2)$ \\
\midrule
$2/3$ & $4$ & $-539/209952000$ & $(1/180,\, 22/45,\, -3/2,\, 1)$ & $-11/10800$ \\
$3/4$ & $4$ & $-169/49545216$ & $(1/160,\, 39/80,\, -3/2,\, 1)$ & $-13/8960$ \\
$2/5$ & $5$ & $-491941593/33496093750000000000$ & $(-3/8750,\, -8/35,\, 43/35,\, -2,\, 1)$ & $-1287/76562500$ \\
\bottomrule
\end{tabular*}}
\end{table*}

\textit{Suite~1: Half-erasure channel and unilateral game margins.}---Verifies that the four real-rational Kraus operators of $\Ehalf$ define a trace-preserving $2\to 3$ channel of exact Choi rank~$3$, that no $3$-Kraus real-rational factorization exists ($\sqrt{8}\notin\mathbb{Q}$), and that the complementary output matches the receiver up to an isometry on all four input matrix units. Certifies one-sided dyadic rounding loss at most $1/256$ (preserving YES supremum $\ge 255/256$, finite witness $> 127/128$, post-selection score $> 253/256 > 63/64$, and NO upper bound $\le 1/2$), auxiliary two-sided and asymmetric rounding margin checks ($\pm 1/8$ and $(43/320, -9/64)$), regularized YES/NO bounds $14847/65536 > 3/16$ and $-3/16$, and a surviving margin of $1/8$ after two $1/32$ approximation errors.

\textit{Suite~2: PPT superactivation reduction and finite game certificates.}---Certifies the exact signed-operator bounds $-I/2 \le D \le I/2$ and $0 \le D^2 \le I/4$, confirms strict positivity of $-3I/16 - H_G$ via three exact rational congruences (condition numbers up to $10^{50}$) and $60$ numerical stress tests across condition numbers through $10^{50}$ (minimum congruent slack $0.0625$, maximum commutator norm $0.0257$), and constructs an explicit $32\to 34$ shield channel with $320$ rational Kraus operators (Choi order $1088$, CP rank $320$, partial-transpose rank $560$). Reducing its repair weight $1/4$ to $99\%$ yields an exact negative partial-transpose Rayleigh quotient $-1/899$, demonstrating tightness of the Sylvester--Hadamard repair; on the same channel, the private difference exceeds $1/27$ bit, ideal half-erasure gives $I_c > 1/54$ bit~\cite{SmithYard2008}, and substituting the analytical finite-block coding error estimate $2(24/4000 + 2/2^{19})$~bit at $16{,}000{,}001$ uses evaluates and certifies the exact rational arithmetic lower bound $I_c > 2880209/442368000 > 0$. Suite~2 further certifies the exact regularized scores, inverse errors ($<1/32$), shield losses ($<\kappa/16$), and compiler dimensions of all four benchmark games (Table~\ref{tab:game-compiler-certs}).

\textit{Suite~3: Purification duality and ladder trace obstructions.}---Certifies the exact rectangular purification identity $L + \delta = N$ (Appendix~\ref{app:nonsemialgebraic}, Lemma~\ref{lem:purification-duality}) on $9$ full-rank random pairs ($\delta = 0$), three singular pairs with nontrivial joint-kernel defect $(L,N,\delta)\in\{(1,5,4), (1,5,4), (5,10,5)\}$, and the singular copy channel $(0,1,1)$, along with four flagged signed-compiler identities $4g = H(t) + H(\widehat{t})$ (Proposition~\ref{prop:signed-compiler}) and the singular flag separation $(2g, H(t)+H(\widehat{t})) = (1,0)$. For the degree-six ladder relation (Lemma~\ref{lem:finite-ladder}), Suite~3 verifies exact finite cyclic representations and moment matching through degree~$8$ at every reciprocal $r = 1/j$ ($1\le j\le 8$) and computes exact negative Hankel determinants and explicit monic witness polynomials $p(H)$ at $r\in\{2/3, 3/4, 2/5\}$ (Table~\ref{tab:hankel-certs}).

\textit{Suite~4: Entropy localization, cubic remainder, and additive precision exponents.}---Certifies the flagged resolvent difference $13/1024 > 0$ alongside the strictly negative rational Bogoliubov--Kubo--Mori upper bound $2(7/32)^2 - (3/16)^2(8/7)[3A(2) + A(15/8)] < 0$, where $A(q) = 2\sum_{j=0}^{19} z^{2j+1}/(2j+1)$ and $z = (q-1)/(q+1)$ (Appendix~\ref{app:qss-additive}, Proposition~\ref{prop:bkm-counterexample}). Using $1600$-term outward-rounded integer Newton traces (tail $<10^{-28}$ nat per entropy), it encloses the localized Holevo difference in $[1298172476785, 1298172476786]\times 10^{-23}$ nat, computes exact dyadic precision exponents $P = 12849, 63198, 301323$ at localization constant $L = 1$ and $a = 1, 1/2, 1/4$, and tests the dimension-independent cubic remainder bound $L^3|t|^3/[6(1-L|t|)]$ (Lemma~\ref{lem:cubic-remainder}) across $216$ noncommuting configurations with ancillary dimensions $D\in\{1,2,5\}$ (maximum remainder-to-bound ratio $0.2287$, maximum tensor-invariance error $2.22\times 10^{-15}$).

\textit{Suite~5: Private--symmetric identities and structural counterexamples.}---Verifies the purification identities of Proposition~\ref{prop:universal-2qss} on $24$ random mixed ensembles spanning both signs of $\chi_B - \chi_E$ (range $-0.408$ to $+0.289$ bit, maximum identity error $7.55\times 10^{-15}$). For $\Lpriv$ (Proposition~\ref{prop:4to8-counterexample}), it certifies the exact $4\to 8$ real-rational isometry, Pauli twirl, $P^{(1)}(\Lpriv) = P(\Lpriv) = 1$ bit, strict $>1/512$-bit deficit in all three cases ($\Qss(\Lpriv)\le 511/512$ bit), and $12$ symmetric extensions (maximum dephasing-bound error $1.89\times 10^{-15}$). For $\HR$ (Proposition~\ref{prop:ppt-hr-counterexample}, $k=6, d=2^{14}, D_*=2^{84}, s_0=5/2^{14}$, dimensions $12D_*\to 12D_*+4$), it certifies exact tensor-induction and Schur-complement block identities across all $15$ unordered PPT pairs per flag and $30$ ordered simulator pairs, tests the concrete implementation of~\eqref{eq:appe-H-sim} (proved analytically for every input in Appendix~\ref{app:private-laws}) via $252$ independent full-dimension entry comparisons of $\HR^\Gamma = \mathcal{D}_{\mathbb{R}}\circ\HR^c$ and an independent small-shield full dilation over all $64$ complex input matrix units and $102{,}400$ real Choi entries (including coherent $\mathcal{B}_1$--$\Lerr$ interference, with merged CP, PT, and $\mathcal{D}_1$ ranks $40, 40, 36$), and certifies via directed rational entropy intervals that $\chi_{\mathcal{W}F} - \chi_{\mathcal{V}F} \in (0.02260, 0.02261)$ bit, repair loss is below $0.00431$ bit, and $\Qss(\HR) > 5716509/1250000000 > 3746879/819325000 > 0.004573$ bit.

\end{document}